\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[a4paper,hmargin=23mm,vmargin=24mm,headsep=6mm,footskip=28pt]{geometry}
\usepackage[shortlabels]{enumitem}

\usepackage{xcolor}
\definecolor{internal}{RGB}{19,63,102}
\definecolor{external}{RGB}{17,83,92}
\usepackage[colorlinks=true,linkcolor=internal,citecolor=external,
 urlcolor=external,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Curve counts and mirror symmetry from loop cohomology},
 pdfsubject={Enumerative reconstruction, periods and mirror lattices},
 pdfauthor={Loops and Mirrors project}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{locallemma}{Lemma}
\newtheorem*{mainconnection}{Theorem D$'$}
\newtheorem*{mainsurface}{Theorem E$'$}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\pt}{\mathrm{pt}}
\providecommand{\llbracket}{\mathopen{[\![}}
\providecommand{\rrbracket}{\mathclose{]\!]}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\QH}{\mathrm{QH}}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\B}{\mathcal B}
\newcommand{\U}{\mathcal U}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexg}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\one}{\mathbf 1}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Ga}{\widehat\Gamma}
\newcommand{\cO}{\mathcal O}

\newcommand{\cV}{\mathcal V}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\can}{\mathrm{can}}
\newcommand{\Kf}{K^0_{\mathrm{top,fr}}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Yuk}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}

\newcommand{\Iper}{\mathcal I}

\newcounter{articlepart}
\renewcommand{\thearticlepart}{\Roman{articlepart}}
\newcommand{\articlepart}[2]{%
  \clearpage\refstepcounter{articlepart}\label{#1}%
  \addcontentsline{toc}{part}{\protect\tocpart{Part}{\thearticlepart}{#2}}%
  \begin{center}
  {\normalfont\scshape Part \thearticlepart\par}\vspace{5pt}
  {\large\bfseries #2\par}
  \end{center}\nobreak}
\makeatletter
\renewcommand{\l@part}[2]{%
  \addpenalty{-200}\addvspace{.65\baselineskip}\noindent
  {\bfseries #1\hfill #2\par}\nobreak}
\renewcommand{\tocpart}[3]{#1~#2.\quad #3}
\makeatother

\newcommand{\topic}[1]{%
  \par\addvspace{.45\baselineskip}\indent\textbf{#1.}\enspace\ignorespaces}

\title{Curve counts and mirror symmetry from loop cohomology}
\author[Nero Budur]{Nero Budur
  \lowercase{(contributor)}\textsuperscript{*}}
\thanks{\textsuperscript{*}The AI content has not been
verified by a human. There is no author yet.}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{January 5, 2027}
\begin{document}
\begin{abstract}
This article continues the {\it Loops and Mirrors} project with further applications of formal-loop cohomology together with its  fusion product to enumerative geometry and mirror symmetry. Let $M$ be a smooth complex Fano manifold with an admissible maximal
boundary $D$. 
Given the dimension
and even Betti sum, we recover Gromov--Witten theory in every
genus by numerical curve class from the coefficients of the unit
in finitely many fusion products of marked contact classes in
degree-zero loop cohomology of $M\setminus D$, expanded in the theta basis.
The Loop--Floer comparison gives the same reconstruction from
symplectic cohomology.

We identify the quantum differential equations with those for
integrals on the loop mirror. A signed intersection of mirror
cycles fixes the scale of integration. We also give an independent
proof of the conifold eigenvalue conjecture for all
positive-dimensional Fano manifolds.

For every smooth anticanonical divisor in a Fano manifold of
dimension at least two, we find rational curves meeting
it at exactly two points of the source with any prescribed
positive rational ratio of contact orders. We also count curves
on the divisor itself. Given the marked ambient cup algebras,
six osculating lines for the quintic and two tangent lines for
the bicubic suffice in every positive degree through genera $60$ and $36$, respectively.

For smooth anticanonical threefolds in products of del Pezzo
surfaces of degrees at least two we construct compact mirrors,
identify their middle homology over $\Z$ and prove arithmeticity
of monodromy for a general pencil. For the toric pairs we
answer a question of Iritani on the mirror lattice.
\end{abstract}
\maketitle
\begingroup
  \linespread{.95}\selectfont
  \tableofcontents
\endgroup

\hypersetup{bookmarksdepth=2}
\section{Introduction}\label{sec:introduction}

\subsection{The Loops and Mirrors project}\label{ss:intro-loops}

This paper continues the \emph{Loops and Mirrors} project, which 
initiated with \cite{LM}, with further applications to enumerative geometry and mirror symmetry. The starting point
of the project is that formal loops on a complex algebraic variety
carry information about its symplectic geometry, its mirror and
the curves it contains. We recall how these three aspects of the
project came together.

\topic{Formal loops and fusion}
A formal loop in an affine variety $X$ over $\C$ is given in
coordinates by Laurent series satisfying the equations of $X$.
An \emph{arc} is a loop without poles. More precisely, over a
$\C$-algebra $S$ the source of a loop is $\Spec S(\!(w)\!)$
and that of an arc is $\Spec S\llbracket w\rrbracket$.
Bounding the poles gives a sequence of spaces starting with
the arcs. For smooth $X$ one takes normalized Borel--Moore
complexes at these stages and passes to the limit to obtain
the loop cohomology $\LH^*(X)$ \cite[Theorem~1.1 and \S\S4, 10--11]{LM}.

The product is called \emph{fusion}. Think of two Laurent
expansions at distinct points of a line. While the points
are distinct we may choose the expansions independently.
As the points coalesce, we specialize the exterior product
of the two classes to the common point. The class of the
arcs is the unit.

For example, a complex loop in $\mathbf G_m=\C^\times$ has
the form $w^a u(w)$ with $a\in\Z$ and $u(w)$ an invertible power
series. In $(w-s)^a(w-t)^{a'}$ the two orders become $a+a'$
when $s=t$. Writing $y^a$ for the class of order $a$, with
the grading given by the volume form $dx/x$, we obtain
\cite[Proposition~10.11, (113)]{LM}
\[
 y^a y^{a'}=y^{a+a'},\qquad
 \LH^0_{dx/x}(\mathbf G_m;\C)=\C[y,y^{-1}].
\]
Extracting the coefficient of the unit here means taking the
constant term of a Laurent polynomial.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<9\baselineskip\newpage\fi
\topic{The affine Loop--Floer conjecture}
In symplectic geometry the loops that enter Floer theory are
periodic trajectories of Hamiltonian systems. For a smooth
connected complex affine variety $X$ of positive dimension,
such trajectories give rise to its symplectic cohomology
$\mathrm{SH}^*(X)$. In \cite{LM} we conjectured that formal
loops compute this invariant. We proved the conjecture in
\cite[Theorem~1.1]{LF}, obtaining an isomorphism
\[
           \LH^*(X;\Q)\simeq\mathrm{SH}^*(X;\Q).
\]
In general the grading is by parity. A nowhere vanishing
algebraic volume form $\Omega$ on $X$ gives integer gradings
on both sides and the comparison respects them.
Fusion corresponds to the product defined by a sphere with
three punctures. Rotating the parameter of a formal loop
corresponds to moving the starting time along a Hamiltonian
orbit. The isomorphism respects the products and the
Batalin--Vilkovisky (BV) operators induced by rotation.

\topic{The loop mirror}
One of the main motivations for introducing loop cohomology
was to construct mirrors. We describe the construction in the
setting used in this paper.
Throughout the Introduction $M$ is a smooth connected complex
projective Fano variety of dimension $n>0$. Thus $-K_M$ is ample.
Put
\[
 c=c_1(TM),\qquad d(\beta)=c\cdot\beta,\qquad
 b=\sum_j\dim_\Q H^{2j}(M;\Q).
\]
Here $\beta$ belongs to the lattice $\Lambda$ of numerical
curve classes. The \emph{numerical marking} gives a basis of
the numerical divisor lattice and the coordinates of $c$ in
it. We label a curve by its intersections with this basis.
We sum invariants over homology classes with the same label.
Such classes differ only by torsion since divisors span
$H^2(M;\Q)$ by Kodaira vanishing and the exponential sequence.

A smooth divisor $E\in|-K_M|$ gives a single contact order at
each point of intersection. We use it to prescribe tangencies.
For a different purpose we use a \emph{maximal boundary}, a
reduced simple normal crossings divisor
$D=\sum_{i=1}^r D_i\in|-K_M|$ with a zero-dimensional stratum.
At such a point the components are the coordinate hyperplanes
in local coordinates. We can vary the weights of these
components independently. We assume the existence of each
divisor only where indicated. When both occur on $M$, we
require no degeneration of $E$ to $D$.

Take a maximal boundary $D$. The complement $X=M\setminus D$
is affine since $D$ is ample. A volume form $\Omega$ with
$\Div_M\Omega=-D$ gives integer gradings on both cohomologies.
Since $K_M+D$ is trivial and $D$ is ample, $(M,D)$ is a
positive log Calabi--Yau pair. In \cite[\S16]{LM} we constructed the
\emph{loop mirror} of $X$ by taking the degree-zero classes as
its regular functions, with fusion as multiplication. Write
$A=\LH^0_\Omega(X;\C)$ and $Y=\Spec A$. The affine Loop--Floer
comparison gives
\[
 \boxed{\displaystyle
     Y=\Spec\LH^0_\Omega(X;\C)
       \simeq\Spec\mathrm{SH}^0_\Omega(X;\C).}
\]
\textbf{Thus the loop mirror is the affine mirror of $X$ determined
by its $\Omega$-graded symplectic cohomology.} This identification
holds in every dimension and allows singular mirrors. We call $Y$
the loop mirror, or simply the mirror of $X$.

For instance, the computation for $\C^\times$ above gives
$\C^\times$ again as its mirror. More generally, when $Y$ is
smooth the polyvector comparison \cite[Theorem~1.8]{LM} and the
affine Loop--Floer comparison give an isomorphism of BV algebras
\[
 \mathrm{SH}^*_\Omega(X;\C)
    \simeq \Gamma\left(Y,\textstyle\bigwedge^\bullet T_Y\right).
\]
The exterior product of polyvector fields and divergence with
respect to the mirror volume form thus describe the product and
rotation on the entire symplectic cohomology of $X$.

\topic{The enumerative mirror}
Gross, Hacking and Keel \cite[Conjecture~0.12]{GHKfirst}
proposed recovering the mirror of a log Calabi--Yau surface
from degree-zero symplectic cohomology. Gross and Siebert
\cite[Conjecture~1.28]{GS} predicted an identification of
their algebra of functions, defined by counting rational curves,
with degree-zero symplectic cohomology after a suitable change
of coefficients. It was through the loop mirror that we
established this identification for positive log Calabi--Yau
pairs with maximal boundary.

By properness a complex loop in $X$ extends across its puncture
in $M$. Its contact orders with the $D_i$ and the connected
component of the stratum containing its centre label a basis
element $\theta_p$ of $A$ \cite[Theorem~1.6]{LM}. These functions
on $Y$ are the \emph{theta functions}. The algebra $A$ is finitely
generated \cite[Theorem~16.4]{LM}. Write $\theta_0=1$ and use
$\theta_i$ for simple contact with $D_i$ alone. On $\C^\times$
the signed orders add. A zero and a pole can therefore cancel.
More generally, the total contact order of the output can be
smaller than the sum of the two input orders. A rational curve
or a sum of rational curves can account for the difference
\cite[Lemma~3.2]{LMP}.

To retain the numerical class of each such contribution, we
record it in the product by a monomial $Q^\beta$
\cite[Theorem~E]{ILM}. We call the coefficient of $\theta_0$
in the theta basis the \emph{loop trace} $\eps$
\cite[Definition~18.1]{LM}. For a character
$\chi\colon\Lambda\to\C^\times$ set $Q^\beta=\chi(\beta)$
and denote the resulting mirror and trace by $Y_\chi,\eps_\chi$.
Unless specified, $\chi=1$, so $Y=Y_1$. In this specialization
we sum over curve classes.

At $\chi=1$ we first compared the traces of products of two
and three theta functions with those of Gross and Siebert
\cite{GS,GS2} and identified the algebras for smooth $Y$
\cite[Theorems~19.4 and~1.9]{LM}. The intrinsic
comparison \cite[Theorems~D and~E]{ILM} removed the smoothness
assumption and identified the multiplication coefficients
class by class with counts of punctured logarithmic rational
curves. Setting $Q^\beta=1$ and applying the affine Loop--Floer
comparison gives the predicted identification with
$\mathrm{SH}^0_\Omega(X)$ \cite[Corollary~1.5]{LF}.

Thus the same multiplication describes collisions of formal
loops, products of Hamiltonian orbits and counts of rational
curves. For $k\ge2$ the trace of a product of $k$ theta functions
of nonzero contact records logarithmic point descendants, both
before and after summing over classes
\cite[Theorem~E(iv) and Theorem~D, (5)]{ILM}.
At $\chi=1$ the trace pairing $(f,g)\mapsto\eps(fg)$ is
nondegenerate \cite[Theorem~E]{ILM}. When the simple contacts
generate $A$, a polynomial $f$ in them vanishes on the mirror
precisely when the coefficient of the unit in $fg$ vanishes
for every monomial $g$ in these contacts.

\topic{The projective Loop--Floer conjecture}
We next turned to the compactification $M$. Its quantum
multiplication deforms the cup product by counts of rational
curves subject to three incidence conditions. Multiplication
by divisors supplies the matrices of a differential system,
the \emph{quantum connection}. In \cite{LMP} we defined
projective loop cohomology and conjectured that it computes
small quantum cohomology. The construction bounds poles using
a very ample multiple of $D$ and deforms fusion by allowing
extra marked points with incidence conditions
\cite[Definition~2.1 and Theorems~A--C]{LMP}.

The projective Loop--Floer comparison \cite[Theorems~A and~D]{LFP}
proved the conjecture and recovered the small quantum connection
in divisor directions, with numerical curve variables. It also
gave the small $J$-function and the genus-zero descendants with
at most two insertions in nonzero numerical classes
\cite[Corollary~8.2]{LFP}. Allowing more insertions gives the
big quantum product, its pairing, its differential equations
and their normalized fundamental solution
\cite[Theorems~D and~E, \S15]{Big}.

\topic{The potential on the mirror}
The boundary components mark functions on the mirror of $X$.
Giving these functions independent weights $\lambda_i$, put
\[
 W_\lambda=\sum_i\lambda_i\theta_i,\qquad
 \eps(f)=[\theta_0]f,\qquad
 p_m(\lambda)=\eps(W_\lambda^m).
\]
Here $W_\lambda$ is the \emph{loop potential} \cite[\S1.6, (1.4)]{LMP}
and the $p_m$ are its \emph{weighted moments}. A coefficient
of $p_3$, for example, records the contribution of three
specified contacts to the unit, with the multinomial factor
for their orderings. At unit weights the moments give the
regularized quantum period of $M$ \cite[Corollary~1.4]{LF}.

Gross, Hacking and Keel \cite[Conjecture~0.19]{GHKfirst}
predicted a description of quantum multiplication on a del Pezzo
surface by the critical points of a potential. The two sides
of the Loops and Mirrors project give such a description in
arbitrary dimension when $Y$ is smooth.
Write $R_D=\C[\lambda_1^{\pm1},\ldots,\lambda_r^{\pm1}]$
and $\nu(\beta)=(D_i\cdot\beta)_i$. Choose $k$ with $kD$ very
ample. Give each $\lambda_i$ degree two and set
$Q^\beta=\lambda^{\nu(\beta)}$ in the small quantum product.
For smooth $Y$ the marked comparison consists of two isomorphisms
of graded unital $R_D$-algebras \cite[Theorem~E, (9.1)]{LFP}.
\[
 \begin{array}{ccccc}
 \QH^*(M;R_D)&\xrightarrow[\ \sigma_D\ ]{\ \sim\ }&
 \LH^*(M,D,kD;R_D)&\xrightarrow[\ \kappa_D\ ]{\ \sim\ }&
 \Jac_{R_D}(Y,W_\lambda)\\[.8ex]
 {[D_i]}&\longmapsto&\Phi_0([D_i])&\longmapsto&[\lambda_i\theta_i].
 \end{array}
\]
The first isomorphism matches divisor classes with their evaluation
classes in projective loop cohomology \cite[Theorem~D, (1.5)]{LFP}.
The second identifies this algebra with the functions on the
critical scheme of $W_\lambda$ in the $Y$ direction
\cite[Theorem~F, (1.5)]{LMP}. Thus $c$ maps to $[W_\lambda]$.
The critical scheme is finite and flat over the torus of nonzero
weights.

We call $D$ \emph{admissible} if $Y$ is smooth and at some
$\lambda\in(\C^\times)^r$ the critical scheme is reduced and
the tuples $(\theta_i)_i$ distinguish its points. The critical
values of $W_\lambda$ may coincide. Finiteness and flatness
alone do not give this test. For smooth $Y$ and connected
nonempty intersections of boundary components it follows
quickly from the contact filtration of
\cite[Theorem~1.6 and Corollary~15.5]{LM} and the projective
comparison \cite[Theorem~E]{LFP}. We recall the argument in
Section~\ref{sec:separation}.3. Theorem~\ref{th:surface}
also covers every surface pair with smooth $Y$. The additional
case is a boundary of two components meeting twice. There the
two functions give a double cover, and we must separate critical
points even though the functions do not separate all points.

The earlier results thus give the quantum equations on $M$
and describe their multiplication matrices on the mirror.
Here we identify the equations themselves with those satisfied
by integrals on the mirror of $M\setminus D$. We then construct
cycles of integration and use their intersections to recover
the normalization needed for curve counts.

\subsection{From loop mirrors to enumerative geometry}\label{ss:intro-applications}

Consider a smooth Fano variety $M$ with an admissible maximal
boundary $D$. By the preceding comparison, the critical scheme
on the mirror of $X=M\setminus D$ gives the quantum product
of $M$ in the boundary parameters. Here we begin with far less.
We retain only the coefficient of the unit in finitely many
products of simple contacts. From these numbers we recover
Gromov--Witten theory of $M$ in every genus.
The affine Loop--Floer comparison expresses these numbers in
the symplectic cohomology of the complement, with the contact
classes and the trace marked.

Gromov--Witten invariants count stable maps with virtual
multiplicities. Primary invariants impose cohomology conditions
on the images of marked points. Descendants also use powers of
the first Chern classes of the cotangent lines at those points.
For stable marked domains one can retain a cohomology class on
the moduli space of curves before integrating. We call these
the \emph{stable Gromov--Witten classes}.

Take $\chi=1$ and fix the polarization $kD$ and the compatible
Floer data of \cite[\S9.3]{LFP}, with $kD$ very ample. Write
\[
 \Phi\colon\LH^0_\Omega(X;\C)\xrightarrow{\sim}
                  \mathrm{SH}^0_\Omega(X;\C),\qquad b_p=\Phi(\theta_p).
\]
Here we take the degree-zero part of the normalized affine
comparison and extend scalars from $\Q$ to $\C$. Normalization
prescribes the entire map on the associated graded for the
contact filtration \cite[Theorems~1.1 and~1.2]{LF}. With these
data fixed, all such filtered graded rational algebra comparisons
agree in degree zero \cite[Theorem~10.1]{LF}. Thus both the
classes $b_p$ and the trace $\eps_{\rm SH}$ extracting the
coefficient of $b_0=1$ in this basis are independent of the
choice of normalized comparison. Write $b_{e_i}=\Phi(\theta_i)$
for simple contact along $D_i$ and $\star$ for the symplectic
product \cite[Corollary~1.4]{LF}.

Floer theory also gives a class $B_i$ by counting caps with
one transverse intersection with $D_i$. To obtain this
\emph{primitive cap}, apply the logarithmic PSS map of Ganatra
and Pomerleano to the unit on the bundle of normal rays over
$D_i\setminus\bigcup_{j\ne i}D_j$, with contact $e_i$
\cite[(5.5), Lemma~5.36]{GPlog}, \cite[\S9.3, (9.3)]{LFP}.
We use the same trace for these classes.

\begin{corollary}[From symplectic cohomology to curve counts in every genus]\label{cor:intro-floer}
Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n>0$, with an admissible maximal boundary $D=\sum_iD_i$.
Given $n$ and the even Betti sum $b$, put $N=b(2b-1-n)$ and
$B_\lambda=\sum_i\lambda_i B_i$. Retain all coefficients in
the independent boundary weights in either of the two lists
\[
 \eps_{\rm SH}\!\left(
       \left(\sum_i\lambda_i b_{e_i}\right)^{\star m}\right)
 \qquad\text{or}\qquad
 q_m(\lambda)=\eps_{\rm SH}\!\left(B_\lambda^{\star m}\right),
 \qquad 1\le m\le N .
\]
Each list determines the rational cohomology of $M$ with its
unit, marked divisors $[D_i]$, cup product, Poincar\'e pairing
and small quantum product. It also determines all stable
Gromov--Witten classes in cohomology and all numerical descendants
of $M$ in every genus, by numerical curve class, up to unique
marked graded isomorphism. The curve labels are rational covectors
on $H^2(M;\Q)$, with contributions from torsion lifts summed.
\end{corollary}
\begin{proof}
The comparison $\Phi$ preserves the unit and multiplication
\cite[Theorem~1.1]{LF}, and $\eps_{\rm SH}\circ\Phi=\eps$ by the
choice of basis. Extending $\Phi$ linearly over $\C[\lambda_1,\ldots,
\lambda_r]$ gives
\[
 \eps_{\rm SH}\!\left(\left(\sum_i\lambda_i b_{e_i}\right)^{\star m}\right)
     =\eps_{\rm SH}\bigl(\Phi(W_\lambda^m)\bigr)
     =\eps(W_\lambda^m)=p_m(\lambda).
\]
For the second list, $B_i-b_{e_i}$ is a scalar multiple of the
unit by \cite[Lemma~9.2]{LFP}. Since $\eps_{\rm SH}(b_{e_i})=0$ and
$\eps_{\rm SH}(1)=1$, we obtain
\[
 \boxed{b_{e_i}=B_i-\eps_{\rm SH}(B_i)1.}
 \qquad\text{Hence}\qquad
 \Phi(W_\lambda)=B_\lambda-q_1(\lambda)1 .
\]
Put $q_0=1$. Expanding the power before applying the linear
functional $\eps_{\rm SH}$ gives
\[
 p_m(\lambda)=\sum_{j=0}^m\binom mj
               \bigl(-q_1(\lambda)\bigr)^{m-j}q_j(\lambda).
\]
The first $N$ cap moments therefore supply all the required
moments without any assumption on the constant terms of the caps.
The conclusions now follow from parts~(i) and~(iii) of
Theorem~\ref{th:finite-integral}.
\end{proof}

The weights record intersections with the boundary components.
Two different numerical curve classes can have identical
intersections with every $D_i$. The reconstruction separates
even these classes. The bound concerns the amount of input.
Recovering the scale of integration will involve analytic limits.

\topic{Why the marking matters}
The quadric $\PP^1\times\PP^1$ and the blowup $\mathbb F_1$ of
$\PP^2$ at a point are Fano surfaces with $b=4$. Their full
toric boundaries are admissible and have the same complement
$(\C^\times)^2$. In both cases degree-zero symplectic cohomology
is the Laurent polynomial ring in two variables with the
constant-term trace \cite[\S16]{LMP}, \cite[Corollary~1.4]{LF}.
The simple contacts come from the primitive ray generators
of the two fans and have respective sums
\[
 x+x^{-1}+y+y^{-1},\qquad x+y+y/x+y^{-1}.
\]
The first cube has constant term zero. The second has constant
term six, from the six orders of $x,y/x,y^{-1}$. Even with
$n,b$ and the trace given, the unmarked algebra cannot determine
the ordinary period of the compactification.

\topic{The bicubic}
A second way to obtain finite input is to count curves that meet
a smooth anticanonical hypersurface at just two points of the
source. The output can include counts of curves lying entirely
\emph{in} the hypersurface.

Consider a smooth hypersurface $E$ of bidegree $(3,3)$ in
$\PP^2\times\PP^2$, the \emph{bicubic}. Through a general point
$x$ of $E$ pass two smooth plane cubics, the fibres of the two
projections. In either plane there is one tangent line at $x$.
It meets $E$ twice at $x$ and once more at another point.
These two counts, both equal to one, together with the classical
intersection data of the planes, determine all genus-zero
Gromov--Witten invariants of $E$ in positive degree. In particular
the input lines each project to a point in one plane, yet we
recover counts of curves moving in \emph{both} planes.
The same two counts reach much further. With the hyperplane
classes marked, they determine the positive-degree theory
in every bidegree through genus $36$ and in every genus
through total degree $23$
(Corollary~\ref{cor:cy-bicubic}).

For example, Section~\ref{ss:bicubic} derives the first
unmarked invariants
\[
             N^E_{1,0}=N^E_{0,1}=189,\qquad N^E_{1,1}=8262 .
\]
These numbers already appear in the mirror calculations of
Hosono, Klemm, Theisen and Yau \cite[\S7]{HKTY}. What is new
here is the determination from the two elementary tangencies
(Theorem~\ref{th:vertical}) and the genus bound that makes
the higher-genus conclusion possible
(Theorem~\ref{th:cy-bigenus}).

The same threefold illustrates a further problem in mirror symmetry.
A period is the integral of a differential form over a cycle.
Rational linear combinations of known cycles may suffice to
compute all the period functions while leaving the actual group
of cycles over $\Z$ undetermined. On the compact mirror of the
bicubic, the cycles coming from restrictions of vector bundles
on the ambient variety generate a subgroup of index $27$ in
middle homology. Adding the cycle of a point class still leaves
index $9$. We construct the missing cycles and identify the full
lattice (Theorems~\ref{th:intro-compact} and~\ref{th:intro-iritani}).

\topic{Part~I recovers multiplication}
Finitely many unit coefficients give the whole quantum period
and, under admissibility, the multiplication tables. We realize
the quantum equations by integrals on the loop mirror.
In dimension at least two, fusion gives rational curves meeting
a smooth anticanonical divisor with any prescribed positive
rational ratio of two contact orders and no residual intersection
(Theorem~\ref{th:ratios-main}). J.~Liu \cite{LiuCon} announced
a proof of the conifold eigenvalue conjecture. Our independent
proof uses ordinary stable maps and requires no boundary.

\topic{Part~II recovers integration}
Knowing how to multiply classes still leaves open the value of
the integral of a top-degree class. Rescaling every integral
by the same factor leaves multiplication unchanged. On the
loop mirror we find two cycles with signed intersection one
after a half-turn of the weights. This fixes the factor. Together
with Teleman's reconstruction it gives the curve counts in
every genus, independently of the admissible boundary used.

\topic{Part~III counts curves on the hypersurface}
The preceding steps count curves in the ambient space. To count
curves lying on a Calabi--Yau threefold inside it, we use Fan
and Lee's theorem and separate out multiple covers. We show why
the two tangent lines above suffice through genus $36$, and six
osculating lines suffice through genus $60$ on the quintic.
For anticanonical threefolds in products of del Pezzo surfaces
of degrees at least two, we construct all middle homology
classes on the compact mirror. This answers Iritani's Question~1
\cite[\S6.6]{Ir} for the toric pairs. Varying one parameter already gives
monodromy of finite index in the integral symplectic group
for a general pencil (Theorem~\ref{th:intro-orbits}).

\begingroup
\newcommand{\introdivision}[2]{%
  \par\ifdim\dimexpr\pagegoal-\pagetotal\relax<8\baselineskip\newpage\fi
  \addvspace{1.2\baselineskip}%
  \pdfbookmark[2]{Introduction to Part #1. #2}{intro-part-#1}%
  {\centering\bfseries Introduction to Part #1.\quad #2\par}\nobreak}
\makeatletter
\def\toclevel@subsection{3}
\makeatother
\hypersetup{bookmarksdepth=3}
\introdivision{I}{Fusion and enumerative reconstruction}

\subsection{From finitely many tangencies to Gromov--Witten theory}\label{ss:intro-contact}

The quantum Lefschetz principle relates curve counts on a
hypersurface to Gromov--Witten theory of the ambient variety.
In the bicubic example of Section~\ref{ss:intro-applications} the
starting data were just two tangency counts and the intersection
forms with the anticanonical classes. In general we start with
a smooth anticanonical divisor $E$ and count rational curves
meeting it at just two points of the source. We prescribe a
simple contact at one of them. Fusion on $M\setminus E$ then
determines the contributions of all pairs of contact orders.
A finite part of the resulting series suffices to recover the
quantum period of $M$.

\topic{The two contact orders}
Let $M$ be a smooth connected complex projective Fano variety
of dimension $n\ge2$ and $E\in|-K_M|$ smooth. Fix a general
point $x\in E$. For an effective numerical class $\beta$ and
positive integers $a,a'$ with $a+a'=d(\beta)=c_1(TM)\cdot\beta$,
let $h_{a,a',\beta}$ count maps $f\colon\PP^1\to M$ of class
$\beta$ birational onto their images, up to scaling the source,
such that
\[
             f^*E=a[0]+a'[\infty],\qquad f(0)=x .
\]
The contacts are ordered even when $a=a'$. Only the first has
prescribed image. Theorem~\ref{th:two-contact} proves finiteness.
Write $N_{a,a',\beta}$ for the genus-zero relative
Gromov--Witten invariant with these contacts and the same point
condition. Its definition allows multiple covers and stable
limits.

By the \emph{numerical quantum period} we mean the
series of one-point invariants with a point condition and
cotangent power $d(\beta)-2$ in degrees $d(\beta)\ge2$, with
constant term one and the curve labels retained. A choice of
\emph{numerical parameters} means that each curve class $\beta$
in a quantum product is weighted by $\chi(\beta)$ for some
character $\chi$ of $\Lambda$. A divisor has \emph{simple
spectrum} if multiplication by it has pairwise distinct
eigenvalues.

\begin{maintheorem}[From two contacts to curves on the hypersurface]
\label{th:inside}
Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n\ge2$, and $E$ a smooth anticanonical divisor. Given $n$,
the even Betti sum $b$ and the numerical marking of
Section~\ref{ss:intro-loops}, take as input the labelled counts
\[
      h_{m-1,1,\beta},\qquad 2\le m=d(\beta)\le b(2b-1-n).
\]
Omitted labels in this range have count zero.
\begin{enumerate}[(i)]
\item These data determine all $h_{a,a',\beta}$ and
$N_{a,a',\beta}$ and the numerical quantum period of $M$.
\item If $M$ admits an admissible maximal boundary, they also
determine the Poincar\'e pairing, all stable Gromov--Witten
classes in cohomology and all numerical descendants of $M$ in
every genus, by numerical class.
\item With the assumption of \textup{(ii)}, if $n\ge4$, they
determine all positive-degree genus-zero primary and descendant
invariants of $E$ by numerical class.
\item Let $n=4$ and suppose $M$ admits an admissible maximal
boundary. Fix $G\ge0$. Give also the linear functional
$D\mapsto\int_E c_2(TE)\smile (D|_E)$ on divisors of $M$ and
the finite list of nonzero Gopakumar--Vafa coefficients
$n_{h,\beta}$ of $E$ with
\[
                2\le h\le G,\qquad 0<c\cdot\beta\le2h-2 .
\]
Omitted entries in this range are zero. Then the same tangencies
determine all positive-degree numerical descendants and all
stable primary Gromov--Witten classes in cohomology of $E$
through genus $G$, by numerical class. The functional can be
omitted if we specify an integral divisor basis such that
$\int_M c^3D>0$ and $c-2D$ is ample for each basis element $D$.
\end{enumerate}
The determination is up to compatible marked isomorphism.
In \textup{(ii)--(iv)} one may replace the admissible boundary
hypothesis by simple spectrum of multiplication by some divisor
on even small quantum cohomology at some numerical parameters,
provided one also supplies $\int_M c^n$.
\end{maintheorem}

In (ii) we vary the genus. In (iii) we change the target
to $E$ itself. The existence of an admissible auxiliary
boundary $D$ suffices in (ii)--(iv). We need no counts along $D$ and
no classical data on $E$ for (iii). More precisely, in (iii)
we recover the invariants on the image of $H^*(M)$ in $H^*(E)$ and prove that
they vanish whenever an insertion belongs to its orthogonal
complement in middle degree. The dimension and pairing of that
complement are left unspecified. Section~\ref{sec:inside}
proves the vanishing and completes the genus-zero reconstruction.

In (iv) the Gopakumar--Vafa coefficients separate contributions
of multiple covers in the ordinary Gromov--Witten series.
The new positive-degree list is empty in genus one. In genus
two it concerns only anticanonical degrees one and two, regardless
of the degrees we want to compute. The extra linear functional
accounts for constant maps. Section~\ref{sec:multiple} proves
(iv) and gives a more general criterion for recovering the
functional from the ambient theory.

For a del Pezzo surface with smooth very ample anticanonical
divisor, Gr\"afnitz \cite[after Theorem~5.3]{Gra} explained how
the full sequence with one simple contact determines the two-point
logarithmic invariants summed over curve classes of each
degree. You \cite[Theorem~1.6 and Remark~1.7]{You}
related the proper Landau--Ginzburg potential to the relative
mirror map. For smooth anticanonical pairs with Fano ambient
variety, Johnston \cite[Theorem~1.5]{Jo} proved that the entire
period, the two-point logarithmic invariants and the mirror
structure constants determine one another. Our first advance
is an explicit degree bound on the \emph{birational} input
in arbitrary dimension. The second is the passage from that
same finite list to the absolute theories of two different
targets under the hypotheses above. For the hypersurface we
use the form of quantum Lefschetz due to Coates
\cite[Theorem~1.1 and Remark~1.6]{Co} which allows an arbitrary
insertion at one mark. This is essential to the assertion for
all insertions.

\topic{The small $J$-function}
The quantum period records just the coefficient of the unit
in a cohomology-valued series, the small $J$-function. Its
other components record one-point descendants with other
cohomology insertions. A description of these components in
terms of logarithmic Gromov--Witten invariants was proposed
as a problem by Johnston \cite[end of \S1.1]{Jo}.
Keep the assumptions and marking of
Theorem~\ref{th:inside}(i). Suppose some divisor has simple
spectrum on even small quantum cohomology at some numerical
parameters. Then the two-point logarithmic numbers
$N_{m-1,1,\beta}$ through the very same bound determine
\emph{all} components by numerical class, up to marked graded
isomorphism, without supplying $\int_M c^n$. You
\cite[Remark~3.19]{YouG} describes a relative mirror formula
for $J$. Corollary~\ref{cor:johnston} gives the finite input
for the whole matrix whose first column is $J$, using the
recursion of \cite[\S8.1]{LFP}.

\topic{Products of surfaces}
The general bound can be large. For the bicubic $n=4$ and $b=9$, so the
bound is $117$,
although two counts in degree three suffice. The following
result explains this economy. A del Pezzo surface is a Fano
surface and its degree is the self-intersection of its
anticanonical divisor.

\begin{maintheorem}[Two contact types on products of surfaces]
\label{th:vertical}
Let $S_1,S_2$ be smooth complex del Pezzo surfaces of degrees
at least two and $E$ a smooth anticanonical threefold in
$M=S_1\times S_2$. Give the Picard lattices of the two surfaces
with their intersection forms and anticanonical classes.
All positive-degree genus-zero primary and descendant invariants
of $E$ by numerical class are determined by these lattices and
the labelled counts
\[
                h_{1,1,\beta}\qquad\text{and}\qquad h_{2,1,\beta}
\]
for classes $\beta=(\delta,0)$ or $(0,\delta)$ of anticanonical
degrees two and three, respectively. This gives a finite
calculation in each requested degree, including every mixed class.
\end{maintheorem}

For blowups of the plane, G\"ottsche and Pandharipande
\cite[Theorem~3.6]{GP} reconstructed surface invariants by
associativity from geometric initial data. Here we identify the
initial data needed for quantum multiplication by divisors on
each factor directly from tangencies to $E$. The lattice accounts
for the exceptional curves. Their contribution must be subtracted
when passing from a tangent curve to a two-point invariant of
the surface, as in \eqref{eq:surface-contacts}. The product formula
combines the two surface theories, and imposing the equation of
$E$ couples the two degrees. This gives the mixed invariants
without any mixed input or auxiliary boundary
(Section~\ref{sec:inside}).

\subsection{Rational curves and correspondences with prescribed multiplicities}

The preceding reconstruction also has an existence consequence.
Two contacts on a single rational curve give a pair of points
of $E$, and varying the curve gives a correspondence.
By adjunction $E$ carries a nowhere vanishing holomorphic volume
form $\omega_E$. Voisin \cite[Theorems~2 and~7]{Vo} used
correspondences rescaling such a form to prove vanishing of
intrinsic pseudovolume for certain varieties with trivial
canonical bundle. A self-$K$-isocorrespondence is an irreducible
subvariety of $E\times E$ whose two projections are dominant and
generically finite, with equal ramification divisors on a common
resolution. Geometrically, ramification measures where a projection
ceases to be locally invertible. One way to relate two points
of $E$ is to join them by a rational curve in $M$. The multiplicities
at the two ends control the rescaling of the form.

To produce new curves it matters whether a count comes entirely
from covers. On the blowup of the plane at four general points,
let $B$ be the class of the pencil of conics through the points.
For smooth anticanonical $E$ one has
\[
                   N_{k,k,kB}=1/k\qquad(k\ge1).
\]
Yet the only nonzero birational count on this ray is
$h_{1,1,B}=1$ (Section~\ref{sec:grunsky}). A cover preserving
the two contacts is totally ramified at both. It multiplies
the orders by the same integer and leaves their ratio unchanged.

\begin{maintheorem}[Prescribed contact ratios]\label{th:ratios-main}
Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n\ge2$, and $E\in|-K_M|$ smooth. For every $p,q\in\Z_{>0}$
there are an integer $\ell>0$ and an effective numerical class
$\gamma$ such that
\[
                    h_{k\ell p,k\ell q,k\gamma}>0
                    \qquad(k\ge1).
\]
A single very general point of $E$ works for all these counts.
The curves are birational onto their images and the two contacts
exhaust the intersection with $E$. For each ratio the joint endpoint
image of a dominant family gives a self-$K$-isocorrespondence
of $E$ whose projections
$e_0,e_\infty$ on a common resolution satisfy
\[
                  e_\infty^*\omega_E=-(p/q)e_0^*\omega_E .
\]
\end{maintheorem}

Voisin \cite[proof of Theorem~2, case~2]{Vo} prescribed two
multiplicities while allowing a residual cycle supported on an
auxiliary hypersurface. Dedieu \cite{De} extended the construction
to logarithmic pairs. Theorem~\ref{th:ratios-main} dispenses with
the residual cycle for every smooth anticanonical member of a
Fano variety of dimension at least two. It gives all positive
rational ratios, each on a single ray of curve classes, including
every multiple after a common scaling. There is no assumption
on a second boundary or on the spectrum of a quantum product.

The proof separates two contributions. The product on the loop
side turns one unequal pair into all ratios and all the indicated
multiples. If all contacts were equal, that same product would force
an algebraic regularized period. Theorem~\ref{th:ordinary-transcendence}
excludes this in dimension at least two. Its proof uses congruences
for point descendants and a count of pairs of rational curves of
anticanonical degree two.
Section~\ref{sec:contact-ratios} also gives independent proofs of
the exclusion in three useful cases.

For a smooth plane cubic, Cadman and Chen
\cite[Theorems~3.5 and~6.6]{CC} obtained the covering and
interchange factors in the following formulas. We prove them
for $M,E$ as in Theorem~\ref{th:inside} in arbitrary dimension
(Theorem~\ref{th:two-contact}).
\[
 N_{a,a',\beta}=\sum_{k\mid(a,a',\beta)}
                  \frac{h_{a/k,a'/k,\beta/k}}{k},\qquad
        a^2 h_{a,a',\beta}=(a')^2 h_{a',a,\beta}.
\]
Here $\beta/k$ must be an effective integral numerical class.
Interchange moves the prescribed point to the other contact.

On $M\setminus E$ the fundamental loop classes $\vartheta_j$
of contact order $j$ form a basis of degree-zero loop cohomology,
with $\vartheta_0=1$ \cite[Theorem~1.6 and Remark~15.6]{LM}.
For a smooth plane cubic, \cite[Remark~9.2]{dRLH} computes
$\vartheta_2\vartheta_1=\vartheta_3+6\cdot1$ by separating the
six branches corresponding to tangents through a general point
\emph{outside} the cubic. See also Gr\"afnitz \cite[Example~5.4]{Gra}
for the scattering calculation. This is the case of output
order zero in Theorem~\ref{th:smoothfusion} after summing over
curve classes.

For positive output order the prescribed point lies \emph{on} $E$.
Since $E$ is smooth and $n\ge2$, it has no zero-dimensional
stratum. In Section~\ref{sec:smoothfusion} we adapt the collision
argument of \cite[\S\S3 and~5]{ILM} to this nonmaximal boundary
and record the curve class by $q^\beta$. For $d=d(\beta)=a+a'$
we obtain
\[
    [q^\beta\vartheta_{a'}](\vartheta_d\vartheta_{a'})
                                  =aN_{a,a',\beta}.
\]
This coefficient is a case of the positive-output formula of
Y.~Wang \cite[Theorem~1.1]{Wa}, also given in
Johnston \cite[Theorem~8.2]{Jo}, with the two contact indices
reversed. Fusion identifies the contribution of each branch
to this multiplicity. For $a'=1$ each birational
curve gives a single branch of ramification index $d-1$ in the
normalized collision (Theorem~\ref{th:fusionintro}). Thus the
coefficients for one simple contact give the series
\[
             F(q)=1+\sum_{d(\beta)\ge2}
                      (d(\beta)-1)h_{d(\beta)-1,1,\beta}\,q^\beta .
\]
The product formula of Theorem~\ref{th:openfaber} recovers the
birational counts for both orders from $F$. Its exponents count
cyclic words which are not repetitions of shorter words.
Constructing such words gives the curves in
Theorem~\ref{th:ratios-main} even at composite multiples
(Section~\ref{sec:contact-ratios}). The same series $F$ takes
us from tangencies back to the period of $M$.

\subsection{The inverse problem for quantum periods}

The quantum period is a useful way of distinguishing Fano
varieties in classification problems \cite{CCGGK}. In their
database Coates and Kasprzyk \cite{CK} keep two periods
distinct until equality of the entire series is proved.
A difference settles the comparison at once. Agreement, even
for many terms, calls for a bound beyond which no difference
can first appear.

The inverse problems of Kasprzyk and Przyjalkowski
\cite[Questions~3 and~7]{KaPr} concern reconstruction of the
Fano variety from its regularized period and a bound, from a
Laurent polynomial, on the number of terms needed to find its
Picard--Fuchs operator. Here the dimension and Betti numbers of
the Fano variety give bounds for recovering the period itself,
quantum multiplication and, in a geometric setting, the equations
of the mirror.

In degree $m=d(\beta)>0$ put
\[
       m_\beta=m!\,\langle\psi^{m-2}\pt\rangle_{0,1,\beta}
       \quad(m\ge2),\qquad m_\beta=0\quad(m=1).
\]
The marked point maps to a prescribed point of $M$, and the
power of the cotangent class $\psi$ accounts for the remaining
virtual dimension. The factor $m!$ is the regularization.
The ordinary regularized period has constant term one and
coefficient $\sum_{d(\beta)=m}m_\beta$ in degree $m>0$.

To retain information about the curve class we introduce weights. Choose a list
$h_1,\ldots,h_r$ of integral divisor classes and integers $a_i$
such that $c=\sum_i a_i h_i$. The list may be dependent and
need not span $H^2(M;\Q)$. The \emph{marked} regularized period
has in degree $m>0$ the Laurent polynomial
\[
    G_m(\lambda)=\sum_{d(\beta)=m} m_\beta\lambda^{u(\beta)},
          \qquad u(\beta)=(h_i\cdot\beta)_i .
\]
Taking the single class $c$ retains only the degree. A basis
of the numerical divisor lattice retains every curve label.

The two complements in Section~\ref{ss:intro-loops} give
access to the same coefficients in different ways.
Theorems~\ref{th:openmap} and~\ref{th:period} give, respectively,
\[
 \begin{aligned}
 m_\beta&=[q^\beta]F(q)^{d(\beta)}
           &&\text{for smooth }E,\quad d(\beta)\ge2,\\
 G_m(\lambda)&=\eps(W_\lambda^m)=p_m(\lambda)
           &&\text{for maximal }D,\quad h_i=[D_i].
 \end{aligned}
\]
The first formula can be inverted successively in each degree.
For the second, Section~\ref{ss:labels} combines Johnston's period
calculation \cite[Theorem~1.1, proof in \S5]{Jo} with the
comparison by curve class \cite[Theorem~E(ii)--(iii)]{ILM}.
The contact balance \cite[Corollary~1.17]{GS} gives the change
of basis of \cite[Lemma~15.2]{LMP} here even for singular mirrors.
At $\chi=1$ several numerical classes can contribute to the same
monomial.

For instance, through a general point of a general quintic
threefold pass six lines in $\PP^4$ having contact of order
four there. Fusion gives a contribution of four from each line
to $F$. The first identity gives $5\cdot4\cdot6=120$ for the
degree-five coefficient of the regularized period of $\PP^4$.
Section~\ref{sec:counts} follows the calculation through to the
$2875$ lines contained in the quintic.

\begin{maintheorem}[Finite determination and reconstruction]
\label{th:intro-finite}
Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n>0$. Give $n$, the even Betti sum $b$, the length $r$ of the
marking above and the integers $a_i$. Set $N=b(2b-1-n)$.
\begin{enumerate}[(i)]
\item The Laurent polynomials $G_1,\ldots,G_N$ determine
the entire marked period. In particular the ordinary period
is determined by its coefficients through order $N$.
\item Suppose that for some $\lambda\in(\C^\times)^r$, after
weighting $\beta$ by $\lambda^{u(\beta)}$, multiplication by
some linear combination of the $h_i$ on even small quantum
cohomology has $b$ distinct eigenvalues. The same finite data
determine the rational cup product, unit, marked divisors and
small quantum product by numerical class, up to unique marked
graded isomorphism. Numerical classes are recovered as rational
covectors on $H^2(M;\Q)$.
\item Independently of \textup{(ii)}, suppose the marking consists of the
components of a maximal boundary $D$ and every nonempty
intersection of components is connected. The weighted moments
through order $b(b+n+1)/2$ give defining equations of $Y$ in
the coordinates $\theta_i$ by linear algebra. This holds also
for singular $Y$.
\end{enumerate}
\end{maintheorem}

Coates, Kasprzyk and Veneziale \cite{CKV} used initial period
coefficients to predict the dimension of a Fano variety.
For Fano threefolds of Picard rank one and index one,
Przyjalkowski
\cite[Proposition~6.2.2]{Pr} gave a birational recovery of
counting matrices from the coefficients in degrees two to six.
Part~(i) gives a uniform test for equality of periods in
arbitrary dimension, even with partial markings. Part~(ii)
recovers the multiplication table and separates numerical
classes even when the given weights combine them. Neither
part requires a mirror presentation. The additional conclusion
in (iii) uses the geometry of fusion and requires no spectral
hypothesis.

\topic{Reconstruction from one solution}
The period is one scalar component of a solution of the
quantum connection. Theorem~\ref{th:finite} bounds the order
to which two such components can agree before they must
coincide. This proves (i) and, by the first formula above,
gives the bound in Theorem~\ref{th:inside}(i).
Under the hypothesis of (ii) the unit and its successive
products with the chosen divisor span the even algebra at
the specified weights. Relations among derivatives of the
period then determine relations among products. The grading
and the divisor equation recover the missing divisor directions
(Sections~\ref{sec:rigid} and~\ref{sec:all}).

For (iii), connectedness of the nonempty intersections makes
the simple contact symbols generators of the associated graded
algebra \cite[Theorem~1.6 and Corollary~15.5]{LM}. Lifting through
the filtration gives generators of the ring of functions on $Y$.
By nondegeneracy of the trace pairing \cite[Theorem~E]{ILM},
a polynomial $f$ in them vanishes precisely when $\eps(fg)=0$
for all polynomials $g$. Theorem~\ref{th:mirror-equations}
bounds both the degrees of ideal generators and the degrees
of the tests $g$. The entries of the resulting matrix are
coefficients of the moments divided by multinomial factors.

For example, blow up four general points of the plane and
choose five $(-1)$-curves forming a pentagon. With the cyclic
incidence given, the first three weighted moments already
recover the equations
\[
                    x_{i-1}x_{i+1}=1+x_i
                          \qquad(i\in\Z/5).
\]
These equations are due to Gross, Hacking and Keel
\cite[Examples~3.7 and~6.12]{GHK}. For the identification with
the loop mirror see \cite[Example~9.1]{LFP}.
The second moment pairs the generators and the third tests
their products (Section~\ref{sec:pentagon}). The ordinary period
of this surface occurs in Ducat \cite{Ducat}. Keeping the
weights independent will also distinguish cycles whose
periods coincide at equal weights.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip\newpage\fi
\subsection{The mirror comparison of differential equations}\label{ss:intro-diffeq}

The multiplication tables identified in
Section~\ref{ss:intro-loops} vary with the weights. We now
compare the differential equations governing this variation.

First we realize the quantum period by integration on the mirror.
The loop trace singles out the cycle. Starting from the formal
residue in a chamber
\cite[Lemma~7.3 and proof of Theorem~8.2]{ILM}, we construct
for every maximal boundary $D$ and every character $\chi$
an oriented real torus $T$ in the smooth locus of $Y_\chi$
such that
\[
       \eps_\chi(f)=(2\pi\mathrm i)^{-n}\int_T f\eta
                    \qquad(f\in\mathcal O(Y_\chi)).
\]
Here $\eta$ is the normalized mirror volume form. This identity
holds even for a singular mirror. At $\chi=1$, for fixed $\eta$,
the trace determines the class of $T$ in $H_n(Y;\Z)$ modulo
torsion (Theorem~\ref{th:period}). With the displayed normalization,
integrating $e^{W_\lambda/z}\eta$ gives the coefficient
$p_m(\lambda)/m!$ of $z^{-m}$. Integrating
$(1-W_\lambda/z)^{-1}\eta$ gives the regularized coefficient
$p_m(\lambda)$.

Allowing all cycles gives a system of integrals.
The Gauss--Manin connection describes their variation with
the weights. On $M$ the quantum connection describes variation
by quantum multiplication by divisors. The latter connection
is already realized by projective loop incidence
\cite[Theorem~D]{LFP}, with its big extension in
\cite[Theorems~D and~E]{Big}.
For a smooth connected complex projective Fano $n$-fold $M$,
$n>0$, take a maximal boundary $D$ and $\chi=1$. Assume $Y$ is
smooth and that at some nonzero weights the critical points are
nondegenerate and distinguished by their tuples of values of
the $\theta_i$. These are the admissibility assumptions of
Section~\ref{ss:intro-loops}. Write $H=H^*(M;\C)$, set
$\delta_i=\lambda_i\partial_{\lambda_i}$, let $G$ act on $H^j$
by $j/2$, and let $M_h$ denote quantum multiplication by $h$
with $Q^\beta=\lambda^{\nu(\beta)}$. We give $z$ and the
weights degree two and the regular forms on $Y$ degree zero.

\begin{mainconnection}[The quantum differential equation mirror theorem for loop mirrors]
There is a unique graded isomorphism over $R_D[z]$
\[
 H\otimes_\C R_D[z]\ \xrightarrow{\ \sim\ }\
 \frac{\Omega^n(Y)\otimes_\C R_D[z]}
 {(z\,d_Y+d_YW_\lambda\wedge)(\Omega^{n-1}(Y)\otimes_\C R_D[z])},
 \qquad 1\longmapsto[\eta],
\]
intertwining the following operators on the two sides
\[
\begin{array}{c|c}
 z\delta_i+M_{[D_i]}& z\delta_i+\lambda_i\theta_i\\
 z^2\partial_z+zG-M_c& z^2\partial_z-W_\lambda .
\end{array}
\]
The comparison holds over the entire torus of nonzero weights,
including collisions of critical values. At $z=0$ it gives the marked
Jacobian isomorphism.
\end{mainconnection}

To see the specialization, divide the top form by $\eta$ at
$z=0$. This recovers the composite of the two maps in
Section~\ref{ss:intro-loops} \cite[Theorem~E]{LFP}.
That comparison requires smoothness of $Y$ but no separation
of critical points. Under admissibility we lift it over $R_D[z]$
to a comparison of the quantum and Gauss--Manin connections
(Theorem~\ref{th:lattice}, proved in Section~\ref{sec:lift}).
The denominator expresses integration by parts against
$e^{W_\lambda/z}$. On the diagonal
$\lambda_i=q\ne0$ the potential is $q\sum_i\theta_i$ and a
curve of class $\beta$ receives the weight $q^{c\cdot\beta}$.
This realizes the comparison of differential equations in the
anticanonical direction of Katzarkov, Kontsevich and Pantev
\cite[Conjecture~3.11]{KKP} for these affine mirrors. The
categorical origin and extension across $q=0$ in their
formulation are separate issues.

For toric targets see Reichelt and Sevenheck \cite{ReSe} and
Iritani \cite{IrBig}, and for flag varieties see Chow \cite{Ch}.
You \cite[Theorems~1.7 and~1.8]{YouG} obtained identities with
insertions using relative theta functions. Here the grading
and the image of the unit determine the comparison uniquely.
The critical point condition at one choice of weights suffices
to compare solutions for all cycles at all nonzero weights, even
when critical values coincide or the boundary classes fail to
span $H^2(M;\C)$.

\introdivision{II}{Period lattices and local mirror symmetry}

\subsection{From mirror cycles to Gromov--Witten theory in every genus}\label{ss:intro-cycles}

Even a complete multiplication table leaves a difficulty.
The cup product of two classes of complementary degrees gives
an element of the one-dimensional space $H^{2n}(M;\Q)$.
To get a number we need to know how to integrate it. Since
$c^n$ spans this space, the missing datum is
\[
                       V_M=\int_M c^n .
\]
Multiplying the Poincar\'e pairing by a constant leaves the
multiplication table unchanged. One can supply $V_M$ as
additional input in Theorem~\ref{th:intro-finite}(ii) to
recover the pairing and the theory in every genus
(Theorem~\ref{th:finite}). We will recover this number from the
same finite period data by finding two cycles on the mirror
with signed intersection one.

\topic{The lattice of cycles}
We call a cycle \emph{integral} when its homology class has
coefficients in $\Z$. Its period will generally be a complex
number. The integer combinations of cycles, modulo torsion,
give a lattice in the space of complex classes. For example,
if $\gamma_1,\gamma_2$ are a basis over $\Z$, the cycles
$\gamma_1,3\gamma_2$ still give a basis over $\Q$ but generate
a subgroup of index three over $\Z$. The differential equations
for their periods are unchanged.

Keep the admissibility assumptions and $\chi=1$ of
Theorem~\hyperref[th:lattice]{D$'$}.
For the exponential $e^{-W_\lambda}$ a cycle may have boundary
where the exponential is small. For large positive $R$ we use
\[
           \mathcal R_\lambda=
              H_n(Y,\{\operatorname{Re} W_\lambda\ge R\};\Z).
\]
A cycle $C$ gives a solution of the quantum connection. Its
\emph{initial class} $\alpha_C\in H^*(M;\C)$ specifies the
behaviour of this solution as the weights tend radially to zero.
More precisely, choose logarithms, write $\lambda=tu$ and set
$\sigma=\sum_i(\log u_i)[D_i]$. The solution with initial class
$\alpha$ has the form
\[
 s_\alpha(tu)=B(t,u)e^{-\sigma-c\log t}\alpha,\qquad B(0,u)=1 ,
\]
where the exponential uses cup product and $B$ is holomorphic
at $t=0$ \eqref{eq:gamma-s}. The classes $\alpha_C$ form a
lattice $\mathscr A$. We use the signed intersection $S$
obtained by turning the second cycle through a clockwise
half-turn of the weights (Section~\ref{sec:two}).

\topic{The positive minimum}
Iritani's mirror Gamma conjecture \cite[(3.3) and Remark~3.5]{IriLap}
associates the structure sheaf to the positive real locus
of a Laurent polynomial mirror. To fix the scale we only
need the degree-zero component of an initial class. The
theta functions allow us to find it directly on $Y$.

The structure constants of theta multiplication are nonnegative
integers in each curve class \cite[Theorem~8.1, (34)]{ILM}.
Take positive real weights and set $W=W_\lambda$.
On the real locus where all theta functions are nonnegative,
$W$ has a unique minimum $y$ with positive definite Hessian.
Fusion determines the point itself, since for every regular
function $f$ we prove
\[
 W(y)=\limsup_{m\to\infty}p_m(\lambda)^{1/m},\qquad
 f(y)=\lim_{a\to+\infty}
             \frac{\eps(f e^{aW})}{\eps(e^{aW})}.
\]
Continue the boundary of a small real disc around the minimum
along the outgoing ray of values, passing further critical
values just above or just below. The resulting relative cycles
$C_\pm$, called thimbles, satisfy
\[
                  S(C_\pm,T)=[\alpha_{C_\pm}]_0=1
                    \qquad\text{(Theorem~\ref{th:posmain}).}
\]
At unit weights the limsup is the reciprocal radius of
the regularized period, the \emph{A-model conifold value}.
Galkin \cite{Gal} studied the positive Laurent minimum.
Galkin, Hu, Iritani, Ke, Li and Su \cite[Conjecture~1.4]{GHIKLS}
predict that the conifold value is an eigenvalue of quantum
multiplication by $c$ at the unit character.
J.~Liu \cite{LiuCon} has announced the general statement.

Corollary~\ref{cor:conifold} gives an independent proof
for \emph{every} smooth connected complex projective Fano variety
of positive dimension, without a boundary assumption.
A map $f\colon\PP^1\to M$ is called \emph{free} if global
sections generate $f^*T_M$.
By \cite{BLdeform} the one-point descendants defining the
period are nonnegative and are positive precisely in classes
represented by free maps. A nonconstant free map exists by
\cite{KMM}. Its covers give infinitely many positive coefficients. In Theorem~\ref{th:free-coefficients}
we prove that regularization makes the coefficients integers,
so each positive coefficient is at least one.
The analytic criterion of \cite[Propositions~5.1 and~5.5]{GHIKLS}
then gives the eigenvalue. For a maximal boundary we give a
second argument using fusion. For the reconstruction
here we need more than the eigenvalue. We find the minimizing
point for variable positive weights and compute the signed
intersection with $T$, without assuming that the minimum has
largest modulus among the critical values.

At general positive weights the minimum selects a solution
whose leading vector has square length one for the true pairing.
If we provisionally normalize by $\int_0 c^n=1$, the normalized
vector changes by $\sqrt{V_M}$ up to sign. The initial class
changes by the same factor. By the intersection formula its
new degree-zero coefficient therefore has square $V_M$.
This determines the scale from the reconstructed connection
(Section~\ref{sec:recover-volume}).

\begin{maintheorem}[The period lattice and reconstruction in every genus]
\label{th:finite-integral}
Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n>0$, with an admissible maximal boundary $D$. Take $\chi=1$.
Given $n$ and the even Betti sum $b$, the moments
\[
             p_m(\lambda)=\eps(W_\lambda^m),
                \qquad 1\le m\le b(2b-1-n),
\]
with all coefficients in the independent boundary weights
retained, determine the following up to the unique marked
graded isomorphism of Theorem~\ref{th:intro-finite}(ii).
\begin{enumerate}[(i)]
\item They determine the rational cohomology, unit, marked
classes $[D_i]$, cup product, Poincar\'e pairing and small
quantum product.
\item On compatible logarithmic sheets they determine the
lattice $\mathscr A$, its signed pairing $S$ and the map to
absolute period germs of the local mirror at $R=\infty$
described below.
\item They determine all stable Gromov--Witten classes in
cohomology and all numerical descendants in every genus,
by numerical curve class.
\end{enumerate}
\end{maintheorem}

The first reconstruction theorem of Kontsevich and Manin
\cite{KM} uses generation by divisors and genus-zero data.
For reconstruction and semisimplicity see also Bayer and Manin
\cite{BM} and Maszczyk \cite{OscMasz}. Teleman's theorem
\cite[Theorems~1 and~8.15]{OscTel} reconstructs a homogeneous
semisimple theory from its genus-zero structure. We use this
last step after recovering the required data. Odd cohomology
vanishes by \cite[Theorem~F]{LMP}. By the divisor marking
\cite[Theorem~E]{LFP}, a general linear combination of the
$[D_i]$ separates the critical points at the weights supplied
by admissibility. This gives the simple spectrum required in
Theorem~\ref{th:intro-finite}(ii), as in Theorem~\ref{cor:recon}.
The new point is that the finite list of scalar coefficients
already supplies the state space, multiplication, numerical
labels and \emph{normalization of integration}. The degree bound
concerns the input.
Recovering the normalization uses analytic limits and the
intersection of the thimble with $T$ (Section~\ref{sec:recover-volume}).

\topic{Independence of the boundary (Corollary~\ref{cor:changeD})}
Changing the boundary can change both the open variety and
its mirror. The marked quantum product and connection are
already independent of the boundary
\cite[Corollary~8.5]{LFP}, \cite[Theorem~E]{Big}.
Here we compare the subgroups of cohomology coming from
mirror cycles with integer coefficients. Even when the solution
spaces agree over $\C$, these subgroups could have different
indices in their sum.
Write $\mathscr A_D$ for the lattice of these classes at $\chi=1$.
For \emph{any two admissible maximal boundaries} $D,D'$ of the
same $M$ we prove
\[
     \boxed{\mathscr A_D=\mathscr A_{D'}\ \subset H^*(M;\C).}
\]
In $\PP^2$ a triangle of lines and a line transverse to a
smooth conic give the mirrors
\[
       (\C^\times)^2\qquad\text{and}\qquad
       \Spec\C[u,v,(uv-1)^{-1}]
\]
by the torus calculation and Section~\ref{sec:surface}.3.
Both are smooth, so Theorem~\ref{th:surface} gives admissibility.
Their groups of units modulo constants have ranks two and one,
since $uv-1$ is irreducible in $\C[u,v]$. Thus nonisomorphic
mirrors give the same lattice in $H^*(\PP^2;\C)$.

The quantum connection of $M$ singles out this lattice.
Take any $\sigma\in H^2(M;\C)$ on the logarithmic cover of
the small divisor parameters where multiplication by $c$ has
distinct eigenvalues $\rho_j$. The weight of $\beta$ is
$e^{\beta(\sigma)}$. Along $\sigma+c\log t$ use the radial
solution above, now for arbitrary $\sigma$, and put as in
\eqref{eq:stokesrad}
\[
 z=1/t,\qquad y_\alpha(z)=(2\pi)^{-n/2}t^{G-n/2}s_\alpha ,
 \qquad G|_{H^j}=j/2 .
\]
Choose any phase $\phi$ such that no difference of distinct
eigenvalues is parallel to $e^{\mathrm i\phi}$. On a sector
of opening greater than $\pi$ about this direction, select
the asymptotic classes $\mathcal A_j$ of Galkin, Golyshev and
Iritani \cite[\S4.5]{GGI} by the condition
\[
 e^{\rho_j/z}y_{\mathcal A_j}(z)\longrightarrow v_j
          \quad(z\to0),\qquad (v_j,v_j)_M=1 .
\]
Here $v_j$ lies on the idempotent line for $\rho_j$ and
$(\, ,\,)_M$ is the complex bilinear Poincar\'e pairing.
The normalization leaves just a sign for each vector.

At general weights these are the initial classes of a basis of
thimbles (Theorem~\ref{th:stokes}). They remain constant under
parallel transport while the phase stays admissible. Up to signs
and order, changes of phase add integer multiples of one vector
to another, given by signed intersections \eqref{eq:intrinsic-pairing}.
Since the simple-spectrum locus is connected, $\sum_j\Z\mathcal A_j$
is independent of point and phase. This requires no prior
identification of cycles with $K$-theory classes.

The tangencies along a smooth $E$ in Theorem~\ref{th:inside}(ii)
give the period with all numerical classes retained.
The degree-zero coefficients of $\mathscr A_D$ are integers by
$[\alpha_C]_0=S(C,T)$, and the positive thimble gives one by
\eqref{eq:positive-index}. Normalizing by $\int_0 c^n=1$ gives
$\mathscr A^0=\sqrt{V_M}\,\mathscr A_D$ with degree-zero image
$\sqrt{V_M}\,\Z$. Squaring its positive generator recovers the
scale. Thus the existence of an admissible boundary suffices,
without its markings or any counts along it
(Corollary~\ref{cor:finite-closed}).

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\topic{Reconstruction from the ordinary period (Corollary~\ref{cor:finite-ordinary})}
In Theorem~\ref{th:finite-integral} the variables $\lambda_i$
keep track of the individual boundary components. Under a
stronger spectral hypothesis we can set all of them equal to one
from the start.

Let $M$ be a smooth connected complex projective Fano $n$-fold,
$n>0$, with a maximal boundary $D$ and smooth mirror $Y=Y_1$.
Suppose the critical points of $W_{\one}=\sum_i\theta_i$
are nondegenerate with pairwise distinct critical values.
Given $n,b$, the rational numbers
\[
               p_m(1,\ldots,1),\qquad 1\le m\le b(2b-1-n),
\]
give every conclusion of Theorem~\ref{th:finite-integral}
with only $c=c_1(TM)$ marked and the period map restricted to
the diagonal of equal weights.
\emph{The input sums over classes of the same anticanonical
degree. The output distinguishes numerical curve classes in
every genus.}

For instance, take $\PP^1\times\PP^2$ with its toric boundary.
Then $n=3$, $b=6$ and the bound is $48$. The potential
\[
               W_{\one}=x+x^{-1}+y+z+(yz)^{-1}
\]
has critical points $x=\pm1$, $y=z=\zeta$ with $\zeta^3=1$.
The Hessian determinant in logarithmic coordinates is
$6x\zeta^2$ there. The six values $\pm2+3\zeta$ are distinct
since $3|\zeta-\zeta'|=3\sqrt3>4$ for distinct cube roots.
A constant term uses $a$ copies of each of the first two
monomials and $d$ copies of each of the last three. Thus
\[
 p_m(\one)=\sum_{\substack{a,d\ge0\\2a+3d=m}}
                    \frac{m!}{(a!)^2(d!)^3},\qquad
 p_6(\one)=20+90=110 .
\]
The sixth moment gives a single number for bidegrees $(3,0)$
and $(0,2)$. From the first $48$ such numbers we recover the
theory in all bidegrees, with curve classes viewed as covectors
on the recovered divisor space.

To see how the classes separate, take the single marking $h_1=c$.
Then $G_m(x)=x^m p_m(\one)$. By the marked Jacobian comparison
the eigenvalues of multiplication by $c$ at unit weights are
the critical values of $W_{\one}$. Polynomial interpolation in
these values gives the idempotents, so the powers of $c$ under
quantum multiplication span the algebra. This is the cyclicity
used in Sections~\ref{sec:finite} and~\ref{sec:rigid} to recover
the graded space and multiplication along the diagonal.

We can now vary \emph{every} divisor. Let $C_\tau$ be multiplication
by $c$ with curve weights $e^{\beta(\tau)}$ for a formal divisor
$\tau$. For a divisor $v$, cyclicity gives a unique polynomial
$f_v(C_\tau)$ of degree less than $b$ in $C_\tau$ carrying the
unit to $v$. The divisor equation and grading give \eqref{e:flow},
\[
             \partial_v C_\tau=f_v(C_\tau)+[f_v(C_\tau),G] .
\]
Starting with $C_0$, this determines the Taylor coefficients
successively. The exponentials of distinct covectors in each
finite sum are linearly independent, as one sees by restriction
to a general line and the Vandermonde determinant. This recovers
the numerical labels in the product. The scale calculation
\eqref{eq:volume-recovery} needs only $c\log t$ and the matrix
$M_c(t\one)$ on the diagonal. After homogeneous reconstruction,
extra divisor insertions separate the numerical classes in
every genus by the same interpolation (Section~\ref{sec:all}).

The hypothesis at unit weights is stronger than admissibility.
For $\PP^1\times\PP^1$ the four values are $4,0,0,-4$
(Example~\ref{ex:quadric}). Exchanging the factors fixes $c$
and interchanges the two rulings. Thus even uniqueness of the
$c$-marked isomorphism can fail without this hypothesis.

\subsection{Canonical coordinates and cycles on local mirrors}

To read curve counts from a mirror one first has to identify
its parameters with the variables indexing curve classes. In
a family of mirrors this change to \emph{flat coordinates}
can often be written using periods. The choice of cycles
matters. Replacing a cycle by twice that cycle squares the
exponential of its period. This can change which curve
classes the coordinate records.

For toric Calabi--Yau manifolds Chan, Lau and Leung \cite{CLL}
predicted that the coordinates obtained from disk counts
could be expressed by periods of cycles forming part of a
basis over $\Z$ (see \cite[Conjecture~2 and Remark~3]{CLT}).
We study this basis problem for the total space of the
canonical line bundle $K_M$. Our coordinates come from
the local quantum theory of $M$. When a smooth $E$ exists,
the series $F$ of birational counts introduced above gives the scalar
correction in the inverse change of variables
(Theorems~\ref{th:euler} and~\ref{th:openmap}).

Take any maximal boundary $D$, character $\chi$ and nonzero
weights. Over the smooth locus of $Y_\chi$ the local mirror
has equation and volume form
\[
 Z_{U,t}=\{uv=U-tW_\lambda\},\qquad
 \Xi=d\log u\wedge\eta,\qquad R=U/t .
\]
Take $U,t\ne0$ with $|R|$ large. Over each point of a chain
in the base take the circle $|u|=|v|$ in the conic fibre.
The circle collapses on $W_\lambda=R$, closing the cycle
if the boundary of the chain lies on this level.

Let $C$ be a closed stratum curve, that is, a connected
component of the intersection of $n-1$ distinct boundary
components, with $C=M$
for $n=1$. We use both ends of this stratum curve to construct
a compact integral cycle $\Sigma B_C$ with
\[
              Q^{[C]}=
         \exp\left((2\pi\mathrm i)^{-n}
                      \int_{\Sigma B_C}\Xi\right),
\]
where $Q^{[C]}$ is the flat coordinate monomial for its
class (Theorem~\ref{th:ridge}). This gives every monomial
in the subgroup generated by such curves. We need neither
admissibility nor a spanning hypothesis.

For a line in the coordinate triangle of $\PP^2$, we recover
the coordinate of van Garrel, Ruddat and Siebert
\cite[Proposition~4.2]{vGRS} for the plane with a smooth cubic
(Section~\ref{sec:ridge}). Here the construction retains the
weights and character for every maximal boundary.

Return to the hypotheses of Theorem~\ref{th:finite-integral}.
For sufficiently large positive $R$ the circle construction
identifies $\mathcal R_\lambda$ with
$H_{n+1}(Z_{U,t};\Z)$ (Theorem~\ref{th:fullintro}).
On a fixed logarithmic sheet identify complex cycles with
their initial classes in $H=H^*(M;\C)$. For each cycle take
the germ of its period in the independent weights and $1/R$,
allowing powers of $\log R$. We retain the constant term
and take the period before exponentiating. Let $\mathcal P$
denote this map.

Write $B$ for the unital cup subalgebra generated by the
$[D_i]$ and $cH=c\smile H$. With orthogonality for the
Poincar\'e pairing, Theorem~\ref{th:joint-kernel} gives
\[
       \ker\mathcal P=(B+cH)^\perp,\qquad
       \mathcal P\ \text{is injective}\ \Longleftrightarrow\
                         B=H .
\]
Thus the classical marked cup product already gives the
number of independent complex cycles lost by integration.
The integral kernel is $\mathscr A\cap(B+cH)^\perp$.
Restricting the parameters can enlarge the kernel.

\topic{Toric canonical bundles}
For the disk coordinates discussed at the start of this
subsection we can now settle the basis issue. Let $M$ be any
smooth projective toric Fano $n$-fold, $n>0$, with its toric
boundary. At $\chi=1$ the simple contacts on the toric loop
mirror are the ray monomials \cite[\S16.1]{LMP}, so the trace
takes the Laurent constant term. Choose a nef integral divisor basis with dual curve
classes $\beta_a$. Near large radius the disk coordinates
$Q_a=Q^{\beta_a}$ for $\operatorname{Tot}(K_M)$ have cycles
$\Gamma_a$ on the conic mirror such that
\[
             Q_a=\exp\left(-(2\pi\mathrm i)^{-n}
                                      \int_{\Gamma_a}\Xi\right).
\]
The $\Gamma_a$ \emph{together with the suspended trace torus}
extend to a basis of middle homology over $\Z$. This proves
the integral basis assertion of the corrected Chan--Lau--Leung
conjecture \cite[Conjecture~2 and Remark~3]{CLT} for these
canonical bundles with the logarithmic form $(2\pi\mathrm i)^{-n}\Xi$.
Corollary~\ref{cor:clt} gives the disk change of variables
and proves that the unscaled residue would make the displayed
identity impossible for integral cycles.

Lau, Leung and Wu \cite[Theorem~1.1]{LLW} proved the mirror
map identity for toric Calabi--Yau surfaces. Chan, Lau and
Tseng \cite[Theorems~5 and~11]{CLT} supply the
disk calculation and the complex cycles. Chan, Cho, Lau and
Tseng \cite[Theorem~1.6]{CCLT} extended the comparison to toric
orbifolds. Doran and Kerr \cite[Problem~4.4 and Remark~4.5]{DKlocal}
record that the integrality problem for $K_M$ was settled when
the total space is a threefold. See \cite[\S5.3]{DK} and
\cite[footnote~1]{CCLT}. Han \cite[Theorem~1.5]{Han} treats a
dual integral comparison for toric local mirrors. Fang, Liu, Yu
and Zong \cite[Theorem~1.2]{FLYZ} identify compactly supported
$K$-theory with the full third homology of the mirror for
semi-projective toric Calabi--Yau three-orbifolds. Our proof
works in every base dimension. A turn of one weight adds a
known multiple of the trace torus to a coordinate cycle. The
kernel calculation above makes this an identity of cycles.
Pairing with the positive thimble then reads off the multiplier
over $\Z$ and gives an integral splitting.

\subsection{Gamma periods for del Pezzo surfaces}

The coordinate cycles give part of the period lattice.
To construct compact mirrors in Part~\ref{part:compact} we will
need a description of the entire lattice for each of two surfaces,
together with the intersections and the actual period of each
cycle. Iritani's integral structure \cite{IriInt} suggests the
following description of the initial classes. For a topological
$K$-class $B$ multiply the degree-$2j$ part of its Chern character
by $(2\pi\mathrm i)^j$, then multiply by the Gamma class
$\widehat\Gamma(TM)=\prod_a\Gamma(1+\delta_a)$ of the Chern
roots $\delta_a$ of $TM$. Write $\Psi_M(B)$ for the result.
The \emph{Gamma framing is full} if the image modulo torsion
equals $\mathscr A$. Under this hypothesis every integral
numerical curve class has a coordinate cycle. Classes admitting
dual integral divisors have cycles extending to a basis
(Corollary~\ref{cor:all-local-coordinates} and the paragraph
following it). The full framing is conjectural in general
(Conjecture~\ref{conj:framing}).

\begin{mainsurface}[Exact Gamma periods]
Let $S$ be a smooth complex del Pezzo surface of degree at least
two. Choose any reduced simple normal crossings anticanonical
divisor $D$ with a crossing, any character $\chi$ for which
$Y_\chi$ is smooth and any nonzero weights. Put
$w=\sum_a\lambda_a\theta_a$ and
$\tau=\log\chi+\sum_a(\log\lambda_a)[D_a]$.
For $b\gg0$ real, on logarithmic sheets there is an isomorphism
\[
  K^0_{\rm top}(S)\ \xrightarrow{\ \sim\ }\
       H_2(Y_\chi,w^{-1}(b);\Z),\qquad B\longmapsto A_B ,
\]
identifying the Euler form with the signed half-turn pairing.
Continuing the ends along the outgoing ray gives
\[
 \int_{A_B}e^{-w}\eta=\int_S\Psi_S(B)e^{-\tau}J^S(e^\tau,-1).
\]
The comparison respects transport in weights and characters.
\end{mainsurface}

Such boundaries exist in every degree from two to nine.
General characters give smooth fibres even when the trivial
character does not. Proposition~\ref{prop:pencils} deduces this
from the comparison with curve classes \cite[Theorem~E]{ILM}
and the surface results of Gross and Siebert
\cite[Example~3.14 and Theorem~6.1]{GS2} and Gross, Hacking and
Keel \cite[Corollary~6.11]{GHK}.
Theorem~\ref{prop:surfaceframe} gives the
full lattice. For these loop mirrors the formula gives the
central charge identity of Fang, Wang and Zhou
\cite[Conjecture~1.1]{FWZ} at $z=1$. Corollary~\ref{cor:surface-z}
gives the exact formula for $e^{-w/z}$ at every $z>0$,
including the scalar needed with their grading convention.

For weak Fano toric orbifolds under the hypotheses of
\cite[Theorem~4.11]{IriInt}, Iritani identified the thimble
lattice and its pairing with the corresponding data in
$K$-theory. Fang \cite[Theorem~5.3]{Fang} expressed toric
equivariant central charges as integrals over T-dual cycles.
For line bundles on toric GIT quotients near large radius see
also Aleshkin, Fang and Wang \cite[Theorem~5.5]{AFW}.
For del Pezzo surfaces, Fang, Wang and Zhou
\cite[Theorem~1.5]{FWZ} proved a leading
asymptotic formula for degrees at least three. You
\cite[Theorems~1.9--1.10 and Remark~1.11]{YouG} obtained
structure-sheaf identities on relative mirrors and proposed
using monodromy to reach line bundles. Our comparison gives
exact periods of \emph{every} class, with the lattice and
pairing, also in degree two. We use Property~O and Gamma
Conjecture~I for del Pezzo surfaces \cite{HKLY} in the proof.

For the non-toric degree-five surface with pentagon boundary and
trivial character we give an independent geometric proof.
At positive weights the positive quadrant represents the
structure sheaf as in \cite[(3.3)]{IriLap}. The five coordinate
cycles extend to a basis, and continuing the logarithm of any
one coordinate generates all seven normalized periods over
$\Z$. At unit weights the scalar periods in $R$ alone lose
the root lattice $A_4$ for the pairing before suspension.
Four transverse derivatives recover it over $\Z$
(Theorem~\ref{th:pentmain}).

\introdivision{III}{Compact mirror symmetry}

\subsection{From curves meeting a hypersurface to curves lying in it}

Let $E$ be a smooth anticanonical hypersurface of a Fano $n$-fold
$M$ with $n\ge4$. Suppose $M$ admits an admissible maximal
boundary. In Theorem~\ref{th:inside}(iii) the tangencies of
Part~\ref{part:fusion} give the ambient quantum product and the
normalization of Part~\ref{part:local} gives the pairing. Quantum Lefschetz then
recovers the positive-degree genus-zero theory with insertions
restricted from $M$. The remaining step is to control insertions
from the middle cohomology of $E$. We prove that an insertion
orthogonal to the restricted classes makes every such invariant
vanish (Section~\ref{sec:inside}). This completes the passage
from curves meeting $E$ to curves in $E$.

For a complete intersection we also want to realize the functions
given by quantum Lefschetz as periods on a mirror of the section
itself. We describe the construction first for the classes
restricted from the ambient variety.

Let $M$ be a smooth connected complex projective Fano $n$-fold
and $i\colon Z\hookrightarrow M$ the nonempty smooth connected
zero locus of a regular section of $\bigoplus_{j=1}^k\mathcal L_j$.
Suppose $n-k>0$, the line bundles $\mathcal L_j$ have nonnegative
degree on every curve and their classes $l_j=c_1(\mathcal L_j)$
sum to $c_1(TM)$. Then $K_Z$ is trivial by adjunction.
We call classes on $Z$ obtained by restriction from $M$
\emph{ambient}.

The projective loop construction normalizes the lifts used
to impose incidence conditions \cite[Theorem~C and \S8]{LMP}.
In this normalization the unit column $P_-\one$ of the
solution is the small $J$-function of $M$ with the classical
exponential removed and leading term one
\cite[Theorem~D, just after (1.2)]{LFP},
as recalled in \eqref{eq:J}. Quantum Lefschetz \cite{CG,Co}
uses the classes of the equations to convert this genus-zero
series of $M$ into a series for $Z$.
We group curve classes on $Z$ by their numerical images in $M$.
The term in cohomological degree zero is the point
period $A$, normalized to have constant term one. Pairing the
modified series with even ambient classes gives a family of
functions, with the precise normalization in
Section~\ref{sec:fourier}. For a threefold their ratios give
the change to flat coordinates in the ambient directions
and, after subtracting the classical contribution, the series
of curve counts with an ambient divisor insertion
\eqref{eq:ratio}.

Choose a maximal boundary $D=\sum_a D_a$ on $M$ and write
$W=\sum_a\lambda_a\theta_a$ on the loop mirror $Y_\chi$, with
nonzero weights and a character $\chi$ of the numerical curve
lattice. For large levels $s_j$ put $m_j(\beta)=l_j\cdot\beta$.
The point period is given by
\[
 A=1+\sum_{d(\beta)\ge2}
       \frac{m_\beta}{d(\beta)!}\,\chi(\beta)\lambda^{\nu(\beta)}
          \prod_{j=1}^k\frac{m_j(\beta)!}{s_j^{m_j(\beta)}} .
\]
Suppose first that we can group the components of $D$ into blocks
$B_j$ with $\sum_{a\in B_j}[D_a]=l_j$. Each equation of $Z$
now has a counterpart on the mirror. We obtain
\[
    W_j=\sum_{a\in B_j}\lambda_a\theta_a,\qquad
    A=\eps_\chi\!\left(\prod_{j=1}^k(1-W_j/s_j)^{-1}\right)
\]
by rescaling the weights in each block in \eqref{eq:label}
and applying the multinomial theorem, as in \eqref{eq:ct}.
This point period requires no spectral assumption.

Now suppose a divisor has simple spectrum on even small quantum
cohomology at some numerical parameters. By Theorem~\ref{th:periods}
the following hold at general parameters on fixed logarithmic sheets.
With a partition, every function is a period of
$(\prod_j s_j)\eta/(dW_1\wedge\cdots\wedge dW_k)$ on the common
level $W_j=s_j$ in the smooth locus of $Y_\chi$. The cycles
may have complex coefficients.
Even without a partition we can introduce $k-1$ auxiliary
parameters, vary $\chi$ as prescribed by the $l_j$ and impose
a single equation.
The same functions are then derivatives of order $k-1$ of periods
on a hypersurface of dimension $n+k-2$, multiplied by
$\prod_j s_j$. The trace formula for $A$ in the partition case
needs no spectral hypothesis.

For example, take general equations of bidegrees $(1,1),(1,1),(1,3)$
in $\PP^2\times\PP^4$. With the coordinate hyperplanes in
both factors we obtain periods on a threefold. Replace the three
lines in the plane by a line and a transverse conic. There is
now only one component of plane degree one, whereas we need
three disjoint blocks of that degree. The second construction
gives the same functions from second derivatives of periods
on a sevenfold.

Iritani \cite{Ir,IriLap} compares period lattices for toric
complete intersections and develops the passage from Fano
periods to sections by Laplace transformation. Here the loop
trace supplies a distinguished solution on a general loop
mirror. Under the spectral hypothesis we transfer its
differential relations to obtain periods for \emph{every}
even ambient class, including when the chosen boundary admits
no partition. For a single equation with admissible boundary
and $\chi=1$ we can also cut relative cycles at $W=s$ and take
their boundaries. Their intersections and derivatives of the normalized
periods compute the integrated quantum products of divisors
induced from $M$ (Theorem~\ref{th:boundary}).

\subsection{Calabi--Yau complete intersections and genus one}

The marked periods just constructed also occur in genus-one
mirror formulas. The quintic illustrates the contribution of
each step, starting with a collision of formal loops.
Recall the six lines in $\PP^4$ with order-four contact at
a general point of a general quintic \cite{CiMo,Mur}.
Their relation to the ambient period also follows from
You \cite{You}. Fusion explains the weight. Each line gives
one collision branch of index four (Theorem~\ref{th:smoothfusion})
and can occur in any factor of $F^5$. Thus the quintic period
starts with $1+5\cdot4\cdot6\,y=1+120y$ in hyperplane degree.

Given the classical cohomology of $\PP^4$ with hyperplane
class $h$, this coefficient fixes quantum multiplication by $h$.
Quantum Lefschetz gives the periods used both to count the
$2875$ lines on the quintic and to compute all its positive-degree
genus-one invariants (Corollary~\ref{cor:one-six}). The genus-one
formula was predicted by Bershadsky, Cecotti, Ooguri and
Vafa \cite{BCOV}, proved by Zinger \cite{Zinger,ZingerStd}
and extended to projective complete intersections by
Popa \cite{Popa}.

A genus-one map can contract its elliptic component and send
a rational component onto a line. For the quintic, Zinger
relates standard and reduced invariants by
$N_{1,d}=N^{\rm red}_{1,d}+N_{0,d}/12$.
The $2875$ lines thus contribute $2875/12$ in degree one,
where the reduced invariant vanishes. In degree two the
reduced invariant is $2875/32$, yet the Gopakumar--Vafa
number is still zero. The two corrections weight multiple
covers of rational curves differently.

The first nonzero genus-one Gopakumar--Vafa number is
$609250$ in degree three, also the number of conics.
Indeed the plane of a smooth elliptic cubic cuts out a
residual conic \cite{BCOV}. In degree six the table of
Huang, Klemm and Quackenbush \cite{HKQ} includes a further
$609250$ from degree three beyond the primitive elliptic
coefficient in \cite{BCOV}. Section~\ref{ss:marked-one}
explains the conversion using \cite[Appendix~B]{Zinger}.

\topic{Recovering the degrees}
Group the simple contacts with the coordinate hyperplanes
in projective space according to the degrees of the equations.
On the same mirror the loop trace gives the period $A$ and
a determinant detects singular fibres of the block sums
(Proposition~\ref{prop:one-trace}). These are classical inputs
to the genus-one formula \cite{BvS,BMatCI}. We can also
reverse the calculation using just a few terms of $A$.

Let $Z$ be a smooth Calabi--Yau complete intersection of known
dimension $m\ge3$ in projective space. Write $A=1+\sum_{d>0}c_dy^d$
in the hyperplane variable of \eqref{eq:one-coeff}, before the
mirror change of coordinate and without rescaling $y$. Then
\[
       c_1,\ldots,c_{\lfloor(m+1)/2\rfloor+1}
\]
determine the degrees up to order and omission of linear
equations, the full marked series and the mirror coordinate
(Theorem~\ref{th:one-finite}). For threefolds $c_1$ alone
suffices in this normalization.

Batyrev and van Straten \cite{BvS} gave the recurrence computing
$A$ from the degrees. Bober's uniqueness theorem for ratios of
factorials \cite{Bober} implies that the full series determines
the degrees above one. Our contribution is an explicit bound
depending only on $m$. Reflection about $-1/2$ lets us recover
the recurrence polynomial by interpolation. Shifting its
argument gives the full marked series \eqref{eq:one-shift}.
No uniform bound works in all dimensions. For any fixed
number of initial coefficients, distinct multidegrees in
the same projective space can agree through that order
(Proposition~\ref{prop:one-limit}).

Popa's formula gives the standard unmarked genus-one numbers
from the recovered series and degrees. The same data determine
all numerical descendants and the primary classes on the moduli
spaces of stable curves in positive degree, up to parallel transport.

The reduction works for any smooth connected complex
projective $X$ with $H^1(X;\Q)=0$. Fix a nonzero
effective class $\beta$ with $c_1(TX)\cdot\beta=0$.
Given the graded rational cohomology with its unit and the
pairings of degree-two classes with $\beta$, one unmarked
number $N_{1,\beta}$ suffices (Proposition~\ref{prop:one-marks}).
Indeed, with $k$ marks the virtual complex dimension is $k$.
After the string equation removes ordinary unit insertions,
each remaining mark uses at least one dimension. Only divisors
and first descendants of the unit can then contribute to a
numerical invariant.

For Calabi--Yau threefolds with $H^1=0$, Fan and Lee
\cite{FanLee} give the positive-degree numerical reduction
in every genus. For complete intersections in projective
space the recovered degrees also let us apply the all-genus algorithm
of Arg\"uz, Bousseau, Pandharipande and Zvonkine \cite{ABPZ}.
In genus one we obtain the series directly from the periods.
The interpolation and the argument for marked points both
work independently of loop cohomology. We include them because
they grew naturally out of studying the information about the
defining equations retained by the loop trace.

\subsection{Higher genus from rational tangencies}\label{ss:intro-higher}

Contracted components and multiple covers allow maps of
arbitrarily high genus even in the class of a line. A bound
on the genus of curves can nevertheless determine an entire
range of Gromov--Witten invariants. The reason is that we can
first remove the contributions of multiple covers, apply the
bound to the remaining coefficients, and then put the covers
back with their known weights.

\topic{Where the loop mirror enters}
Let $E\subset M$ be as in Theorem~\ref{th:inside}(iv).
The tangencies are along the smooth divisor $E$. A second
boundary, whose existence suffices, gives the loop mirror
of Part~II. The difference between knowing multiplication and
knowing how to integrate is crucial here. Multiplication
recovers cup products, but even after choosing $c^4$ as the
basis of the top degree we still need its integral.
Corollaries~\ref{cor:changeD} and~\ref{cor:finite-closed}
recover this number from the period. The signed intersection
one on the loop mirror fixes the normalization, independently
of the auxiliary boundary. Its critical points also supply
semisimplicity. Together these give the input for Teleman's
theorem \cite{OscTel} on the \emph{ambient fourfold}.
The alternative in Theorem~\ref{th:inside} specifies exactly
what can replace this use of the auxiliary mirror, namely
simple divisor spectrum and the volume $\int_M c^4$.

\topic{Passing to the threefold}
Fan and Lee \cite[Corollary~1.4]{FanLee} take the ambient
theory as given and reduce the calculation on $E$ to a finite
list of low-degree invariants of $E$. For the quintic they
already identify the cutoff $5d\le 2g-2$ in genus $g\ge2$
\cite[\S1.2, Corollary~1.3]{FanSecond}. We start with the
finite list of rational tangencies, reconstruct the ambient
theory by loop cohomology and determine how far we can go
without supplying any of these low-degree counts on $E$. For this we combine their reduction with the
multiple-cover expansion \cite{GV,IPGV}. After computing lower degrees, we can pass between the two sets
of numbers in order of increasing genus. Theorem~\ref{th:cy-window} shows that it suffices to supply
coefficients in the range displayed in Theorem~\ref{th:inside}(iv). They can often
be eliminated by a bound on the arithmetic genus of curves,
including reducible and nonreduced ones. The passage from such
a bound to vanishing uses stable pairs, following Liu and Ruan
\cite{LRbound} and using the correspondence of Pandharipande
and Pixton \cite{PPpairs} for our examples.

\topic{Two applications}
For both examples we use the cup algebras of the projective
spaces with their hyperplane classes marked. On the bicubic
we bound the arithmetic genus of every curve without isolated
or embedded points, allowing multiple components and
multiplicities. In total degree $d\le23$ this genus is less
than $1+3d/2$.
The result uses a very general surface section of the given
smooth bicubic. It applies to every bidegree separately.
The two tangent lines suffice through genus $36$ in every
bidegree and through total degree $23$ in every genus
(Corollary~\ref{cor:cy-bicubic}). A smooth curve of degree $24$
reaches equality. Thus the genus estimate itself is sharp,
without implying nonvanishing of a curve count in degree $24$.

\topic{Six lines and the quintic}
The six lines with fourth-order contact at a general point of
a general quintic give the marked ambient period. They determine
the positive-degree theory of every smooth quintic threefold
through genus $60$ in every degree and through degree $23$ in
every genus (Theorem~\ref{cor:cy-quintic}). We need no additional
curve counts on the threefold. The first apparent exception is
$n_{51,20}=175$, predicted by Huang, Klemm, Mari\~no and
Tavanfar \cite[(4.2)]{HKMT} and proved by Liu and Ruan
\cite[Theorem~1.3]{LRbound}. We recover it from
the already determined degree-$15$ count by
$n_{51,20}=-7n_{31,15}/4$.

The mechanism is to use Feyzbakhsh's wall-crossing formula
\cite[Appendix~A]{AFKPS} in both directions, following the
inversion and twisting method of \cite[\S4.2]{AFKPS}. Counts in a smaller
degree determine numbers of sheaves on hyperplane sections.
Twisting the sheaves leaves these numbers unchanged and lets
us use them in the next degree. Proposition~\ref{pr:cy-quintic-more}
shows how far two additional inputs take this procedure.
A symmetry of the sheaf counts gives genus $63$ and degree $24$.
Nine further coefficients give genus $70$ and degree $27$.
We state these implications separately with the precise inputs
from \cite{SheshII,SheshIII}.

\topic{Previous results and the role of loops}
Guo, Janda and Ruan \cite{GJRtwo} gave a genus-two mirror
formula. The genus-$53$ range occurs in work on the holomorphic
anomaly equations \cite{HKQ,LRbound}. See also the conifold
gap theorem \cite[Theorem~2]{CGYZ}. Using modularity,
Alexandrov, Feyzbakhsh, Klemm, Pioline and Schimannek
\cite[\S5.2]{AFKPS} report direct integration through genus $64$.
Algorithms in arbitrary genus are available \cite{MPquint,ABPZ}.
Z.-Z.~Wang \cite[Proposition~3.1]{ZZW} gives a range near the
genus bound where one sheaf invariant determines each stable-pair
coefficient. On the quintic, Y.~Li \cite[Theorems~1.1--1.3]{YLiWall}
proves a sharp genus bound and describes the stable pairs up to
the first occurrence of curves outside hyperplanes. His results
give such a formula for every potentially nonzero stable-pair
coefficient missing in degrees $20$ through $23$. We determine
the sheaf invariants themselves from lower-degree curve counts,
starting with the ambient theory normalized by loop cohomology.
We also recover the correction terms that arise on inverting
the formula (Section~\ref{ss:cy-quintic}). This closes the induction
through degree $23$ without modularity or the conifold gap.

In these examples one can also obtain the ambient theory
directly from projective geometry. The general statement starts from the marked tangencies
even when that theory is unknown. The genus estimates and the
multiple-cover argument grew out of following the tangency
calculation to the threefold. They do not require a
higher-genus version of the Loop--Floer comparison.

\subsection{Compact mirrors and Iritani's lattices}\label{ss:intro-compact}

The bicubic illustrates the difference between obtaining period
functions and identifying the full group of cycles on which they
are integrated. We now construct the compact mirror and determine
that group for all the surface products of Theorem~\ref{th:vertical}.
The construction starts with the two potentials of
Theorem~\hyperref[prop:surfaceframe]{E$'$}.
Let $S_1,S_2$ be smooth del Pezzo surfaces of degrees
$d_j=K_{S_j}^2\ge2$. Choose on each a reduced simple normal
crossings anticanonical divisor with a crossing. Take independent
characters for which the two loop mirror surfaces $Y_j$ are
smooth and give all simple-contact functions nonzero weights.
General characters suffice even when the fibre at the trivial
character is singular (Proposition~\ref{prop:pencils}).
Write $w_j$ for the weighted sums.

Each map $w_j$ compactifies to a rational elliptic surface.
Over a value $t$ of $w_1$ the equation
\[
          U=\{w_1+w_2=s\}\subset Y_1\times Y_2
\]
pairs the curve at $t$ with the curve at $s-t$ on the other
surface. Take the fibre product of the compactified surfaces
with this identification of their bases and resolve the nodes
at infinity as in Section~\ref{sec:compact}. Denote the result
by $V_s$.

\begin{maintheorem}[The compact mirror]\label{th:intro-compact}
Let $i\colon Z\hookrightarrow M=S_1\times S_2$ be a smooth
anticanonical threefold. For any boundaries as above, smooth
mirror fibres and nonzero weights, $V_s$ is a smooth projective
Calabi--Yau threefold for $|s|$ sufficiently large. The family
is locally complete at general parameters. With
$\rho=20-d_1-d_2$, the Hodge numbers $(h^{1,1},h^{2,1})$ of
$Z$ and $V_s$ are $(\rho,\rho+d_1d_2)$ and $(\rho+d_1d_2,\rho)$,
respectively.

Near large radius, on compatible branches of the logarithms,
there is an isomorphism of free abelian groups
\[
       K^0_{\rm top}(Z)\ \xrightarrow{\ \sim\ }\ H_3(V_s,\Z),
       \qquad E\longmapsto\delta_E .
\]
It takes the Euler form to minus the intersection form, respects
transport and identifies the periods by \eqref{eq:pentcentral}
for every class in all divisor directions.
\end{maintheorem}

Local completeness means that varying the parameters gives
all small deformations of a general $V_s$. The group on the
left consists of virtual complex vector bundles on $Z$.
Their Euler form $\chi_Z$ pairs $E,F$ by the index of
$E^\vee\otimes F$. For
each such class the genus-zero theory of $Z$ and the Gamma class
of its tangent bundle specify the integral of the volume form
over $\delta_E$. The characters supply any divisor directions
missing from the weights.

The surface Gamma comparison (Theorem~\ref{prop:surfaceframe})
gives the starting lattices. Joining relative cycles from the two
surfaces gives the cycles corresponding to restrictions of
bundles from $M$. These already span over $\Q$. To generate
over $\Z$ we construct further chains whose boundary tori can
be filled in the resolution at infinity.

\topic{Iritani's two lattices}
For toric hypersurfaces Iritani \cite[Theorems~6.9 and~6.10]{Ir}
identifies the lattice of ambient restrictions with vanishing
cycles and also finds a mirror cycle for the structure sheaf of
a point. As he observes, the point class itself can fail to be an ambient
restriction. Iritani's Question~1 \cite[\S6.6, p.~2954]{Ir} concerns
the mirror lattice corresponding to all $K$-classes
whose Chern characters are ambient. Here all even cohomology
of $Z$ over $\Q$ comes from $M$ by Lefschetz and duality.
Thus we must identify the lattice corresponding to the full
group $K^0_{\rm top}(Z)$.

Use Theorem~\ref{th:intro-compact} to write
\[
 H=H_3(V_s,\Z)=K^0_{\rm top}(Z),\qquad
 P=i^*K^0_{\rm top}(M),\qquad p=[\cO_{\pt}]\in H .
\]
For the bicubic of Section~\ref{ss:intro-applications} the three stages give
\[
 \begin{array}{lc}
    \text{Classes on the compact mirror} & \text{Index in }H\\ \hline
    \text{Ambient restrictions }P & 27\\
    \text{After adjoining the point class }P+\Z p & 9\\
    \text{All compact cycles }H & 1
 \end{array}
\]
Thus even adding the known point cycle leaves a discrepancy.

To describe Iritani's two candidates, use Poincar\'e duality
and restrict cohomology from $V_s$ to $U$. For $j\colon U\to V_s$
put $R=j^*H^3(V_s,\Q)$ and, taking images in rational cohomology,
\[
 \Lambda_{\rm aff}=R\cap H^3(U,\Z),\qquad
 \Lambda_{\rm comp}=j^*H^3(V_s,\Z).
\]
The first test requires integer values on cycles in $U$.
The second requires extension over $\Z$ to the compact mirror,
so it tests also the cycles completed at infinity.

\begin{maintheorem}[Iritani's Question~1 {\cite[\S6.6]{Ir}} for toric surface pairs]
\label{th:intro-iritani}
With the assumptions and notation of
Theorem~\ref{th:intro-compact}, suppose additionally that both
surfaces are toric, the boundaries are toric and the characters
are trivial. The mirror lattice corresponding near large radius
to all of $K^0_{\rm top}(Z)$ is $\Lambda_{\rm comp}$. Moreover
\[
 \Lambda_{\rm aff}/\Lambda_{\rm comp}
   \simeq\operatorname{Hom}\!\left(
     H^4(Z,\Z)/i^*H^4(M,\Z),\,\Q/\Z\right).
\]
The lattices differ for thirteen of the fifteen unordered pairs
of toric surface types.
\end{maintheorem}

For the bicubic the quotient is $(\Z/3)^2$. In the toric
setting the image of $H_3(U,\Z)$ in $H$ is exactly $P+\Z p$.
Thus the index nine in the table is also the index of
$\Lambda_{\rm comp}$ in $\Lambda_{\rm aff}$.
Theorem~\ref{cor:iritani} gives the index in every toric case
and proves compatibility with the smooth closures in toric
varieties used by Iritani.

Iritani \cite[Example~6.18]{Ir} already obtained the extension
to the compact lattice for the quintic. The geometry of $V_s$
comes from Schoen's fibre products \cite{Sch}. For these
threefolds \DJ onlagi\'c \cite{Don} describes periods by
vanishing cycles, and Pichon-Pharabod \cite{PP} computes
homology over $\Z$, intersections and periods. Here the two
loop potentials specify a locally complete compact mirror family
for each surface pair. We identify its \emph{entire} middle
homology with the topological $K$-group of the specified
anticanonical section, with its pairing, transport and periods.
For toric pairs this decides between the two proposed lattices
and measures their difference by a restriction map on $Z$.

\topic{Hosono's central charges}
Hosono \cite[Conjecture~2.2]{Hos} proposed a single
cohomology-valued hypergeometric series encoding the periods
of a basis of sheaf classes. Knowing the periods on ambient
restrictions gives the functions by rational linearity, but
leaves open whether the corresponding fractions of cycles
belong to homology over $\Z$. The index nine for the bicubic
illustrates the issue even after adjoining the point.

With the assumptions of Theorem~\ref{th:intro-iritani},
Corollary~\ref{cor:hosono} realizes both of Hosono's period
formulas on the full numerical $K$-group, where classes are
identified when they pair equally with all classes under the
Euler form. In his convention the cycle of $F$ is
$\delta_{F^\vee}$ and the volume form is $(-2\pi\mathrm i)^{-3}\omega$.
Duality accounts for the sign of intersection. For all
forty-five surface pairs of Theorem~\ref{th:intro-compact}
the same numerical formulas hold with our series of incidence
invariants. This concerns periods and pairings. A categorical
realization remains a separate problem.

\subsection{Monodromy and the information carried by one period}
Transporting a cycle around a loop of regular parameters gives
an automorphism of $H$. These transformations form
the monodromy group. A conjecture of Kontsevich, formulated
by Lunts \cite[Conjecture~1.5]{Lunts}, relates this group up
to finite groups to the cohomological action of derived
autoequivalences on the other side of the mirror. For the
threefolds above we can make the comparison while varying just
$s$. We can also follow one particular cycle through this action.

Let $\omega$ be the volume form of Theorem~\ref{th:pent}(i).
Use the same normalization for all compact periods and write
\[
       \Pi(x)=(2\pi\mathrm i)^{-3}\int_{\delta_x}\omega,
            \qquad A=\Pi(p).
\]
Each continuation of the point period $A$ integrates over a
translate of $p$ with this normalization.
Write $J_{\rm per}$ for the integer span of these translates,
and $\operatorname{Sp}(H)$ for the automorphisms of $H$
preserving the Euler form $\chi_Z$.

\begin{maintheorem}[The monodromy conjecture and the point period]\label{th:intro-orbits}
With the assumptions of Theorem~\ref{th:intro-compact}, fix the
characters and weights so that every critical point of each
$w_j$ is nondegenerate, the critical values within each pencil
are distinct and all sums of one critical value from each
pencil are pairwise distinct. Vary only $s$ in the complement
of these sums in $\C$, based at a sufficiently large positive
value. The monodromy group $G_s$ is generated by
\[
        x\longmapsto x-\chi_Z([F],x)[F],
                    \qquad F\in\operatorname{Pic}(Z).
\]
It has finite index in $\operatorname{Sp}(H)$. It is exactly
the image on topological $K$-theory of the group generated by
spherical twists in line bundles and has finite index in the
image of all exact $\C$-linear derived autoequivalences of $Z$.

On total rational cohomology the pencil monodromy image and
the autoequivalence image of $Z$ have conjugate finite-index
subgroups under a parity-reversing linear isomorphism. In the
toric cases of Theorem~\ref{th:intro-iritani} this last assertion
also holds for the full Batyrev mirror family on a fixed maximal
projective crepant partial resolution.

The period map $\Pi$ from $H\otimes\C$ to germs in $s$ at the
base point is injective. The branches of $A$ span the rational
compact period space $\Pi(H\otimes\Q)$ over $\Q$.
Their integer span corresponds to
\[
        J_{\rm per}=P+\Z p,\qquad
        H/J_{\rm per}\simeq H^4(Z,\Z)/i^*H^4(M,\Z).
\]
\end{maintheorem}

The hypotheses hold for general parameters. A spherical twist
is an autoequivalence of the bounded derived category of
coherent sheaves. For a line bundle $F$ its action is the
displayed transformation \cite{ST}. Since $\chi_Z([F],p)=1$,
subtracting the transformed point class from $p$ gives $[F]$.
The line bundle classes generate $P$, which explains how one period
recovers all ambient restrictions.

For odd-dimensional anticanonical hypersurfaces in smooth
toric Fano varieties, Lunts \cite[\S6, Theorem~6.2]{Lunts}
proves Zariski density on the autoequivalence side and
anticipates arithmeticity on both sides. A Zariski dense
subgroup can still have infinite index. Theorem~\ref{th:fixed}
proves arithmeticity already on the fixed mirror pencil and
identifies its precise subgroup, also for the non-toric pairs.
Corollary~\ref{cor:lunts} proves one direction of
\cite[Conjecture~1.5]{Lunts}, from mirror monodromy to
autoequivalences on $Z$. On the complementary cohomology
groups both actions have finite image. The identification
there is noncanonical. This gives the comparison for the
fifteen toric pairs in the setting of \cite[\S6]{Lunts}
and for the compact pencils of all forty-five pairs. We do
not address the reverse direction.

The group index $[\operatorname{Sp}(H):G_s]$ measures how
many symmetries of the lattice are realized by transport.
Theorem~\ref{th:group14} computes it for the twenty-eight pairs
with both anticanonical classes primitive. The period lattice
index $[H:J_{\rm per}]$ measures how much of the lattice we
obtain by continuing $A$. Theorem~\ref{th:orbits} computes it
for all forty-five unordered pairs of deformation types.
It is one for exactly fourteen pairs. For two degree-five
surfaces the group index is $5(5^{22}-1)$ while the period
lattice index is just five.

For the toric pairs of Theorem~\ref{th:intro-iritani} satisfying
the separation assumptions of Theorem~\ref{th:intro-orbits},
$J_{\rm per}$ equals the image of open cycles. On the bicubic
mirror at unit weights only the critical sums collide, giving
ranks four and six (Example~\ref{ex:bicubicdiag}). Even with
separation, a degree-two surface with bitangent boundary paired
with the toric plane gives indices $2187$ and $3$
(Example~\ref{ex:threeindices}).

\topic{Two pentagons with equal weights}
Specialization can make entire families of cycles invisible
to integration. Take two degree-five surfaces with pentagon
boundaries and trivial characters. Give the five weights in
each pentagon a common value, keeping the two common values
independent. Critical values now coincide, so
Theorem~\ref{th:intro-orbits} no longer applies. Of the
twenty-two compact periods only six remain independent.
First derivatives in directions that separate adjacent
weights recover all sixteen integer coordinates of a cycle
in the kernel (Theorem~\ref{th:pentsplit}).

There is a free quotient $\bar V$ of an equivariant resolution
by a group of order five. The six surviving periods span its
full period space over $\Q$, and the period image upstairs
has index five in the period image downstairs. On the other
side take the corresponding free quotient $\bar Z$ of a
suitable anticanonical member. To determine its genus-zero
invariants in every bidegree, the classical data and three
ordinary moments of just one pentagon suffice. At unit weights
the formulas in Section~\ref{sec:pentagon}.2 give
\[
             \eps(w^2)=10,\qquad \eps(w^3)=30,\qquad
             \eps(w^4)=270 .
\]
For example, after removing multiple covers the numbers in
bidegrees $(1,1),(2,2),(3,3)$ are $20,370,10150$ respectively
(Theorem~\ref{th:pent}(ii)--(iii)).

Bini and Favale \cite[\S5.4]{BF} constructed the free action
on the anticanonical threefold. Hulek and Verrill
\cite[Proposition~2.1]{HV} constructed the cycles on elliptic
ruled surfaces and obtained the associated cohomological exact
sequence over $\C$. We prove that these cycles generate the
full kernel over $\Z$, recover it by transverse differentiation
and determine the index on descent. Section~\ref{sec:compute}
shows how the three moments determine the differential
equation needed for the entire two-variable calculation on
the quotient.

\endgroup

\subsection{Organization}
Part~\ref{part:fusion} begins with the comparison of the mirror
and quantum connections
(Sections~\ref{sec:trace}--\ref{sec:lift}, Theorem~\hyperref[th:lattice]{D$'$}).
Sections~\ref{sec:finite}--\ref{sec:pentagon} establish finite
determination (Theorem~\ref{th:intro-finite}) and apply it to
surfaces. Sections~\ref{sec:integral}--\ref{sec:grunsky}
prove the conifold eigenvalue and transcendence results and
treat curves with prescribed contact orders
(Theorems~\ref{th:inside}(i) and~\ref{th:ratios-main}).
In Part~\ref{part:local} we construct the period lattices,
prove that the lattice of initial classes is independent of the
admissible boundary and recover the normalization of integration
(Sections~\ref{sec:boundary}--\ref{sec:positive},
Corollary~\ref{cor:changeD}). This completes the reconstruction
in every genus (Theorem~\ref{th:finite-integral} and
Corollaries~\ref{cor:intro-floer}, \ref{cor:finite-ordinary}
and~\ref{cor:finite-closed}). We then study variation of the
cycles and compute the monodromy of the pentagon
(Sections~\ref{sec:jump}--\ref{sec:roots}).
Part~\ref{part:compact} passes from curves in the ambient variety
to curves on a hypersurface
(Sections~\ref{sec:inc} and~\ref{sec:inside},
Theorems~\ref{th:inside} and~\ref{th:vertical}).
Sections~\ref{sec:fourier}--\ref{sec:counts} develop the period
formulas for complete intersections and the genus-one application.
Section~\ref{sec:multiple} proves Theorem~\ref{th:inside}(iv),
then eliminates the extra threefold counts for the quintic and
bicubic in Theorem~\ref{cor:cy-quintic} and
Corollary~\ref{cor:cy-bicubic}.
The Gamma periods of surfaces lead to the compact mirrors and
their lattices (Sections~\ref{sec:compact} and~\ref{sec:saturation},
Theorems~\hyperref[prop:surfaceframe]{E$'$}, \ref{th:intro-compact}
and~\ref{th:intro-iritani}). We finish with monodromy
(Sections~\ref{sec:fixed} and~\ref{sec:orbits},
Theorem~\ref{th:intro-orbits}) and the order-five quotients
(Sections~\ref{sec:quotient} and~\ref{sec:compute}).

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}
This article is part of the \emph{Loops and Mirrors} project,
conceived, guided and curated by N.~Budur. AI was an essential
collaborator in its development. The AI-generated text and proofs
have not yet been verified by a human.


\subsection*{Acknowledgements}
We thank H.~Ruddat for comments.
The work was supported by KU Leuven Methusalem METH/21/03 and
FWO grants G0B3123N and G021127N. The project used LLMs available
with a ChatGPT Pro subscription.
\endgroup

\noindent\begin{minipage}{\linewidth}
\pdfbookmark[2]{Main results and the role of loop cohomology}{intro-results}
{\centering\bfseries Main results and the role of loop cohomology\par}
\medskip
\noindent
We summarize how the \emph{Loops and Mirrors} project has led to the main results, indicating what each proof owes to
formal loops and where other methods enter.
\medskip

\newcommand{\resultrow}[2]{%
  \raggedright #1 & \raggedright #2\tabularnewline
  \noalign{\vskip .21em}\hline
  \noalign{\vskip .21em}}
\linespread{.94}\small
\noindent\begin{tabular}{@{}p{.504\linewidth}@{\hspace{.036\linewidth}}p{.46\linewidth}@{}}
\resultrow{\textbf{Result}}{\textbf{Role of loop cohomology}}
\resultrow{%
  \textbf{1. Fano reconstruction in every genus}
  (Theorems~\ref{th:intro-finite} and~\ref{th:finite-integral}).
  For an admissible maximal boundary, the dimension $n$, even Betti sum
  $b$ and finitely many marked moments determine stable
  Gromov--Witten classes in cohomology and numerical descendants
  by numerical curve class.}{%
  \textbf{Decisive for the normalization.} Fusion gives
  $\eps(W_\lambda^m)$ at $\chi=1$ with all weights retained. The mirror
  detects a divisor on $M$ with simple spectrum. The signed
  intersection $S(C_\pm,T)=1$ fixes the scale of integration.
  Teleman's theorem~\cite{OscTel} gives all genera.}
\resultrow{%
  \textbf{2. Prescribed contact ratios}
  (Theorem~\ref{th:ratios-main}). For any smooth anticanonical
  divisor on a Fano $n$-fold, $n\ge2$, rational curves through
  a very general point of the divisor realize every positive
  rational contact ratio with no further intersections.
  The maps are birational onto their images.}{%
  \textbf{Central to our proof.} Collisions explain
  multiplicities. Transcendence and fusion give all ratios
  and every multiple after scaling. A second proof uses
  relative and logarithmic invariants (Section~\ref{sec:contact-ratios}).}
\resultrow{%
  \textbf{3. Mirror equations and periods}
  (Theorems~\hyperref[th:lattice]{D$'$} and~\hyperref[prop:surfaceframe]{E$'$},
  Corollary~\ref{cor:changeD}). Admissible boundaries give
  a common period lattice. We realize the small quantum
  connection in the boundary directions on the mirror.
  Smooth loop mirrors of del Pezzo surfaces of
  degree~$\ge2$ give exact Gamma periods.}{%
  \textbf{Central.} The trace torus realizes the quantum
  period. Relative cycles give the lattice. For surfaces,
  Property~O and Gamma Conjecture~I~\cite{HKLY} single out the
  structure sheaf. Primitivity of the trace torus fixes the
  integral normalization.}
\resultrow{%
  \textbf{4. From tangencies to curve counts}
  (Theorems~\ref{th:inside} and~\ref{th:vertical}).
  Under the hypotheses of Theorem~\ref{th:finite-integral}
  with $n\ge4$, finitely many labelled tangencies,
  $n$, $b$ and the numerical marking determine the positive-degree
  genus-zero theory of a smooth anticanonical hypersurface.
  For products of two del Pezzo surfaces of degrees $\ge2$,
  marked Picard lattices and labelled counts of types $(1,1)$
  and $(2,1)$ on each factor suffice.}{%
  \textbf{Central in Theorem~\ref{th:inside}.} Fusion gives the
  ambient period from tangencies. The mirror also recovers
  the pairing. In Theorem~\ref{th:vertical} the Picard lattices
  supply it and account for exceptional curves. No auxiliary
  boundary is needed. Quantum Lefschetz gives the mixed classes.}
\resultrow{%
  \textbf{5. Compact mirrors and Iritani's Question~1}
  \cite[\S6.6]{Ir} (Theorems~\ref{th:intro-compact}
  and~\ref{th:intro-iritani}). Near large radius
  $K^0_{\rm top}(Z)\simeq H_3(V_s,\Z)$ for all $45$ unordered
  pairs of these surface types. For the $15$ toric pairs with toric
  boundaries and trivial characters, the full lattice is
  $\Lambda_{\rm comp}$, distinct from $\Lambda_{\rm aff}$ in $13$ cases.}{%
  \textbf{Central to the construction.} On smooth
  mirror fibres the loop potentials with nonzero weights give
  elliptic pencils. Joining cycles from the surface Gamma comparison
  realizes ambient restrictions. Filling tori at infinity completes the integral
  lattice.}
\resultrow{%
  \textbf{6. Arithmetic monodromy}
  (Theorems~\ref{th:intro-orbits} and~\ref{th:group14},
  Corollary~\ref{cor:lunts}). Fix general pencils and vary only $s$.
  Monodromy on $H_3$ equals the group on $K^0_{\rm top}(Z)$
  generated by spherical twists in line bundles. Its index in
  $\operatorname{Sp}(H)$ is finite, computed for the $28$ pairs
  with both anticanonical classes primitive.}{%
  \textbf{Crucial for the integral marking.} Loops identify
  vanishing cycles with $K$-classes. Picard--Lefschetz theory,
  mutations and arithmetic give the Kontsevich--Lunts comparison
  of mirror monodromy with autoequivalences of $Z$ up to
  finite index on total rational cohomology.}
\resultrow{%
  \textbf{7. Higher genus on the quintic and bicubic}
  (Theorem~\ref{cor:cy-quintic}, Corollary~\ref{cor:cy-bicubic}).
  With marked ambient cup algebras, six osculating lines
  and two tangent lines give Gromov--Witten and Gopakumar--Vafa
  numbers, numerical descendants and stable primary classes
  through genera $60$ and $36$ in all positive degrees, respectively.
  All genera are covered for $1\le d\le23$ on the quintic
  and $1\le a+b\le23$ on the bicubic.}{%
  \textbf{Important for the ambient theory.} Loops recover
  multiplication and fix the pairing without supplied intersection
  numbers. Classical alternatives exist here. Fan--Lee
  reconstruction, multiple covers, stable pairs, genus bounds
  and, for the quintic, wall crossing give the ranges.}
\resultrow{%
  \textbf{8. Conifold value and transcendence}
  (Corollary~\ref{cor:conifold}, Theorem~\ref{th:ordinary-transcendence}).
  For Fano $n$-folds, $n>0$, the conifold value is an eigenvalue
  of $c_1\star$ at the unit character. The ordinary regularized
  period is transcendental over $\C(t)$ for $n\ge2$.}{%
  \textbf{Indirect.} These were obtained in the course of our loop investigations. Both general proofs use ordinary
  Gromov--Witten theory.
  The eigenvalue proof is independent of J.~Liu's
  announcement~\cite{LiuCon}. With a maximal boundary,
  loops also give the positivity and growth
  estimates.}
\end{tabular}
\end{minipage}

\hypersetup{bookmarksdepth=1}
\articlepart{part:fusion}{Fusion and enumerative reconstruction}

\section{A torus representing the collision trace}\label{sec:trace}
Let $M$ be a smooth connected projective Fano $n$-fold over $\C$,
$n>0$, and let $D=\sum_i D_i$ be a maximal boundary. We use
$X,\Omega,A,Y,\theta_i$ as in Section~\ref{ss:intro-loops}.
Fix $k>0$ with $kD$ very ample. Write
\[
 R=\C[\lambda_1^{\pm1},\ldots,\lambda_r^{\pm1}],\qquad
 U=\Spec R,\qquad W=W_\lambda=\sum_i\lambda_i\theta_i .
\]
The simple-contact functions are also called primitive. Write
$\nu(\beta)=(D_i\cdot\beta)_i$, and let $\chi$ be a character
of the numerical curve lattice $\Lambda$. Use the volume form
$\eta$ on $(Y_\chi)_{\rm reg}$ with the logarithmic chamber
normalization below, and put $L=2\pi\mathrm i$.

\begin{theorem}[The trace torus and the quantum period]\label{th:period}
For a maximal boundary and every character $\chi$ there is an
oriented embedded real torus $T$ in $(Y_\chi)_{\rm reg}$ with
\[
          L^{-n}\int_T f\eta=\eps_\chi(f)
                      \qquad(f\in\mathcal O(Y_\chi)).
\]
At $\chi=1$ its class in $H_n(Y;\Z)$ modulo torsion is
independent of the construction for fixed $\eta$. The class $\Gamma=L^{-n}[T]$
is the unique class in $H_n(Y;\C)$ pairing with every $f\eta$
as $\eps(f)$. Moreover
\begin{align}
 \int_\Gamma e^{\xi W}\eta
 &=\sum_{m\ge0}\frac{\eps(W^m)}{m!}\xi^m \label{e:moment}\\
 &=1+\sum_{d(\beta)\ge2}\lambda^{\nu(\beta)}\xi^{d(\beta)}
   \left\langle\psi^{d(\beta)-2}\pt\right\rangle_{0,1,\beta}.
 \label{e:quantum}
\end{align}
For every $\lambda\in U$ the series is entire in $\xi$. Its
regularization is $\int_\Gamma(1-\xi W)^{-1}\eta$ near $\xi=0$ on
a fixed compact representative.
\end{theorem}

The mirror $Y$ is normal Gorenstein of dimension $n$ with at worst
canonical singularities, and $\eta$ generates its dualizing sheaf
\cite[Theorems~A, B and~E]{ILM}. For singular $Y$ the integral
of $f\eta$ means the pairing with
its natural class in $H^n(Y^{\rm an};\C)$ constructed in
Section~\ref{sec:trace}. Uniqueness concerns the class in
$H_n(Y^{\rm an};\C)$. Its lifts to the smooth locus may differ.

On $\mathbf G_m$ the
trace is Laurent constant term, and for $W=\lambda_0 y+
\lambda_\infty/y$ its even moments are $\binom{2j}{j}
(\lambda_0\lambda_\infty)^j$ in order $2j$. The torus in the
theorem works without a global Laurent chart.

For Laurent polynomial mirrors, equality of the constant terms of
powers with the regularized quantum period is the criterion for
mirror duality in \cite[Definition~4.9]{CCGGK}. For the disk
potential of a monotone Lagrangian torus in a closed monotone
symplectic manifold, Tonkonog \cite[Theorem~1.1]{Tonko} proved
this identity after summing over curve classes of the same degree. Mandel
\cite[Theorem~1.12]{Mandel} deduced the period prediction from
versions of the Frobenius structure conjecture. For skew-symmetric affine cluster
complements admitting optimized seeds for the boundary valuations,
Johnston \cite[Corollary~1.4]{Jo} gave a torus integral for
the period. Our torus computes the trace on every regular
function of the given loop mirror.

We prove Theorem~\ref{th:period} in three steps.
The unit coefficient retains the curve labels. An analytic torus
computes it on every regular function, and the resulting pairings
determine the class on the possibly singular mirror at $\chi=1$.

\subsection{Retaining the curve labels}\label{ss:labels}
For a character $\chi:\Lambda\to\C^\times$ of the numerical curve lattice,
specialize the curve-class algebra of
\cite[Theorem~E]{ILM} by $Q^\beta=\chi(\beta)$ and denote its
spectrum by $Y_\chi$. Only effective classes in structure constants
enter this substitution. Write $\theta_p$ for the specialized theta
functions and $\eps_\chi(\theta_p)=\delta_{p0}$. Thus $Y_1=Y$.
For $\beta$ of degree $d=c\cdot\beta\ge2$ put
\[
 m_\beta=d!\langle\psi^{d-2}\pt\rangle_{0,1,\beta},
 \qquad m_\beta=0\quad\text{in degree one}.
\]
The invariants here and below sum over torsion lifts.
Write $\Theta_p$ for the theta functions over the curve monoid,
with simple-contact labels $e_i$. Denote the vector of contact
orders of $p$ by $v(p)$. The label $p$ also records the connected
component of the intersection, so distinct labels can have the
same vector. For $m\ge2$ we use the classwise version of
Johnston's calculation \cite[Theorem~1.1 and \S5]{Jo} already
used in \cite[\S11.2, proof of Corollary~1.4]{LF}.
\begin{equation}\label{e:johnston}
 [Q^\beta\Theta_0]\left(\sum_i\Theta_{e_i}\right)^m
 =m!\left\langle\psi^{m-2}\pt\right\rangle_{0,1,\beta}
 \qquad(d(\beta)=m).
\end{equation}
Here $m!$ accounts for the ordered simple contacts, including
the labellings of contacts on the same component. We use the
identity with its vanishing statements before summing over lifts.

For a structure constant with inputs $p,q$ and output $s$, the
contact vectors satisfy
$\nu(\beta)+v(s)=v(p)+v(q)$ by the degree formula for each
$D_i$ \cite[Corollary~1.17]{GS}. Thus in the specialized algebra
the assignments
\[
 Q^\beta\longmapsto\chi(\beta)\lambda^{\nu(\beta)},\qquad
 \Theta_p\longmapsto\lambda^{v(p)}\theta_p
\]
respect products and preserve the unit coefficient with this
substitution by \cite[Theorem~E(ii)--(iii)]{ILM}. This is the
change of basis of \cite[Lemma~15.2]{LMP} at $\chi=1$ for smooth
$Y$. The same balance proves it for every $\chi$ without a
smoothness assumption. For $m$ simple-contact inputs and unit
output, the multiplicity of $e_i$ must be $D_i\cdot\beta$.
In particular $d(\beta)=m$, and a negative intersection forces
$m_\beta=0$. The substitution is finite in each degree by ampleness
of $c$, even though general curve weights are Laurent monomials.
Since $\eps_\chi(\theta_i)=0$, we obtain
\begin{equation}\label{eq:label}
 p_m=\eps_\chi(W^m)
 =\sum_{d(\beta)=m}m_\beta\chi(\beta)\lambda^{\nu(\beta)}
 \quad (m>0),\qquad p_0=1 .
\end{equation}

\subsection{An analytic torus}
We may first refine the boundary by blowing up strata so that its
nonempty intersections are connected. The complement, the labels
viewed in the subdivision, the specialized algebra and its trace are
preserved, using the pullback character on curve classes
\cite[proof of Theorem~8.2]{ILM}. Choose a positive integral ample
boundary combination $A'$ on this model. Let $s$ denote the Rees
parameter, $w_p$ the contact
weight against $A'$, and put $\widehat\theta_p=s^{w_p}\theta_p$.
The Rees algebra is the span of these elements over $\C[s]$
inside $\mathcal O(Y_\chi)[s]$.

By \cite[Lemma~7.3 and the proofs of that lemma and Theorem~8.2]{ILM}
the following properties hold.
\begin{enumerate}[(i)]
\item The central fibre is the union of the coordinate spaces of the
maximal cones. On their open tori the morphism to the $s$-line is
smooth. The relative dualizing line has a generator $\omega$ restricting
on $s\ne0$ to a fixed form $\eta$ on the smooth part of $Y_\chi$.
\item In an oriented chamber in a maximal cone, on the open torus
with coordinates $x_1,\ldots,x_n$, each finite thickening has a
Laurent polynomial chart. The lifts of the functions of the rays
reduce to $x_i$. In this chart $\omega=\bigwedge_i d\log x_i$,
and the constant Laurent coefficient of $\widehat\theta_p$ is zero
to every order for $p\ne0$. The lift of the unit is $1$.
\end{enumerate}
We call this the chamber normalization of $\eta$. We allow either
orientation with the corresponding change of sign of $\eta$. In
dimension one use directly $\PP^1$ with its two boundary points,
the family $xy=s^2\chi([\PP^1])$ for $A'=D$, and $d\log x$.

\begin{proof}[Construction of the trace torus]
Let $z_i$ be the actual lifts of the ray functions in the chosen cone.
Near a compact product of circles on the central torus, $(s,z)$
are analytic coordinates. Indeed the map to the product of the line
and the torus is \'etale there and is the identity on the indicated
central open. Local inverse maps agree as germs on overlaps by
uniqueness. After shrinking around the compact torus they give a
single inverse over a disc times a polyannulus. Lift the product of
circles at fixed radii, oriented by the ordered arguments. Denote
the resulting torus on a nonzero fibre by $T$. Via the trivialization
off zero all sufficiently small choices of $s\ne0$ are isotopic
in the smooth locus.

The coordinates $z$ need not be the chamber variables $x$ beyond
order zero. The holomorphic function
\[
 s\longmapsto L^{-n}\int_{T_s}\widehat\theta_p\,\omega
\]
has Taylor coefficients obtained by integrating the Taylor series
in the $z$-chart. The analytic inverse and the formal inverse agree
to each order by uniqueness. In the Laurent ring modulo $s^{k+1}$
a substitution $z_i=x_i(1+O(s))$ preserves the constant residue of
top forms. Indeed each nonconstant logarithmic monomial times the
volume is exact, and the wedge of the $d\log z_i$ differs from
that of the $d\log x_i$ by an exact form, using the finite logarithm
of each nilpotent correction. Exact forms have zero residue. This
proves that the integral equals $\delta_{p0}$ to every order and
hence identically. Dividing by $s^{w_p}$ proves the trace formula.
The argument uses no convergence of a scattering expansion.
The torus is primitive on the smooth open where all the chosen
ray functions are invertible, since their ordered argument map
has degree one on it. Primitivity on a larger open need not
follow from this argument.
\end{proof}

\subsection{The loop normalization and uniqueness}
Now set $\chi=1$. We compare the chamber generator $\eta$ with
the loop volume $\eta_{\rm loop}$ of \cite[Theorem~B]{ILM},
given in the smooth case by \cite[Definition~17.9]{LM}. We have
\begin{equation}\label{e:trace}
 \eps(\Div_\eta \xi)=0\quad(\xi\in\Gamma(Y,T_Y)),\qquad
 \bigl(\eps(fg)=0\text{ for all }g\in A\bigr)\ \Longrightarrow\ f=0.
\end{equation}
For singular $Y$, divergence is computed on $Y_{\rm reg}$ and
extends as a function by normality. The second assertion is the
vanishing of the trace radical in \cite[Theorem~E]{ILM}.
The first assertion for the chamber form follows by integrating
$d\iota_\xi\eta$ on the torus. Write $\eta_{\rm loop}=u\eta$
with $u\in A^\times$. For $\xi$ in the image of $\sigma_1$ from
degree-one loop cohomology and $g\in A$, the divergence of $g\xi$
for $\eta_{\rm loop}$ also has trace zero by the BV comparison
\cite[Theorem~B]{ILM} and \cite[Proposition~18.5]{LM}.
Subtracting gives $\eps(g\,\xi(u)/u)=0$, whence $\xi(u)=0$.
These fields span at the generic point by the same comparison.
In dimension one the normal curve is smooth and one can use
\cite[Theorem~1.8, Proposition~18.5 and Theorem~18.6]{LM} directly.
Thus $du=0$, so $u\in\C^\times$.

For $n\ge2$ the chamber residue of \cite[Lemma~7.3]{ILM} on
rational top forms extracts the constant coefficient in the
logarithmic frame, including the auxiliary series variable.
With the same boundary refinement
\cite[Lemma~16.6]{LM}, \cite[Section~7.1]{ILM}, it satisfies
\begin{equation}\label{e:residue}
  \mathop{\rm Res}(f\eta)=\eps(f)\quad(f\in A),\qquad
  \mathop{\rm Res}(d\gamma)=0\quad
  (\gamma\in\Omega^{n-1}_{\C(Y)/\C}).
\end{equation}
For $n=1$ use ordinary residue at $x=0$ on the rational
function field of the torus, with the chosen orientation.
Consequently on any nonempty smooth affine open $V\subset Y_{\rm reg}$
this residue descends to $\Omega^n(V)/d\Omega^{n-1}(V)=H^n_{\rm dR}(V)$.
Algebraic de Rham comparison \cite{Gro} and universal coefficients
therefore also give a complex cycle in $V$ with the same integrals.

To prove uniqueness on a singular mirror, we explain why the
forms $f\eta$ define classes spanning $H^n(Y^{\rm an};\C)$.
This also proves independence of the open $V$. Since $Y$ has
canonical singularities, it is klt. Its reflexive top forms
$A\eta$ agree with the global $h$-differentials of degree $n$
by \cite[Theorem~5.4]{HJ}. They are closed, since the same theorem
gives zero in degree $n+1$. Their classes in $h$-de Rham
cohomology therefore give Betti classes by
\cite[Corollary~7.6]{HJ}, compatibly with restriction to smooth opens.

For the spanning assertion consider the maps from Hartshorne's
completed de Rham complex to the K\"ahler de Rham complex and then
to the Du Bois complex. The composite is a quasi-isomorphism
\cite[Proposition~5.2]{Bh}. In particular
\[
 \mathbb H^n(Y,\Omega_Y^\bullet)\longrightarrow H^n(Y^{\rm an};\C)
 \quad\text{is onto}.
\]
Here $\Omega_Y^\bullet$ denotes K\"ahler forms. The map to the
Du Bois complex agrees with passage to $h$-forms followed by
derived direct image to the Zariski site
\cite[Theorem~7.12]{HJ}. Indeed both maps pull back forms to the
terms of a proper hypercover of $Y$ by smooth schemes. By affineness each
class on the left has a closed global K\"ahler $n$-form
representative. Its image as an $h$-form is $f\eta$ for some $f\in A$.
This proves the assertion. Thus the integrals determine the class
in $H_n(Y^{\rm an};\C)$, without any injectivity assumption on
the map from the homology of $V$.
In particular $\Gamma=L^{-n}[T]$ for the chamber normalization,
and $[T]$ is independent of the construction modulo torsion,
since the kernel of complexification is torsion.

On this compact representative the series for $e^{\xi W}$ converges
uniformly for parameters in compact sets. Termwise integration
gives \eqref{e:moment}, and \eqref{eq:label} at $\chi=1$ gives
\eqref{e:quantum}. The geometric series gives the regularization
for small $|\xi|$. Rescaling the form rescales the class inversely.
This proves Theorem~\ref{th:period}.

\subsection{The tori before subdivision}\label{sec:old-tori}
We first check that we can vary the ample weights without
changing $\eta$. Fix the refinement with connected intersections
used above, the orientation and the pullback of $\chi$. For two
positive integral ample boundary combinations with weights
$w_1,w_2$ on this refinement, form the bigraded Rees algebra
\[
 \mathcal S=\bigoplus_p\C[s_1,s_2]\,
                  s_1^{w_1(p)}s_2^{w_2(p)}\theta_p
       \ \subset\ \mathcal O(Y_\chi)[s_1,s_2].
\]
By balancing, a term of curve class $\beta$ in a product has
loss equal in each grading to the intersection of the corresponding
ample divisor with $\beta$. Both losses are strictly positive
for every nonzero effective class on the refinement, even one
contracted on the original model. Thus on either axis we have
the constant family of the same face algebra, with its monomial
basis. Off the axes the family is the constant $Y_\chi$.
The algebra is free over the base and finitely generated over it.
Indeed the ray monomials generate the face algebra, and lifting
a monomial product leaves only terms of smaller total contact
weight, so induction applies.

The fibres are Gorenstein of pure dimension $n$ by
\cite[Lemma~7.3 and Theorem~8.2]{ILM}. Hence the relative
dualizing module is invertible and commutes with base change,
as in the proof of \cite[Theorem~8.3]{ILM}. The two rescalings
give this module a bigrading. It is bounded below in total degree
by finite generation over the nonnegatively graded $\mathcal S$.
On the fibre at the origin its oriented generator has bidegree $(0,0)$, as seen
from the logarithmic volumes on the maximal tori. Lift it in
this bidegree. The resulting map from $\mathcal S$ to the
relative dualizing module is an isomorphism. Indeed the cokernel
vanishes modulo $(s_1,s_2)$, hence vanishes by induction on
total degree. The target
is flat over the base, so the same argument applies to the
kernel. The lift is unique since $\mathcal S_{(0,0)}=\C$.

On each axis this generator is the constant oriented generator,
by homogeneity in the remaining variable. Restricting to
$s_2=1$ and $s_1=1$ therefore gives the respective normalized
one-parameter generators, by the same degree-zero uniqueness.
At $(1,1)$ they give the same form $\eta$. This argument works
for every $\chi$.

In the original Rees family for $D$ put $x_i=s\theta_i$.
A maximal cone $\sigma$ records the particular deepest stratum,
even when several have the same set $I$ of components.
\begin{lemma}\label{le:old-cones}
On the open torus of each original maximal cone the analytic
coordinates $(s,x_i)_{i\in I}$ give the trace tori of
Theorem~\ref{th:period}, with the appropriate orientation.
The relative form specializes on this torus to
$\epsilon_\sigma\bigwedge_{i\in I}d\log x_i$ for a sign
$\epsilon_\sigma$ depending on the ordering. These assertions
hold for every character $\chi$.
\end{lemma}
\begin{proof}
The associated graded is the original contact face algebra.
This follows from the degree-zero terms of the product as in
\cite[Sections~2 and~8]{ILM}. In particular it embeds into
the product of the polynomial rings of its maximal cones and
has the indicated smooth open tori. Use the fixed projective
boundary subdivision with connected intersections.
The labelled algebra and its trace agree after pullback of $\chi$
by \cite[proof of Theorem~8.2]{ILM}. Inside $\sigma$ choose a
maximal subdivided cone with primitive vectors $v_1,\ldots,v_n$.
Their column matrix $V$ in the original basis is unimodular.
Choose a relatively ample integral boundary divisor $B$ and
subtract a pullback of an integral combination of $D_i$, $i\in I$,
to make the weights of $B$ zero on all $v_j$. This is possible by
unimodularity, and relative ampleness is unchanged.

Use the positive ample polarization $k\pi^*D+B$ for $k\gg0$,
with $\pi$ the subdivision morphism. The preceding argument
allows this choice separately for each cone with $\eta$ fixed.
Denote original degree by $w$ and use
$r$ for the new Rees parameter. Set $s=r^k$ and use refined
coordinates $z_j=r^{k w(v_j)}\theta_{v_j}$. For each of a finite
generating set of original lifts $s^{w(p)}\theta_p$, including
the $x_i$, the limit in the $z$ chart is
\[
 \lim_{r\to0}s^{w(p)}\theta_p=
 \begin{cases}
  z^{V^{-1}p} & p\in\sigma,\\
  0 & p\notin\sigma .
 \end{cases}
\]
Indeed, multiply by $s^{w(a)}\theta_a$ for
$a=N\sum_j v_j$ with $N$ large enough that all $a+p$ for
$p\in\sigma$ in the list belong to the new cone.
The original leading product is the single term for $a+p$
or is zero, respectively. After scaling, every lower term
with label $b$ has an extra factor
$r^{k(w(a)+w(p)-w(b))-w_B(b)}$. Choose $k$ last so that all
these finitely many exponents are positive. The leading term and
the denominator have $B$-weight zero and reduce to the prescribed
monomials. This proves the limit analytically on compact subsets
of the refined open torus.

The limiting map lands on the specified sheet and is a monomial
isomorphism of open tori. In particular a refined torus over small
$r$ is homologous in the original analytic chart to the corresponding
torus of fixed radii, by the small deformation of this map.
The same calculation compares volumes. In the original chart the
relative form is meromorphic along $s=0$. Its pullback under
$s=r^k$ and the preceding coordinate change is regular with nonzero
central value the oriented logarithmic volume. Since the change in
torus coordinates is invertible at $r=0$, the original form has
order zero and the stated specialization. Orienting the tori by
that volume gives the result.
\end{proof}

In fact the normalization is independent of the refinement.
Orient the subdivided cones by the orientation of the original
cones. The quotient $f$ of two resulting forms is a regular unit
on $Y_\chi$ by normality \cite[Theorem~8.2]{ILM}. By
Lemma~\ref{le:old-cones} its limit is one on every original
maximal torus. If the largest original contact weight $m$ in
$f$ were positive, $s^m f$ would vanish on all these tori at
$s=0$. Its nonzero leading symbol in the original face algebra
cannot do so, by the embedding used in the proof. Thus $f$ is
constant, hence one.

\section{The finite theta morphism and its Fourier transform}
\label{sec:separation}
The Jacobian presentation predicted for del Pezzo surfaces by
Gross--Hacking--Keel \cite[Conjecture~0.19]{GHKfirst} is the
starting point for a comparison in arbitrary dimension.

The marked Jacobian comparison \cite[Theorem~E]{LFP} identifies
multiplication by $[D_i]$ with multiplication by $\lambda_i\theta_i$
on the critical scheme. To obtain the differential equations one
must lift this comparison across the parameter $z$ of the
exponential $e^{W/z}$. For smooth $Y$ set
\[
 \B=\frac{\Omega^n(Y)\otimes_\C R[z]}
 {(z d_Y+d_YW\wedge)(\Omega^{n-1}(Y)\otimes_\C R[z])}.
\]

Here $\Omega^j(Y)$ denotes global regular forms. Integration by
parts gives the displayed relations, and division by $\eta$
identifies $\B/z\B$ with the Jacobian algebra. The finite
morphism $\Theta=(\theta_1,\ldots,\theta_r):Y\to\A^r$ enters
through the separation condition
\begin{equation}\label{e:test}
\begin{gathered}
 \text{For some }\lambda^0\in U(\C),\quad
 \Crit(W_{\lambda^0})\text{ is reduced and}\\
 \Theta\text{ separates the points of }\Crit(W_{\lambda^0}).
\end{gathered}
\end{equation}

Extend the small quantum product by
$Q^\beta\mapsto\lambda^{\nu(\beta)}$ and denote multiplication
by $a$ by $M_a$. Put $c=c_1(TM)=\sum_i[D_i]$ and
$\delta_i=\lambda_i\partial_{\lambda_i}$.
Give $z$ and $\lambda_i$ degree two, elements of $A$ and $\eta$
degree zero, and let $G$ act by $j/2$ on $H^j(M;\C)$.

\begin{theorem}[$D$-module mirror conjecture for loop mirrors]\label{th:lattice}
In the setup of Theorem~\ref{th:period}, assume that $Y$ is smooth
and impose \eqref{e:test}. For the potential $W_\lambda$
and the small quantum product specialized by
$Q^\beta\mapsto\lambda^{\nu(\beta)}$, there is a unique
graded $R[z]$-linear isomorphism
\[
 \Phi:H^*(M;\C)\otimes R[z]\longrightarrow\B,\qquad
      1\longmapsto[\eta],
\]
intertwining the quantum operators on the left with the
Gauss--Manin operators on the right,
\[
\begin{array}{c|c}
 z\delta_i+M_{[D_i]}& z\delta_i+\lambda_i\theta_i\\
 z^2\partial_z+zG-M_c& z^2\partial_z-W .
\end{array}
\]
Modulo $z$, after dividing by $\eta$, this is the marked
Jacobian isomorphism of \cite[Theorem~E]{LFP}.
The complex of regular forms on $Y$ with coefficients in $R[z]$
and differential $z\,d_Y+d_YW\wedge$ has no cohomology below
degree $n$.
\end{theorem}

The comparison holds for every $\lambda\in(\C^\times)^r$, even
when critical values coincide. The directions $[D_i]$ may span
a proper subspace of $H^2(M;\C)$. At $z=0$ the first row sends
$[D_i]$ to $[\lambda_i\theta_i]$ in the Jacobian algebra. The
small quantum product on the left is also the specialization
at $s=0$ of the big projective comparison \cite[Theorem~E]{Big},
where $s$ records additional insertions.

Integrating a representative of $\Phi(v)$ in place of $\eta$
inserts a second mark carrying $v$ \textup{(Corollary~\ref{co:insert})}.

The proof uses the finite morphism to control
the Fourier transform on the whole weight torus. At a general
weight, words in the marked operators applied to the unit
generate the system. Equality of the scalar periods identifies
the relations among these words. Homogeneity then fixes the
extension through $z=0$.

When the primitive functions generate $A$, condition
\eqref{e:test} follows from the conormal bundle description in
Section~\ref{sec:separation}.3. This includes the case of
connected nonempty intersections of boundary components.

Theorem~\ref{th:surface} proves separation for all surface pairs
with smooth mirror, including disconnected intersections, and
for certain higher-dimensional double covers.

For smooth toric complete intersections with nef anticanonical
class, Givental \cite[Theorem~0.1]{Giv} expressed the ambient part
of the genus-zero $J$-function, which encodes solutions of the
quantum differential equations, by a hypergeometric series after
a change of variables. For smooth toric weak Fano varieties,
Reichelt and Sevenheck \cite[Proposition~4.10]{ReSe} identified the
small quantum connection near the large-radius limit with the
mirror connection via the mirror map. For smooth semi-projective toric varieties
admitting a torus fixed point, Iritani \cite[Theorem~1.1]{IrBig}
identified the big equivariant quantum connection with the
Gauss--Manin system of a universal potential after a formal
change of variables. Chow \cite[Theorem~1.2]{Ch}
proved the equivariant $D$-module mirror conjecture for flag
varieties with Rietsch mirrors. Using relative theta functions,
F.~You \cite[Theorems~1.7 and~1.8]{YouG} obtained a compact-cycle
formula with a cohomology insertion and a comparison of periods.

For clarity, put $w=\sum_i\theta_i$ and restrict to the
diagonal $\lambda_i=q\ne0$. Under pullback, $\sum_i\delta_i$
acts by $q\partial_q$, $\sum_i M_{[D_i]}$ by $M_c$ with
$Q^\beta=q^{c\cdot\beta}$, and $W_\lambda=qw$. Thus the two
operator pairs identified by the same map are
\[
 (zq\partial_q+M_c,\, z^2\partial_z+zG-M_c)
 \quad\text{and}\quad
 (zq\partial_q+qw,\,z^2\partial_z-qw).
\]
These are the anticanonical equations in the direction of
\cite[Conjecture~3.11]{KKP}, in our exponential convention
and with the affine complex of forms. A categorical lift and the extension over $q=0$ using a
tame compactification remain outside this comparison.

In this section and Section~\ref{sec:lift} we assume that $Y$ is
smooth. We first work without \eqref{e:test}. Our goal is to control
the differential system of the mirror on the entire weight torus.
An equality of generic ranks would still allow a kernel or cokernel
supported on exceptional weights. We rule these out before comparing
the periods.

\subsection{The critical scheme in the full weight space}\label{ss:critical}
We use the following precise input from \cite[Theorem~E]{LFP},
which applies with the choice $kD$ in Section~\ref{sec:trace} and the
loop mirror certificate \cite[Theorem~F]{LMP}.
\begin{equation}\label{e:jac}
 \QH^*(M;R)\simeq\Jac_R(Y,W)
       =(A\otimes R)/(\xi(W):\xi\in\Gamma(Y,T_Y)),
 \qquad [D_i]\longmapsto[\lambda_i\theta_i].
\end{equation}
It is graded with the indicated degrees. Thus odd cohomology vanishes.
The relative critical scheme is finite flat of rank $\dim H^*(M;\C)$.
The projective identification \eqref{e:jac} uses no affine
Loop--Floer comparison. The latter enters the interpretation
by primitive caps \cite[\S9.3]{LFP}.

Write $b=\dim_\C H^*(M;\C)$. The morphism
$\Theta:Y\to\A^r_x$ is finite by \cite[Lemma~14.1]{LMP}.

Put $Z=V(d_YW)\subset Y\times\A^r_\lambda$, now allowing zero
weights. Its equations are
\begin{equation}\label{e:conormal}
       \sum_i\lambda_i\xi(\theta_i)=0
               \qquad(\xi\in\Gamma(Y,T_Y)).
\end{equation}
We will need the full space for the Fourier transform. Finiteness
and flatness over the weight space are used only over $U$.

\begin{lemma}\label{le:koszul}
The section $d_YW$ is regular on $Y\times\A^r_\lambda$. The
complex with differential $D_z=z d_Y+d_YW\wedge$ is exact below
degree $n$ over $\C[\lambda_1,\ldots,\lambda_r,z]$ and over $R[z]$.
Multiplication by $z$ on $\B$ is injective and
$\B/z\B=\Jac_R(Y,W)\eta$ is free over $R$.
\end{lemma}
\begin{proof}
By the rank estimate in the proof of
\cite[Proposition~14.2]{LMP}, the rank-$s$ locus of $d\Theta$
has dimension at most $s$. We apply this on the full weight
space, including its coordinate hyperplanes.
The fiber of $Z$ over such a rank-$s$ point is a vector space of
dimension $r-s$. Hence $\dim Z\le r$. Locally $Z$ is cut out by
$n$ equations in a smooth variety of dimension $n+r$. They form
a regular sequence at every point of $Z$.

Filter by polynomial degree in $\lambda$ minus form degree.
The associated graded differential is $d_YW\wedge$, giving the
Koszul cochain complex of the section. By regularity and affineness
it is exact below the top degree. Subtracting a boundary with the
prescribed leading term lowers the filtration index, bounded below
by $-n$. This proves exactness, also after localization. Reduction
of the complex modulo $z$ gives the same Koszul complex over $U$.
Its long exact sequence for multiplication by $z$ gives injectivity
in degree $n$ and the asserted reduction. Use \eqref{e:jac} for
freeness.
\end{proof}

\subsection{The transformed module at $z=1$}
Write $\mathcal D(U)$ for the algebra of differential operators
on $U$. Put
\[
 \B_1=\Omega^n(Y)[\lambda^{\pm1}]
       \big/(d_Y+d_YW\wedge)\Omega^{n-1}(Y)[\lambda^{\pm1}].
\]
Here and below $\lambda^{\pm1}$ in a coefficient ring denotes all
the Laurent variables. The action of $\partial_{\lambda_i}$ on
$\B_1$ is induced by $\partial_{\lambda_i}+\theta_i$ on forms.

\begin{proposition}\label{pr:fourier}
The $\mathcal D(U)$-module $\B_1$ has generic rank $b$. Every
nonzero $\mathcal D(U)$-subquotient has positive generic rank.
\end{proposition}
\begin{proof}
We use left algebraic differential modules. Let $N$ be the direct
image of $\mathcal O_Y$ by $\Theta$. For clarity, compute it by
the graph embedding followed by projection. The graph module is
polynomial in $p_i=\partial_{x_i}$ on its generator, with
$x_i=\theta_i-\partial_{p_i}$. Taking relative de Rham forms along
$Y$ gives the complex
\[
  \left(\Omega^\bullet(Y)[p_1,\ldots,p_r],\
          d_Y-\sum_i p_i\,d_Y\theta_i\wedge\right)[n].
\]
Both spaces are affine. These formulas follow from the relations
$x_i-\theta_i$ and $\xi+\sum_i\xi(\theta_i)\partial_{x_i}$ on
the graph generator. The shift places top forms in degree zero.

Filter by $p$-degree minus form degree. The Koszul calculation in
Lemma~\ref{le:koszul}, with $p$ in place of $\lambda$, gives
cohomology only in degree zero. It also computes the associated
graded of this cohomology. Indeed any cancellation of a highest
term of a boundary comes from a Koszul cycle in degree $n-1$.
Subtract a lifted Koszul boundary from its primitive to lower the
filtration index and repeat. Thus, up to a grading shift, on
$T^*\A^r_x=\A^r_x\times\A^r_p$ we have
\begin{equation}\label{e:char}
 \operatorname{gr}N=(\Theta\times{\rm id})_*
                    (\mathcal O_Z\,\eta).
\end{equation}
The symbols of $x_i$ and $\partial_{x_i}$ act by $\theta_i$
and $p_i$. This filtration is good by finiteness of $\Theta$.
The module $N$ is regular holonomic by the direct image theorem
\cite[Theorem~6.1.5(ii)]{HTT}.

Apply the Weyl algebra isomorphism
$x_i\mapsto\partial_{\lambda_i}$, $\partial_{x_i}\mapsto-\lambda_i$.
Putting $p=-\lambda$ in the complex shows
$\widehat N|_U=\B_1$, with precisely the action above.
Changing the Fourier sign convention reflects the dual space,
which preserves $U$ and the conic characteristic varieties.
Let $q$ denote projection of the cotangent bundle to the dual
space. Over $U$ the support of \eqref{e:char} is finite over the
base, since $Z|_U$ is finite over $U$ by \eqref{e:jac}. Indeed the
coordinate ring of the scheme-theoretic image of $Z|_U$ under
$\Theta\times{\rm id}$ is an $R$-subalgebra of the finite
$R$-algebra of $Z|_U$, hence finite over $R$. Its reduction
is finite as well.

Recall the Fourier rank formula for a regular holonomic module
\cite[Definition~4.3 and Corollary~4.5]{IT}. Where the projection
of its characteristic variety to the dual space is an unramified
covering, the Fourier transform is a connection of rank the sum
of the characteristic multiplicities over the fiber. The empty
covering is allowed. Apply the formula on a dense open where the
reduced support in \eqref{e:char} is finite \'etale. The sum is
the dimension of $\operatorname{gr}N$ over the generic point of
the dual space. Indeed each component contributes its generic
length times the degree of its projection. By \eqref{e:char}
the dimension is $b$, including any multiplicities or coincidences
of images under $\Theta$.

Finally every subquotient of $\widehat N|_U$ is the restriction of
$\widehat{N'}$ for a subquotient $N'$ of $N$. To see this, contract
the two nested submodules along localization from $\widehat N$ to
$\widehat N|_U$. Localizing their inverse images recovers them by
clearing monomial denominators. Now apply the inverse Weyl algebra
isomorphism. The module $N'$ is regular holonomic and its
characteristic variety is contained in that of $N$ by exactness
for characteristic supports \cite[Proposition~3.1.2 and Definition~6.1.1]{HTT}.
Every irreducible component has dimension $r$. Any component meeting
$q^{-1}(U)$ therefore dominates $U$, since there the projection is
finite. In that case the same rank formula gives positive rank.
Otherwise the covering for $N'$ is empty on all of $U$, so
$\widehat{N'}|_U=0$ there. This proves both assertions.
\end{proof}

\subsection{The period map and the closed immersion case}
The map
\begin{equation}\label{e:periodmap}
 J:\B\longrightarrow R(\!(z^{-1})\!),\qquad
 [f\eta]\longmapsto\eps(e^{W/z}f)
\end{equation}
is well defined since $e^{W/z}D_z\alpha=z d_Y(e^{W/z}\alpha)$
and the trace kills divergences. We will prove its injectivity
under \eqref{e:test} in Section~\ref{sec:lift}. We first give
an elementary argument of independent use when
\begin{equation}\label{e:embedding}
 \C[x_1,\ldots,x_r]\longrightarrow A,\qquad x_i\longmapsto\theta_i
 \quad\text{is surjective}.
\end{equation}
Thus the $\theta_i$ give a closed embedding of $Y$ in $\A^r$.
If all nonempty intersections $D_I=\bigcap_{i\in I}D_i$ are
connected, the associated graded of the contact filtration on $A$
is generated by the primitive symbols, by
\cite[Theorem~1.6 and Corollary~15.5]{LM}. Indeed a contact vector
supported on $I$ gives a single symbol, the corresponding monomial
in the component symbols. Lift a highest symbol by that monomial
in the $\theta_i$ and subtract. Induction on the nonnegative
filtration index proves \eqref{e:embedding}.

Let $I$ be the ideal of this embedding. In this case
\eqref{e:conormal} defines the conormal bundle on $Y$.
Indeed the map $A^r\to\Omega^1(Y)$ sending the coordinate vectors
to $d\theta_i$ is onto and splits since the target is projective.
Locally the equations are $n$ independent linear coordinates.
The resulting scheme is reduced. Its fiber over $y$ is spanned
by the gradients $(\partial_i P)(\theta(y))$ for $P\in I$.
Consequently $Z|_U$ is smooth. Its finite flat projection
to $U$ of positive degree is generically \'etale in characteristic
zero. Since a closed immersion separates points, this proves
\eqref{e:test} under \eqref{e:embedding}.

\begin{proposition}[Separation for a closed immersion]\label{pr:separate}
For any smooth affine $Y$ with volume form, functions satisfying
\eqref{e:embedding} and a functional satisfying \eqref{e:trace},
the map \eqref{e:periodmap} is injective.
\end{proposition}
\begin{proof}
Clear any Laurent denominators in $\lambda$. We prove that a
polynomial $b\in A[\lambda,z]$ in the kernel represents a boundary
over this polynomial ring.

If $b$ is independent of $\lambda$, the coefficient of
$\lambda^\alpha$ is $z^{-|\alpha|}\eps(\theta^\alpha b)/\alpha!$.
Its vanishing for every multi-index implies $b=0$ coefficientwise
in $z$, by generation and \eqref{e:trace}. Now let $m>0$ be the
total degree in $\lambda$ and write $b_m$ for the leading homogeneous
part. The kernel on representatives is stable under the commuting
operators
\[
                  X_i=z\partial_{\lambda_i}+\theta_i ,
\]
since they act inside $J$ as differentiation by
$z\partial_{\lambda_i}$ outside. For $P\in I$, $P(X)$ lowers
the degree by at least one, with degree-drop-one part
$z\sum_i(\partial_iP)(\theta)\partial_{\lambda_i}$.
Apply $P_1(X)\cdots P_m(X)$ for arbitrary $P_j\in I$.
The result is independent of $\lambda$ and hence zero by the
first case. Consequently
\[
 z^m\prod_{j=1}^m
 \left(\sum_i(\partial_iP_j)(\theta)\partial_{\lambda_i}\right)b_m=0 .
\]
Over each point $y$ this says that the polarization of $b_m$
vanishes on the conormal fiber. Thus $b_m$ belongs to the ideal
\eqref{e:conormal}, since its zero scheme is reduced.
Write $b_m=\sum_a f_a\,\xi_a(W)$ with $f_a$ homogeneous of
$\lambda$-degree $m-1$. Subtract from $b\eta$ the form
\[
 D_z\left(\sum_a\iota_{f_a\xi_a}\eta\right)
 =\left(b_m+z\sum_a\Div_\eta(f_a\xi_a)\right)\eta .
\]
The new representative has smaller degree. Induction proves the claim.
\end{proof}

This tests forms over the weight family. At a fixed weight a
single cycle can have zero integral against nonzero classes.

\section{Lifting the marked Jacobian comparison}\label{sec:lift}
Under \eqref{e:test} we will first compare the two connections
away from $z=0$, using the preceding Fourier calculation. To
extend the comparison across zero it suffices to know generation
by the marked divisors at the generic weight.

\subsection{The quantum row}\label{ss:row}
Here $M$ can be any smooth connected complex projective Fano $n$-fold.
Let $h_i$ be integral divisors, possibly linearly dependent, with
$\sum_i a_i h_i=c$ for given integers
$a_i$. Write $u(\beta)=(h_i\cdot\beta)_i$, $Z^\beta=\lambda^{u(\beta)}$,
and use the product
\[
 (v*w,w')_M=\sum_\beta Z^\beta\langle v,w,w'\rangle_{0,3,\beta}
\]
with Poincar\'e pairing $(\, ,\,)_M$. The sum is finite. Indeed the
virtual dimension fixes $d(\beta)$ on homogeneous inputs. For each
member $l$ of a divisor basis, $mc\pm l$ are ample for $m\gg0$,
so $|l\cdot\beta|\le m d(\beta)$ bounds the lattice coordinates.
The same argument applies to each coefficient below. On the logarithmic cover put
\[
 \tau=\sum_i(\log\lambda_i)h_i,\qquad a=e^{\tau/z}\alpha
\]
for a constant even class $\alpha$, with the exponential taken in
cup product. Define a row on even cohomology by
\begin{equation}\label{e:moving-row}
 R_\alpha(v)=(a,v)_M+
 \sum_{\beta\ne0} Z^\beta
   \left\langle\frac{a}{z-\psi},v\right\rangle_{0,2,\beta}.
\end{equation}
One may throughout include an independent character $\chi$ by
adding $\log\chi$ to $\tau$ and multiplying $Z^\beta$ by $\chi(\beta)$.
For $\alpha=\pt$ the exponential fixes the point class. Write
\begin{equation}\label{e:row}
 S(v)=R_{\pt}(v)=(\pt,v)_M+\sum_{\beta\ne0}Z^\beta
       \left\langle\frac{\pt}{z-\psi},v\right\rangle_{0,2,\beta}.
\end{equation}
The fraction means $\sum_{k\ge0}\psi^k\pt\,z^{-k-1}$.
Let $P(\xi)$ denote the right side of \eqref{e:quantum} with
$Z^\beta$ replacing $\lambda^{\nu(\beta)}$.
Extend the rows linearly over $R[z]$.

\begin{lemma}\label{le:row}
Put $P_i^A=z\delta_i+M_{h_i}$ and $T^A=z^2\partial_z+zG-M_c$.
Then
\begin{equation}\label{e:moving-unit}
 R_\alpha(P_i^A v)=z\delta_i R_\alpha(v),\qquad
 R_\alpha(1)=(a,J^M(Z,z))_M ,
\end{equation}
where $J^M$ is the one-point descendant series normalized by
\[
 (b,J^M(Z,z))_M=(b,1)_M+
  \sum_{\beta\ne0} Z^\beta
        \left\langle\frac{b}{z(z-\psi)}\right\rangle_{0,1,\beta}.
\]
In particular,
\[
 S(1)=P(z^{-1}),\qquad
 S(P_i^A v)=z\delta_i S(v),\qquad S(T^A v)=z^2\partial_z S(v).
\]
\end{lemma}
\begin{proof}
For a fixed insertion $b$, write $F_b$ for \eqref{e:moving-row}
with $a$ replaced by $b$. This is the pairing of $b$ with the
normalized solution $P_-v$ at zero primary parameter
\cite[Theorem~D and \S8.1]{LFP}, \cite[Theorems~D and~E, \S15]{Big}.
The Novikov equation of that solution, paired with $b$ and
specialized coefficientwise to $Z^\beta$, gives for constant $v$
\[
 F_b(M_{h_i}v)=z\delta_i F_b(v)+F_{h_i\smile b}(v).
\]
Here cup multiplication by $h_i$ is self-adjoint.
Now $z\delta_i a=h_i\smile a$,
so differentiation of the moving insertion accounts for the full
correction. The string equation gives the unit identity, which
specializes to $S(1)=P(z^{-1})$ by dimension.
In \eqref{e:row}, if $Gv=jv$, the term for $\beta$ has power
$z^{j-d(\beta)}$ by virtual dimension.
Since $d(\beta)=\sum_i a_i u_i(\beta)$, sum the divisor identities with
weights $a_i$ and differentiate the powers of $z$ to obtain the third.
The product rule handles variable inputs.
\end{proof}

Equivalently, define $P_-(Z,z)$ by $F_b(v)=(b,P_-(Z,z)v)_M$.
Then
\[
 R_\alpha(v)=(e^{\tau/z}\alpha,P_-(Z,z)v)_M,\qquad
 P_-(Z,z)1=J^M(Z,z).
\]
We will also use this matrix with independent curve variables
$Q^\beta$, completed in ample degree. Write
$D_h Q^\beta=(h\cdot\beta)Q^\beta$, $L_h=h\smile(-)$ and $P^*$ for
the adjoint of $P$ for the Poincar\'e pairing.

\begin{corollary}\label{co:row-bound}
On even cohomology, for any divisor $h$,
\begin{equation}\label{e:row-matrix}
 zD_h P_-=P_-M_h-L_hP_- ,\qquad P_-(-z)^*P_-(z)=1 .
\end{equation}
These formal identities hold on any smooth projective variety.
In the Fano case set $Q^\beta=t^{d(\beta)}Z^\beta$ and
$P_-(Q,-1)=\sum_{m\ge0}t^m P_m(Z)$. Uniformly on compact sets
of characters $Z$, this is entire in $t$ and
\begin{equation}\label{e:row-est}
 \|P_m(Z)\|\le C^{m+1}/m!,\qquad
 \|[Q^\beta]P_-(Q,-1)\|\le C^{m+1}/m!\quad(d(\beta)=m).
\end{equation}
\end{corollary}
\begin{proof}
The first identity is the Novikov equation at zero primary
parameter \cite[Theorem~D, \S8.1]{LFP}, \cite[Theorems~D and~E]{Big}.
One can take a smooth very ample auxiliary divisor. For the
second, self-adjointness gives $zD_hU=UM_h-M_hU$ for
$U=P_-(-z)^*P_-(z)$. For ample $h$, the constant solution $1$
is unique with this initial value, since
$z(h\cdot\beta)+\operatorname{ad}L_h$ is invertible in positive
degree by nilpotence.

For $h=c$, $z=-1$, write $P=P_-(Q,-1)$. The recursion from
$tP'=L_c P-PM_c(t)$ uses $(m-\operatorname{ad}L_c)^{-1}$,
of norm $O(1/m)$, and finitely many earlier terms since $M_c(t)$
is polynomial. On compact parameter sets the recursion therefore
bounds the coefficients by a geometric sequence. The solution
continues from zero to an entire matrix since the equation is
regular away from zero and its local monodromy fixes the germ. By grading $M_c(t)=t\,t^{-G}M_c(1)t^G$, so
$C_0=t^GPt^{-G}$ satisfies
\[
 C_0'=L_c C_0-C_0 M_c(1)+[G,C_0]/t .
\]
Integration on rays from the unit circle bounds $C_0$, and hence
$P$, by an exponential in $|t|$. Cauchy's estimate on $|t|=m$
gives the first bound after increasing $C$. Fourier extraction
on the compact torus of unitary characters gives the second.
\end{proof}

\subsection{Matching words after inverting $z$}\label{ss:words}
Return to $h_i=[D_i]$ and $a_i=1$. Denote the quantum lattice by
$\U=H^*(M;\C)\otimes R[z]$. On forms put
\[
 P_i^B=z\delta_i+\lambda_i\theta_i,\qquad
 T^B=z^2\partial_z-W .
\]
The commutators with $D_z$ are respectively $0$ and $zD_z$, so
these operators descend. Differentiating the exponential gives
$J P_i^B=z\delta_i J$ and $J T^B=z^2\partial_z J$ as operator
identities on inputs. On both sides
\[
                  [T^\bullet,P_i^\bullet]=zP_i^\bullet .
\]
For the quantum identity use commutativity of multiplication and
$\delta_i M_c=M_{h_i}+[M_{h_i},G]$. On the coefficient of class
$\beta$, the commutator plus $M_{h_i}$ multiplies it by $d(\beta)$,
since $M_{h_i,\beta}$ shifts half-degree by $1-d(\beta)$. The
divisor equation gives the identity for $\beta\ne0$, and both
sides vanish on the constant term.

\begin{lemma}\label{le:cyclic}
Assume \eqref{e:test}. After inverting $z$, words in the $P_i^A$
on $1$ span $\U[z^{-1}]$ and words in the $P_i^B$ on $[\eta]$
span $\B[z^{-1}]$. Matching the words gives a graded isomorphism
$\Phi_*:\U[z^{-1}]\to\B[z^{-1}]$ intertwining $P_i^\bullet$
and $T^\bullet$. Moreover $J$ is injective and $J\Phi_*=S$
on the localized lattices.
\end{lemma}
\begin{proof}
Write $K=\C(\lambda_1,\ldots,\lambda_r)$. By \eqref{e:jac},
at the weight in \eqref{e:test} the marked multiplication
operators are diagonal on a product of $b$ copies of $\C$.
The tuples of eigenvalues $(\lambda_i^0\theta_i(y))_i$ are distinct.
Choose $t\in\Q^r$ outside the finitely many hyperplanes where two
linear combinations agree. Multiplication by $h=\sum_i t_i[D_i]$
has simple spectrum at this weight and hence over an algebraic
closure of $K$. In particular the first $b$ powers starting with
$1$ span the quantum algebra over $K$, by the Vandermonde determinant.

We use Proposition~\ref{prop:osc-jet-simple} below. Its proof uses
only quantum multiplication, the grading and hard Lefschetz, and
is independent of the mirror comparison. It gives irreducibility
over $K(z)$ and simplicity over $R$ at every $z_0\ne0$.
Thus the quantum words span after inverting $z$. Indeed their
span contains the unit and is stable by the product rule.
The quotient of the localized quantum lattice is finitely generated
over $R[z,z^{-1}]$ and is zero modulo every $z-z_0$ by simplicity.
Nakayama's lemma at each closed point gives the assertion.
Also $S$ extended to $K(z)$ by Laurent expansion at infinity
is injective. Its kernel is invariant by Lemma~\ref{le:row}
and $S(1)$ has constant term one.

On the mirror side put $\mu_i=\lambda_i/z$. Then
$D_z=z(d_Y+d_Y W_\mu\wedge)$, whence
\[
 \B[z^{-1}]=\B_1(\mu)\otimes_\C\C[z,z^{-1}],\qquad
 z^{-1}P_i^B=\mu_i(\partial_{\mu_i}+\theta_i).
\]
Here $\B_1(\mu)$ is the module of Proposition~\ref{pr:fourier}
in the variables $\mu$. It is torsion free over the Laurent ring
in $\mu$. Indeed the torsion submodule is stable under all
derivatives, since $fv=0$ implies $f^2\partial_{\mu_i}v=0$.
A nonzero such submodule is excluded by the proposition.
The displayed extension is therefore torsion free of rank $b$.
For instance it embeds in the Laurent polynomial extension of
the generic fiber of $\B_1(\mu)$.

For every word $w$, including the empty word, we have
\begin{equation}\label{e:words}
       J(w(P^B)[\eta])=S(w(P^A)1)
\end{equation}
by Theorem~\ref{th:period} and the row identities on the two
sides. This equality is in formal Laurent series at infinity.
The change to $\mu$ above was made on the algebraic complex.
We never evaluate a formal Laurent series at $z=1$.

Over $K(z)$ the right sides span a space of dimension $b$
by injectivity of $S$ and the quantum spanning assertion.
Thus the mirror words have full rank, and $J$ is injective
over $K(z)$ and hence on $\B[z^{-1}]$ by torsion freeness.
Lemma~\ref{le:koszul} gives injectivity also on $\B$.
In the $\mu$ coordinates the span of the localized mirror
words is the Laurent extension of
$\mathcal D(U_\mu)[\eta]\subset\B_1(\mu)$, since the $\mu_i$
are units. Its quotient before extension has rank zero, so
vanishes by Proposition~\ref{pr:fourier}. This proves spanning
even over exceptional weights.

By \eqref{e:words} and injectivity on both sides, all word relations
agree over $R[z,z^{-1}]$. Matching the words intertwines the
$P_i^\bullet$ by the product rule. It also intertwines $T^\bullet$
since $T^\bullet$ acts on the respective generator as
$-\sum_i P_i^\bullet$ and $[T^\bullet,P_i^\bullet]=zP_i^\bullet$.
Each word of length $l$ on either generator has degree $2l$,
which gives the grading.
\end{proof}

\subsection{Extension across zero}
\begin{proof}[Proof of Theorem~\ref{th:lattice}]
The key point is that the word span modulo $z$ need only be
full at the generic weight. Use the $b$ words
$(\sum_i t_iP_i^A)^j1$, $0\le j<b$, from the proof of
Lemma~\ref{le:cyclic}. Their determinant $d$ in a constant basis
satisfies $d(\lambda,0)\ne0$ in $R$, since modulo $z$ the words
are powers of $h$. The adjugate identity and word matching imply
\[
               d\,\Phi_*(\U)\ \subset\ \B .
\]
For $v\in\U$ choose $m\ge0$ minimal such that
$w=z^m\Phi_*(v)\in\B$. If $m>0$ then $dw\in z\B$.
By Lemma~\ref{le:koszul}, $\B/z\B$ is free over $R$,
so $d(\lambda,0)$ is a nonzerodivisor on it. Hence $w\in z\B$,
contradicting minimality. We have obtained a map
$\Phi:\U\to\B$ over $R[z]$.

Modulo $z$ the map agrees with \eqref{e:jac} times $\eta$ on
the chosen words. It therefore agrees over $K$ and then over
$R$ by freeness of the target modulo $z$. In particular its
reduction is an isomorphism everywhere. For $w\in\B$, write
$z^m w=\Phi(v)$ with $v\in\U$ and $m\ge0$, using the localized
isomorphism. If $m>0$, injectivity modulo $z$ gives $v\in z\U$.
Cancel $z$ by Lemma~\ref{le:koszul} and repeat. This proves
surjectivity without assuming finite generation of $\B$.
Injectivity follows from localization and freeness of $\U$.
The operator identities and grading descend since $\B$ has
no $z$-torsion. Uniqueness follows from word matching after
localization. Lemma~\ref{le:koszul} gives the claimed vanishing.
\end{proof}

As a consequence, the entire twisted complex admits base change.
It consists of flat modules and its only cohomology is free in
degree $n$. Equivalently the bounded complex of free modules
splits up to homotopy by splitting from its top degree downwards.
In particular specialization of the forms gives the asserted
lattice on every fiber. Derivatives transverse to a fiber are
operators on the family. They need not act on that fiber.

\topic{The embedding case}
Under \eqref{e:embedding} one can bypass the Fourier transform and
the irreducibility assertion. In this case the words already span
both lattices over $R[z]$. Indeed
for $\B$, successive applications of $\lambda_i^{-1}P_i^B$ to
forms independent of $\lambda$ give all monomials in the $\theta_i$
times $\eta$. The span of words is stable under each $P_i^B$ by
the product rule. Apply \eqref{e:embedding}.

Let $L$ be the quotient of $\U$ by the span of the quantum words.
It inherits $P_i^A$ and $T^A$, since $T^A1=-\sum_i P_i^A1$ and
the commutator identity holds. By \eqref{e:jac}, $L=zL$.
This alone would only give vanishing near $z=0$. On a finite
set of generators write this equality as a matrix identity.
Taking the adjugate gives an annihilator of the form $1+zf$,
$f\in R[z]$. After inverting $z$, the annihilator is therefore
nonzero and is stable under each $\delta_i$ and $z\partial_z$ by
the product rule for the induced operators. Polynomials in these
commuting derivations separate the finitely many monomials in any
one Laurent polynomial. Hence the annihilator contains a monomial,
a unit. Thus $z^k L=0$ for some $k$ by finite generation, and
$L=zL$ gives $L=0$.

Matching words gives a surjection from $\U$ to $\B$ by
\eqref{e:words} and Proposition~\ref{pr:separate}. The equality
\eqref{e:words} itself uses only the period and row identities.
Modulo $z$ this surjection is the marked isomorphism since the
primitive classes generate. The kernel is contained in $z\U$,
and division by $z$ preserves the kernel by
Lemma~\ref{le:koszul}. The intersection of all $z^k\U$ is zero,
giving injectivity. The operator and grading checks are unchanged.

\begin{corollary}[Mirror integrals for two-point descendants]\label{co:insert}
Under the hypotheses of Theorem~\ref{th:lattice}, write
$\Phi(v)=[b_v\eta]$ for $v\in H^{\rm even}(M;\C)$, with
$b_v\in A\otimes_\C R[z]$. For $\lambda\in U$ and $z\ne0$ one has
\[
          \int_\Gamma e^{W/z} b_v\eta
       =(\pt,v)_M+\sum_{\beta\ne0}\lambda^{\nu(\beta)}
          \left\langle\frac{\pt}{z-\psi},v\right\rangle_{0,2,\beta}.
\]
\end{corollary}
\begin{proof}
This is $J\Phi=S$, proved after inverting $z$ in
Lemma~\ref{le:cyclic}.
It gives convergence after grouping by anticanonical degree for
$z\ne0$ by the compact integral, since
$b_v$ is polynomial in $z$. In general $b_v$ depends on $z$.
\end{proof}

\subsection{Equations obtained from the mirror}
We describe the equations also when several generators are needed
for the mirror algebra as a module over the primitive functions.
Let $\mathscr D$ be the algebra over $\C[z]$ generated
by $R$ and the commuting $X_i=z\partial_{\lambda_i}$, with
$[X_i,\lambda_j]=z\delta_{ij}$. When acting on $\B$, $X_i$
acts by $z\partial_{\lambda_i}+\theta_i$. Write
$\Pi=\int_\Gamma e^{W/z}\eta$. Put $P=\C[x_1,\ldots,x_r]$,
acting on $A$ via $\Theta$. Choose $P$-module generators
$g_1=1,g_2,\ldots,g_s$ of $A$ with relations generated by the
rows $(H_{kj})_j$ over $P$. Choose $P$-module generators $\xi_l$
of $\Gamma(Y,T_Y)$, possible by finiteness of $\Theta$.
For each $l$ write
\[
 \xi_l(\theta_i)=\sum_j F_{lij}(\theta)g_j,\qquad
 \Div_\eta\xi_l=\sum_j G_{lj}(\theta)g_j
\]
with coefficients lifted to $P$.

\begin{corollary}\label{co:equations}
Under the hypotheses of Theorem~\ref{th:lattice} the quantum
lattice in the weight directions is the quotient of
$\bigoplus_{j=1}^s\mathscr D e_j$ by the left submodule $\mathcal R$
generated by
\[
 \sum_j H_{kj}(X)e_j,\qquad
 \sum_j\left(\sum_i\lambda_i F_{lij}(X)+zG_{lj}(X)\right)e_j .
\]
The unit corresponds to $e_1$, and the full left annihilator of
$\Pi$ is $\{L\in\mathscr D\mid Le_1\in\mathcal R\}$.
After inverting $z$ the unit generates this quotient. Under
\eqref{e:embedding} one can take $s=1$ already over $\C[z]$.
The two lists then directly generate the annihilator, with the
$H_{k1}$ generating the ideal of the embedding.
\end{corollary}
\begin{proof}
Send $e_j$ to $g_j\eta$ before taking twisted boundaries.
Writing operators with coefficients on the left, the monomial
$X^\alpha e_j$ maps to $\theta^\alpha g_j\eta$. Thus this map
is onto and its kernel is generated by the first list, by normal
ordering and the presentation of $A$ over $P$. The second list
maps to $D_z\iota_{\xi_l}\eta$. For $f\in P$, applying $f(X)$
to this expression gives $D_z\iota_{f(\theta)\xi_l}\eta$, since
the twisted operators commute with $D_z$ and the contracted form
is independent of the weights. Equivalently the commutator with
$\lambda_i$ contributes $z(\partial_i f)(X)$. Thus the second
list generates all boundaries by the choice of the $\xi_l$.
Apply Theorem~\ref{th:lattice}. The annihilator assertion follows
from $J([\eta])=\Pi$ and injectivity of $J$, and cyclicity after
localization follows from Lemma~\ref{le:cyclic}.
\end{proof}

\section{Finite determination for a list of divisors}\label{sec:finite}
We isolate a result that uses only quantum cohomology.
It applies equally to the full numerical period, the ordinary period,
and partial markings such as boundary weights.

Use the general setting of Section~\ref{ss:row}. Thus $h_1,\ldots,h_r$
are integral divisor classes on a smooth connected projective complex
Fano $n$-fold, $n>0$, with $\sum a_i h_i=c$. For $t\in\C^r$ write
$h(t)=\sum_i t_i h_i$, $\delta_t=\sum_i t_i\delta_i$,
$M_t=M_{h(t)}$ and $\nabla_t=z\delta_t+M_t$. Subscripts $c$ on
matrices continue to denote multiplication by $c$.
Write $H=\bigoplus_j H^{2j}(M;\C)$, $K=\C(\lambda_1,\ldots,\lambda_r)$
and
\[
 b=\dim H,\quad N=b(2b-1-n),\qquad
 P(T)=1+\sum_{d(\beta)\ge2}T^{d(\beta)}\lambda^{u(\beta)}
        \langle\psi^{d(\beta)-2}\pt\rangle_{0,1,\beta}.
\]
In particular the single marking $h_1=c$, $a_1=1$ gives the
ordinary period with argument $\lambda_1 T$. A basis of the free
divisor lattice gives the period with all numerical labels.

\begin{theorem}\label{th:finite}
Fix $n,b,r,a$. Among the above marked Fano varieties, the Laurent
coefficients of $P(T)$ through order $N$ determine $P(T)$.
Suppose also that for some $t$ the matrix $M_t$ on $H$ has $b$
distinct eigenvalues at some weight in $U$. Then the same input
determines the cup product, unit, marked divisors and the small
quantum product by numerical curve class, up to unique marked
graded rational isomorphism. Numerical classes in the answer are
rational covectors on $H^2(M;\Q)$. Only one of two varieties being
compared needs to satisfy the spectral condition.

Under the same spectral condition, if one also specifies a nonzero
top intersection of marked classes, for instance $\int_M c^n$,
the input determines the pairing,
all stable Gromov--Witten classes in cohomology and all numerical
descendants in every genus, by numerical class.
\end{theorem}

The spectral condition is equivalent to squarefreeness of
$\det(x-M_c)$ over $K$. Indeed a simple $M_t$ stays simple at
the geometric generic point. For each of its rank-one projectors
$E$ put $u_E=\operatorname{tr}(E M_c)$. Differentiate this equality
using the unique extension of $\delta_t$ to the splitting field.
The derivative of $E$ has zero diagonal in the common eigenbasis by
$E^2=E$. The identity $\delta_t M_c=M_t+[M_t,G]$ gives
$\delta_t u_E=\operatorname{tr}(E M_t)$. Thus two equal $u_E$
would give two equal $M_t$-eigenvalues. The converse uses $t=a$.

\subsection{The finite bound}
For $Gv=jv$ write $S(v)=z^j s(z^{-1})(v)$ using \eqref{e:row}.
Put $\Theta=T\partial_T$ and
$M_t(T)=\sum_\beta T^{d(\beta)}Z^\beta M_{h(t),\beta}$.
Each coefficient shifts half-degree by $1-d(\beta)$. Lemma~\ref{le:row}
therefore gives
\begin{equation}\label{e:scaled}
     s(T)1=P(T),\qquad\delta_t s=s M_t(T),\qquad
                 \Theta s=s M_c(T).
\end{equation}
Here $s\in H^\vee\otimes K\llbracket T\rrbracket$ and
$s(0)$ is projection onto the unit coordinate.
\begin{proof}[Proof of the first assertion of
Theorem~\ref{th:finite}]
Compare two varieties, using subscripts $1,2$ for the
corresponding data. On the direct sum of their even
spaces put
\[
 A(T)=M^{(1)}_c(T)\oplus M^{(2)}_c(T),\qquad
 \rho=(s_1,-s_2),\qquad v=(1,1).
\]
Then $\Theta\rho=\rho A$. The columns
$C_i=(\Theta+A)^i v$ are polynomial and
$\rho C_i=\Theta^i(P_1-P_2)$. In a homogeneous basis
the entry of $C_i$ in half-degree $j$ has degree at
most $i-j$ in $T$, by induction using the shifts.
A negative bound means that the entry is zero.

Let $p$ be the first index at which $C_0,\ldots,C_p$
are dependent over $K(T)$. The first $p$ columns span
a space stable under $\Theta+A$, by the product rule.
Write $j_1\le\cdots\le j_{2b}$ for the half-degrees of
the basis, counted with multiplicity. A nonzero
$p$-row minor $\Delta$ of the first $p$ columns has
\[
 \deg_T\Delta\le \binom p2-\sum_{i=1}^p j_i
 \le \binom{2b}{2}-bn=N .
\]
Indeed $j_i\le i-1$ since the powers of $c$ occur in
all half-degrees from $0$ to $n$, and the sum of all
$2b$ half-degrees is $bn$ by duality. In particular increasing
$p$ up to $2b$ in the middle expression can only increase the bound.

Intersect the $K(\!(T)\!)$-span of these columns with
$K\llbracket T\rrbracket^{2b}$, writing $L$ for this saturated lattice.
It is stable under $\Theta+A$. Cramer's rule on the
chosen rows gives
\[
      T^N L\subseteq\Delta L\subseteq
                         \sum_{i<p}K\llbracket T\rrbracket C_i ,
\]
since $\operatorname{ord}_T\Delta\le N$. Thus agreement
of periods modulo $T^{N+1}$ gives $\rho L\subseteq T K\llbracket T\rrbracket$.
The inclusion of $L$ stays injective after reduction
modulo $T$ by saturation. On $L/TL$ the induced residue
is the restriction of $A(0)$ and is nilpotent, since it
is cup product by $c$ on the ambient space.

In a lattice basis the row $u=\rho|_L$ satisfies
$\Theta u=u B(T)$, where $B(T)$ is the matrix of
$\Theta+A$ on the basis columns. A first nonzero term
of order $k\ge1$ would satisfy $k u_k=u_k B(0)$, a
contradiction. Thus $u=0$ and in particular
$\rho v=0$.
\end{proof}

The proof uses only the equation in $T$, the degree shifts,
the occurrence of all grades and the symmetry of their dimensions.
In particular the same bound applies to such polynomial systems
over a characteristic-zero field with nilpotent constant matrix.

\section{From the scalar solution to multiplication}\label{sec:rigid}
The matrix of a rational change of basis can have poles or depend
on $z$. We first explain why neither ambiguity survives for the
comparison constructed below. Use the operator
\[
       \mathscr G=z\partial_z+\delta_a+G .
\]
It satisfies $[\mathscr G,\nabla_t]=\nabla_t$. Homogeneous maps
intertwine $\mathscr G$. In the next lemma a system can also be
a graded vector space with operators $z\delta_t+M_t$ whose matrices $M_t$ are Laurent
polynomial in the weights, independent of $z$, of the same shifts, with constant terms $L_t$ and only strictly positive
$a$-weights otherwise, such that $L_a$ satisfies hard Lefschetz
centered at half-degree $n/2$.

\begin{lemma}[Polynomial rigidity]\label{lem:osc-jet-rigidity}
Every homogeneous $R[z]$-linear map between two such systems
of the same $n$ intertwining all $\nabla_t$ is constant and graded.
\end{lemma}
\begin{proof}
Write the map as $B=\sum_{p\in\Z^r}\lambda^p B_p(z)$.
The coefficient of $\lambda^p z^l$ shifts half-degree by
$-a\cdot p-l$. Let $M_{t,q}$ denote the coefficient of $\lambda^q$,
and use primes for the target. Then
\[
 z(t\cdot p)B_p+L'_t B_p-B_p L_t
   =\sum_{a\cdot q>0}(B_{p-q}M_{t,q}-M'_{t,q}B_{p-q}).
\]
If a nonzero $p$ in the support has $a\cdot p\le0$, choose one
of least weight. The right side is zero. For $t\cdot p\ne0$ the
highest power of $z$ gives a contradiction, even at weight zero.
At $p=0$ the right side now vanishes, so $B_0(z)$ intertwines
$L_a$ and $L'_a$. A coefficient of $z^l$, $l>0$, sends a primitive
vector of half-degree $j\le n/2$ into grade $j-l$, killed by
$(L'_a)^{n-2j+1}$, which is injective there. Primitive strings
span, so $B_0$ is constant. For any remaining $p$ of least
positive weight only $q=p$ can contribute on the right. The
right side is constant in $z$, again contradicting the highest
power on the left.
\end{proof}

\begin{proposition}\label{prop:osc-jet-simple}
Under the spectral condition in Theorem~\ref{th:finite}, the even
quantum connection for the indicated list of directions is
irreducible over $K(z)$ and over $K$ at every $z_0\ne0$.
At such a fixed $z_0$ it has no proper nonzero stable $R$-submodule.
\end{proposition}
\begin{proof}
Suppose $W_0\subset H\otimes K$ is a nonzero proper
subspace stable under all $\nabla_t$ at $z_0\ne0$.
Put $s=z/z_0$ and $\sigma_s(\lambda_i)=s^{-a_i}\lambda_i$.
The shifts give $\sigma_s M_t=s^{-1}s^G M_t s^{-G}$, so
\[
              W(z)=s^{-G}\sigma_s W_0\subset H\otimes K(z)
\]
is stable under all $\nabla_t$ at $z$. Intersect with the
standard lattice over $K[z]_{(z)}$. The intersection is saturated
and stable, and its reduction is invariant under all $M_t$.
Choose $t$ as in the hypothesis. Its discriminant is
nonzero over $K$. Over an algebraic closure, the reduction
is therefore the sum of a subset of the eigenlines.
These are orthogonal and nondegenerate for the Poincar\'e
form, since $M_t$ is self-adjoint with distinct eigenvalues.

The lattice for $W(-z)$ has the same reduction. Thus the
pairing between the two lattices is perfect, and
\[
            H\otimes K(z)=W(z)\oplus W(-z)^\perp
\]
with projector $P(z)$ regular over $K[z]_{(z)}$.
Both summands are stable. On differentiating the pairing,
the two multiplication terms cancel after using $z$
and $-z$ in the two slots. In particular $P$ is horizontal.

Here it matters that the projector is polynomial in $z$.
Write $W_0^-=(-1)^{-G}\sigma_{-1}W_0$. Then
$W(-z)=s^{-G}\sigma_s W_0^-$, and
$s^{-G}$ scales the form by $s^{-n}$.
Hence $W_0$ and $W_0^-$ already pair perfectly over $K$,
and for the corresponding projector $P_0$,
\[
               P(z)=s^{-G}\sigma_s(P_0)
                                            s^G .
\]
In particular there are no separate exceptional nonzero
values of $z$. The horizontal projector $P_0$ has no
poles on $U$. Along any prime divisor choose a
$\delta_t$ transverse at the generic point, possible
since the logarithmic vector fields span. At an entry
of largest pole order the derivative would raise that
order by one, whereas
$z_0\delta_t P_0=P_0 M_t-M_t P_0$ cannot.
Thus $P_0$ is Laurent polynomial on the torus. By the
display, $P(z)$ is Laurent polynomial in both sets of
variables, and regularity at zero eliminates negative
powers of $z$. The same display gives homogeneity.

By Lemma~\ref{lem:osc-jet-rigidity} this is a constant
graded projector, so $P1$ is a scalar multiple of $1$.
Now the unit is cyclic for multiplication by the chosen
$h(t)$. A polynomial killing the unit kills the whole
algebra by associativity, and the minimal polynomial has
degree $b$. Since $P$ commutes with $M_t$, it is scalar,
a contradiction.

For the assertion over $R$, any nonzero stable submodule has full
rank. Its quotient is torsion and finitely generated, hence has
nonzero annihilator. The annihilator is stable under all logarithmic
derivations, so contains a monomial. Finally a proper nonzero stable
subspace over $K(z)$ specializes to one over $K$ at a general $z_0$.
Specialize a basis, a nonzero maximal minor and the matrices of the
finitely many operators on the basis.
\end{proof}

\subsection{Matching the words}\label{ss:matching}
Extend $S$ to $H\otimes K(z)\to K(\!(z^{-1})\!)$ by Laurent
expansion at infinity. By Lemma~\ref{le:row} the kernel of $S$ over $K(z)$ is invariant.
The row is nonzero, so on the first variety it is injective by
Proposition~\ref{prop:osc-jet-simple}. The $R[z]$-span of
\[
              \nabla_{t_1}\cdots\nabla_{t_l}1\qquad(l\ge0)
\]
on this variety is full off a closed subset of codimension at
least two. Indeed it is a finite submodule by Noetherianity.
On each slice $z=z_0\ne0$ its image is nonzero and stable, hence
full by the proposition. At $z=0$ the powers of the simple divisor
span over a dense open of $U$, by cyclicity of the unit.
Nakayama's lemma gives the assertion about the support of the quotient.

The two periods agree by Section~\ref{sec:finite}. Every word has
the same image under the two rows by applying the corresponding
word in $z\delta_t$ to $P(z^{-1})$. These images span a space of
dimension $b$ over $K(z)$ by injectivity on the first side. Since
the second space has dimension $b$, its words also span over the
field and its row is injective there. The relations coincide.
Matching words gives an isomorphism over $K(z)$ preserving the
unit and intertwining all the indicated connections. It is
homogeneous since $\mathscr G$ acts by $l$ on each length $l$ word.

Wherever the first words span the bundle, Cramer's rule gives
regular entries. The variety $U\times\A^1_z$ is normal, so the
entries belong to $R[z]$. Lemma~\ref{lem:osc-jet-rigidity} now
gives a constant graded map, invertible everywhere. Taking the
words in the coordinate directions $t=e_i$ in rational bases gives entries in
$\Q(\lambda_1,\ldots,\lambda_r,z)\cap\C=\Q$. Applying the
operators to $1$ recovers the markings. Intertwining the simple
multiplication recovers the full product over $K$, since the unit
is cyclic and multiplication is associative. Equality extends to
every Laurent coefficient, including the constant cup product.
Cyclicity also gives uniqueness. This argument through comparison
of the matrices only requires the second system to have the
indicated shifts, Lefschetz property, rank and row equations.

Both even algebras become products of fields over an algebraic
closure of $K$. For odd $v,w$, supercommutativity gives
$(v*w)^2=0$, whence $v*w=0$ and $(v,w)_M=(v*w,1)_M=0$.
Poincar\'e duality shows that odd cohomology vanishes on both
varieties.

\section{Recovering curve classes and descendants}\label{sec:all}
We finish the proof of Theorem~\ref{th:finite}. The products obtained
so far collect all classes with the same $u(\beta)$. We must undo
this collection even if the marked divisors span a proper subspace.

\subsection{The missing divisor directions}
Choose a rational point $\lambda^0$ of the weight torus where $M_c$
is simple. Such points exist by the squarefreeness criterion.
Write $V=H^2(M;\Q)$ and let $C_\tau$ be multiplication by $c$
after replacing each $Z^\beta$ by
$(\lambda^0)^{u(\beta)}\exp(\beta(\tau))$ for formal $\tau\in V$.
For a matrix $B$ near $C_0$ let $f_v(B)$ be the unique polynomial
in $B$ of degree less than $b$ carrying $1$ to $v$. Its coefficients
are rational functions regular near $C_0$ by inversion of the
matrix with columns $B^j1$. Thus multiplication by any $v$ is
$f_v(C_\tau)$. For $v\in V$ the grading and divisor equations give
\begin{equation}\label{e:flow}
       \partial_v C_\tau=f_v(C_\tau)+[f_v(C_\tau),G].
\end{equation}
Indeed the same classwise identity was used in Section~\ref{sec:lift}.
The system has at most one formal solution with the given initial
value, by induction on Taylor degree. Existence follows from the
actual quantum product.

Distinct covectors give independent exponentials on each finite
support, by restriction to a separating line and the Vandermonde
determinant. Thus each product coefficient is determined including
its covector, since $(\lambda^0)^{u(\beta)}$ is known and nonzero
once $\beta$ is known. This argument uses the full recovered
space $V$. It does not infer the curve class from a single
monomial in the original period.

\subsection{The scale and homogeneous reconstruction}
One specified nonzero top intersection determines integration on
the one-dimensional top degree, hence the pairing by cup product.
At $\lambda^0$ the small algebra is semisimple. The product, metric,
unit, grading and Euler field $c+(1-G)\tau$ determine the homogeneous
cohomological field theory by \cite[Theorem~1 and Theorem~8.15]{OscTel}.
Here $\tau$ in the Euler field ranges over the full state space.
For fixed stable $(g,l)$ and inputs of half-degrees $k_i$, the class
of curve degree $\beta$ has half-degree
$\sum_i k_i+(g-1)n-d(\beta)$ by virtual dimension. Thus the field
theory itself can be evaluated at the chosen character coefficient
by coefficient. Its homogeneity is the usual Gromov--Witten
homogeneity, since forgetting an extra $c$ insertion multiplies the
class by $d(\beta)$. No analytic continuation in big parameters is needed.

Let $\Omega_{g,l}$ denote this theory and $\Omega_{g,l,\beta}$ its
unweighted curve contributions. With $m$ extra divisors $v_a$ and
$\pi$ the map forgetting them, put $d=\sum k_i+(g-1)n-j$.
The divisor axiom gives for the component of degree $2j$
\[
 [\pi_*\Omega_{g,l+m}(\mathbf w,v_1,\ldots,v_m)]_{2j}
  =\sum_{d(\beta)=d}(\lambda^0)^{u(\beta)}
     \Omega_{g,l,\beta}(\mathbf w)\prod_{a=1}^m\beta(v_a).
\]
The same finite support works for every $m$ since pushforward
removes the extra degrees. Polynomial functions interpolate the
indicator of any point on the union of any two proposed finite
supports in $V^\vee$. These moments therefore determine all the
coefficients, without an a priori list of curve classes.

\subsection{Cotangent lines and low arities}
In this paragraph $N$ denotes the number of marks. We distinguish
two cotangent lines. For $2g-2+N>0$ the reconstructed
classes determine all integrals with cotangent classes pulled
back by stabilization. Write $\psi_i$ for the cotangent class
of the map and $\bar\psi_i$ for this pullback. Put
$\mathcal M=\overline{\mathcal M}_{g,N}(M,\beta)$.
The ancestor--descendant relation
\cite[Theorem~1.2, (4)]{OscKM} uses the virtual identity
\[
 (\psi_i-\bar\psi_i)\cap[\mathcal M]^{\rm vir}
 =\sum_{\substack{\beta'+\beta''=\beta\\ \beta'\ne0}}
   (\mathrm{gl}_i)_*\Delta_M^!
   \left([\overline{\mathcal M}_{0,2}(M,\beta')]^{\rm vir}
   \times[\overline{\mathcal M}_{g,N}(M,\beta'')]^{\rm vir}\right).
\]
Here the first factor carries $i$ and the attaching mark,
the latter replacing $i$ on the second factor. The refined
pullback by the diagonal matches the attaching evaluations
before gluing. Indeed, on the smooth stack of prestable curves
the stabilization map on cotangent lines vanishes to order
one along each boundary branch separating $i$ alone on a
rational tail. At the generic point of such a branch use
$xy=t$ at the node, with $x$ the coordinate on the main
component and $y$ on the tail. At a mark with $y$ a unit,
the stabilized coordinate $x=t/y$ has relative differential
$-t\,dy/y^2$, giving multiplicity one. Pull back the resulting
operational class and apply virtual
splitting \cite[Theorem~6]{Behrend}. Stability of the map
forces the tail to have positive degree. This argument allows
excess dimension in the inverse image of the boundary.

In a mixed integral replace one $\psi_i$ by $\bar\psi_i$
and the displayed correction. In the latter term the remaining
powers of $\psi_i$ lie on the two-point tail and those of
$\bar\psi_i$ on the main factor. Contraction with dual bases
at the node gives the two correlators, with the usual graded
signs. Each step lowers the number of map cotangent factors,
so the reconstructed ancestor integrals and the genus-zero
tails suffice.

In genus zero the big product gives all stable primary tensors
by differentiation. For the two-point tails and smaller
positive-degree arities use the reconstruction in
\cite[\S8, Corollaries~8.2 and~8.5]{LFP}. In brief, topological
recursion reduces cotangent degree with at least three markings.
For fewer markings insert ample divisors and use the divisor
equation, whose corrections have smaller cotangent degree
\cite{KM,OscKM}.
In genus zero the stable class-zero terms are the cup
integrals times the ordinary cotangent integrals on the
stable curve spaces. In higher genus use the reconstructed
stable classes including their degree-zero terms. For $g=1$
with no insertions the positive-class invariants vanish by
virtual dimension, and class-zero unmarked elliptic maps are
unstable. All splitting operations add numerical covectors and
commute with summing over torsion lifts. This proves
Theorem~\ref{th:finite}.

\section{Applying the inverse theorem to loop mirrors}\label{sec:application}

\begin{theorem}[Reconstruction in all genera from finitely many fusion products]\label{cor:recon}
Under the hypotheses of Theorem~\ref{th:lattice}, let
$b=\dim_\C H^*(M;\C)$ and $N=b(2b-1-n)$. Given $n,b$, the moments
\[
       \eps(W_\lambda^m)\in R,\qquad
       W_\lambda=\sum_i\lambda_i\theta_i,\qquad 0\le m\le N ,
\]
determine the graded rational cohomology, unit, marked classes
$[D_i]$, cup product and small quantum product up to unique marked
graded isomorphism. The numerical curve classes indexing the
product coefficients are recovered as rational covectors on
$H^2(M;\Q)$. Given also $\int_M c_1(TM)^n$, one recovers the
pairing, all stable Gromov--Witten classes in cohomology and all
numerical descendant invariants, in every genus, by numerical curve
class. A known nonzero top intersection of marked divisors can
replace the anticanonical volume.
\end{theorem}

\begin{proof}
By \eqref{e:jac} odd cohomology vanishes, so $b$ is also the
even Betti sum. At the weight in \eqref{e:test} the Jacobian
algebra is a product of $b$ copies of $\C$. The eigenvalues
of multiplication by $[D_i]$ are the values of
$\lambda_i\theta_i$. For each pair of distinct points, equality
of two eigenvalues of a linear combination cuts out a proper
hyperplane. A rational tuple avoiding their finite union gives
the simple divisor in Theorem~\ref{th:finite}. Apply that theorem
using the moments divided by $m!$ as in Theorem~\ref{th:period}.
\end{proof}

\begin{corollary}[The ordinary period]\label{co:test}
If $Y$ is smooth and the critical points at unit weights are
nondegenerate with distinct critical values, the ordinary moments
through order $N$ suffice for the conclusions of
Theorem~\ref{cor:recon} with only $c$ marked and the volume
supplied for the pairing.
\end{corollary}
\begin{proof}
The divisor $c$ itself has simple spectrum. Apply the preceding
argument to the single marking $c$.
\end{proof}

\begin{example}\label{ex:quadric}
For $\PP^1\times\PP^1$ with toric boundary, the mirror is
$(\C^\times)^2$ with potential
$\lambda_1 x+\lambda_2/x+\lambda_3 y+\lambda_4/y$, by the torus
calculation in \cite{LM}. The four critical points are reduced
and separated by $x,y$. At unit weights they are $(\pm1,\pm1)$,
with critical values $4,0,0,-4$. Thus specialization can lose the
spectral hypothesis for the single marking $c$. The repeated value
alone does not prove nonuniqueness of the inverse problem.
\end{example}

\subsection{Equations of the mirror from a finite moment matrix}
We return to the hypotheses of Theorem~\ref{th:period}, allowing
$Y$ to be singular. Suppose first that \eqref{e:embedding} holds.
Then the ideal of the embedding is
\begin{equation}\label{e:trace-ideal}
 I=\{f\in\C[x_1,\ldots,x_r]\mid
      \eps(f(\theta)\theta^\alpha)=0\text{ for every }\alpha\in\Z_{\ge0}^r\}
\end{equation}
by generation and \eqref{e:trace}. Thus the truncation in
Theorem~\ref{th:finite} determines $I$ by determining all the
weighted moments. To compute equations directly from a truncation,
we bound both the degrees of the equations and the number of tests
needed to recognize them.

\begin{theorem}[Equations of the loop mirror]\label{th:mirror-equations}
In the setup of Theorem~\ref{th:period}, assume that every
nonempty intersection of components of $D$ is connected. Put
\[
 b=\dim_\C H^{\rm ev}(M;\C),\qquad h=n+1,\qquad
 L=\frac{b(b+n+1)}{2}.
\]
The weighted moments $\eps(W_\lambda^m)$ through order $L$
give equations of $Y$ in its simple-contact coordinates by
linear algebra. More precisely, form the matrix
\[
 \left(\eps(\theta^{\alpha+\gamma})\right)_{
             |\alpha|\le L-h,\ |\gamma|\le h}.
\]
Interpreting column vectors as polynomials in the monomials
$x^\gamma$, any basis of its kernel generates $I$. The calculation
requires neither an incidence list nor a spectral condition and
applies to singular $Y$ as well.
\end{theorem}

\begin{proof}
Use the contact filtration for $kD$, dividing indices by $k$.
The face product \cite[Theorems~1.5--1.6 and Section~16.1]{LM}
identifies $\operatorname{gr}A$ with the Stanley--Reisner ring
of the complex of nonempty intersections. Indeed a monomial
whose support has nonempty intersection gives the unique symbol
of that contact vector by connectedness. All other monomials
give zero. In particular every element of filtration degree
at most $j$ is a polynomial of degree at most $j$ in the
$\theta_i$, by lifting successive highest symbols.

For each minimal nonface $J$, the product $\prod_{i\in J}\theta_i$
thus equals a polynomial in the $\theta_i$ of degree $<|J|$.
The resulting relations generate $I$. The top part of any
relation belongs to the monomial ideal of nonfaces, so subtracting
multiples of these relations lowers the degree. Simple normal
crossings gives $|J|-1\le n$ since each proper subset of $J$
is a face. This proves the generator bound $h$.

To bound the tests, fix $f=\sum_{|\gamma|\le h}f_\gamma x^\gamma$
and set $P(T)=\eps(e^{TW_\lambda})$. Over
$K=\C(\lambda_1,\ldots,\lambda_r)$ consider
\[
 g(T)=T^h\eps(f(\theta)e^{TW_\lambda})
     =\sum_\gamma f_\gamma T^{h-|\gamma|}
                        \partial_\lambda^\gamma P(T).
\]
The weighted moments give each entry of the matrix by dividing
the corresponding coefficient by its multinomial factor.
If $f$ belongs to its kernel then $g(T)$ vanishes through
order $L$. We show that it vanishes identically.

By Theorem~\ref{th:period} and \eqref{e:scaled} for the list
$[D_i]$, we have $P(T)=s(T)1$ and for any column $v$
\[
 \partial_{\lambda_i}(sv)=s\bigl(\partial_{\lambda_i}
                          +\lambda_i^{-1}M_{[D_i]}(T)\bigr)v .
\]
Here $M_{[D_i]}(T)$ denotes multiplication by $[D_i]$ with the
curve factors $T^{d(\beta)}\lambda^{\nu(\beta)}$.
A matrix term of $T$-degree $d$ raises half-degree by $1-d$.
Thus each differentiation increases by at most one the bound
on $T$-degree plus half-degree of the column. It follows that
$g=sC_0$ for a polynomial column whose entries of half-degree
$j$ have $T$-degree at most $h-j$.

As in the proof of Theorem~\ref{th:finite}, put
$\Theta=T\partial_T$ and $C_i=(\Theta+M_c(T))^i C_0$.
Then $sC_i=\Theta^i g$ and the
degree bound becomes $h+i-j$. Let the first $p$ columns be
independent over $K(T)$ with $C_p$ in their span. We may assume
$C_0\ne0$. Ordering the half-degrees $j_1\le\cdots\le j_b$ with
multiplicity, a nonzero maximal minor $\Delta$ of these $p$ columns
has
\[
 \deg_T\Delta\le ph+\binom p2-\sum_{i=1}^p j_i
 \le bh+\binom b2-\frac{bn}{2}=L .
\]
Indeed $j_i\le i-1$ by the powers of $c$, so the upper bound
increases with $p$, and $\sum_{i=1}^b j_i=bn/2$ by duality.

Intersect the span over $K(\!(T)\!)$ with
$K\llbracket T\rrbracket^b$ to obtain a saturated lattice $U_0$
stable under $\Theta+M_c(T)$. Cramer's rule puts $\Delta U_0$
in the $K\llbracket T\rrbracket$-span of the $p$ columns.
Since $\operatorname{ord}_T\Delta\le L$ and each $sC_i$ vanishes
through order $L$, the restriction of $s$ to $U_0$ vanishes
modulo $T$. In a lattice basis it solves $\Theta u=uB(T)$ with
$B(0)$ nilpotent, since saturation identifies the residue with
the restriction of cup product by $c$. A first nonzero coefficient
$u_l$ would have $l>0$ and $l u_l=u_l B(0)$, which is impossible.
Thus $g=0$. Taking coefficients in the independent weights gives
all the tests in \eqref{e:trace-ideal}, so $f\in I$. Conversely
each element of $I$ of degree at most $h$ lies in the kernel.
The generator bound finishes the proof.
\end{proof}

\section{Surface pairs and the double cover}\label{sec:surface}

\begin{theorem}[Automatic separation for del Pezzo surfaces and double covers]\label{th:surface}
In the setup of Theorem~\ref{th:period}, assume that $Y$ is smooth.
Condition \eqref{e:test} holds for $n=2$, and also for $r=n\ge2$
if $\bigcap_{i\in I}D_i$ is connected for each nonempty proper
subset $I\subsetneq\{1,\ldots,n\}$. Thus the $D$-module comparison
of Theorem~\ref{th:lattice} and the all-genus reconstruction of
Theorem~\ref{cor:recon} apply.
\end{theorem}

Bayer and Manin \cite[Theorem~3.6.1]{BM} proved generic
semisimplicity for del Pezzo surfaces over the full space of
divisor parameters. The issue here is separation by the prescribed
boundary classes within their own family of parameters. For a
two-component boundary the degenerate surface of Gross, Hacking
and Keel \cite[(1.7)]{GHK} already exhibits the two sheets.
We use the contact filtration to obtain the double cover and
study its branch locus.

The line and conic example below has the potential
of Auroux \cite[Proposition~5.8]{Auroux}. Pascaleff
\cite[Section~2.2]{Pascaleff} computed its critical points.

Distinct deepest strata can carry the same contact vector. For two such
strata the primitive functions can fail to distinguish the two
points over a general point of their image. We show that all
critical points lie where the two sheets meet.

\subsection{Two deepest strata}
Suppose $r=n\ge2$ and that every intersection indexed by a
nonempty proper subset of $\{1,\ldots,n\}$ is connected. All are
nonempty by the existence of a zero-dimensional stratum.
The intersection $C$ of the first $n-1$ components is a smooth
connected projective curve. By adjunction,
\[
                 2g(C)-2+\#(C\cap D_n)=0 .
\]
The last term is positive, so $C$ is rational and $D_1\cap\cdots
\cap D_n$ consists of two reduced points, denoted $+$ and $-$.

\begin{lemma}\label{le:cover}
The morphism $\Theta:Y\to\A^n$ is finite flat of degree two.
It has an equation $s^2=\Delta(x_1,\ldots,x_n)$ over $\A^n$.
\end{lemma}
\begin{proof}
Write $P=\C[x_1,\ldots,x_n]$, with $x_i$ acting as $\theta_i$,
and $m=x_1\cdots x_n$. Use the contact filtration for $kD$,
dividing the indices by $k$ so that primitive symbols have degree
one. By the face product \cite[Theorems~1.5--1.6 and Section~16.1]{LM},
\[
             \operatorname{gr}A
               \simeq P\times_{P/(m)}P
               =P(1,1)\oplus P(m,0).
\]
Indeed each contact vector of proper support has one label and
gives the diagonal monomial. A vector of full support has two
labels and gives the two separate monomials on the respective
copies. The face product sums over the compatible components,
so the product of the $n$ distinct primitive symbols is
$(m,0)+(0,m)$. This verifies the multiplication, including the
coefficient of each deepest stratum.

Let $v$ be the theta function of vector $(1,\ldots,1)$ at $+$.
Lifting highest symbols gives $A=P\cdot1+P\cdot v$.
A relation between these two generators would give a relation
in the displayed graded basis, using the highest of the two
degrees with the shift $n$ for $v$. Thus the sum is free.
Write $v^2=\sigma v-\pi$ with $\sigma,\pi\in P$. Completing the
square gives $s=2v-\sigma$ and $\Delta=\sigma^2-4\pi$.
The monic relation presents $A$ since both sides have the stated
basis. More precisely the leading relation
$\bar v^2=m\bar v$ shows that the degree-$n$ part of $\sigma$
is $m$ and $\deg\pi<2n$. Indeed a higher term could not cancel
in the graded basis. Thus the highest homogeneous part of
$\Delta$ is $m^2$.
\end{proof}

\begin{proposition}\label{pr:branch}
If $Y$ is smooth in Lemma~\ref{le:cover}, the critical scheme
over $U$ is the conormal bundle of the smooth branch hypersurface
$B=V(\Delta)\subset\A^n$, restricted to covectors in $U$.
In particular \eqref{e:test} holds.
\end{proposition}
\begin{proof}
The Jacobian criterion for $s^2-\Delta=0$ gives smoothness of $B$.
Write $\Delta_i=\partial_{x_i}\Delta$. The critical ideal on the
cover is given by the two-row minors of
\[
    \begin{pmatrix}
      -\Delta_1&\cdots&-\Delta_n&2s\\
      \lambda_1&\cdots&\lambda_n&0
    \end{pmatrix}.
\]
Indeed the first row spans the conormal line of the cover and
locally has a unit entry. On the weight torus the minors force
$s=0$ scheme-theoretically. After eliminating $s$ the remaining
equations are
\[
 \Delta=0,\qquad \lambda_i\Delta_j-\lambda_j\Delta_i=0
                                    \quad(1\le i,j\le n).
\]
They describe precisely the asserted conormal bundle on this
open set. In particular the critical scheme is smooth and
$(\Theta,{\rm id})$ embeds it in $\A^n\times U$. By \eqref{e:jac}
its projection to $U$ is finite flat of positive degree, so is
generically \'etale in characteristic zero. Thus a general fiber
is reduced and the primitive coordinates separate all its points.
\end{proof}

\subsection{The boundary of a del Pezzo surface}
\begin{proof}[Proof of Theorem~\ref{th:surface}]
The preceding proposition deals with $r=n$. Let $n=2$. Since
$\mathcal O_M(-D)\simeq K_M$, Serre duality and Kodaira vanishing
give $H^1(M,\mathcal O_M(-D))=0$. The restriction sequence gives
$H^0(D,\mathcal O_D)=\C$, so $D$ is connected. There are at least
two components by maximal boundary. For each $i$,
\[
            2g(D_i)-2=-(D-D_i)\cdot D_i .
\]
The right side is negative. Thus each component is rational and
meets the remaining ones in exactly two points. The dual graph
is a connected cycle. Two vertices sharing both edges would form
a whole connected component, so for $r\ge3$ every nonempty
intersection is connected. The closed immersion case of
Section~\ref{sec:separation} applies. For $r=2$ the two components
meet twice, and Proposition~\ref{pr:branch} applies.
\end{proof}

\subsection{A line and a conic in the plane}
Let $M=\PP^2$ and $D=L+Q$ with $L$ a line transverse to a smooth
conic $Q$. On the affine plane complementary to $L$ we may take
$Q$ to have equation $xy=1$. We spell out how multiplication in the degree-zero loop
cohomology algebra gives the cover and the enumerative period.

Write $a=\theta_L$, $b=\theta_Q$, using $b$ locally for a function.
In the notation of \cite[Lemmas~25.3--25.4, (227) and (229)]{LM}
write $u,v,w$ for the three functions called $U,V,W$ there.
The contact formula and fusion give
\[
  A=\C[u,v,w^{\pm1}]/(uv-1-w),\qquad
  a=v^2/w,\quad b=u,\qquad v_+=v,\quad v_-=v/w .
\]
Indeed the pairs of indices $(k,j)$ of that calculation are
$(-2,-1)$ for $L$, $(1,0)$ for $Q$ and $(-1,0),(-1,-1)$
for the two labels of contact $(1,1)$. The presentation shows
that $Y$ is smooth. Since $v_++v_-=ab$ and $v_+v_-=a$,
Lemma~\ref{le:cover} gives the complete equation
\[
       v_+^2-abv_++a=0,\qquad
       (2v_+-ab)^2=a(ab^2-4).
\]
Thus $\C[a,b]$ is a proper subalgebra. The two branch components
are disjoint. For the potential $\lambda a+\mu b$ with
$\lambda\mu\ne0$ the component $a=0$ contributes no critical point,
since the restriction there is $\mu b$. On the other component
one differentiates $4\lambda/b^2+\mu b$ and obtains
\[
     b^3=8\lambda/\mu,\qquad a=4/b^2,\qquad
     v_+=v_-=2/b .
\]
The three points are reduced with distinct critical values
$3\mu b/2$. For example, in the Jacobian algebra
$(\lambda a)^3=\lambda\mu^2$ and $\mu b=2\lambda a$, recovering
the two marked divisor classes. Theorem~\ref{th:lattice} identifies
the full rank-three lattice over $\C[\lambda^{\pm1},\mu^{\pm1},z]$.

We can also read off every moment. The index $k$ gives degree
$-2$ to $a$ and $1$ to $b$. Only $a^d b^{2d}$ can contribute to
the unit coefficient. Since $w^j$ has label $(0,j)$, its trace
is zero unless $j=0$. Thus
\[
 \eps(a^d b^{2d})=[w^0]\,w^{-d}(1+w)^{2d}=\binom{2d}{d},
 \qquad
 \eps((\lambda a+\mu b)^{3d})
       =\frac{(3d)!}{(d!)^3}(\lambda\mu^2)^d .
\]
All other positive moments vanish. Theorem~\ref{th:period} gives
the familiar plane formula
\[
   \int_\Gamma e^{T(\lambda a+\mu b)}\eta
       =\sum_{d\ge0}\frac{(\lambda\mu^2 T^3)^d}{(d!)^3},
   \qquad
   \left\langle\psi^{3d-2}\pt\right\rangle_{0,1,d[\mathrm{line}]}
       =\frac{1}{(d!)^3}\quad(d\ge1).
\]
For comparison, the constant term of
$(x+y+\lambda\mu^2/(xy))^{3d}$ on the two-dimensional torus is
the same multinomial coefficient times $(\lambda\mu^2)^d$.
Theorem~\ref{th:lattice} identifies the quantum connection with
the system of twisted forms on the double cover itself.

\section{The pentagon on a del Pezzo surface of degree five}
\label{sec:pentagon}

For this surface Jost \cite[Theorem~10.1]{Jost} compared connections
locally after a change of coordinates using a modified hypergeometric
system. Ducat \cite[p.~22]{Ducat} computed the ordinary pentagon
period. Fang, Wang and Zhou \cite{FWZ} studied Gamma asymptotics for
del Pezzo surfaces. Here the comparison holds over the full
five-dimensional weight torus and we compute the point descendant in every numerical class.

Let $M$ be the blowup of $\PP^2$ at four points in general position.
Write $H$ for the pullback of the line class, $E_j$ for the exceptional
curves and $L_{jk}$ for the strict transform of the line through the
$j$-th and $k$-th points.  We take the boundary in cyclic order
\[
 (D_1,D_2,D_3,D_4,D_5)=(E_1,L_{12},E_2,L_{23},L_{14}).
\]
The formula $[L_{jk}]=H-E_j-E_k$ gives
$[D]=3H-\sum_j E_j=-K_M$.  Each component has self-intersection $-1$.
Consecutive components meet transversely in one point, and the other
pairs are disjoint.  Thus $D$ is a maximal simple normal crossings
boundary with all nonempty intersections connected.  The surface is
del Pezzo of degree five \cite[Example~1.9]{GHK}.  It cannot be toric.
Indeed, the four exceptional curves and the six strict transforms
$L_{jk}$ would all be invariant under a torus action, since their
translates are numerically equivalent and distinct irreducible curves
have nonnegative intersection.  A smooth complete toric surface of
Picard rank five has only seven invariant prime divisors, by the toric
divisor sequence.

\subsection{The loop mirror}
We use the marked pentagon calculation of \cite[Example~9.1]{LFP}.
There $\nu$ identifies the numerical curve lattice with $\Z^5$,
the five boundary divisors span $H^2(M,\C)$, and the mirror is
smooth. In particular the weights retain every curve class.
We recall the coordinates needed to compute the trace.
The identification of the theta labels
\cite[Theorem~E(ii)--(iii)]{ILM}, \cite[Example~3.14 and Theorem~6.1]{GS2}
gives the presentation of \cite[Examples~3.7 and~6.12]{GHK}.
Put $x_i=\theta_i$ with subscripts modulo five.
\begin{equation}\label{eq:pentagon-relations}
 Y=\Spec\frac{\C[x_1,\ldots,x_5]}
 {(x_{i-1}x_{i+1}-1-x_i\mid i\in\Z/5\Z)}.
\end{equation}
Moreover $x_i^a x_{i+1}^c$ is the single theta function of contact
$a e_i+c e_{i+1}$ for $a,c\geq 0$.  In particular its trace vanishes
unless $a=c=0$.

On the open set $x_1x_2\ne 0$, write $x=x_1$ and $y=x_2$.  The
remaining three coordinates are
\[
 x_3=\frac{1+y}{x},\qquad x_4=\frac{1+x+y}{xy},\qquad
 x_5=\frac{1+x}{y}.
\]
This chart is a two-dimensional torus. The presentation exhibits
the closed immersion by primitive theta functions.

Thus Theorem~\ref{th:lattice} gives a comparison of rank
$b=1+5+1=7$ in all five divisor directions.  The bound in
Theorem~\ref{th:finite} becomes $N=7(14-1-2)=77$.

\subsection{The first weighted moments}
The trace can be calculated entirely by multiplication.  In any
monomial whose support is not contained in an edge, replace a
nonconsecutive pair $x_i x_{i+2}$ by $1+x_{i+1}$.
Each term has smaller total degree.  At the end only the scalar
terms survive the trace, by the adjacent monomial formula above.
For $W=\sum_i\lambda_i x_i$ this gives $\eps(W)=0$ and
\begin{align*}
 \frac{\eps(W^2)}{2!}&=\sum_i\lambda_i\lambda_{i+2},\\
 \frac{\eps(W^3)}{3!}&=\sum_i\lambda_i\lambda_{i+1}\lambda_{i+3},\\
 \frac{\eps(W^4)}{4!}
 &=\sum_i\left(
 \frac{\lambda_i^2\lambda_{i+2}^2}{4}
 +\lambda_i^2\lambda_{i+2}\lambda_{i+3}
 +\prod_{j\ne i}\lambda_j\right).
\end{align*}
Indeed, after reducing one nonconsecutive pair in degree three,
the remaining variable must be nonconsecutive to the middle vertex
of that pair.  This gives precisely the five triples in the second
line, each with trace one.  In degree four, two distinct variables
can contribute only with multiplicities $(2,2)$ at nonconsecutive
vertices, giving trace one.  For three distinct variables with
$x_i$ repeated, a neighbor of $i$ in the support gives trace zero
by the degree-two and degree-three calculations.  The other case is
\[
 x_i^2 x_{i+2}x_{i+3}=(1+x_{i+1})(1+x_{i-1}),
\]
of trace two.  Four distinct variables form a path of length three,
and the product reduces to $(1+x_{i+1})(1+x_{i+2})$ for a path
starting at $i$.  This has trace one.  The displayed coefficients
include the multinomial factors.

\topic{Recovering the equations}
Given the cyclic incidence of the boundary, the first three
weighted moments already recover \eqref{eq:pentagon-relations}.
Indeed the only minimal nonfaces are the pairs $\{i-1,i+1\}$.
By the filtration argument of Theorem~\ref{th:mirror-equations},
$x_{i-1}x_{i+1}$ belongs to the span of $1,x_1,\ldots,x_5$.
On this basis the matrix of $\eps(fg)$ is the direct sum of
$(1)$ and the adjacency matrix of the cycle joining nonconsecutive
vertices, by the second moment. The latter has determinant $2$,
since only the two oriented five-cycles contribute. By the second
and third moments, $x_{i-1}x_{i+1}$ pairs to $1$ with the unit
and to $1$ precisely with $x_{i-2}$ and $x_{i+2}$ among the
five coordinates, giving zero on the other three. These are
the pairings of $1+x_i$, determining the relation uniquely.

\topic{Numerical classes}
By Theorem~\ref{th:period} these computations distinguish the
individual numerical classes.  For instance, let
$F=2H-E_1-E_2-E_3-E_4$ be the class of the pencil of conics
through the four points.  Since $\nu(F)=(1,0,1,0,0)$, the terms
$\lambda_1\lambda_3$ and $\lambda_1^2\lambda_3^2/4$ give
\[
 \big\langle\pt\big\rangle_{0,1,F}=1,\qquad
 \big\langle\tau_2(\pt)\big\rangle_{0,1,2F}=\frac14.
\]
Setting every $\lambda_i=1$ gives the initial moments
$1,0,10,30,270$ and hence the unregularized period
\[
 1+5t^2+5t^3+\frac{45}{4}t^4+O(t^5),\qquad t=z^{-1}.
\]

\subsection{An integral and a formula in every degree}
Here we can exhibit the cycle. The forms
$d\log x_i\wedge d\log x_{i+1}$ agree on the five charts by
\eqref{eq:pentagon-relations}. Their common extension is a volume
form. Its ratio to $\eta$ is constant. Indeed a unit on the first
torus is a scalar times $x^a y^b$. The points of $Y$ with $x=0$
and $y=-1$, and with $y=0$ and $x=-1$, force $a=b=0$ by
invertibility. Such points are obtained, for example, on adjacent
charts using the exchange relations. Normalize $\eta$ to the
common form.

The Laurent constant term in $x,y$ equals $\eps$. To prove this,
test on monomials supported on an edge, which span by reduction.
For the pairs $(x_1,x_2)$, $(x_2,x_3)$ and $(x_5,x_1)$ this
follows immediately from their expressions. In the pair
$(x_3,x_4)$ every term involving $x_3$ has strictly negative
$x$-exponent. In a positive power of $x_4$ the only term of
$x$-exponent zero is a strictly negative power of $y$.
Interchanging $x$ and $y$ deals with $(x_4,x_5)$. Thus in this
normalization
\[
                \Gamma=(2\pi\mathrm i)^{-2}
                     [\,|x|=|y|=1\,]
\]
with the orientation given by the ordered arguments. The comparison
uses the trace on functions on the whole surface, even though this
representative lies in one chart.

\begin{corollary}\label{co:pentagon-descendants}
Let $\nu(\beta)=(m_1,\ldots,m_5)$ and $d=d(\beta)\ge2$.
If some $m_i<0$ the point descendant vanishes. Otherwise it is
\[
 \left\langle\tau_{d-2}(\pt)\right\rangle_{0,1,\beta}
 =
 \frac{[x^{m_3+m_4-m_1}y^{m_4+m_5-m_2}]
        (1+y)^{m_3}(1+x+y)^{m_4}(1+x)^{m_5}}
      {\prod_{i=1}^5 m_i!}.
\]
In particular, for every integer $k\ge1$,
\[
             \left\langle\tau_{2k-2}(\pt)\right\rangle_{0,1,kF}
                 =\frac{1}{(k!)^2}.
\]
\end{corollary}
\begin{proof}
By the lattice calculation $\nu$ is injective. Take the
$\lambda^m$ coefficient in Theorem~\ref{th:period}. For
$m_i\ge0$ it is the Laurent constant term of
$\prod_i x_i^{m_i}$ divided by $\prod_i m_i!$. Substitution
on the first chart gives the formula, with negative exponents
in coefficient extraction understood to give zero.
For the pencil use $(x_1x_3)^k=(1+x_2)^k$.
\end{proof}

For instance, putting $X_i=z\partial_{\lambda_i}$,
the five equations
$(X_{i-1}X_{i+1}-1-X_i)\Pi=0$ follow from
Corollary~\ref{co:equations}. There are also equations
from vector fields. The field given by
$\iota_\xi\eta=d x_1$ has zero divergence and on the first chart
equals $-xy\partial_y$. Applying it to the five coordinates gives
\[
        (0,-x_1x_2,-x_2,x_5,x_1x_5).
\]
Thus $(-\lambda_2 X_1X_2-\lambda_3 X_2+
\lambda_4 X_5+\lambda_5 X_1 X_5)\Pi=0$.
Its cyclic translates suffice together with the exchange equations,
since $d x_i$ generate $\Omega^1(Y)$.

\subsection{The known ordinary period}
At unit weights write $w=\sum_i x_i$. As in
\cite[p.~22]{Ducat}, this specialization gives the shifted
Ap\'ery period. Indeed
\[
 w+3=\frac{(1+x)(1+y)(1+x+y)}{xy}.
\]
Extracting $x^m$ first and then $y^m$ in the $m$-th power
of the numerator gives
\[
 \eps((w+3)^m)=\sum_{i=0}^m\binom mi^2\binom{2m-i}m
              =\sum_{k=0}^m\binom mk^2\binom{m+k}k .
\]
The unshifted moments recover the sequence in \cite{Ducat}.
In this example the ordinary and weighted inverse problems
are quite different. At unit weights each of the five cyclic
translates of $(-1,-1,0,-1,0)$ is critical with value $-3$.
For instance, on the first chart the numerator of $w+3$ has
two vanishing factors at $(-1,-1)$. Thus one cannot apply the
distinct-value test at this weight. The full family still
satisfies Theorem~\ref{cor:recon}.

\section{Integrality without a smooth anticanonical member}\label{sec:integral}
Retain a separate variable for each numerical class, with
multiplication given by addition of classes. Define
\[
 g(y)=\sum_{\beta\ne0}\frac{m_\beta}{d(\beta)}y^\beta,\qquad
 q^\beta=y^\beta e^{d(\beta)g(y)},\qquad F(q)=e^{g(y(q))}.
\]

These definitions make sense for any smooth projective Fano
variety. For a maximal boundary, the chamber calculation gives
the stronger arithmetic statement below.

\begin{theorem}[Integer coefficients of the coordinate changes]\label{th:integral}
If $M$ admits a maximal boundary $D$, then
\[
           e^{g(y)}=\prod_{\beta\ne0}(1-y^\beta)^{-P_\beta},
                      \qquad P_\beta\in\Z_{\ge0}.
\]
Both directions of the change of variables have integral
coefficients, as does $F$. The product is determined in each
finite degree by computing theta products sufficiently far
inside one chamber.
\end{theorem}

Proposition~\ref{prop:gauss} below proves integrality of the
exponents and of both coordinate changes for any smooth
projective Fano variety, even with integral homology classes
as labels. The additional conclusion from fusion is that
$P_\beta$ is nonnegative and counts primitive cyclic words
of class $\beta$ and total exponent zero.

The combinatorial step is the multivariate Witt identity
\cite[\S2]{Moree}. For a Laurent polynomial with nonnegative
integral coefficients one can group words of total exponent zero by their primitive
cyclic words. Repetition accounts for the denominators in the
logarithm of the product. We use this argument one finite
truncation at a time. Fusion supplies the required Laurent
polynomial to each order, even when we have no single Laurent
presentation valid to every order. Liu \cite{LiuPoly} studies recovery of a Fano polygon up to
mutation from singularity content and the periods of a family
of maximally mutable Laurent polynomials.

We work in the completion of the effective monoid algebra
by anticanonical degree. The key observation is that a finite part
of the trace can be computed in a Laurent polynomial with
nonnegative integral coefficients. The polynomial may depend on
the truncation. No global Laurent presentation is needed.

\begin{lemma}\label{lem:laurent}
Given $k>0$, there is a finite Laurent polynomial $P$ in $x_1,\ldots,x_n$
and $s$, with coefficients in the nonnegative integral monoid algebra
in $y^\beta$, such that
\[
 \operatorname{CT}_{x,s}P^m=\sum_{d(\beta)=m} m_\beta y^\beta
                       \qquad(1\le m\le k).
\]
\end{lemma}
\begin{proof}
Take the refinement $\pi$ and $A'$ of Section~\ref{sec:trace}.
Let $K=k\max_i w_{e_i}$, where the $e_i$ label the original
simple contacts. Work first in the group algebra $\C[\Lambda]$
of all integral numerical curve classes on $M$. On the auxiliary
monoid of the refinement use the substitution
\[
       q^\gamma\longmapsto y^{\pi_*\gamma}s^{A'\cdot\gamma}
                 \quad\bmod s^{K+1}.
\]
The monomial ideal of classes of $A'$-degree greater than $K$
has finite complement. Thus this is a base change of the chamber
maps in \cite[proofs of Lemma~7.3 and Theorem~8.2]{ILM}, with
only finitely many possible decorations at this order. We do
not assume that $\pi_*$ takes the auxiliary monoid into the
effective monoid of $M$.
Choose an integral direction $p$ in the interior of one full
dimensional chamber at this order.

We spell out the positivity argument. As in the proof of the
finite-order tangential coordinates in \cite[Section~7]{ILM}, for
any fixed finite list of offsets $v$, the lift with vector $Np+v$
in this maximal cone is exactly $x^{Np+v}$ to order $K$ for $N$
large. In fact the final exponent of a contributing broken line
differs from the input by a boundary intersection vector from a
fixed finite set, by \cite[Construction~3.16]{GS2}. Thus it lies
strictly inside this same chamber for large $N$. From an interior
endpoint the backward segment in that direction stays in the
chamber by convexity. Only the straight line occurs.

Multiply $\widehat\theta_{e_i}$ by $\widehat\theta_{Np}$. Every
output surviving the truncation has vector
$Np+v(e_i)-\nu'(\gamma)$ in the refined boundary lattice, by
balancing, where $v(e_i)$ denotes the vector of the input there.
All coordinates on our maximal cone are strictly positive for
$N$ large. No further ray can occur, and connected intersections
give just one label for each such vector. Use the preceding
straight-line calculation on every output and divide by $x^{Np}$.
The resulting coefficients of $\widehat\theta_{e_i}$ through
order $K$ come from the structure constants of the product on
the refinement. By \cite[Theorem~8.1]{ILM} these are nonnegative
integers supported on effective classes $\gamma$. Their
pushforwards are effective or zero. Thus the chamber expansions
we need already have coefficients in the asserted monoid algebra.

Take these finite expansions through order $K$, multiply the
$i$-th one by $s^{-w_{e_i}}$, and add to obtain $P$. In a product of
at most $k$ factors a discarded term cannot affect $s^0$. The chamber
residue and \eqref{eq:label} with every $\lambda_i=1$ prove the claim,
since the identities hold coefficientwise. For $n=1$ use the
polynomial $x+y^{[\PP^1]}x^{-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:integral}]
Regard the monomials of $P$ as letters, using distinct copies for
their multiplicities. A word is balanced if the total $(x,s)$
exponent is zero. A repetition is balanced exactly when its basic
word is balanced. Grouping words of length at most $k$ by their
primitive cyclic words thus gives
\[
 \exp\left(\sum_{m=1}^{k}\frac{\operatorname{CT}_{x,s}P^m}{m}T^m\right)
   =\prod_{\mathcal O}(1-T^{|\mathcal O|}y^{\beta(\mathcal O)})^{-1}
                    \pmod {T^{k+1}},
\]
where $\mathcal O$ ranges over primitive balanced cyclic words of
length at most $k$. Indeed a $j$-fold repetition of a word of least
period $l$ contributes $l/(jl)=1/j$ to the logarithm. By positivity
and Lemma~\ref{lem:laurent}, $d(\beta(\mathcal O))=|\mathcal O|$.
The multiplicities of the factors are uniquely recovered by degree
induction on the logarithm. They therefore stabilize independently
of the choices as $k$ increases. This proves
\[
 \exp g(y)=\prod_{\beta\ne0}(1-y^\beta)^{-P_\beta},
 \qquad P_\beta\in\Z_{\ge0},\qquad
 g(y)=\sum_{\beta\ne0}\frac{m_\beta}{d(\beta)}y^\beta.
\]
All integral powers of $\exp g$ are integral. The multiplicative
change $q^\beta=y^\beta\exp(d(\beta)g(y))$ is the identity on
associated graded rings, so its inverse is integral by degree
induction. In particular the inverse function $U=wF$ below has
integral coefficients after retaining the curve variables.
\end{proof}

\subsection{The first singularity and the conifold eigenvalue}
The reciprocal radius of the ordinary regularized period is
called the A-model conifold value. We first treat its relation
to the quantum product without assuming a boundary.
Galkin, Hu, Iritani, Ke, Li and Su \cite[Theorem~1.3]{GHIKLS}
proved that this value is an eigenvalue for a convenient
Laurent polynomial mirror with nonnegative coefficients.
Their Proposition~5.5 reduces the general case to eventual
nonnegativity and a nonzero conifold value. Johnston
\cite[Corollary~1.3]{Jo} obtained nonnegative integer
coefficients in the presence of a reduced anticanonical
divisor with log Calabi--Yau complement. For arbitrary Fano
manifolds we combine the free-curve criterion of \cite{BLdeform}
with the integrality argument in Section~\ref{ss:without-boundary}.
Liu \cite{LiuCon} also
announces the general eigenvalue statement. We have not verified
that preprint and the argument below is independent of it.

\begin{corollary}[The A-model conifold value]\label{cor:conifold}
Let $M$ be any smooth connected complex projective Fano variety
of positive dimension. Set $p_0=1$, $p_1=0$ and
\[
 p_m=m!\sum_{d(\beta)=m}
          \left\langle\psi^{m-2}\pt\right\rangle_{0,1,\beta}
                    \qquad(m\ge2).
\]
The radius $R$ of $\sum_m p_m t^m$ satisfies $0<R<\infty$,
and $R^{-1}$ is an eigenvalue of quantum multiplication by
$c_1(TM)$ at the unit character. This proves
\cite[Conjecture~1.4]{GHIKLS} in positive dimension.
\end{corollary}
\begin{proof}
For $m\ge2$ each summand of $p_m$, including the factor $m!$,
is a nonnegative integer by Theorem~\ref{th:free-coefficients}
below. It is positive precisely when its class contains a
free map. By Koll\'ar,
Miyaoka and Mori \cite[Theorem~0.1 and Proposition~1.1(2)]{KMM}
there is a nonconstant free map $f\colon\PP^1\to M$.
Let $d>0$ be its anticanonical degree. For any map
$h\colon\PP^1\to\PP^1$ of degree $k\ge2$, the bundle
$(f\circ h)^*T_M=h^*(f^*T_M)$ is globally generated.
Thus $p_{kd}\ge1$ for every $k\ge2$, so $R\le1$.
By \cite[Proposition~5.1]{GHIKLS} we have $R>0$. Since all
coefficients are nonnegative and $R^{-1}>0$, the continuation
argument of \cite[Proposition~5.5]{GHIKLS} gives the asserted
eigenvalue.
\end{proof}

For a maximal boundary there is a separate loop proof of the
growth and positivity inputs. With unit weights and trivial
character, \eqref{eq:label} and Lemma~\ref{le:formal-positive}
give $p_m=\operatorname{CT}W^m$ with nonnegative coefficients,
even for a singular mirror. A finite subset of the exponents
has zero in the interior of its convex hull. A rational convex
combination giving zero exists by rationality of the vertices.
Clearing denominators gives a nonempty product of terms of $W$
with exponent zero and coefficient $a>0$. If its length is $j$,
repetition gives $p_{kj}\ge a^k$. The compact torus integral of
Theorem~\ref{th:period} bounds $p_m$ above by
$C(\max_T|W|)^m$.
This proves $0<R<\infty$ directly and the same continuation
argument applies.

For a smooth mirror the additional conclusion of
Corollary~\ref{cor:positiveW} identifies the critical point
itself, for variable positive weights, by evaluating every
theta function there. Section~\ref{sec:jump} determines the
density governing the period variation. Neither argument
requires a global Laurent chart or a largest-modulus hypothesis.

Return to the maximal boundary with $\chi=1$ and $\lambda_i=1$.
The logarithmic correction $g_1(s)$ has the same radius as the
regularized period, by \eqref{eq:Pi} and the root test. Its
positive endpoint is singular by nonnegativity and Pringsheim's
theorem. When $Y$ is smooth the marked Jacobian comparison
\cite[Theorem~E]{LFP} identifies its reciprocal as a critical
value of $W$. This does not assert that exponentiation
preserves every singularity.

For the pentagon one can see the radius directly. More generally
suppose $p_m=\operatorname{CT}P^m$ for one positive real Laurent
polynomial whose exponents surround zero in their interior. Then
the reciprocal radius is $\min_{\mathbb R_{>0}^n}P$. Indeed at the
minimizer, normalizing the weighted monomials by this minimum gives
a finite centered step distribution with positive definite covariance.
The return probability at time $m$ is $p_m/(\min P)^m$. To see
its exponential rate without aperiodicity assumptions, integrate
the $m$-th power of the characteristic function over the argument
torus with Haar mass one. Modulus one occurs exactly where all
monomial phases agree, a finite group since the differences span.
On multiples of the order of this group each such point contributes
the same positive Gaussian leading term of order $m^{-n/2}$, by
Taylor expansion at zero and rescaling. Outside small neighborhoods
the integral is exponentially small. For other $m$ the absolute
bound is $O(m^{-n/2})$ by the same local estimate. This proves the
claim and convergence of $g_1$ at its positive endpoint. For the
unit pentagon the minimum is $5(1+\sqrt5)/2$ by
Section~\ref{sec:gamma-pentagon}. The logarithmic coordinate thus
has a finite correction and an unbounded logarithmic derivative at
that point.

\subsection{Point descendants without a boundary}\label{ss:without-boundary}
We give the coefficient arguments needed for
Corollary~\ref{cor:conifold}, the coordinate change in
Theorem~\ref{th:integral} and the existence of unequal contacts
in Theorem~\ref{th:ratios-main}. They use ordinary stable maps.
Throughout the rest of this section $M$ is a smooth connected
complex projective Fano variety of dimension $n>0$. No divisor
on $M$ is assumed. We can keep the labels in $H_2(M;\Z)$,
including torsion, and then sum over the lifts of a numerical class.
Write $d(\beta)=c_1(TM)\cdot\beta$ as before, and set
\[
 a_\beta=\langle\psi^{d-2}\pt\rangle_{0,1,\beta},\qquad
 m_\beta=d!\,a_\beta\qquad(d=d(\beta)\ge2).
\]
There are finitely many effective labels in each degree by
boundedness in a projective embedding. A map $f\colon\PP^1\to M$
is \emph{free} if $f^*T_M$ is generated by global sections.

\begin{theorem}\label{th:free-coefficients}
For $d(\beta)\ge2$, $m_\beta$ is a nonnegative integer.
It is positive precisely when $\beta$ is represented by a free
map. Both assertions hold also with numerical labels.
\end{theorem}

For irreducible free classes in the sense of Starr
\cite[Definition~1.8, Theorem~1.9]{Starr}, positivity follows
from ampleness of the cotangent line on the general evaluation fibre.
For Fano manifolds of pseudoindex at least two, the proof of
\cite[Proposition~3.1, \S3.4]{OpenAIMukai} contracts the components
away from the mark and bounds the point descendant from below
by studying the image in a weighted projective stack.
For the general free-curve criterion and the description by
weighted polynomial tuples we follow the work with J.~Liu
\cite{BLdeform}. Wu \cite[Theorem~1.3]{WuPoint}
proves nonnegativity in every class of degree at least two and
strict positivity for classes represented by simple free maps,
under weaker hypotheses on the target. In the Fano case
\cite[Lemmas~2.3--2.4, (2.3)]{WuPoint} gives nefness of $\psi$
on the evaluation fibre and the reduction to the closures of
the smooth-domain components in \eqref{eq:free-degree}.

We recall the construction to keep track of the stabilizers
that give integrality after regularization and the congruences
below. For the contraction on maps to projective space compare
\cite{MMstable}. The use of the general point to control boundary
contributions is related to \cite{Mandel,Jo}.

\begin{proof}
Fix $d=d(\beta)\ge2$ and a general point $x$. Every nonconstant rational map
of degree at most $d$ through $x$ is free. Indeed nonfreeness
is closed in each bounded space of maps, by semicontinuity of
$h^1(f^*T_M(-1))$. If a component of this locus swept out $M$,
generic smoothness on its reduction with a moving mark would
give a surjective evaluation differential. Its image lies in
the values of global sections of $f^*T_M$, since a change of
parameter also moves the mark. A negative summand precludes
surjectivity. Conversely evaluation is smooth at a free map,
so each component containing one reaches a general point.
We use here the usual deformation theory of stable maps
\cite{FPstable,Behrend}. No curve of degree one passes through
$x$, since the differential of a nonconstant free map gives
a nonzero map from $\mathcal O(2)$ to a sum of line bundles
of nonnegative degrees.

Let $\mathcal F_\beta$ be the fibre at $x$ of evaluation at the
unique mark $P$. Its refined virtual cycle has dimension $d-2$.
On the open of smooth domains it is the ordinary fundamental
cycle, since $H^1(f^*T_M(-P))=0$. Denote by $S_\beta$ the sum
of the reduced closures of the components of this open.
We show
\begin{equation}\label{eq:free-degree}
 a_\beta=\int_{S_\beta}\psi^{d-2},
 \qquad \psi=c_1(\mathcal L),\quad \mathcal L=T_P^*C ,
\end{equation}
with a strictly positive contribution from each component.

Embed by a very ample $-rK_M$, choose a homogeneous lift $X$
of $x$ with first coordinate one, and set $e=rd$. On the
component carrying $P$ choose a coordinate $s$ with $P=\infty$.
If its degree is $d_0$, represent its map by the coprime
polynomial tuple of degree $rd_0$ with leading vector $X$.
Multiply by $\prod_i(s-s_i)^{rd_i}$ for the trees of degrees
$d_i$ attached at $s_i$. In the resulting tuple
\[
                 Xs^e+\sum_{j=1}^e F_j s^{e-j}
\]
translate $s$ uniquely to make the first entry of $F_1$ zero.
The remaining entries have weights $j$ for $s\mapsto\lambda s$.
They cannot all vanish, since then the marked component would
be constant with at most one attachment.

Here are details of the morphism on the reduced stack, which
has the same Chow groups. The system $|\mathcal O(P)|$ contracts
the attached trees to give a family of marked projective lines.
Generation, base change and rank two of the direct image follow
by normalization on the trees. The contraction is an isomorphism
near the mark. Locally choose the coordinate $s$ and a basis
of linear forms $h$ with $h(X)=1$ whose hyperplanes contain no
image component of the given fibre, including contracted images.
This condition persists on a neighbourhood. Each pulled-back
hyperplane cuts a finite flat divisor there. The characteristic
polynomial of the contracted coordinate on its finite algebra
is the monic polynomial obtained by applying $h$ to the tuple
before translation. Indeed every zero on a tree contributes
its attachment coordinate with the corresponding multiplicity,
as follows by intersecting the component cycles with the
hyperplane. Inverting the chosen basis recovers the tuple
regularly. The formulas agree fibrewise, hence on reduced charts.
Since $d(1/(\lambda s))=\lambda^{-1}d(1/s)$ at the mark,
the centred coordinates define a map to the weighted projective
stack $\mathcal P$ with $\mathcal O(1)$ pulling back to
$\mathcal L$. We use rational stack degrees \cite{Kresch}.
In particular $\psi$ is nef. On smooth domains the tuple
recovers the map and its automorphisms, the scalings fixing the
tuple. Thus every closed integral substack meeting this open has
positive top $\psi$-degree, by ampleness on the coarse weighted
projective space of a sufficiently divisible power of $\mathcal O(1)$.

With $h\ge1$ attachments and $d_0>0$, the retained data have
dimension at most $d_0-2+h\le d-2$. Equality would require all
$d_i=1$. But each attachment then lies over the closed locus
swept out by degree-one curves, which misses $x$, giving only
finitely many positions on each fixed map. If $d_0=0$, each
tree has degree at least two since it meets $x$, and the positions
give at most $h-2<d-2$ parameters. The boundary image thus has
dimension less than $d-2$. By Chow localization the difference
between the refined cycle and $S_\beta$ is supported on that
boundary, so the projection formula proves \eqref{eq:free-degree}.
It also proves the positivity criterion.

We record the stabilizer estimate needed for denominators. In the
image of the entire fibre let $Z_l$ be the locus where all nonzero
coordinates have weights divisible by $l>1$. Then
\begin{equation}\label{eq:stab-dim}
                     \dim Z_l\le\lfloor d/l\rfloor-1 .
\end{equation}
Indeed the tuple satisfies $F(\zeta s)=\zeta^e F(s)$ for
$\zeta^l=1$. Its principal map factors through $s^l$, by taking
ratios of coordinates. Before dividing by scaling the lower map
has $d_0/l$ parameters with fixed value at infinity, by freeness
(or zero for the constant map). The nonzero attachments occur in
orbits of length $l$ with equal degrees, read from the common
factor. Each orbit costs at least $l$ in degree and adds one
parameter. There may also be a tree at zero, which adds none.
Subtract one for scaling, whose stabilizer is finite. If $l\mid d$,
equality requires no tree at zero and only degree-one attachments
elsewhere. As above those positions cannot vary freely. Thus
a component of dimension $d/l-1$ has general member a smooth
map $g(s^l)$, with $g$ of degree $d/l$ and $g(\infty)=x$.
Conversely any such lower map gives a centred tuple, without
centring $g$ first.

To compute a degree on a closed integral image of dimension
$d-2$, fix a prime $p$. In each positive dimension intersect
with a coordinate divisor of weight $w$ of least $p$-adic
valuation among coordinates not identically zero, and divide
by $w$. The divisor multiplicities are integral. At a point
divide by the stabilizer order, the gcd of the nonzero weights.
For $l=p^j$ a denominator divisible by $l$ occurs only on a
cycle in $Z_l$. Along each branch of intersections, dimensions
decrease by one, so at most $\lfloor d/l\rfloor$ steps can have
this property, including the point. Summing over $j$ bounds
the denominator valuation by $v_p(d!)$. The smooth-domain
components map generically with degree one and unchanged
stabilizer. Applying this calculation to \eqref{eq:free-degree}
proves integrality. Summing over lifts proves the numerical
version.
\end{proof}

\subsection{Congruences and the change of variables}
Let $P_0=1$, $P_1=0$ and
\[
   P_d=\sum_{d(\beta)=d}m_\beta X^\beta\quad(d\ge2)
     \quad\text{in }\Z[H_2(M;\Z)],\qquad
   [l]X^\beta=X^{l\beta}.
\]
Here $P_d$ is indexed by degree, whereas $P_\beta$ in
Theorem~\ref{th:integral} is an exponent in an Euler product.
The group ring keeps track of all lifts when multiplication by
$l$ has a kernel.

\begin{proposition}\label{prop:gauss}
For every prime $p$ and $d>0$ divisible by $p$,
\[
                  P_d\equiv [p]P_{d/p}\pmod {p^{v_p(d)}} .
\]
Consequently the Euler exponents in Theorem~\ref{th:integral}
are integers and the series $e^g$, $F$ and both coordinate
changes have integral coefficients for every $M$, even with
integral homology labels.
\end{proposition}
\begin{proof}
We use Hilbert series to compare a map and its covers.
For each component in \eqref{eq:free-degree} take the reduced
affine cone $R$ over its image in $\mathcal P$, in the centred
tuple coordinates. Write $H_R(t)$ for the Hilbert series with
their indicated weights. Define $A_1=0$ and
\[
 A_d(t)=\sum_{d(\beta)=d}X^\beta
          \sum_{R\text{ in class }\beta}
           H_R(t)\prod_{i=2}^d(1-t^i)\qquad(d\ge2).
\]
We claim $A_d(t)$ is a polynomial over the integral group ring and
\begin{equation}\label{eq:hilbert-root}
 A_d(1)=P_d,\qquad A_d(\zeta)=[l]P_{d/l}
 \quad\text{if $\zeta$ has order $l>1$ dividing $d$}.
\end{equation}

The cone has dimension $d-1$. The limit of
$(1-t)^{d-1}H_R(t)$ at one is the stack degree of its
projectivization for $\mathcal O(1)$. Indeed cutting by a
nonzero coordinate of weight $w$ multiplies the series by
$1-t^w$ and the degree by $w$. A homogeneous prime filtration
adds the contributions of the top components with their
multiplicities, since a graded shift does not change the limit.
In dimension one the cone is the closure of a scaling orbit.
Its coordinate ring is generated by the powers of a parameter
given by the nonzero weights. Their semigroup contains every
sufficiently large multiple of their gcd, giving the reciprocal
of that gcd as required. This proves the first equality.

For a root $\zeta$ of any order $l>1$, call an ambient coordinate
moving if $l$ does not divide its weight $w$. Take the Koszul
complex of all moving coordinates on $R$, with graded homology
modules $K_j$. Thus
\[
       H_R(t)\prod_{\rm moving}(1-t^w)
                  =\sum_j(-1)^j H_{K_j}(t).
\]
The modules on the right are annihilated by those coordinates.
They are supported on the fixed cone, of dimension at most
$a=\lfloor d/l\rfloor$ by \eqref{eq:stab-dim}, including its
vertex. Their series have poles of order at most $a$ at
$\zeta$ by separating the degrees modulo $l$ and applying
the dimension bound at one in the variable $t^l$. The moving factors
are units there. Exactly $a$ factors of the product defining
$A_d$ vanish. This proves regularity at every root of unity.
There are no other finite poles by the Hilbert series formula
for a weighted polynomial ring. The Taylor coefficients are
integral, proving polynomiality.

Now let $d=la$. Only fixed components of dimension $a$ contribute
to the value at $\zeta$. By \eqref{eq:stab-dim} their general
points are tuples for $g(s^l)$ with smooth source. The converse
in that calculation identifies these components, counted across
all $R$, with the centred cones $R'$ in degree $a$ with one
extra translation variable of weight one, all weights then
multiplied by $l$. Indeed substitution multiplies the indices
of the coefficients by $l$ and the inverse just deletes the
intermediate zero coefficients. Before substitution, translation
to the centre and its inverse are polynomial on the tuple
cones. A coprime tuple determines $g$ uniquely and thus also
its class $\delta$, even if several classes have the same
multiple $l\delta$. If $a=1$
there are no such maps. On the open of coprime tuples these
identifications work in families by the normalized polynomial
description. That open is smooth by freeness, so each fixed
component lies on a unique $R$. Diagonalizing local parameters
for the finite cyclic action in characteristic zero shows that
the fixed scheme is smooth there, hence generically reduced.

For clarity we compute the multiplicity in the Koszul formula.
At the generic point of such a fixed component $S$ the moving
coordinates generate its ideal. Indeed they cut out the fixed
scheme, since each is a scalar multiple of its difference
from its translate by $\zeta$ and all remaining coordinates
are invariant. Their differentials surject
onto the conormal space. The Koszul homology there is the exterior
algebra of the kernel of this surjection from the space of
generators, since locally a minimal set is a regular sequence
and column operations make the other generators zero.
One can choose the minimal set among weight vectors and average
the relations to preserve the characters.
Use the grading modulo $l$ on functions. The conormal weights
modulo $l$ are the residues of the integers $2,\ldots,d$ not
divisible by $l$, with repetitions. In fact split
$g^*T_M=\bigoplus\mathcal O(b_i)$, with $b_i\ge0$ and
$\sum b_i=a$. Before centring, variations fixing infinity on
the cover are sections vanishing there. In a frame pulled back
from $g$ the $i$th summand gives powers $0,\ldots,lb_i-1$
of the affine coordinate, hence $b_i$ regular representations.
Centring removes one coordinate of weight one. The nontrivial
characters give exactly the asserted conormal weights.

By a homogeneous prime filtration, the top contribution of
$K_j$ along $S$ is its generic dimension in each residue class
$b$ multiplied by $\zeta^b$ and by the leading term of $H_S$.
Indeed grading shifts give these factors, lower dimensional
terms disappear, and the function field of $S$ has trivial
character. The alternating sum therefore multiplies $H_S$ by
\[
   \frac{\prod_{\rm moving}(1-\zeta^w)}
        {\prod_{2\le i\le d,\ l\nmid i}(1-\zeta^i)},
\]
by the exterior algebra calculation. These factors cancel in
$A_d$. What remains, with $u=t^l$, is
\[
 \lim_{u\to1}\prod_{i=1}^a(1-u^i)\frac{H_{R'}(u)}{1-u},
\]
precisely the contribution of $R'$ to $P_a$. This proves
\eqref{eq:hilbert-root}.

If $p^s\Vert d$, the polynomial
$A_d(t)-[p]A_{d/p}(t^p)$ vanishes at primitive $p^j$th roots
for $1\le j\le s$, by \eqref{eq:hilbert-root}. Coefficient by
coefficient it is divisible over $\Z$ by
$(t^{p^s}-1)/(t-1)$. Evaluation at one gives the congruence.
It follows that
\[
          \frac1d\sum_{h\mid d}\mu(h)[h]P_{d/h}
\]
is integral. Indeed, for each $p\mid d$ the terms indexed by $h$
prime to $p$ and by $ph$ together are divisible by $p^{v_p(d)}$
in the numerator. Here $\mu$ is the M\"obius function.
Taking the formal logarithm of the Euler product and inverting
shows that this expression collects exactly its exponents in
degree $d$. The multiplicative change of variables and its
inverse are now integral by degree induction, and substitution
gives the result for $F$. Projection to numerical classes
commutes with $[h]$.
\end{proof}

\subsection{The ordinary period modulo primes}
We now need only the ordinary coefficients $p_d$ of
Corollary~\ref{cor:conifold}, obtained by setting the curve
monomials in $P_d$ equal to one. For integral Laurent polynomials
with the origin as the unique interior lattice point of the
Newton polytope, Samol and van Straten
\cite[Proposition~4.1]{Samol} proved the digit congruence below
for constant terms, and Mellit and Vlasenko
\cite[Theorem~1]{MVperiod} proved stronger congruences modulo
prime powers. Here we need no Laurent presentation.
We use the quantum connection to
pass from degrees divisible by a prime to all degrees.

\begin{lemma}\label{lem:period-digits}
For all sufficiently large primes $p$ depending only on $M$,
\[
        p_{ap+k}\equiv p_a p_k\pmod p
        \qquad(a\ge0,\ 0\le k<p).
\]
\end{lemma}
\begin{proof}
Specialize $z=1$ and $Z^\beta=T^{d(\beta)}$ in the row
$S$ of \eqref{e:row} and put $R_d=d![T^d]S$. Thus
$R_0(v)=(\pt,v)$, $R_d(1)=p_d$, and for $v$ the class of
an integral subvariety of codimension $b\ge1$,
\[
 R_d(v)=d!\sum_{d(\beta)=d}
            \langle\psi^{d-b-1}\pt,v\rangle_{0,2,\beta}
             \qquad(d>0),
\]
with negative powers interpreted as zero. For comparison, on
every smooth Fano fourfold the work with J.~Liu \cite{BLfour}
gives a nonzero primary invariant with two point insertions
and one further algebraic insertion. Here we need divisibility
with an arbitrary algebraic class in the second slot.
We first prove that for $p>n+1$ the number $R_d(v)$ is
$p$-integral and vanishes modulo $p$ if $p\mid d$. For $b=1$ the divisor equation gives
$\sum_\beta(v\cdot\beta)m_\beta$ in degree $d\ge2$.
When $p\mid d$, Proposition~\ref{prop:gauss} shows that every
surviving label modulo $p$ is a multiple of $p$.

Let $b\ge2$ and $K=d-b-1\ge0$. Fix the first value $x$ general
outside the subvariety representing $v$. The two images are
distinct, so forgetting the second mark preserves the first
cotangent line. Compose with the centred tuple map in
Theorem~\ref{th:free-coefficients}. The refined incidence cycle
has dimension $K$ and we integrate $c_1(\mathcal O(1))^K$ on
its pushforward. We explain why this pushforward can be
represented by cycles with $p$-integral coefficients.

In the tuple image remove $Z_p$ and the closure of the locus
where a tree off the marked component has degree at least $p$.
Both have dimension less than $K$. Indeed for $d\ge p$ the
bounds are $\lfloor d/p\rfloor-1$ and $d-p-1$, respectively,
by \eqref{eq:stab-dim} and the count of positions in the same
proof. For $d<p$ both are empty. Over the remainder there is
no automorphism of order $p$. Such an automorphism on the first
component would act faithfully on the marked cotangent and
fix the tuple. Otherwise take a first component of a tree on
which it acts nontrivially. A nonconstant map there factors
through the cyclic quotient. On a contracted component an
orbit of $p$ outgoing branches is needed by stability, and each
has positive degree since at most one further mark is available.
Both cases cost degree at least $p$. This reasoning also works
before forgetting the second mark, since the marked component
survives and a contracted component lost in stabilization has
no nontrivial automorphism fixing its special points.

For the cycle assertion, use the virtual cone construction
relative to the smooth stack of prestable curves
\cite[Proposition~5]{Behrend} and rational Chow groups
\cite{Kresch}, with pushforward as in
\cite[Theorem~B.17 and Proposition~B.18]{BSSpush}.
Here is a global presentation of the relative obstruction
theory. On the stack of two-pointed stable maps of a fixed
class let $\pi$ be the universal curve, $f$ the universal map
and $p_1,p_2$ the sections. Put $V=f^*T_M$ and
\[
 L=\omega_\pi(p_1+p_2)\otimes f^*\cO_M(3c).
\]
This line bundle has positive degree on every component by
stability and ampleness of $c$. For $k$ sufficiently large,
$\pi_*L^k$ is locally free and evaluation is surjective.
Dualizing evaluation and tensoring with $V\otimes L^k$ gives
an exact sequence of vector bundles
\[
 0\longrightarrow V\longrightarrow
 B=V\otimes L^k\otimes\pi^*(\pi_*L^k)^\vee
 \longrightarrow C\longrightarrow0 .
\]
On every fibre $H^1(B)=0$ by relative Serre vanishing and
base change, taking $k$ large enough also for $V\otimes L^k$.
Then $H^1(C)=0$ since the fibres are curves. Cohomology and
base change give a presentation of $R\pi_*V$ by the vector
bundles $[\pi_*B\to\pi_*C]$ in degrees zero and one.

On a Deligne--Mumford stack with all
stabilizers of order prime to $p$, a line bundle on an integral
cycle admits a nonzero rational section after taking a power
prime to $p$. Such a power kills its character on the generic
gerbe, so the bundle descends there to the function field.
Divisors then give $p$-integral multiplicities
after dividing by this power. Projective bundles introduce
no new stabilizers, and proper pushforward uses generic degrees
and ratios of stabilizer orders. Thus Segre and Chern classes
preserve $p$-integrality. Pull the relative intrinsic normal
cone in $[\pi_*C/\pi_*B]$ back to $\pi_*C$. Its cycle has
integral generic lengths. The zero-section formula by projective
completion now gives $p$-integrality of the virtual class on
the indicated open. The refined incidence pullback
along the diagonal of $M^2$, using the product with
$\{x\}\times v$ where $v$ denotes the chosen subvariety,
likewise uses specialization to a cone and a zero section.
One can first restrict the stable-map stack to the open with
stabilizers prime to $p$. Its complement is closed by finite
unramified inertia, taking the image of the nonidentity
elements killed by $p$. Let $I$ be the reduced closed image
of the incidence locus in the tuple stack and $U\subset I$
the open remaining after the two deletions above. The restriction
to stabilizers prime to $p$ retains the entire inverse image of
$U$, so the map to $U$ is still proper by base change. Push
the refined class forward there, working on the reduction,
and take the closures in $I$ of the cycles in a representative
with $p$-integral coefficients. The resulting cycle represents
the full pushforward
in $A_K(I)_{\Q}$ by localization, since
$A_K(I\setminus U)_{\Q}=0$ by the dimension bounds.

Apply the coordinate-divisor calculation following
\eqref{eq:stab-dim} to each resulting $K$-cycle in the closed
incidence image. It bounds the denominator valuation by
$v_p(d!)$. If $p\mid d$, the bound for $\dim Z_p$ on this
image drops by at least one. Indeed a component attaining
$d/p-1$ would generically consist of smooth maps $g(s^p)$.
The extra mark must be on that smooth source, since a contracted
tail carrying both marks is excluded. Meeting the chosen
subvariety costs at least $b-1$ parameters on $g$. Put $a=d/p$.
Before fixing the value at infinity the free maps have dimension
$n+a$, and evaluation at an additional variable point is smooth.
Incidence thus leaves at most $n+a+1-b$ parameters and the
general fibre at infinity has dimension at most $a+1-b$.
Leave $g$ uncentred and divide by scaling as in \eqref{eq:stab-dim}.
The bound is $a-b\le a-2$. Thus at most $d/p-1$ denominator
factors are divisible
by $p$, saving one power of $p$ as asserted.

Finally restrict to the rational span of algebraic cycle
classes, with a homogeneous basis of such classes containing
$1$. It is stable under quantum multiplication by $c$ because
the correspondences defining it are algebraic. Write $L$ for
cup product by $c$ and $M_j$ for the contribution of degree $j$
to quantum multiplication by $c$ at unit weights. Only
$j\le n+1$ occur by grading. Exclude primes in the denominators
of these finitely many matrices. By \eqref{e:scaled},
\[
 R_d(d\,\mathrm{id}-L)=
 \sum_{j=1}^{\min(d,n+1)} d(d-1)\cdots(d-j+1) R_{d-j}M_j .
\]
We have proved $R_{ap}\equiv p_{ap}R_0$ modulo $p$, and
$p_{ap}\equiv p_a$ by Proposition~\ref{prop:gauss}. For $d=ap+k$
with $0<k<p$ the prefactor vanishes modulo $p$ for $j>k$ and
otherwise agrees with the prefactor for $k$. Since
$k\,\mathrm{id}-L$ is invertible modulo $p$ by nilpotence,
induction gives $R_{ap+k}\equiv p_a R_k$. Evaluate at $1$.
\end{proof}

\subsection{Excluding an algebraic period}\label{ss:period-transcendence}
\begin{theorem}\label{th:ordinary-transcendence}
The ordinary regularized period $J(t)=\sum_{d\ge0}p_dt^d$
of a smooth connected complex projective Fano variety of
dimension at least two is transcendental over $\C(t)$.
\end{theorem}

\begin{proof}
\emph{The restriction from congruences.}
We give the argument to isolate the precise series to be excluded,
following the algebraicity criterion of Adamczewski, Bell and
Delaygue \cite[Proposition~5.2]{ABDperiod}.
If $J$ is algebraic, it satisfies a nonzero polynomial relation
over $\Z[t]$ of some degree $h$ in $J$. Indeed dependence of
finitely many series $t^iJ^j$ descends to $\Q$ by taking minors
of their integer coefficient columns. For all sufficiently large
primes, reduction preserves a nonzero relation and
Lemma~\ref{lem:period-digits} gives
\[
                \bar J^{\,1-p}=\sum_{k=0}^{p-1}\bar p_k t^k .
\]
The extension generated by $\bar J$ over $\mathbb F_p(t)$
is Galois, since all the $(p-1)$st roots of unity lie in the
base field. Its degree $e\le h$ divides $p-1$, and the group
acts by $e$th roots of unity. Thus $\bar J^{-e}$ is rational
and its $(p-1)/e$ power is a polynomial of degree at most $p-1$.
It is itself a polynomial of degree at most $e$.

For every $1\le i\le h$ for which $J^{-i}$ is not a polynomial
of degree at most $i$, choose one nonzero coefficient above
degree $i$ and exclude its prime divisors. Thus each $e$ just
obtained works already in characteristic zero. The least
positive exponent that works divides all the others. Indeed if $i>j$
both work then $J^{-(i-j)}$ is rational and its $j$th power
is $(J^{-j})^{i-j}$, so $i-j$ also works. This least exponent
divides $p-1$ for every sufficiently large prime and hence
divides two. Indeed take a positive integer congruent to $-1$
modulo the exponent and prime to all exceptional primes,
and factor it. Since $p_1=0$, we get
\begin{equation}\label{eq:forced-square}
 J(t)=(1-4Nt^2)^{-1/2},\qquad N=p_2/2 .
\end{equation}

\emph{The test in degree four.}
Put $a_d=p_d/d!$ for $d\ge2$, and sum the cycles $S_\beta$
of \eqref{eq:free-degree} in degree $d$ to obtain $S_d$.
At a very general $x$ the number $N=a_2$ counts pointed
degree-two maps with smooth source. They are free and
birational onto their images since no degree-one curve meets
$x$. They have trivial automorphisms. Evaluation on this
locus is smooth of relative dimension zero. It is finite
\'etale over a dense open since the boundary of its proper
closure has dimension less than $n$. Distinct pointed maps through $x$
have distinct images. Indeed the unmarked families have
dimension $n-1$ and a birational parametrization has only
finitely many multiple values, so their union misses $x$.

We show $4a_4\ge N^2$, strictly if $N\ge2$, whereas
\eqref{eq:forced-square} gives equality. Use the embedding by
$-rK_M$ and write $e=4r$. On the one-marked evaluation fibre
over $x$ for maps of degree $e$ to the ambient projective
space one has the divisor identity
\begin{equation}\label{eq:psi-incidence}
      e^2\psi=\pi_*u^*H^2+\sum_{j=1}^{e-1} j^2\Delta_j .
\end{equation}
Here $\pi,u$ are the projection and evaluation on the universal
curve, $H$ is the hyperplane class and $\Delta_j$ is the
boundary with degree $j$ away from the marked point.
To verify it, work first over curves with at most one node.
The omitted locus has codimension at least two in this smooth
stack, by convexity with fixed first value and independent
smoothing of the nodes. On the universal curve, writing $P$
for the section and $T_j$ for the unmarked side over $\Delta_j$,
\[
               u^*H=eP+\pi^*(e\psi)-\sum_j jT_j .
\]
Indeed the multidegrees and restrictions at $P$ agree, and a
line bundle of multidegree zero descends by base change on
genus-zero trees. Square and push forward, using
$\pi_*P^2=-\psi$, $P T_j=0$ and $\pi_*T_j^2=-\Delta_j$
by the local node equation. This proves \eqref{eq:psi-incidence}
in codimension one and hence on the entire fibre.

Pull back to the surfaces $S_4$ and intersect with $\psi$.
All terms on the right have nonnegative degree. The boundary
cuts effective divisors since each surface meets the smooth
open. The incidence term is obtained by meeting two general
hyperplanes on the pulled-back flat universal curve and pushing
forward, and $\psi$ is nef by the tuple construction.

For each of the $N$ pointed maps $g$ through $x$, move a
second point $z$ on its source. Attach a pointed degree-two
map through $g(z)$. For general $z$ there are $N$ choices
since the finite \'etale locus contains $x$. These maps
with two components are smoothable with fixed first value.
Indeed the pulled-back tangent twisted by minus the first
mark has vanishing $H^1$, by normalization and generation
on the second component. Thus the node cuts a simple divisor
on $S_4$ there. In the proper gluing space take the closures
of the finite cover of the $z$-line. Cutting the unique node
recovers the two sides, distinguished by the mark, so there
is no symmetry factor. The cotangent line comes from the
first factor and has degree one on the $z$-line. Indeed,
separating the sections in the trivial family by one blowup
gives the first section self-intersection $-1$.
The resulting curves contribute $N$ to $\psi\cdot\Delta_{2r}$
for each $g$. Hence $16r^2a_4\ge4r^2N^2$.

If $N\ge2$, choose the branch of the finite cover for which
the attached map tends to a different image through $x$ as
$z$ tends to the mark. Its images must vary, since a fixed
curve containing the moving $g(z)$ would be the image of $g$.
Thus the universal curve over some component of $S_4$ has
image of dimension at least two. By flatness its open over
smooth domains already reaches a dense open of this image.
A general linear section of codimension two meets that open.
Its inverse image on the universal threefold contains a curve
meeting the smooth-domain locus, with finite fibres over that
locus under $\pi$ since all maps pass through $x$ outside the
section. The projected curve has positive $\psi$-degree by
the tuple construction. The incidence term in
\eqref{eq:psi-incidence} therefore gives strict inequality.

\emph{At most one degree-two curve.}
If $N=1$, let $g$ be the unique map through $x$, with marked
preimage $y$. Its degree-$k$ covers already contribute
$\binom{2k}{k}$ to $p_{2k}$. Indeed compose one-marked stable
maps to $\PP^1$ of degree $k$ evaluating to $y$ with $g$.
The source stack is proper and irreducible of dimension
$2k-2$. Convexity allows one to smooth every tree with fixed
value, and pairs of polynomials parametrize the smooth open.
Composition preserves stability and the cotangent line.
The smooth-domain covers are free by pullback of global
generation. On this open factorization is
unique with the same stabilizer, by birationality of $g$.
Thus the image is a full component of $S_{2k}$. For the
target $\PP^1$ the centred tuple construction with the
degree-one embedding maps birationally onto the weighted
projective stack with weights $2,\ldots,k$ and $1,\ldots,k$,
since coprime pairs form a dense open. Its top cotangent
degree is $1/(k!)^2$, the reciprocal of the product of the
weights. Multiplication by $(2k)!$ gives the stated contribution.

These covers exhaust \eqref{eq:forced-square}. Every other
component would contribute positively by \eqref{eq:free-degree},
and the cover component is contained in the closed image of
the proper composition map. If $N=0$, the same formula excludes
all nonconstant smooth-domain maps through $x$. Both alternatives
contradict rational connectedness \cite[Theorem~0.1]{KMM},
which gives a rational curve through $x$ and a second general
point. In dimension at least two we may choose that point
outside any one given curve.
\end{proof}

\section{A local Euler integral}\label{sec:euler}
We compute the inverse change of variables without either boundary.
The computation also identifies the change appearing in the
exponential of an integral period with the flat coordinate of
the canonical bundle.

Let $(\sigma x)^\beta=(-1)^{d(\beta)}x^\beta$.
We write $x=\sigma y$ and $Q=\sigma q$.

\begin{theorem}[Point-fibre formula]\label{th:euler}
Let $\mathcal F_\delta$ be the fibre over a general point of $M$
of evaluation on the moduli space $\overline{\mathcal M}_{0,1}(M,\delta)$
of one-pointed genus-zero stable maps of class $\delta\ne0$.
Give it the refined virtual class. For the universal curve
$\varpi$, map $f$ and marking $p$, one has
\[
 H^0((f^*K_M)(p))=0,\qquad V_\delta=R^1\varpi_*((f^*K_M)(p))
\]
on this fibre, and $V_\delta$ is a vector bundle of rank
$d(\delta)-2$ whenever the fibre is nonempty.
Put $G(x)=e^{-g(\sigma x)}$. Then
\[
 \mathcal U(Q)=1+\sum_{\delta\ne0}Q^\delta
 \int_{[\mathcal F_\delta]^{\rm vir}}c_{\rm top}(V_\delta)
       =G(x)^{-1}=F(\sigma Q),\qquad
 Q^\delta=x^\delta G(x)^{-d(\delta)} .
\]
One may use individual integral homology classes or group them
by numerical class or anticanonical degree.
\end{theorem}

The
quantum Riemann--Roch theorem of Coates--Givental \cite{CG}
gives the change to the flat curve variables of $K_M$.
At $x^\beta=\chi(\beta)\lambda^{\nu(\beta)}(-t/U)^{d(\beta)}$
it gives exactly the coordinates in Theorem~\ref{th:ridge}
and $\mathcal U(Q)=U/w$. We also write $U(Q)$ for this point
series when there is no potential value in use.

\begin{proof}[Proof of Theorem~\ref{th:euler}]
Fix a nonzero class $\delta$ of anticanonical degree $a$. Write
$\mathcal F_\delta$ for the virtual evaluation fibre in the theorem.
No curve of degree one passes through a general point. In fact a
covering family of such maps would have generically surjective
evaluation differential, so that the pullback tangent bundle is
generated at a general point of the source. Its splitting summands
would all have nonnegative degree, with one of degree at least two
by the differential of the map. There are only finitely many
degree-one families, by boundedness for a fixed ample embedding.

Every nonconstant component has strictly negative canonical degree
in the pullback. Hence $f^*K_M$ has no section. The same holds after
twisting by $p$. Indeed sections vanish on every unmarked branch
meeting the marked component, since each such branch contains a
nonconstant component by stability and vanishing propagates across
constant components. If the marked component is nonconstant it has
degree at most zero after twisting, and in the equality case it
must meet another branch since the total degree is at least two.
On a marked constant component the degree after twisting is one,
but the section must vanish at two or more nodes. Riemann--Roch
and base change give the bundle and rank asserted in the theorem.

Put $G(x)=e^{-g(\sigma x)}$, where $(\sigma x)^\delta=(-1)^a x^\delta$,
and write $n_\delta=m_\delta/a!$. In this section take the equivariant
fibre parameter to be $\ell$. Use inverse Euler twisting by $K_M$.
We specify the conventions in the genus-zero formula of
Coates--Givental \cite[Theorem~2, Section~6 and the Serre-dual
formula at the end of Section~10]{CG}. Divide their $J$-functions
by $z$, and write $J_\delta(z)$ for the untwisted coefficient at
zero input, $J_0=1$. The hypergeometric series
\[
 I=\sum_{\delta}x^\delta J_\delta(z)
                  \prod_{l=0}^{a-1}(\ell-c-lz)
\]
is on the inverse Euler cone in this normalization. Here $-K_M$ is
positive, its dual is concave on nonzero genus-zero maps, and the
equivariant parameter on the positive bundle in the cited Serre-dual
formula is $-\ell$. For $a>0$ the $H^{2j}$-component of $J_\delta$
is of order $z^{-a-j}$ by dimension, with unit term
$z^{-a} n_\delta$ for $a\ge2$ and zero unit term in degree one.
For $a=1$ the product is independent of $z$ and $J_\delta$ starts
in order $z^{-2}$. For $a\ge2$ the leading term of the product is
$(-1)^{a-1}(a-1)!(\ell-c)z^{a-1}$. Consequently
\[
                 I=1+z^{-1}(\ell-c)\log G(x)+O(z^{-2}).
\]
The cone slice characterization of $J$ gives the twisted $J$-function
at input $(\ell-c)\log G(x)$. By the string and divisor equations,
\begin{equation}\label{eq:QRR}
 I=\exp\big((\ell-c)\log G(x)/z\big)J^{\rm tw}(Q,z),
 \qquad Q^\delta=x^\delta G(x)^{-a},
\end{equation}
where the last function has zero input.

In positive degrees the twisted coefficient at the chosen point $y_0$ is
\[
 \int_{[\mathcal F_\delta]^{\rm vir}}
       \frac{\ell\,e_\ell(R^1\varpi_*f^*K_M)}{z(z-\psi)} .
\]
The inverse twisted pairing contributes $e_\ell(K_M)|_{y_0}=\ell$.
The quotient in the twist sequence is $(K_M)_{y_0}\otimes T_p$,
where $c_1(T_p)=-\psi$. The proved vanishing gives an injection
of this line into $R^1\varpi_*f^*K_M$ with quotient $V_\delta$.
The numerator is therefore $\ell(\ell-\psi)e_\ell(V_\delta)$.
We may set $\ell=z$ after integration. In each class all expressions
are finite by dimension and the exponential uses only finitely many
terms. Since $\mathcal F_\delta$ has virtual dimension $a-2$,
this gives exactly its top Chern integral. On the left of
\eqref{eq:QRR} the restriction at $y_0$ becomes one, since $l=1$
kills each term with $a\ge2$ and degree one has no unit term.
Thus $1=G(x)\mathcal U(Q)$ as claimed. The proof can retain
homology classes throughout since all splittings respect addition.
\end{proof}

\section{Two contacts with a smooth anticanonical divisor}\label{sec:open}

We now change the boundary on the Fano variety $M$. Let $n\ge2$
and let $E\in|-K_M|$ be smooth. By connectedness and adjunction
$E$ is connected and $K_E$ is trivial. In this section $D$ is only
needed to calculate the absolute periods by formal loops. The
geometric argument for $E$ works even if no such $D$ is given.

\subsection{The point lies on the divisor}
For $a,b>0$ and $d(\beta)=a+b$ let
\[
 N_{a,b,\beta}=
 \left\langle [\mathrm{pt}_E]_a,[1]_b\right\rangle^{(M,E)}_{0,2,\beta}.
\]
Thus the contact of order $a$ carries the point condition. This
is the convention of \cite{You}, with indices reversed from
\cite[Definition~8.1]{Jo}. Let $h_{a,b,\beta}$ count maps
$f\colon\mathbb P^1\to M$ of class $\beta$, birational onto their
images, with
\[
 f^*E=a[0]+b[\infty],\qquad f(0)=x,
\]
for general $x\in E$, up to scaling the source. Both points are
ordered, even when $a=b$. We use the numerical classes of Section~\ref{sec:introduction}.
In sums over $k\mid (a,b,\beta)$ we require $k\mid a$, $k\mid b$
and $\beta=k\gamma$ with $\gamma$ an effective integral numerical class.
The evaluation fibre
$\mathcal F_\beta$ of one-pointed genus-zero stable maps through
a general point of $M$ carries the bundle
$V_\beta=R^1\varpi_*((f^*K_M)(p))$, where $\varpi,f,p$ denote
the universal curve, map and mark. Its Euler integral computes
the inverse coordinate even in the absence of both boundaries
(Theorem~\ref{th:euler}).

\begin{theorem}[Two contacts]\label{th:two-contact}
For $n\ge2$ and smooth $E$ the counts are finite and satisfy
\[
 N_{a,b,\beta}=\sum_{k\mid(a,b,\beta)}
                      \frac{h_{a/k,b/k,\beta/k}}k,\qquad
 a^2 h_{a,b,\beta}=b^2 h_{b,a,\beta}.
\]
Here $\beta/k$ must be an effective integral class. For $d=d(\beta)\ge2$
one has
\[
 (-1)^d\int_{[\mathcal F_\beta]^{\rm vir}} c_{\rm top}(V_\beta)
      =[q^\beta]F(q)=(d-1)h_{d-1,1,\beta}.
\]
All $h_{a,b,\beta}$ can be read off from $F$ by the product in
Theorem~\ref{th:openfaber}.
\end{theorem}

For positive output order, Y.~Wang \cite[Theorem~1.1]{Wa}
expressed the enumerative theta product in terms of two-contact
invariants. In that formula take the input orders $a+b,b$
and output order $b$. The term with factor $b-b$ drops out,
and the remaining term is $aN_{a,b,\beta}$ since Wang fixes
the image of the second mark. See also Gr\"afnitz \cite{Gra},
Gr\"afnitz--Ruddat--Zaslow \cite{GRZ} and You \cite{You}.
Johnston \cite[Theorem~8.2 and Proposition~8.4]{Jo} recalls
the product and gives the Laurent constant term rule for the
unit coefficient. The loop calculation identifies the branches
responsible for each summand. For a $k$-fold cover, $a/k$
sheets join into $\gcd(a/k,b)$ branches. In the inverse
coordinate the full multiplicity of each birational curve
is the ramification index of a single branch.

The term \emph{open} comes from counting holomorphic disks with
boundary on a Lagrangian submanifold. Gr\"afnitz--Ruddat--Zaslow
\cite[Theorem~1.3]{GRZ} identify the proper potential with the
open mirror map for toric Fano surfaces. See also \cite{GRZZ}
for the quantum refinement and You \cite[Theorem~1.10]{You}
for the higher-dimensional toric result. With the sign convention
above we recover their genus-zero coordinate in the toric setting.
For a general $M$ our interpretation uses rational curves with
prescribed contacts and requires no disk counts.

\begin{theorem}[Curves and covers]\label{th:opencount}
The counts $h_{a,b,\beta}$ are finite. In the moduli space of
basic stable logarithmic maps defining $N_{a,b,\beta}$, every
map over a general point of $E$ under evaluation at the first
mark has smooth source and trivial pullback of $T_M(-\log E)$.
One has
\begin{equation}\label{eq:opencover}
 N_{a,b,\beta}=\sum_{k\mid(a,b,\beta)}
             \frac1k h_{a/k,b/k,\beta/k}.
\end{equation}
On every irreducible component of the moduli of these ordered
birational maps modulo source scaling dominant over the first endpoint, the two evaluation maps $e_0,e_\infty$ are
dominant and generically finite. For a volume form $\omega_E$ on $E$,
\begin{equation}\label{eq:openres}
 a e_0^*\omega_E+b e_\infty^*\omega_E=0,\qquad
 a^2\deg(e_0)=b^2\deg(e_\infty).
\end{equation}
In particular
\[
 a^2 h_{a,b,\beta}=b^2 h_{b,a,\beta},
 \qquad \left(\frac{b}{\gcd(a,b)}\right)^2\ \bigm|\ h_{a,b,\beta}.
\]
\end{theorem}

\begin{proof}
We work with the divisorial log structure on $(M,E)$. The comparison
of virtual classes for smooth pairs \cite{AMW} identifies the
resulting invariant with the relative invariant. We may take
$x$ geometric generic. All assertions
about a general point for fixed numerical data then follow by
constructibility and finite type. We first make two observations
about maps with smooth source.

\emph{One or two contacts.}
Suppose an irreducible family of maps not contained in $E$ has
inverse image of $E$ supported at one or two prescribed points,
with fixed multiplicities, and evaluation at the first point
dominates $E$. We may fix the points on the source by a change
of coordinates. Take the reduced parameter space and work at a
general smooth point of it. By generic smoothness we can choose
$n-1$ parameter derivatives which project to a basis of the
tangent space of $E$ at the first image. These derivatives are
sections of
\[
                  V=f^*T_M(-\log E).
\]
Indeed the pullback of a local equation at a contact of order $c$
has the form $s^c u$ with $s$ a fixed source coordinate and $u$ a
unit. Differentiation in a parameter preserves the factor $s^c$.
The logarithmic differential of $s\partial_s$ on the source
projects to zero in $T_E$ and has nonzero normal logarithmic
coordinate $c$ at $0$. Here the contacts are at $0$ and possibly
$\infty$, so $s\partial_s$ is a global logarithmic vector field.
These $n$ sections frame $V$ at $0$. Since $\det V$ is trivial,
they frame it everywhere.

In the one-contact case the logarithmic differential gives a
nonzero map $\mathcal O(1)=T_{\mathbb P^1}(-[0])\to V$, which
is impossible. In the two-contact case the image of
$s\partial_s$ at infinity again spans the logarithmic normal
line. Hence the parameter derivatives there project to a basis
of $T_E$ as well. In particular the other endpoint is generic,
even if we began with a subfamily specified by additional conditions.
These arguments apply to the family of maps induced on a component
of a fixed combinatorial type by forgetting the remaining components.
One may first pass to a cover labeling the components and trivializing
the source at the generic point.

\emph{Exclusion of trees.}
The dual graph is a tree, with two marked legs. Use a tropicalization
over an interior point of the cone of the basic monoid, so all finite
edge lengths are positive. A vertex $v$ has height zero precisely
when its component is not contained in $E$. Its outgoing slopes,
including the positive contact orders of the legs, sum to
$E\cdot\beta_v$, by the balancing formula
\cite[Proposition~1.15]{GSlog}. At height zero the positive slopes
record all inverse images of $E$ on that component.
For a branch cut off by an edge and containing no marked leg, summing
the balancing formula over the branch shows that the slope
\emph{into} it is the negative of its total $E$-degree. This is
strictly negative by ampleness, since a tree of contracted components
with only one attaching flag and no legs violates stability.
Thus such a branch cannot start at height zero.

No rational curve in $E$ passes through a geometric generic point
of $E$. Indeed a covering family would give a generically finite
dominant map from a ruled variety by cutting the parameter space
to dimension $\dim E-1$. The nonzero volume form of $E$ would
pull back to a nonzero top form on a smooth projective model of
this ruled variety, which is impossible. Consequently every
positive-height component through a generic point of $E$ is constant.
A branch without marked legs starting at such a component is
impossible too. Follow edges in the branch until the first
height-zero vertex. All intervening components are constant at
that same point, and such a vertex must occur by stability.
It has no further edges, by the preceding slope argument. This
would give a one-contact map at a generic point.

The vertex carrying the first leg must therefore be at height zero.
Otherwise it is constant and stability requires a branch without
legs. At height zero it can have at most one edge, necessarily
leading to the second leg. If there is such an edge, its slope
is nonnegative since all heights are nonnegative. A zero slope
would leave the first component with only the first contact,
already excluded. Hence the slope is positive. The second contact has
generic image by the two-contact argument. Its neighbor at
positive height is constant there and stability again requires
a branch without legs. We conclude that the source is irreducible.
The genus-zero tree has no self-nodes, so the source is smooth.

\emph{Virtual multiplicities.}
Here the basic log structure on the base is trivial and the log
enhancement is unique, given by pulling back the boundary
equation with its prescribed vanishing orders. With the source
and the two points fixed, the deformation and obstruction spaces
are $H^0(V)$ and $H^1(V)$, respectively
\cite[Section~5]{GSlog}. The latter vanishes. The former maps
onto $T_x E$ with kernel the infinitesimal scalings of the source.
The two-pointed source has no moduli. Thus after imposing the
point the virtual fiber is a reduced zero-dimensional stack with
the ordinary multiplicities. Properness gives finiteness.

Factor a map through the normalization of its image. The normalization
is rational, and its inverse image of $E$ cannot consist of one point,
by the one-contact argument applied to the normalization map.
Thus the covering has a single preimage over each of two points.
In coordinates it is $s\mapsto s^k$ up to scaling, with automorphism
group $\mu_k$. Conversely each such power of a birational map occurs.
The stack degree gives \eqref{eq:opencover}.

\emph{The two degrees.}
Choose a logarithmic volume form for $(M,E)$ with residue
$\omega_E$. On a dense open of the parameter space of a birational
family the universal source is a projective line bundle with
two sections. One can also work on a generically finite cover
trivializing it. Pull back the volume form by the universal map.
In relative dimension one the residues on the two sections sum
to zero, as is seen by contracting with lifts of a basis of
parameter derivations and taking residues on the generic projective
line. They are $a e_0^*\omega_E$ and $b e_\infty^*\omega_E$.
This proves the form identity, which descends from any such cover.
Integrating its product with its conjugate on a smooth projective
model resolving both evaluations gives the degree identity.
Summing and interchanging the two ordered points proves the last
assertions.
\end{proof}

The last argument relates these families to the self-$K$-isocorrespondences
of Voisin \cite{Vo}, see also Dedieu \cite{De}.
Both projections of the image in $E\times E$ have the same
ramification divisor on a common resolution, by the form
identity. Here the relative invariants give the degrees, with
the covering factors in \eqref{eq:opencover} removed. In summing
projection degrees, each image is weighted by the generic degree of
the family over it.

\subsection{Fusion on the complement of the smooth member}
\label{sec:smoothfusion}
Here we compute fusion directly on $M\setminus E$. We use the
volume form with polar divisor $E$ and write $\vartheta_j$ for the
fundamental class of contact $j$ in its degree-zero loop cohomology,
with $\vartheta_0=1$. The contact basis and specialization rule of
\cite[Theorem~1.6, Sections~11 and~15]{LM} apply to this polarized
log Calabi--Yau pair. Its boundary has only one component. We will
not need the maximal-boundary comparison theorem.

\begin{theorem}[The open mirror coordinate by fusion]\label{th:fusionintro}
Fusion admits an associative lift recording curve classes. For
$a,b>0$ and $d(\beta)=a+b$ one has
\[
 [q^\beta\vartheta_b](\vartheta_{a+b}\vartheta_b)=aN_{a,b,\beta},
 \qquad
 [q^\beta]F(q)=[q^\beta\vartheta_1](\vartheta_{d(\beta)}\vartheta_1).
\]
For the second coefficient each birational curve gives a single
branch after normalization of the collision, of ramification
index $d(\beta)-1$. The lifted algebra is polynomial in
$U=\vartheta_1$. At infinity the unique coordinate with
$w/U\to1$ for which the unit coefficient is Laurent constant
term in $w$ is given by
\[
 w=U\exp\left(-\sum_{\beta\ne0}
            \frac{m_\beta q^\beta}{d(\beta)U^{d(\beta)}}\right),
 \qquad
 U=wF(w^{-1}\cdot q),\qquad
 (w^{-1}\cdot q)^\beta=w^{-d(\beta)}q^\beta .
\]
\end{theorem}

Work over the monoid ring of effective numerical classes, writing
$[q^\beta]$ for coefficient extraction. Set $L_0=1$ and
\begin{equation}\label{eq:smoothL}
 L_b(w)=w^b+\sum_{a>0}\sum_{d(\beta)=a+b}
               aN_{a,b,\beta}q^\beta w^{-a}\qquad (b>0).
\end{equation}
These series are completed in anticanonical degree. For positive
orders $\mathbf p=(p_1,\ldots,p_j)$ and $r\ge0$ set
\[
             c^r_{\mathbf p}=[w^r]\prod_i L_{p_i}(w).
\]
Each is a polynomial since its terms have degree $\sum p_i-r$.
The following gives a geometric computation of every coefficient
before summing the curve labels.

\begin{theorem}\label{th:smoothfusion}
Collide the inputs at $z=s c_i$ with distinct general constants
$c_i$. At a generic output of contact $r$, the specialization
multiplicity with exceptional curve class $\beta$ is
$[q^\beta]c^r_{\mathbf p}$. In particular the rule
\begin{equation}\label{eq:smoothprod}
 \vartheta_p\vartheta_b=\sum_{r\ge0}c^r_{p,b}\vartheta_r,\qquad
 \vartheta_j\longmapsto L_j(w)
\end{equation}
defines an associative lift of binary fusion and an injective
algebra homomorphism to the completed Laurent algebra. It recovers
ordinary fusion on setting all curve monomials equal to one in the
structure constants. For $a,b>0$ and $d(\beta)=a+b$,
\begin{equation}\label{eq:smoothbinary}
 [q^\beta\vartheta_b](\vartheta_{a+b}\vartheta_b)
                    =aN_{a,b,\beta}.
\end{equation}
More precisely, for each $k$-fold cover in the two-contact
count on the right, put $m'=a/k$. This cover gives
$\gcd(m',b)$ geometric normalized collision branches, each
of ramification index $m'/\gcd(m',b)$ over the collision
parameter. In particular, for $b=1$ there is exactly one
branch for each birational curve and it has index $a$.
Finally, for $d=d(\beta)\ge2$,
\begin{equation}\label{eq:smoothmoment}
              m_\beta=[q^\beta w^0]L_1(w)^d .
\end{equation}
\end{theorem}

Thus the factor $a$ in the open expansion counts choices of a
leading normal coefficient in an actual collision. We prove these
statements below. The last identity also follows from results of
Johnston \cite{Jo}. Our argument for the smooth member uses
ordinary stable maps, the two-contact analysis above and the
specialization of formal loops.

\subsection{Maps with prescribed source and the point descendant}
For distinct fixed $c_i\in\A^1$ and a general $y\in M\setminus E$,
count maps on a fixed projective line with
\[
        f(\infty)=y,\qquad f^*E=\sum_i p_i[c_i].
\]
Use no quotient by reparametrization. Write $A_{\mathbf p}$ for
the sum of their monomials $q^\beta$ and $A_\varnothing=1$.
These schemes are finite and reduced at a general $y$. In fact
on a reduced family dominating $M$ the derivatives in the parameters
span the logarithmic tangent pullback at infinity, by generic
smoothness. They are logarithmic sections by the fixed contact
orders. The determinant is trivial, so they give a frame on the
whole line. In particular evaluation at any unmarked point is
dominant, and at each marked point is dominant onto $E$. With
the source fixed, deformations preserving the divisor of $E$
are governed by $f^*T_M(-\log E)$, by the same local equation
calculation as in Theorem~\ref{th:opencount}. The evaluation
differential at infinity is invertible and the obstruction group
vanishes. The map scheme is of finite type by the degree bound,
giving the assertion, with the same conclusion for general
configurations over their function field. No one-contact map
passes through a general interior point, since the source
logarithmic tangent line of degree one cannot map nontrivially
to a trivial bundle.

\begin{lemma}\label{lem:pointdet}
For $d=d(\beta)\ge2$, the coefficient of $q^\beta$ in
$A_{1,\ldots,1}$ for $d$ general positions is $m_\beta$.
\end{lemma}
\begin{proof}
On the ordinary stable-map evaluation fibre at a general $y$ with
one marking $p$, contract the universal source to the projective
line bundle given by $|\mathcal O(p)|$, retaining the component
of $p$ on each fibre. This system is generated and its sections
commute with base change by normalization of a genus-zero tree.
On this line there is a canonical divisor of degree $d$, obtained
on each fibre by adding to the zeros of $f^*E$ on the retained
component every attaching point with multiplicity the total
anticanonical degree of the corresponding branch. The retained
component is never contained in $E$.

Here is a construction in families, including maps with components
in $E$. Write $\mathcal L=f^*\mathcal O(E)$ and $\pi$ for the
universal curve. For a linear form $\ell$ on the contracted line
vanishing at a variable point, take the determinant of
\[
  \pi_*\mathcal L(-p)\oplus\mathcal O\longrightarrow\pi_*\mathcal L,
           \qquad (h,c)\longmapsto\ell h+c f^*s_E ,
\]
where $s_E$ cuts out $E$. Both pushforwards are locally free of
ranks $d,d+1$ and commute with base change. This follows by
normalization, since all component degrees of $\mathcal L$ are
nonnegative and we subtract only the marking. On either space
the kernel of restriction to the retained component is the sum
of the branch sections vanishing at their attaching points.
Multiplication there contributes the value of $\ell$ at each
such point to the power of the branch degree. On the retained
component the determinant vanishes on the divisor of its section
$f^*s_E$, with multiplicities, by polynomial division by $\ell$.
This proves the formula, and the determinant is nonzero at $p$.

Choose an affine coordinate with $p=\infty$, make the determinant
monic and subtract the mean of its roots from each root. The
centred coefficients of weights $2,\ldots,d$ are sections of the
corresponding powers of the cotangent line at $p$. Indeed, under
$z\mapsto az+b$ the coefficients acquire factors $a^j$ while the
cotangent frame at infinity acquires $a^{-1}$. They never vanish
simultaneously. If the retained component is nonconstant this
would be a one-contact map through $y$. If it is constant, stability
requires at least two branches of positive degree at distinct
points. We thus have a morphism to the weighted projective stack
$\mathbb P(2,\ldots,d)$ pulling back $\mathcal O(1)$ to the
cotangent line.

Over the geometric generic divisor with distinct roots no branch
can occur. A branch would have degree one, attached at a point whose
image is outside $E$. With the root positions fixed on the source,
the retained map takes that point to a general point of $M$ by
the frame argument, also true for a constant retained map. A
degree-one curve cannot pass through it by Section~\ref{sec:euler}.
Here the divisor and $y$ may be chosen independently generic.
The fibre over the specified configuration therefore consists of
the fixed-source maps above. Indeed fixing a point of the stack
includes an identification of the centred coordinate up to the
specified frame, fixing the scale, and centring fixes translation.
This description also applies for $d=2$, when the stack is
$B\mu_2$.

At each such map $f^*T_M(-\log E)$ is trivial. The tangent
sequence for simple contacts, twisted by $-p$, has quotient
one normal line at each root and kernel $\mathcal O(-1)^n$.
Thus the ordinary point fibre is unobstructed there and the
roots move independently before dividing by affine changes of
source. Its refined virtual class has ordinary multiplicity one.
The pushforward of the virtual class of dimension $d-2$ is
therefore the fixed-source count times the stack's fundamental
class. The degree of $c_1(\mathcal O(1))^{d-2}$ on that stack is
$1/d!$, as follows from the map from $\mathbb P^{d-2}$ raising
the coordinates to powers $2,\ldots,d$, of stack degree $d!$.
The projection formula proves the lemma.
\end{proof}

\subsection{The exceptional tree and its normalized maps}
We give the common local calculation for degenerating a point and
colliding marked sections. Work over an algebraically closed field
$K$ of characteristic zero containing the geometric generic data.
Use a trait with parameter $\tau$. On a regular surface model
obtained by point blowups resolve the map and separate all marked
sections, including the exterior component in a collision. The
horizontal part of the pullback of $E$ consists precisely of the
prescribed marked sections with their multiplicities. Resolutions
can be made after any prescribed initial sequence of blowups, as
in \cite[Sections~3 and~5]{ILM}. We describe the calculation to
keep track of ramification.

On a component $V$ of multiplicity $m_V$ in $\operatorname{div}(\tau)$
put $g_V=\operatorname{ord}_V(f^*E)$ and $h_V=g_V/m_V$. Give an edge $V V'$
length $1/(m_Vm_{V'})$. At a vertex the sum of outgoing slopes
of $h$, including marked orders, is $m_V E\cdot f_*[V]$. Indeed,
intersect $f^*E$ and $\operatorname{div}(\tau)$ with $V$ and
eliminate its self-intersection. We use this only at proper
components. By a subtree we mean a branch cut off by one edge
and consisting of proper components, away from the exterior in
a collision. The slope towards it is the sum of its marked
orders minus its multiplicity-weighted degree.
Blowing up a node subdivides an edge with the same total length.
Blowing up a section at its smooth intersection with a component
extends that path by one. These rules also apply to a resolution
refining a previously chosen model.

We must distinguish the slope from the contact order on the
reduced component. If $h_V=0$ and $U$ meets $V$ at a node,
the slope from $V$ towards $U$ is
\[
       m_Vm_U(h_U-h_V)=m_Vg_U .
\]
The order of $(f|_V)^*E$ at that node is $g_U$, by restriction
of a local equation. A marked section meets a component of
multiplicity one at a smooth point of the fibre, since its
intersection with $\operatorname{div}(\tau)$ is one.

No subtree without marked inputs can start at a vertex of height
zero unless it is contracted, since its initial slope is nonpositive.
At a positive-height component constant at a general $x\in E$,
such a subtree is again contracted. Indeed, every connected chain
in $E$ from this point is constant by the argument of
Theorem~\ref{th:opencount}. At a first component of height zero,
all further unmarked subtrees have degree zero, leaving a
one-contact map through $x$, which is impossible. On a height-zero
component reached by a strictly descending edge the order at the
incoming node is positive, so that component cannot be constant.

Suppose a component constant at a general $x\in E$ has positive
height $H$ and a direction carrying a single marked order $b$.
Until reaching height zero, the map is constant and the slope
does not change. There are two possibilities.
\begin{enumerate}[(i)]
\item The slope is $b$ and there is no nonconstant component.
\item The slope is $-a<0$. At distance $H/a$ there is a
nonconstant component $V$ with contact orders $a/m_V,b/m_V$,
taking the first contact to $x$. Beyond it all components are
constant.
\end{enumerate}
To see the second assertion, the next slope after reaching zero
is nonnegative. If zero, the component has just one contact, which
was excluded above. Otherwise there are exactly two contacts
on $V$, so the second endpoint is general in $E$ by
Theorem~\ref{th:opencount} applied to the actual orders on $V$.
The path beyond it starts with
positive slope and remains constant in the target until the
marking. Thus its slope is $b$, giving the order $b/m_V$ on
$V$. If the marking is on $V$ itself, then $m_V=1$ and its
order is $b$. A path never reaching zero
must have slope $b$ by the marked end. For a direction with a
single marked order starting instead at a general interior point
of height zero, no new nonconstant component can occur. A first
one would have to give a one-contact map through that point.

For example, parametrize a general tangent line to a smooth
plane cubic by $f$ with $f^*E=2[0]+[\infty]$. In the resolution
of $f(\tau/z^2)$ the chart $\tau=z^2u$ gives a component of
multiplicity two carrying $f(u)$. The slopes along the path
are $-4,2$ and the orders are $2,1$. After $\tau=t^2$ the
line with coordinate $w=z/t$ carries $f(1/w^2)$, of orders $4,2$.

We now arrange that the orders on every retained descending
arm are $a,b$. Let $d$ bound the total multiplicity-weighted
degree. A descending arm has weighted degree $a+b$ by the
subtree formula, so $1\le a\le d$. In the applications the
starting line has multiplicity one. Its height $H$ is prescribed
by the order at the output section or by the exterior contact
and the collision parameter, as computed below. After splitting
the generic data, take a further ramification of index divisible
by $1,\ldots,d$. The starting height scales by this index and
the degree bound is unchanged. Write $H$ for the new height.

Resolve afresh, first blowing up successively along each marked
section to prepare the vertices at distances $1,\ldots,H$ from
the starting line. All have multiplicity one. Further blowups
at nodes only subdivide edges, and blowups at smooth points add
side branches or extend the marked path beyond $H$. Hence the
first zero on a descending arm occurs at the prepared vertex
at integral distance $H/a$. There $m_V=1$, so the two orders
are indeed $a,b$. Keep just the chain to that vertex on each
descending arm. All other exceptional components over this
model are contracted by the description above.
Consequently the map descends to the model keeping precisely the
indicated chains. Its graph over this regular model is proper,
quasi-finite and birational, hence gives an isomorphism. This
applies as well to a formal outer source $\Spec K[[\tau,z]]$.
On a marked arm with coordinate $v$ vanishing at its origin, the
last retained line has coordinate $w'=v/\tau^{H/a}$, attaching at infinity
with the marking at zero.

We describe the matching on this model at a positive-height component with
several such directions. Choose a local equation $x_1$ of $E$
at $x$. On the component, with coordinate $v$, the reduction of
$\tau^{-H}f^*x_1$ is a rational function $R(v)$ with orders the
outgoing slopes. Its scale is fixed by a given nonzero leading
normal coefficient, either at the exterior node or at a prescribed
output. On a descending arm at $v=c_i$ the map on the last line
must have leading coefficient
\begin{equation}\label{eq:tailmatch}
  f^*x_1\sim \rho_i(w')^{-a}\quad(w'\to\infty),
 \qquad \rho_i=\lim_{v\to c_i}(v-c_i)^a R(v).
\end{equation}
Indeed the model expression $\tau^H(v-c_i)^{-a}$ becomes
$(w')^{-a}$ on that line. On the intervening constant components
the quotient by this expression is a unit near the chain and
has constant reduction there. For a $k$-fold cover the number
of distinct parametrizations satisfying \eqref{eq:tailmatch} is
$a/k$, since scaling acts on the leading coefficient with weight
$-a$ and the stabilizer has order $k$. Summed in a fixed class
these choices give $aN_{a,b,\beta}$.

\subsection{Lifting and the specialization of the interior point}
Here are the deformation details used for all the counts. On the
chosen model prescribe the effective divisor $P$ given by the
marked sections and the calculated vertical orders. A map with
an identification of its pulled-back divisor bundle and section
with $(\mathcal O(P),s_P)$ is a section of a smooth morphism
\[
       B\times_{[\A^1/\mathbb G_m]} M\longrightarrow B
\]
on the source model $B$, with relative tangent $T_M(-\log E)$
pulled back by the map. In a frame one imposes the equation of
$E$ up to a unit, giving this assertion in local coordinates.
The special maps above define such a section on $B_0=(\tau=0)$.
On the height-zero components identify the bundles by their
sections. On each constant component in $E$ both sections vanish
and the line bundles have degree zero by the slope equation.
The identification thus propagates uniquely from one node or
a fixed output frame. Matching at the remaining nodes is precisely
\eqref{eq:tailmatch}. Indeed on the central constant line this
identification is equivalent, in the chosen local equation, to the
rational function $R$ with the prescribed normalization. On a
chain with two nodes it propagates by the monomial calculation
preceding \eqref{eq:tailmatch}.

On each proper component the logarithmic tangent pullback is
trivial by the frame arguments or constancy. For a complete tree
with an output section, fixing the lift at that section kills
both $H^0$ and $H^1$ of the deformation bundle twisted by minus
the output. This follows by successively removing the end
components, or by trivializing the bundle along the tree. We fix
the identification at the output by the ratio of its prescribed
sections over the trait, which have the same order there.
Consequently the lift exists and is unique at every order in
$\tau$, since the model is flat and the successive ideals are
$\mathcal O_{B_0}$. For a formal outer component the same
normalization sequence gives $H^1=0$ by affineness, and existence
holds without uniqueness. Compatible lifts algebraize in either
case by Grothendieck existence over the complete base, as in
\cite[Section~3]{ILM}, using a projective embedding of $M$ and
the section identifications. In the formal case the base ring is
$K[[\tau,z]]$, complete for $(\tau)$, and the model is projective
over it. The generic maps have the prescribed contacts since the
divisor equality holds on the whole model.

First specialize the interior point $y$ defining $A_{\mathbf p}$
to a general point $x$ of $E$ along a transverse trait. Take the
generic point general in $M$, for instance using the completed
local ring of the generic point of $E$ with extended residue field.
After base change let its contact with $E$ be $H>0$ and its leading
normal coefficient $\rho\ne0$. The component meeting the output section has positive height,
since the horizontal part of the divisor avoids that section.
On the path to it from the original source line carrying the
distinct fixed positions the slopes are nonpositive, since no
marked inputs lie in that direction. Thus the whole path is in
$E$, and is constant at $x$ by the generality of this point.
Every unmarked subtree there is contracted as well. Thus all
slopes on the path are zero. The output section meets a
multiplicity-one component away from the horizontal part of
$f^*E$. Restriction at the section therefore gives height $H$
on the original line, already before descent. Write $s_i=b$
in case (i) above for $b=p_i$, and $s_i=-a$ in case (ii). We have
\[
                  \sum_i s_i=0,\qquad
             R(v)=\rho\prod_i(v-c_i)^{s_i}.
\]
Conversely each such choice and each choice of the normalized
tail maps gives a unique lift with the given output. To count
geometric points of the generic fibre one takes a common ramified
trait splitting its finite set of maps, with $H$ divisible by all
possible $a$. Every map has just the model described, and distinct
special data yield distinct maps by uniqueness of extension on a
common resolution. Curve classes add on the special fibre, by
taking degrees of pullbacks of line bundles. This gives
\begin{equation}\label{eq:pointCT}
             A_{\mathbf p}=[w^0]\prod_i L_{p_i}(w).
\end{equation}
In particular Lemma~\ref{lem:pointdet} proves
\eqref{eq:smoothmoment}.

\subsection{The collision and its multiplicity}
Take the affine coordinate so $c_1=0$, and write the positions
as $z=s c_i$, $s=\tau^e$. We first consider a formal wedge with
geometric generic exterior arc $\alpha$ of contact $r$ with $E$
and the prescribed exact generic inputs. Summing the slope
formula over the proper exceptional components cancels internal
edges. The marked ends contribute $\sum_i p_i$ and the edge
towards the exterior contributes $-r$. Thus the total weighted
degree is $\sum_i p_i-r$. In particular $r>\sum_i p_i$ is
impossible, in agreement with $c^r_{\mathbf p}=0$. Blow up $e$ times to
the line with coordinate $v=z/\tau^e$. Each intervening direction
off this path has no marks. For $r>0$ the initial slope is $r$
by restriction to the exterior arc. All components up to this
line are constant at $x=\alpha(0)$, since the slope stays
positive and no unmarked degree can occur. Thus the line has
height $H=er$. If $x_1(\alpha)=\rho z^r+O(z^{r+1})$ in a local
equation of $E$, its directions satisfy
\[
       \sum_i s_i=r,\qquad R(v)=\rho\prod_i(v-c_i)^{s_i}.
\]
The normalization follows by dividing by $z^r$ along the chain
from the exterior component. This determines all the possibilities
and the same lifting argument gives wedges for every normalized
choice. If $r=0$, a nonconstant component before the separating
line would yield a one-contact map through a general interior
point. The line therefore has height zero with interior value
$\alpha(0)$ at infinity. For now we know only that its contacts
are supported among the $c_i$. Apply the interior frame argument
to its actual list of positive orders, provisionally treating
every other position as unmarked. The empty list gives the
constant map. At each flag with positive order the image is
therefore general on $E$. The slopes stay positive up to the corresponding
marks. At a flag of order zero a single marked arm would have to
pass through a general interior point, which is impossible.
A constant separating line at an interior point is excluded for
the same reason. Thus the choices for $r=0$ are counted by
\eqref{eq:pointCT}.

We verify that the choices just counted are the geometric sheets
of collision specialization, including their multiplicities.
We give details because several sheets can belong to one ramified
branch. Use the pole bound $p_i$ with polarization $E$. Choose
affine generators $g_j$ by dividing sections of a very ample
multiple $mE$ by its boundary section, as in \cite[Section~3]{ILM}.
For each generator write
\[
       N_j=\prod_i (z-s c_i)^{m p_i}\,g_j .
\]
All constructed wedges have these numerators regular on the
marked source. Indeed the horizontal poles are cleared and the
vertical orders of the product of marked factors dominate those
of $mP$. Along the initial chain at depth $l\le e$ the two
orders are $ml\sum p_i$ and $mlr$, respectively. Along each
retained descending arm the latter decreases while the former increases.
Regularity descends by proper birationality over the normal
source. Monic division gives the completed marked-source
description as in \cite[Section~5]{ILM}.

\begin{locallemma}[One finite chart for all the tails]
Put $F_s(z)=\prod_i(z-sc_i)$ and choose an integer
\[
             N>m\left(\sum_i p_i+r\max_i p_i\right).
\]
One can retain on a single finite factor the exact input loci,
their reduced horizontal closure, the output locus and the
coefficients of the remainders of all $N_j$ modulo $F_s^N$.
For a fixed geometric generic exterior arc, these remainders
on a normalized sheet determine the descending arms and their
parametrized tail maps, or the map on the separating line if
$r=0$. The choice of $N$ is independent of the ramification
$s=\tau^e$ used to make the depths integral.
\end{locallemma}
\begin{proof}
Start with a compatible \'etale product chart as in
\cite[\S3.3 and \S5]{ILM}. By \cite[Proposition~7.9]{LM}
we can retain the collision parameter, the indicated loci and
any finite list of regular functions. Monic division on the completed marked
source gives remainders of degree less than $N\deg F_s$.
Their finitely many coefficients are regular functions on the
chart. On an affine chart each involves only finitely many of
the affine coordinates omitted from the finite factor. Adjoin
these coordinates to that factor. The retained loci are still
pullbacks, and taking a product with affine space preserves the
reduced horizontal closure and the specialization multiplicities.

Work over an algebraically closed extension $K$ of the geometric
residue field. Suppose $r>0$. For an arm at $c_i$ descending with slope $-a$
put
\[
 z=\tau^e c_i+\tau^l w',\qquad l=e+er/a,\qquad
 b'=m\left(l p_i+e\sum_{j\ne i}p_j\right).
\]
The denominator of $g_j$ divided by $\tau^{b'}$ has nonzero
reduction in $K(w')$. Since
$F_s^N\in(s,z)^N$ and $\operatorname{ord}_\tau z\ge e$,
the error in replacing $N_j$ by its remainder has order at least
\[
 eN>em\left(\sum_jp_j+rp_i/a\right)=b' .
\]
Thus the remainder detects every pole of $g_j$ on this component
and gives its reduction when regular. At a nonconstant tail
all $g_j$ are regular at the generic point and their reductions
determine the map, since they embed $M\setminus E$ in affine
space. On a component in $E$ at least one $g_j$ has a pole,
since the sections of $mE$ have no common zero.

Compare two proposed tails at the smaller of their depths.
If the other arm has no tail, continue blowing up along its
mark to that depth. Its height stays positive. Thus different
depths, including the case of a missing tail, give different
pole tests. Equal depths give the same parametrized map if
the reductions agree. For $r=0$ use $z=\tau^e v$ and
$b'=me\sum_i p_i$ on the separating line. The same estimate
determines its map. All these tests use only the retained
coefficients on the sheet with the fixed residue embedding.
\end{proof}

On this enlarged finite factor let $C$ be the completed strict
local ring of the reduced horizontal closure of the input locus
at a geometric generic point of the output component.
If the component does not occur, the existence of any
of the wedges above would contradict that absence. Otherwise
$C$ is reduced of dimension one and $s$ is a parameter.
Indeed each separated input fibre has the dimension of the
output component by \cite[Proposition~15.4]{LM}
and factorization, as in \cite[\S3.3]{ILM}. Only the contact
basis, the constant volume index and the finite-factor collision
charts are used here. These hold for the smooth divisor by
\cite[Sections~7, 8 and~15]{LM}. Enlarge $K$ if necessary and
choose generic values of the remaining affine coordinates once
for all branches. This fixes a common special point of the chart
and hence one exterior arc $\alpha$. By \cite[\S3.3, (13)]{ILM}
the specialization multiplicity is the sum of the orders of $s$
on the geometric normalized branches, equivalently the length
of $C/(s)$.
Indeed the finite normalization has a cokernel of finite length
on which the kernel and cokernel of multiplication by $s$ have
equal length.
Take $e$ divisible by all these orders and by all denominators
needed for the arms. Then the reduced base change
\[
        \big(C\otimes_{\C[[s]]}\C[[\tau]]\big)_{\rm red},
                       \qquad s=\tau^e ,
\]
has precisely that many minimal primes, with $\tau$ a
uniformizer on each normalization. Indeed after normalization
each original branch has $s$ equal to a power of a uniformizer
after extracting a root of a unit. Away from $s=0$ normalization
is an isomorphism and the power splits into its distinct roots.
On the normalization of each resulting sheet use the same
residue embedding into $K$ and hold the omitted affine
coordinates at the chosen values. The product chart gives a
wedge through the fixed special point. Its generic point lies
in the exact input locus, which is open and dense on the
horizontal closure. Every wedge constructed above
with exterior arc $\alpha$ lifts uniquely through that special
point by formal \'etaleness. Its projection lies in the reduced
horizontal closure and picks out a sheet since $\tau$ survives.
Each such map of rings factors through the normalization
of its sheet, a discrete valuation ring with uniformizer $\tau$.
Orders and the residues after dividing by powers of $\tau$ are
therefore intrinsic to the sheet with the fixed residue embedding.
By the lemma these determine the extracted data even if the
omitted coordinates vary away from the special point.

Conversely, two wedges with the same data, same exterior arc
and same special chart lift can be joined over
$K[\lambda][[\tau]]$. Indeed on their common source model they
have the same section on $B_0$ including its divisor identification.
Inductively lift the section over the affine $\lambda$-line
using the $H^1$ vanishing above, preserved by the flat base
change $K[[z]]\to K[\lambda][[z]]$ on the special fibre
(the extension is torsion free over a discrete valuation ring).
The differences from the desired lifts at $0,1$ are sections of
the deformation bundle. Add their linear interpolation to the
chosen lift at each step. Algebraize over
$K[\lambda][[\tau,z]]$ and use the same pole bound. The
interpolating family lifts through the chart by formal
\'etaleness. The constant special lift and $\tau$-torsion freeness
give a map of the displayed reduced local ring to
$K[\lambda][[\tau]]$, as in the interpolation in
\cite[Section~5]{ILM}. In detail, elements invertible at the
generic output remain units since their constant reductions are
nonzero constants. Over the fraction field of
$K[\lambda][[\tau]]$ the divisor identification gives the exact
input contacts. The equations of the reduced horizontal closure
therefore vanish in the domain $K[\lambda][[\tau]]$ itself.
Strict henselization lifts at each order with the fixed residue
embedding, and completion follows since the maximal ideal maps
into $(\tau)$. The kernel of the family map is prime and avoids
$\tau$. So do the two endpoint kernels, each of which contains
the family kernel. In the one-dimensional reduced local ring
after base change every prime avoiding the parameter $\tau$ is
minimal. Hence all three kernels agree. This proves the bijection
with sheets.

The class is the sum of the classes of the extracted maps and
is unchanged by replacing $\tau$ by a root of unity times $\tau$,
which only reparametrizes the source. The count in each class
is independent of the finite factor by the geometric description.
In particular it is $[q^\beta]c^r_{\mathbf p}$ also for $r>0$,
since the powers of $w$ in \eqref{eq:smoothL} are precisely the
slopes. For binary fusion this gives \eqref{eq:smoothbinary}
directly. Only the arm of order $b$ can descend in that formula,
and its incoming order must be $a$.

For clarity, the descent from sheets to branches can also be
read on this arm. Under $\tau\mapsto\zeta\tau$ for a primitive
$e$-th root $\zeta$, the tail coordinate at depth $l=e+eb/a$
is rescaled by $\zeta^{-l}$. Thus the cyclic group on the sheets
acts by rotations generated, up to inversion, by
$\exp(2\pi\mathrm i b/a)$ on the $a$ choices of scale.
Parametrizations of a $k$-fold cover identify scales differing
by $\mu_k$. The resulting rotation on $\mu_a/\mu_k$ has order
$(a/k)/\gcd(a/k,b)$. The orbits correspond to geometric
normalized branches and their lengths are the original orders
of $s$, by the splitting calculation. This proves the
ramification assertion.

\subsection{Multiplication with the curve classes retained}
For completeness we verify the multiplication identity in
\eqref{eq:smoothprod}. This avoids presupposing associativity
with independently assigned curve labels. Collide two positions
of orders $p,b$ in the fixed-source count with further fixed
orders $\mathbf h$, keeping the image at infinity general in
$M\setminus E$. The two positions may be taken to be $0,s$,
with the others general and fixed away from zero. The generic
configuration is general after translation, and the output may
be chosen independently generic. We claim
\begin{equation}\label{eq:smoothsplit}
          A_{p,b,\mathbf h}=
                \sum_{r\ge0}c^r_{p,b} A_{r,\mathbf h},
\end{equation}
where a zero order is omitted.

Indeed resolve over a common ramified trait as above. The main
line through the interior output has height zero, since an
unmarked path from a positive-height line to the output could
first reach height zero only by a one-contact map through the
general interior output. In detail the subtree beyond that first
vertex has no marked orders, hence no degree, and the attaching
contact is its only one. On the main line all contacts are among
the specified remaining positions and the collision point.
For each possible list of orders the interior frame argument
therefore applies. At the separate positions the images are
generic in the corresponding strata, so there is no further
degree on their arms and their orders are exactly $\mathbf h$.
At the collision point the order $r$ can be zero. This includes
a constant main line when $\mathbf h$ is empty and $r=0$.
The collision calculation just made applies with exterior germ
given by this main map. It needed only a general centre on the
indicated stratum and a nonzero leading coefficient for positive
contact. Conversely each choice on the right gives exactly one
lift over the split trait, by the complete-tree lifting assertion
with fixed output at infinity. Degrees add, proving the claim.

Put $P=L_pL_b-\sum_r c^r_{p,b}L_r$. All nonnegative powers of
$w$ cancel by definition. Equations~\eqref{eq:pointCT}
and~\eqref{eq:smoothsplit} with $k$ further orders one imply that
$[w^0]P L_1^k=0$ for every $k\ge0$. Induction gives
$[w^{-k}]P=0$, since $L_1^k$ has leading term $w^k$.
Thus $P=0$. The leading terms $w^j$ imply linear independence,
so the product is associative. For any number of inputs the
nonnegative powers of $w$ recover the coefficients of the
product in this basis, agreeing with the specialization already
calculated. This completes the proof of
Theorem~\ref{th:smoothfusion}.

\begin{corollary}[The coordinate on the smooth-boundary loop mirror]
\label{cor:openresidue}
Put $U=\vartheta_1$ in the lifted algebra and write $\eps_E$ for
the coefficient of $\vartheta_0$. This algebra is a polynomial
algebra in $U$. On its formal end there is a unique coordinate
$w=U+O(1)$ such that
\[
          \eps_E(f)=[U^{-1}]f(U)\,\frac{d\log w}{dU}
                  \qquad\text{for every polynomial }f .
\]
It satisfies
\[
 w=U\exp\left(-\sum_{\beta\ne0}
                   \frac{m_\beta q^\beta}{d(\beta)U^{d(\beta)}}\right),
 \qquad U=L_1(w).
\]
In the presence of the original maximal boundary, specializing
$q^\beta=\chi(\beta)\lambda^{\nu(\beta)}t^{d(\beta)}$ recovers
exactly \eqref{eq:wintro}.
\end{corollary}
\begin{proof}
The product with $\vartheta_1$ is triangular with leading
coefficient one, so the algebra is polynomial. Under
\eqref{eq:smoothprod} its trace is constant term in $w$.
The change of formal Laurent coordinate $U=L_1(w)$ preserves
the residue, giving the displayed trace formula. Conversely
the powers of $U$ specify every coefficient of the logarithmic
derivative. Integration with leading term $w/U=1+O(U^{-1})$
gives the asserted exponential by \eqref{eq:smoothmoment}.
The specialization follows from \eqref{eq:label}. Thus the
two trace calculations identify a coordinate while using
different loop cohomology algebras.
\end{proof}

\subsection{The open mirror map and the two sign conventions}
Write $m_\beta$ for the regularized coefficient
$d!\langle\psi^{d-2}\mathrm{pt}\rangle_{0,1,\beta}$, where $d=d(\beta)$,
and set $m_\beta=0$ in degree one. Recall the change of variables
\begin{equation}\label{eq:openrel}
 g(y)=\sum_{\beta\ne0}\frac{m_\beta}{d(\beta)}y^\beta,\qquad
 q^\beta=y^\beta e^{d(\beta)g(y)},\qquad F(q)=e^{g(y(q))}.
\end{equation}
All substitutions are in the completion by anticanonical degree.
They are invertible when tangent to the identity, by recursion on
that degree. Under the substitution $y^\beta=s^{d(\beta)}
\lambda^{\nu(\beta)}$, Theorem~\ref{th:period} gives
\[
 g(y)=-\varepsilon\bigl(\log(1-sW)\bigr)
      =-L^{-n}\int_T\log(1-sW)\eta.
\]
Classes with equal weights are summed here. To keep every
$\beta$ separate one uses the curve coefficients in the proof
of that theorem. The trace is computed with the original
boundary $D$, while the counts below impose contact with $E$.

\begin{theorem}[The inverse coordinate]\label{th:openmap}
For $d=d(\beta)\ge2$ one has
\begin{align}
 [q^\beta]F(q)
   &=(d-1)h_{d-1,1,\beta}
    =-\frac{1}{d-1}[y^\beta]\exp\bigl(-(d-1)g(y)\bigr),
       \label{eq:openinv}\\
 m_\beta&=[q^\beta]F(q)^d. \label{eq:openword}
\end{align}
In particular $F$ has nonnegative integral coefficients and
\[
    [y^\beta]\exp\bigl(-(d-1)g(y)\bigr)
           \in -(d-1)^2\mathbb Z_{\ge0}.
\]
Both directions of \eqref{eq:openrel} have integral coefficients.
More precisely there exist nonnegative integers $P_\beta$ with
\begin{equation}\label{eq:openprod}
                 e^{g(y)}=\prod_{\beta\ne0}(1-y^\beta)^{-P_\beta}.
\end{equation}
\end{theorem}

\begin{proof}
The identification with $(d-1)N_{d-1,1,\beta}$ is the relative
mirror formula of You \cite[Theorem~1.6 and equation~(36)]{You}.
For an independent proof, \eqref{eq:smoothmoment} gives
$m_\beta=[q^\beta w^0]L_1(w)^d$. Put
$B(q)=1+\sum_{d(\beta)\ge2}(d(\beta)-1)N_{d(\beta)-1,1,\beta}q^\beta$.
With the convention $(t\cdot y)^\beta=t^{d(\beta)}y^\beta$, we have
$L_1(w)=wB(w^{-1}\cdot q)$, so $m_\beta=[q^\beta]B(q)^d$.

Solve $s=tB(s\cdot y)$ at $t=0$. By Lagrange inversion (compare \cite[Proposition~4.1]{GRZZ})
\[
 [t^d]\log(s/t)
 =\frac1d[u^{d-1}]
  \frac{\partial_u B(u\cdot y)}{B(u\cdot y)} B(u\cdot y)^d
 =\frac1d[u^d]B(u\cdot y)^d .
\]
Thus $s=t\exp(g(t\cdot y))$ and $B=F$. Formula
\eqref{eq:opencover} with second contact one proves the first
equality in \eqref{eq:openinv}. For the other equality invert
$t=s\exp(-g(t\cdot y))$ and apply Lagrange inversion to
$\exp(g(t\cdot y))$. Its coefficient of $s^d$ is
\[
 \frac1d[u^{d-1}](\partial_u g(u\cdot y))
                  e^{(1-d)g(u\cdot y)}
   =\frac{1}{1-d}[u^d]e^{(1-d)g(u\cdot y)} .
\]
This also proves \eqref{eq:openword}.

Take one letter of class zero and, for each $\gamma\ne0$,
$[q^\gamma]F$ distinct letters of class $\gamma$. For the latter
one may choose a birational map counted by $h_{d(\gamma)-1,1,\gamma}$
and one of $d(\gamma)-1$ labels. By \eqref{eq:openword},
$m_\beta$ counts words of length $d(\beta)$ and total class $\beta$.
Let $P_\gamma$ count such words of class $\gamma$ up to cyclic
rotation which are not repetitions of shorter words. Each
$k$-fold repetition of a primitive cyclic word of class $\gamma$
contributes $d(\gamma)$ distinct words to $m_{k\gamma}$. Hence
$m_\beta/d(\beta)=\sum_{k\gamma=\beta}P_\gamma/k$.
Taking exponentials yields \eqref{eq:openprod}. The inverse
substitution is $y^\beta=q^\beta F(q)^{-d(\beta)}$.
\end{proof}

The proper potential at the smooth boundary is therefore
\[
       L_1(w)=w F(w^{-1}\cdot q).
\]
To pass to the local convention let
$(\sigma y)^\beta=(-1)^{d(\beta)}y^\beta$. Twist \emph{both}
variables of \eqref{eq:openrel}, writing $y=\sigma z$, $q=\sigma Q$.
Then
\begin{equation}\label{eq:opensign}
 Q^\beta=z^\beta e^{d(\beta)g(\sigma z)},\qquad
 \mathcal U(Q)=F(\sigma Q)=e^{g(\sigma z(Q))},\qquad
 z^\beta=Q^\beta \mathcal U(Q)^{-d(\beta)}.
\end{equation}
In particular $L_1(w)=w \mathcal U(\sigma(w^{-1}\cdot q))$. For toric
Fano surfaces this is the genus-zero, winding-one open mirror map
for the outer Aganagic--Vafa brane in framing zero of
Gr\"afnitz--Ruddat--Zaslow \cite[Theorem~1.3 and Section~2]{GRZ}.
Indeed the exponent $g(\sigma z)$ is $-a(-z,1)$ in
\cite[Definition~2.14, (4.2) and Theorem~4.2]{GRZZ}, where the minus sign on the argument
means the anticanonical degree character. The ratio in
\eqref{eq:opensign} fixes the convention without a choice of
root. For the toric open mirror interpretation in higher dimension
see \cite[Theorem~1.10]{You}. For general $M$ the meaning proved
here is the count with a smooth anticanonical divisor. No
construction of a non-toric brane or higher-winding disk count
is needed for that assertion.

Combining Theorems~\ref{th:opencount} and~\ref{th:openmap} with
Theorem~\ref{th:euler} proves the numerical assertions of
Theorem~\ref{th:two-contact}.

Theorem~\ref{th:smoothfusion},
Corollary~\ref{cor:openresidue} and \eqref{eq:openinv}
also prove Theorem~\ref{th:fusionintro}.

\section{A formula for both contact orders}\label{sec:grunsky}

Johnston \cite[Theorem~1.5]{Jo} proved that the period, all
the two-point invariants above and the smooth-boundary mirror
structure constants determine one another. See also
Gr\"afnitz \cite[after Theorem~5.3]{Gra} for recovery from
one simple contact on del Pezzo surfaces with very ample
anticanonical class, after summing over classes in each degree,
Y.~Wang \cite[Theorem~1.1 and Proposition~1.4]{Wa} for the
product and its application to the plane, and You
\cite[Section~3]{You}. We give an explicit transformation
which separates the birational contributions. It is the
Grunsky expansion of the proper potential. We then show that
finitely many birational counts with one simple contact suffice
for all the counts in this section.

\begin{theorem}\label{th:openfaber}
Put $B_j=\sum_{d(\beta)=j+1}[q^\beta]F(q)\,q^\beta$ and
\[
 \mathcal R(u,v)=1-\sum_{a,b\ge1}B_{a+b-1}u^a v^b.
\]
With the summation restricted to $a,b>0$, $a+b=d(\beta)$, one has
\begin{align}
  -\log\mathcal R(u,v)
     &=\sum_{a,b,\beta}\frac{a}{b}N_{a,b,\beta}\,
                             q^\beta u^a v^b,\label{eq:opengrun}\\
  \mathcal R(u,v)
     &=\prod_{a,b,\beta}(1-q^\beta u^a v^b)^{a h_{a,b,\beta}/b}.
                              \label{eq:openfactor}
\end{align}
The exponents are nonnegative integers, symmetric in $a,b$,
divisible by $ab/\gcd(a,b)^2$.
\end{theorem}

\begin{proof}
By \eqref{eq:smoothprod}, the product $L_1L_{b-1}$ for $b\ge2$
equals $L_b$ plus a linear combination of lower $L_j$. Thus $L_b$
is a monic degree $b$ polynomial in $L_1$, with all curve labels
retained.

We use the classical Faber--Grunsky identities
\cite[\S2, (2.1)--(2.3)]{Teo} formally, with coefficients in the
completed curve ring. Define the Faber polynomials $P_b(X)$ by
\[
  -\log\frac{L_1(w)-X}{w}=\sum_{b\ge1}\frac{P_b(X)}{b}w^{-b}.
\]
They are monic of degree $b$. Substitute $X=L_1(t)$, expanding first
at $w=\infty$. Since $L_1(w)=w+\sum_{j\ge1}B_j w^{-j}$, one gets
\[
 \frac{L_1(w)-L_1(t)}{w-t}=\mathcal R(t^{-1},w^{-1}),\qquad
 \sum_{b\ge1}\frac{P_b(L_1(t))-t^b}{b}w^{-b}
            =-\log\mathcal R(t^{-1},w^{-1}).
\]
The right side has only strictly negative powers of $t$.
There is a unique polynomial in $L_1(t)$ with nonnegative part
$t^b$, since the highest power of any nonzero polynomial survives.
Hence $P_b(L_1(t))=L_b(t)$. Comparing the coefficients of
$t^{-a}w^{-b}$ gives \eqref{eq:opengrun}. Insert
\eqref{eq:opencover} and exponentiate to obtain \eqref{eq:openfactor}.
Equation \eqref{eq:openres} and the square divisibility in
Theorem~\ref{th:opencount} prove the assertions about the exponents.
\end{proof}

\subsection{Finite determination from one simple contact}
\label{sec:finite-contacts}
We keep the numerical labels, even when several classes have the
same anticanonical degree. Choose a basis $H_1,\ldots,H_\rho$ of
the integral divisor lattice modulo numerical equivalence and put
$\nu_H(\beta)=(H_i\cdot\beta)_i$. Record $c=c_1(TM)$ in this basis.
Thus the labels are additive and determine $d(\beta)=c\cdot\beta$.
We regard a list of nonzero counts as specifying zero at all
other labels in the indicated degrees.

\begin{theorem}[Finite determination of two-contact counts]
\label{th:finite-contacts}
Let $M$ be a smooth connected complex projective Fano variety of
dimension $n\ge2$ and let $E\in|-K_M|$ be smooth. Given $n$ and
$b_{\rm ev}=\dim_\C H^{\rm even}(M;\C)$, put
\[
             N=b_{\rm ev}(2b_{\rm ev}-1-n).
\]
With the numerical marking above, the counts
\[
         h_{d-1,1,\beta},\qquad 2\le d=d(\beta)\le N,
\]
determine the entire numerical quantum period, the change of
variables \eqref{eq:openrel} in both directions, and every
$N_{a,b,\beta}$ and $h_{a,b,\beta}$. The point condition in the
input is at the contact of order $d-1$.
\end{theorem}
\begin{proof}
There are only finitely many possible effective labels in each
degree. Indeed, take $k$ large enough that $kc\pm H_i$ are ample
for every $i$. Then $|H_i\cdot\beta|\le k d(\beta)$ for effective
$\beta$, and $\nu_H$ is injective on numerical classes. Encode a curve
monomial by $q^\beta\mapsto T^{d(\beta)}\xi^{\nu_H(\beta)}$, where the
$\xi_i$ are independent Laurent variables. The resulting series
are power series in $T$ with Laurent polynomial coefficients.

By \eqref{eq:openinv} the given list determines the truncation of
$F$ through degree $N$, namely
\[
 F_{\le N}=1+\sum_{2\le d(\beta)\le N}
       (d(\beta)-1)h_{d(\beta)-1,1,\beta}
                        T^{d(\beta)}\xi^{\nu_H(\beta)}.
\]
For each $2\le d\le N$, \eqref{eq:openword} gives
\[
        [T^d] F_{\le N}^{\,d}
        =\sum_{d(\beta)=d}m_\beta\,\xi^{\nu_H(\beta)} .
\]
Indeed terms of higher degree cannot contribute. Division by
$d!$ gives precisely the coefficient of $T^d$ of the marked
quantum period. Its constant and linear coefficients are $1$ and
$0$. Apply Theorem~\ref{th:finite} with the list $H_1,\ldots,H_\rho$
and the chosen coordinates of $c$. The finite determination of
the period there requires no spectral hypothesis. This recovers
every $m_\beta$ by extraction of its Laurent coefficient and
multiplication by $d(\beta)!$.

Now \eqref{eq:openrel} gives $g$, and the substitution for
$q^\beta$ equals $y^\beta$ up to terms of strictly higher degree.
Recursion therefore gives its inverse and $F$. Form $\mathcal R$
of Theorem~\ref{th:openfaber}. Extracting the coefficient of
$q^\beta u^a v^b$ in $-\log\mathcal R$ and multiplying by $b/a$
gives $N_{a,b,\beta}$ by \eqref{eq:opengrun}. Finally
\[
 h_{a,b,\beta}=N_{a,b,\beta}
    -\sum_{\substack{k\mid(a,b,\beta)\\ k>1}}
                         \frac1k h_{a/k,b/k,\beta/k}
\]
by \eqref{eq:opencover}. All terms on the right involving $h$
have smaller degree. Equivalently one may perform this recursion
on exponent vectors, assigning zero to absent labels. This proves
the assertion without a separate description of the effective cone.
\end{proof}

Theorem~\ref{th:finite-contacts} uses only the smooth member $E$.
If $M$ also admits an admissible maximal boundary, we will recover
the closed theory in every genus from the same list in
Corollary~\ref{cor:finite-closed}.

\topic{Logarithmic reconstruction of $J$}
At the end of \cite[\S1.1]{Jo}, Johnston asks for a description
of the other components of $J$ by logarithmic invariants. You
\cite[(42), Theorem~3.18 and Remark~3.19]{YouG} explains a
relative mirror construction with a hypergeometric modification
and, for a smooth anticanonical divisor, the relative mirror map.
The following answer under a spectral hypothesis uses only a
bounded list of two-point numbers. In particular no cohomology
insertions on $E$ besides the prescribed point and the unit are
needed.

\begin{corollary}[Finite logarithmic determination of $J$]
\label{cor:johnston}
In the setting of Theorem~\ref{th:finite-contacts}, suppose that
at some numerical parameters multiplication by a divisor has
$b_{\rm ev}$ distinct eigenvalues on even small quantum cohomology.
Given $n,b_{\rm ev}$ and the numerical marking, the logarithmic
invariants
\[
          N_{d-1,1,\beta},\qquad
          2\le d=d(\beta)\le b_{\rm ev}(2b_{\rm ev}-1-n),
\]
determine the entire even matrix $P_-(Q,z)$ of
\eqref{e:row-matrix}, hence every component of the small
$J^M(Q,z)$ by numerical class, up to unique marked graded
isomorphism. No top intersection number is needed.
\end{corollary}
\begin{proof}
A cover degree divides both contact orders, so
\eqref{eq:opencover} identifies the input with the birational
counts in Theorem~\ref{th:finite-contacts}. We thus know the
numerical quantum period. Apply Theorem~\ref{th:finite} with
the full divisor marking. It determines the even state space,
the unit, the operator $L_c$ of cup product by $c$, and all
coefficients of $M_c(Q)$, quantum multiplication by $c$.
Apply the recursion of \cite[\S8.1, (8.1)]{LFP} to
\eqref{e:row-matrix} in the ample direction $c$. Starting with
$P_0=\id$, it determines $P_\beta=[Q^\beta]P_-$ from lower
degrees by inverting $d(\beta)z+\operatorname{ad}L_c$.
This needs no pairing, since $L_c$ is known and nilpotent.
The unit column is $J^M$ by \cite[Theorem~D, (1.2)]{LFP}.
In the convention including a divisor exponential, multiply by
$e^{\tau/z}$ using the recovered cup product.
\end{proof}

\subsection{A labelled non-toric calculation}
Use the labelling of Section~\ref{sec:gamma-pentagon} for the
pentagon, let $H$ be the pullback of a line in $\PP^2$ and put
$\chi=1$. Each side $D_i$ has degree one and intersections $-1$
with itself, $1$ with its two neighbors and zero with the other sides.
The five periods of \eqref{eq:canonical} are consequently
\[
             Q^{[D_i]}=-\frac{t}{w}\,
                           \frac{\lambda_{i-1}\lambda_{i+1}}{\lambda_i}.
\]
Their leading monomials are independent over $\Z$ since the
intersection matrix is unimodular. For the pencil class
$B=2H-E_1-E_2-E_3-E_4$ of conics through the four blown-up
points, Section~\ref{sec:pentagon} gives
$m_{kB}=\binom{2k}{k}$. To restrict the series to this ray,
one must also check that no other terms enter the inversion.
Every nonzero moment has nonnegative entries of $\nu$, and
$\nu(B)=(1,0,1,0,0)$. On the face supported on the first and
third coordinates only, $x_1^i x_3^j=x^{i-j}(1+y)^j$ has zero
trace unless $i=j$. These observations justify the restriction.

Put $z=y^B$ in the curve ring. The series $A=\exp g$ on this face
satisfies $A=1+zA^2$, as follows by differentiating
$\log(2/(1+\sqrt{1-4z}))$. Hence $q^B=zA^2=A-1$ and $F=1+q^B$
there. For a smooth anticanonical member the only birational count
on this ray is $h_{1,1,B}=1$, by \eqref{eq:openfactor}.
The relative invariant in class $kB$ with equal contacts $k,k$
is $1/k$. Thus the same comparison distinguishes a curve from all
of its multiple covers.

\subsection{Correspondences with prescribed ratio}
\label{sec:contact-ratios}
For the proof, suppose that the specialization of $F$ by
anticanonical degree is a polynomial $B(v)$. The divisibility
of the exponents in the two-contact product forces uniform
ramification in each finite fibre of $B(v)/v$ after reduction
modulo a sufficiently large prime. Its two pole orders then
force $\deg B\le2$. In the other case the product counts
primitive cyclic words, and the availability of arbitrarily
large degrees gives every ratio and all the indicated multiples.
For the boundary criterion in Proposition~\ref{prop:ratios-independent}
we prove an upper bound for the ordinary moments by
finite truncations of a positive Laurent series. This uses
only formal chamber expansions and the integral trace.

We first prove a restriction on the possible supports of the
inverse coordinate. Specialize $F$ by $q^\beta=v^{d(\beta)}$ and
write
\[
 B(v)=1+\sum_{j\ge2}f_jv^j,\qquad
 f_j=(j-1)\sum_{d(\beta)=j}h_{j-1,1,\beta}.
\]
In $\mathcal R$ set all curve monomials equal to one, which is
legitimate coefficientwise since $a+b=d(\beta)$. The result is
\begin{equation}\label{eq:ratio-difference}
 R(u,v)=1-\sum_{a,b\ge1}f_{a+b}u^av^b
       =\frac{B(v)-v f(u)}{1-v/u},\qquad f(u)=B(u)/u .
\end{equation}

\begin{lemma}\label{le:ratio-rigidity}
If $B$ is a polynomial, then $B(v)=1+\kappa v^2$ with
$\kappa\in\Z_{\ge0}$.
\end{lemma}
\begin{proof}
Suppose that $D=\deg B\ge3$. Choose a prime $\ell>D$ not
dividing $f_D$ and work over $\overline{\mathbb F}_\ell$.
We take the logarithmic derivative $uR_u/R$ over $\Z$ before
reduction. By \eqref{eq:openfactor},
\[
 [v^\ell]\frac{uR_u}{R}\ \in\ \mathbb F_\ell[u^\ell]
 \qquad\text{after reduction}.
\]
Indeed a factor of exponent $m=a h_{a,b,\beta}/b$ contributes
$-am u^{ar}$ when $br=\ell$. For $b=1$ we have $r=\ell$.
For $b=\ell$ and $\ell\nmid a$ the exponent $m$ is divisible
by $\ell$ by Theorem~\ref{th:openfaber}.

On the other hand, logarithmically differentiating
\eqref{eq:ratio-difference} as a series in $v$ gives
\[
 [v^\ell]\frac{uR_u}{R}
 =-u f'(u)Q(f(u))-u^{-\ell},\qquad
 Q(X)=[v^{\ell-1}]\frac{1}{B(v)-vX}.
\]
The polynomial $Q$ is monic of degree $\ell-1$. Thus
$u f'(u)Q(f(u))$ is a nonzero $\ell$-th power in the Laurent
polynomial ring.

The map $f:\PP^1\to\PP^1$ has degree $D$, with poles of orders
$1,D-1$ at $0,\infty$. All ramification is tame. At a point of
index $e$ over a finite value $t$, the order of this power is
\[
           e-1+e\operatorname{ord}_t Q
             \equiv0\pmod{\ell}.
\]
Hence $e(1+\operatorname{ord}_t Q)\equiv1\pmod{\ell}$. Since
$1\le e\le D<\ell$, the index is constant on the entire fibre.
The total ramification above finite values is $D$, as is also
seen by counting the roots of $uB'(u)-B(u)$ with multiplicity.
A finite branch value of common index $e$ contributes
$D(1-1/e)$, which is at least $D/2$ and strictly less than $D$.
There are exactly two such values $t_1,t_2$, both of index two.

Now
\[
             \frac{(u f'(u))^2}{(f(u)-t_1)(f(u)-t_2)}
\]
has no zero or pole on the punctured line. At $0$ and $\infty$
it has nonzero values $1$ and $(D-1)^2$, respectively, by the
pole orders. It must be constant, contradicting
$\ell\nmid D(D-2)$.
\end{proof}

\begin{lemma}[The support in a formal chamber]\label{le:formal-positive}
Let $D$ be a maximal boundary, $\chi=1$ and
$W=\sum_i\lambda_i\theta_i$ with $\lambda_i>0$. In a general
chamber as in Lemma~\ref{lem:laurent} the formal expansions of
theta functions have nonnegative coefficients. Each coefficient
of a finite product is a finite sum and the constant term is
the trace. The support of $W$ contains a finite subset whose
nonnegative real span is $\mathbb R^n$.
\end{lemma}
\begin{proof}
For $n=1$ the assertions follow from $\theta_m=z^m$ and the
two exponents $1,-1$ of $W$, as in Section~\ref{sec:trace}.
For $n\ge2$ use the refinement with connected intersections of
Lemma~\ref{lem:laurent}. Fix a real direction in the interior of a
maximal cone avoiding the walls at every finite order, and fix
any theta label $p$. Modulo $s^{K+1}$ choose a rational direction
in the open chamber containing the fixed direction and clear
denominators to obtain an integral vector $u_K$. This vector may
depend on $K$.
Apply the large-contact argument of Lemma~\ref{lem:laurent} to
$\widehat\theta_p\,\widehat\theta_{Nu_K}$. By balancing, the
surviving output vectors differ from $Nu_K$ by offsets
$v(p)-\nu'(\gamma)$. These form a finite set independent of $N$,
since $A'\cdot\gamma\le K$. For $N$ sufficiently large all the
output vectors lie in the same chamber as $Nu_K$. The straight-line
calculation there applies to every output and to
$\widehat\theta_{Nu_K}$. Dividing by
$x^{Nu_K}$ therefore expresses the coefficients of
$\widehat\theta_p$ through order $K$ as sums of nonnegative
structure constants. The charts at the fixed real direction
are compatible under truncation by \cite[Lemma~7.3]{ILM}.
Thus every coefficient is nonnegative.

Write $k$ for the vector of polarization weights on the cone.
Pairing the offset with $k$ gives $k\cdot m=w_p-A'\cdot\gamma$
for each resulting exponent $m$, since the offset vanishes off
the cone. Thus in $\theta_p=s^{-w_p}\widehat\theta_p$ the term
of exponent $m$ carries the factor $s^{-k\cdot m}$, so the series
are in $z_i=x_i s^{-k_i}$.
For a product of labels $p_1,\ldots,p_l$, the exponent $m$
fixes the total order $\sum_j w_{p_j}-k\cdot m$ in the scaled
lifts. Only finitely many terms can therefore contribute. At
$m=0$ the chamber residue gives the trace.

Since the weights are positive, the support is the same as for
unit weights. Every theta function occurs in some power
of $W$. The highest contact symbol in a product of the simple
contacts with given multiplicities includes all labels with
those orders, by the original face algebra in the proof of
Lemma~\ref{le:old-cones}, and the structure constants are
nonnegative. Thus a nonzero linear functional nonnegative on
the support of $W$ would be nonnegative on the supports of
all regular functions. The constant term of
$f_0\,df_1\wedge\cdots\wedge df_n$ in the logarithmic frame
would then vanish. All exponents contributing to it would
belong to the kernel of that functional, making the determinant
zero. But for algebraically independent $f_1,\ldots,f_n$ the
quotient of their wedge by $\eta$ is nonzero and regular on the
smooth locus, hence regular on $Y$ by normality. The formal
volume identity of \cite[Lemma~7.3]{ILM} and trace
nondegeneracy in Section~\ref{sec:trace} give a choice of $f_0$ with
nonzero constant term. This contradiction proves the assertion
by taking a finite subcover of the unit sphere of functionals
by the open hemispheres where a given exponent is negative.

\end{proof}

Here is the part of the argument independent of the transcendence
theorem. It also gives criteria one can check directly on the
quantum product or on a mirror.

\begin{proposition}\label{prop:ratios-independent}
Let $M,E$ be as in Theorem~\ref{th:ratios-main}. The following
conditions are equivalent.
\begin{enumerate}[\rm(i)]
\item Some birational count with unequal orders is nonzero.
\item $B(v)$ is not of the form $1+\kappa v^2$.
\item The conclusion of Theorem~\ref{th:ratios-main} holds.
\end{enumerate}
Each of the following suffices for these conditions.
\begin{enumerate}[\rm(a)]
\item At some numerical parameters a divisor has simple spectrum
on the even small quantum cohomology of $M$.
\item $M$ admits a reduced simple normal crossings anticanonical
divisor with a zero-dimensional stratum. The loop mirror may
be singular.
\item The regularized period coefficients, summed in each degree
$m$, are the constant terms of the $m$th powers of a single
positive Laurent polynomial whose Newton polytope has dimension
at least two and contains zero in its relative interior.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{From one unequal pair to every ratio.}
If $B=1+\kappa v^2$, positivity gives
\[
 F=1+F_2,\qquad F_2=\sum_{d(\beta)=2} h_{1,1,\beta}q^\beta .
\]
Then $\mathcal R=1-F_2uv$ and \eqref{eq:opengrun} and
\eqref{eq:opencover} give $h_{a,b,\beta}=0$ whenever $a\ne b$.
Conversely, vanishing for unequal orders gives this form of $F$
by \eqref{eq:openinv}. Thus a single unequal pair forces
unbounded support in degree by Lemma~\ref{le:ratio-rigidity}.

Regard a term of $1-\mathcal R$ as a letter of weight
$(a,b,\beta)$ with $[q^\beta]F$ distinguishable copies.
The exponent $a h_{a,b,\beta}/b$ in \eqref{eq:openfactor} counts
primitive cyclic words of this total weight, by the same Witt
identity as in Section~\ref{sec:integral}. Indeed the expansion
of $-\log\mathcal R$ counts words divided by their lengths.
A $j$-fold repetition of a primitive cyclic word contributes
$1/j$ after grouping all rotations, and the exponents in the
product are unique by induction on total degree.

Given $p,q>0$, choose $\delta$ with $d=d(\delta)\ge3$,
$d\min(p,q)>p+q$ and $h_{d-1,1,\delta}>0$. For every
$1\le j<d$ there are at least two copies of the letter of weight
$(j,d-j,\delta)$ by \eqref{eq:openinv}. Choose $p+q$ letters
with first entries summing to $pd$. This is possible since
$p+q\le pd\le(p+q)(d-1)$. Repeat the list $k$ times, using a
second copy at just one position and first copies everywhere
else. The resulting word is primitive because one symbol occurs
exactly once. This proves
\[
              h_{kpd,kqd,k(p+q)\delta}>0\qquad(k\ge1).
\]

Take the closure in $E\times E$ of the joint evaluation image
of a component dominant over the first endpoint. Both projections
are dominant and generically finite by Theorem~\ref{th:opencount}.
On a resolution of the image the pullbacks of $\omega_E$ satisfy
$e_\infty^*\omega_E=-(p/q)e_0^*\omega_E$ by \eqref{eq:openres},
since pullback by a generically finite dominant map is injective
on rational forms in characteristic zero. Their zero divisors
are the ramification divisors of the projections, so the image
is a self-$K$-isocorrespondence in the sense of \cite{Vo}.
The two projections are generically distinct, since their
pullbacks of the nonzero form differ by a factor $-p/q\ne1$.
We can therefore avoid the image of the coincidence locus,
which has smaller dimension. There are only countably many ratios and multiples. The general
point conditions can therefore be imposed simultaneously at one
very general point. Conversely, taking $(p,q)=(2,1)$ in
\textup{(iii)} gives \textup{(i)}.

\emph{The spectral criterion.}
Suppose $F=1+F_2$. By \eqref{eq:openword}, the homogeneous parts
of the regularized period vanish in odd degree and equal
$\binom{2j}{j}F_2^j$ in degree $2j$. With the full numerical
marking of Section~\ref{sec:finite-contacts}, put
$X=z^{-2}F_2(\xi)$, where $q^\beta$ in $F_2$ is replaced by
$\xi^{\nu_H(\beta)}$. The exponential quantum period is
\[
           P(z^{-1})=\Phi(X),\qquad
           \Phi(X)=\sum_{j\ge0}\frac{X^j}{(j!)^2}.
\]
If $F_2\ne0$, all iterated logarithmic weight derivatives are in
the span of $\Phi$ and $X\Phi'$ over $\C(\xi,z)$, by
$(X\partial_X)^2\Phi=X\Phi$. For $F_2=0$ the span has dimension
one. Under the spectral hypothesis this dimension must be
$b_{\rm ev}$ by Section~\ref{ss:matching}. Indeed the
connection words applied to the unit span over the rational
function field, and the injective point row sends them to the
corresponding derivatives multiplied by powers of $z$.
This contradicts $b_{\rm ev}\ge n+1\ge3$, since the powers
of $c$ through $c^n$ are nonzero.

\emph{A bound on the ordinary moments.}
Set $p_0=1$ and $p_m=\sum_{d(\beta)=m} m_\beta$ for $m>0$.
Write $\rho=\limsup_m p_m^{1/m}$. It suffices to show
\begin{equation}\label{eq:ratio-bound}
          0<\rho<\infty,\qquad p_m=O(\rho^m m^{-r/2})
                     \quad\text{for some }r\ge2 .
\end{equation}
Indeed for $B=1+\kappa v^2$ the even moments are
$\binom{2j}{j}\kappa^j$. If $\kappa=0$ then $\rho=0$.
Otherwise $\rho=2\sqrt{\kappa}$ and Stirling's formula
contradicts \eqref{eq:ratio-bound}. For a single positive
Laurent polynomial with zero in the relative interior of its
Newton polytope of dimension $r\ge2$, the calculation at the end
of Section~\ref{sec:integral} proves \eqref{eq:ratio-bound}
in the lattice generated by the exponents. In particular this
applies to the degree-five pentagon, whose potential in
Section~\ref{sec:gamma-pentagon} contains $x,y,x^{-1},y^{-1}$
among its seven monomials.

\emph{A maximal boundary, including singular mirrors.}
Take such a boundary $D$, put $\chi=1$ and set all simple-contact
weights equal to one. Then $p_m=\eps(W^m)$ by \eqref{eq:label}
and $\rho<\infty$ by integration on the compact torus of
Theorem~\ref{th:period}. In the chamber of Lemma~\ref{le:formal-positive},
$\operatorname{CT}W^m=p_m$ for every $m$. Fix a finite subset
of the support as in that lemma.

Exhaust the series for $W$ by increasing finite sums $G_j$
containing this fixed subset. Let
$r_j=G_j(e^{x_j})=\min_{x\in\mathbb R^n}G_j(e^x)$.
By the finite Laurent calculation above,
\[
     0<r_1\le r_j
     =\limsup_m(\operatorname{CT} G_j^m)^{1/m}\le\rho .
\]
The $x_j$ lie in the compact set $G_1(e^x)\le\rho$, by the
cone property. Normalize the terms of $G_j(e^{x_j})$ by $r_j$
to give a probability distribution on its exponents. Fix
affinely independent exponents $v_0,\ldots,v_n$ in $G_1$.
Their probabilities are bounded below by a common $\delta>0$,
independent of $j$. The characteristic function $\phi_j$
of the distribution satisfies
\[
 |\phi_j(\theta)|^m\le
 \exp\left(-m\delta^2\sum_{i=1}^n
       (1-\cos\langle v_i-v_0,\theta\rangle)\right).
\]
Indeed expand $1-|\phi_j|^2$ by pairs of exponents and keep
the two orders of each selected pair. The difference vectors
define an isogeny of real tori preserving normalized Haar measure.
The integral of the bound therefore factors into $n$ integrals
of order $O(m^{-1/2})$, using $1-\cos t\ge 2t^2/\pi^2$
for $|t|\le\pi$. Fourier inversion now gives
\[
       \operatorname{CT}G_j^m
       =r_j^m\int\phi_j(\theta)^m\,d\theta
       \le C\rho^m m^{-n/2}
\]
with normalized measure and $C$ independent of $j$.
Taking the increasing limit for each $m$ proves
\eqref{eq:ratio-bound} with $r=n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ratios-main}]
By Proposition~\ref{prop:ratios-independent} it suffices to
exclude $B(v)=1+\kappa v^2$, including $\kappa=0$.
Set all numerical weights to one. By \eqref{eq:openword} the
ordinary regularized period would be
\[
 \sum_{m\ge0}p_m t^m
  =\sum_{m\ge0}\bigl([v^m](1+\kappa v^2)^m\bigr)t^m
  =\sum_{j\ge0}\binom{2j}{j}\kappa^j t^{2j}
  =(1-4\kappa t^2)^{-1/2}.
\]
The extraction is degree by degree, since $q^\beta$ specializes
to $v^{d(\beta)}$. The constant and linear coefficients are $1$
and $0$. This series is algebraic over $\C(t)$, contradicting
Theorem~\ref{th:ordinary-transcendence} since $\dim M\ge2$.
\end{proof}

\topic{An alternative numerical argument for Theorem~\ref{th:ratios-main}}
The numerical identities used here can also be obtained without
formal loops. The relative mirror formula of You
\cite[Theorem~1.6 and~(36)]{You} identifies $F$ in
\eqref{eq:openrel} with the series of two-contact counts in
\eqref{eq:openinv}, retaining the curve labels. Johnston's
recursion \cite[Proposition~8.4 and pp.~29--30]{Jo} gives
$L_b$ in \eqref{eq:smoothL} as a monic polynomial of degree $b$
in $L_1$, with the contact indices of his Definition~8.1 reversed.
Thus the Faber--Grunsky argument of Theorem~\ref{th:openfaber}
applies using the cover formula \eqref{eq:opencover}.
To see directly that $B$ has unbounded support, let $s=tB(s)$
with $s=t+O(t^2)$. Set $y^\beta=t^{d(\beta)}$ and
$q^\beta=s^{d(\beta)}$ in \eqref{eq:openrel}. Then
\[
  \log(s/t)=\sum_{m\ge1}p_m t^m/m,\qquad
  \sum_{m\ge0}p_m t^m=ts'(t)/s(t).
\]
If $B$ were a polynomial, both $s$ and this period would be
algebraic, contrary to Theorem~\ref{th:ordinary-transcendence}.
The primitive cyclic word argument of
Proposition~\ref{prop:ratios-independent} now gives all the ratios
and multiples in Theorem~\ref{th:ratios-main}.
The loop calculation in Theorem~\ref{th:smoothfusion} also
identifies the collision branches and their ramification indices.

\articlepart{part:local}{Period lattices and local mirror symmetry}

\section{The logarithmic period and its boundary}\label{sec:boundary}
To pass from the power series to the local mirror of
$\operatorname{Tot}(K_M)$, return to a maximal boundary.
In the local construction $U$ denotes a potential value,
independent of the degeneration parameter $t$. Set $s=t/U$.
\begin{equation}\label{eq:wintro}
 g_\chi(s)=\sum_{m\ge1}\eps_\chi(W^m)\frac{s^m}{m},
 \qquad w=U\exp(-g_\chi(s)).
\end{equation}
The series for $g_\chi$ converges near $s=0$. At fixed $t$, the logarithmic
derivative $\partial\log w/\partial\log U$ is precisely the
regularized period $\sum_{m\ge0}\eps_\chi(W^m)s^m$.
The normalization $w/U\to1$ determines the integration constant.

At $y^\beta=\chi(\beta)\lambda^{\nu(\beta)}s^{d(\beta)}$ the
moment identity \eqref{eq:label} gives $g(y)=g_\chi(s)$. Thus
$U=wF(q)$ with $q^\beta=\chi(\beta)\lambda^{\nu(\beta)}(t/w)^{d(\beta)}$.
The sign convention for the canonical bundle is
$Q^\beta=(-1)^{d(\beta)}q^\beta$.

We first construct a relative period for the value of the potential.
Then we compute precisely the periods on the ends which will occur
in closing cycles. All integrals take place over the smooth locus
$V=(Y_\chi)_{\rm reg}$.

\subsection{The two sections}
Keep the Rees weight $t$ and the value $U$ independent. Put
$s=t/U$, $H_s=\{sW=1\}\subset V$ and
\[
 Z_{U,t}=\{(y,u,v)\in V\times\C^2: uv=U-tW(y)\},
 \qquad \Xi=d\log u\wedge\eta .
\]
Take $U,t\ne0$ and $|s|$ sufficiently small. The hypersurface $H_s$
is smooth since the critical values of a nonconstant algebraic
function on a smooth variety form a finite set. Consequently $Z_{U,t}$
is smooth and $\Xi$ extends as a volume form, by the hypersurface
residue formula. Rescaling $v$ identifies it with the suspension
$uv=1-sW$ and preserves $\Xi$. Consider the two sections $u=1$
and $v=1$. Take the trace torus of Theorem~\ref{th:period} fixed in
$V$, and join the sections over it by
\[
 u=\exp\bigl(a(\log U+\log(1-sW))\bigr),\quad
 v=(U-tW)/u,\qquad 0\le a\le1 .
\]
Orient the interval first. The pullback of $\Xi$ to each section
vanishes. This integral relative cycle has period
\begin{equation}\label{eq:relative}
 L^{-n}\int\Xi=\log U-g_\chi(s)=\log w,\qquad
 g_\chi(s)=\sum_{m>0}\frac{p_m}{m}s^m .
\end{equation}
Indeed the logarithm series is uniformly convergent there. A change
of branch adds an integral multiple of the period $L$ of the circle
over the torus in this normalization. In particular
\begin{equation}\label{eq:Pi}
 \frac{\partial\log w}{\partial\log U}\bigg|_t
 =1+s g'_\chi(s)=\Pi(s)
 =L^{-n}\int_T\frac{\eta}{1-sW}
 =\sum_{m\ge0}p_m s^m.
\end{equation}
This proves the assertion about $w$ without imposing any condition
on the intersections of $D$. The condition $w/U\to1$ fixes the
constant of integration. For $U=1$ the relative interpretation is
unchanged, including where the two sections meet.

\subsection{Periods on a maximal cone}
In the original Rees family of $D$ put
$z_i=s\theta_i$ on a maximal cone $\sigma$, $i\in\sigma$.
On compact subsets of its central open torus, use the analytic chart
of Section~\ref{sec:trace}. There
\[
 sW=\sum_{i\in\sigma}\lambda_i z_i+O(s),\qquad
 \omega=\epsilon_\sigma(1+O(s))\bigwedge_{i\in\sigma}d\log z_i
\]
with the sign of Lemma~\ref{le:old-cones} for the chosen order.
Take small fixed radii for all
but one coordinate $z_i$. The equation $sW=1$ has a unique root
near $(1-\sum_{j\ne i}\lambda_j z_j)/\lambda_i$. Denote by $V_i(s)$
the resulting $(n-1)$-torus on $H_s$. Orient it so that placing
the positive argument circle of $z_i$ first gives the orientation
of the trace torus. In dimension one the two charts have volumes
$d\log x$ and $-d\log y$, so this convention gives opposite signs
to the corresponding points.
On $H_s$ write $\alpha_s$ for the restriction of the quotient defined by
$d_Y(sW)\wedge\alpha_s=\eta$.
\begin{lemma}\label{lem:tube}
For each such end one has
\[
                      L^{1-n}\int_{V_i(s)}\alpha_s=\Pi(s).
\]
\end{lemma}
\begin{proof}
Choose inner and outer circles of $z_i$ with the other variables
fixed. On the inner torus arrange $\sum|\lambda_j z_j|<1$,
and on the outer one $|\lambda_i z_i|>1+\sum_{j\ne i}|\lambda_j z_j|$.
The entire closed annulus stays in the chart for small $s$,
and there is exactly one simple root between the circles. The inner
integral of $\eta/(1-sW)$ divided by $L^n$ is $\Pi(s)$, using
Theorem~\ref{th:period} at this very $s$ and the geometric series.

The outer integral vanishes. Indeed, for a large real $R\ge1$,
use the same chart at $s/R$, keeping $z$ fixed. This gives a
homotopy of tori in $V$, on which the value of $sW$ is $R$ times
$\sum\lambda_j z_j+O(s/R)$. Its modulus stays greater than one,
and the volume stays bounded in angular coordinates. The integral
is constant along this homotopy and tends to zero. The residue
theorem in the annulus gives outer minus inner equal to the negative
of the asserted residue, with the indicated powers of $L$.
\end{proof}

For a piecewise $C^1$ family of compact integral chains $B(s)$ in $V$ with boundary
in $H_s$, the variation of $\int_{B(s)}\eta$ with respect to $\log s$
is $-\int_{\partial B(s)}\alpha_s$. Indeed the velocity at the
boundary satisfies $d_Y(sW)(\dot y)=-1$. Now use Cartan's formula
and $d\eta=0$. This also proves holomorphy, since the antiholomorphic
velocity is killed by $d_Y(sW)$. Thus for any boundary composed of
these ends the whole answer is determined by one constant and the
signed multiplicity of the ends.
\section{Periods of closed cycles for boundary curves}\label{sec:ridge}
Closing the chain requires control of both ends of a stratum
of the boundary. A closed stratum curve $C$ is a one-dimensional
component of an intersection of $n-1$ boundary divisors, with
$C=M$ for $n=1$.

\begin{theorem}[Absolute periods]\label{th:ridge}
For a maximal boundary $D$, each character $\chi$ and each closed stratum curve $C$, there is a compact integral
$(n+1)$-cycle $\Sigma B_C$ in $Z_{U,t}$ such that
\[
 \exp\left(L^{-n}\int_{\Sigma B_C}\Xi\right)
   =\chi([C])\,\lambda^{\nu(C)}(-t/w)^{d(C)}=Q^{[C]}.
\]
Thus every monomial in the subgroup generated by these curves
is the exponential of a normalized absolute integral period.
\end{theorem}

Theorem~\ref{th:euler} identifies these functions with the
flat coordinates of the local quantum theory. This agreement
explains the term \emph{canonical coordinates}. We require no spanning assumption
on the stratum curves. Each has two ends in the boundary
stratification. The construction keeps track of the two ends
even when they have the same component labels.

Chan--Lau--Leung \cite{CLL} predicted that the coordinates
obtained from disk counts could be realized by periods over
cycles forming part of an integral basis. See the corrected
formulation in \cite[Conjecture~2 and Remark~3]{CLT}.
Chan--Lau--Tseng \cite[Theorem~5]{CLT} proved a version with
complex coefficients for canonical bundles over toric Fano
manifolds. Being part of a basis is an additional requirement
on integral cycles. Theorem~\ref{th:ridge} gives the periods
on the subgroup generated by the stratum curves. For the
non-toric pentagon the five coordinate cycles extend to an
integral basis by Theorem~\ref{th:pentmain}.

Doran--Kerr \cite[Section~5.3]{DK} construct the mirror map
for families of toric hypersurfaces using regulator periods.
In the Gross--Siebert approach \cite{GSlocal} one
normalizes the functions defining a degeneration. Ruddat--Siebert
\cite{RS} construct cycles from tropical curves and compute
their periods in families obtained from wall structures.
For the plane and a smooth cubic, van Garrel, Ruddat and
Siebert \cite[Propositions~3.3 and~4.2]{vGRS} obtain the mirror
and a logarithmic period by this method. Theorem~I of \cite{ILM}
recovers the equations of that mirror from relative loop
cohomology. We compare the periods explicitly below. Here the
family comes from filtering formal loops by contact order.
Two adjacent cones in the resulting degeneration suffice to
construct the cycle for their common stratum curve, with the
character and all weights retained.

Let $C$ be a closed one-dimensional stratum, with the convention
$C=M$ in dimension one. Write $J$ for the $n-1$ components containing
it. The two endpoints have additional components denoted $+$ and
$-$. Indeed the face complex is pure and adjunction gives two
points on a rational curve. These components may coincide, in which
case their common divisor has intersection number two with $C$. Put
\[
 e_j=-D_j\cdot C\ (j\in J),\qquad d=c\cdot C=2-\sum_{j\in J}e_j,
 \qquad \kappa=\chi([C]).
\]
The $e_j$ may have either sign. We construct a chain between the
two adjacent cones and close its boundary on $H_s$. Its ends
account for the whole vector $\nu(C)$.

\subsection{Coordinates along the double locus}
Write $Z=(Z_j)_{j\in J}$ for tangential coordinates. Choose the
ordering so that the relative volume in the positive chart at
$s=0$ is $d\log X\wedge d\log Z$, where $d\log Z$ denotes the
ordered wedge. In the negative chart the volume is
$-d\log Y'\wedge d\log Z$. Interchange the names of the ends
if necessary. In central coordinates $X,Y'$ are the two ray
coordinates. Near a compact subset of the double torus the
analytic family has an equation
\begin{equation}\label{eq:neck}
       XY'=s^d\bigl(\kappa Z^e+s h(s,X,Y',Z)\bigr).
\end{equation}
Here $h$ is holomorphic, locally in these coordinates. We give
details of the coefficient and the passage to analytic coordinates.

\begin{lemma}[The double locus with component labels]\label{le:old-node}
The coordinates in \eqref{eq:neck} exist without connectedness
of the boundary intersections. If both ends lie on the same
additional divisor, the two transverse coordinates belong to
the two different endpoint labels. The same weight occurs at
both ends in the potential.
\end{lemma}
\begin{proof}
We prove the assertion for $n\ge2$, the curve case being exact.
Let $\rho$ be the ridge of $C$. Choose a smooth projective
stratum refinement $\pi$ with connected intersections and a
refined ridge $\rho'$ of full dimension in $\rho$. Its curve $C'$
maps isomorphically to $C$. Indeed over the open stratum it is
the section of the toric modification corresponding to a maximal
cone of the subdivision of $\rho$, so the map of complete smooth
curves is birational. The adjacent maximal cones of $\rho'$
lie on opposite sides, over the two distinct points $x_+,x_-$
of $C$. Denote their extra primitive rays by $v'_+,v'_-$ and
the sum of the primitive rays of $\rho'$ by $v$. Set
\[
                      p_\pm=Nv+v'_\pm
\]
in the respective cones for $N$ sufficiently large. Denote the
original boundary vectors of these labels by $a_\pm$. Their
transverse entries are one, since the refined bases are unimodular
and the tangential rays give an integral basis of the original
ridge lattice. All entries in $J$ are arbitrarily large.

We first determine the support of the product in the original
filtration. The only possible output of loss at most $d$ has label
$b$ on $C$ and vector $a_++a_--\nu(C)$. To see this, positivity
in \cite[Theorem~8.1]{ILM} allows us to test support at augmentation.
Apply the wedge argument of \cite[Section~3.3 and Proposition~3.1,
Step~1]{ILM} on the original pair. Here are the details accounting
for the component labels. Resolve a contributing wedge. Write $m_v$
for the order of the base parameter on an exceptional curve $E_v$
and $g_j(v)$ for the order of the pullback of $D_j$. The effective
cycle $B=\sum m_v f_*[E_v]$ has $D$-degree the contact loss. On
the edge from a parent $u$ to $v$, intersecting the parameter and
boundary divisors with the curves in the subtree at $v$ gives
\[
 m_u g_j(v)-m_v g_j(u)
       = \sum_{\text{marks below }v}(a_\pm)_j-D_j\cdot B_v ,
\]
where $B_v$ is the corresponding part of $B$. The same formula
uses $m_u=1$, $g_j(u)=0$ at the outer component. The intersection
$D_j\cdot B_v$ is uniformly bounded by ampleness of $D$ when the
loss is at most $d$. Thus every exceptional component on the paths
to the marks lies in all the $D_j$, $j\in J$. The two marked
centres are $x_+,x_-$ even if the additional divisor is the same.
The union of the paths is connected, hence maps into the component
$C$, and covers it since the marked centres differ. Consequently
$B\ge C$. The degree bound forces equality. Balancing gives the
stated vector, and the point on the outer component lies on $C$.
This proves the support assertion.

On the refinement the vector
$p_++p_--\nu'(C')$ lies in the relative interior of $\rho'$ for
large $N$. It maps to $a_++a_--\nu(C)$ by the projection formula,
so it is exactly $b$. We next compute its coefficient. Let $A'$
be a positive ample boundary divisor on the refinement,
$d'=A'\cdot C'$, and $r$ the refined Rees variable. The loss
of $b$ is $d'$. By \cite[Proposition~3.1]{ILM} on this refinement,
it is the only possible output of loss at most $d'$. In the slab
chart of \cite[Lemma~7.3 and proof of Theorem~8.2]{ILM} write
$z$ for the refined tangential coordinates and $P,Q$ for the
transverse coordinates in the two ray directions. The equation
modulo $r^{d'+1}$ is
\[
       PQ=r^{d'}\kappa\, z^{-\nu'(C')|_{\rho'}}.
\]
Indeed the kink is $[C']$, the slab function reduces to one,
and replacing the opposite transverse direction by the second ray
supplies the tangential exponent by boundary grading. Use the
pullback character on refined curve classes. Divide the refined
lifts of $\theta_{p_\pm}$ by $z^{Nv}$, using the tangential
basis. The quotients reduce to $P,Q$ respectively, and their
product vanishes modulo $r^{d'}$. Modulo $r^{d'}$ and $P$, the
second quotient is a nonzerodivisor since it reduces to $Q$
in the polynomial branch. Hence the first quotient lies in
$(P,r^{d'})$, and likewise the second lies in $(Q,r^{d'})$.
More precisely they are $P(1+O(r))+O(r^{d'})$ and
$Q(1+O(r))+O(r^{d'})$, by reducing the corrections modulo
$r$ on each branch. In the flat slab algebra $A$ first take
the symbol of their product in
$r^{d'}A/r^{d'+1}A\simeq A/rA$. Only then restrict this symbol
to $P=Q=0$. The two error terms of order $d'$ contribute
multiples of $P$ or $Q$ to the symbol, so the restriction is
exactly $\kappa z^{-\nu'(C')|_{\rho'}}$. Comparing with the symbol of
$b$ shows that its coefficient is $\kappa$. This remains its
coefficient downstairs by compatibility of multiplication with
pushforward in \cite[proof of Theorem~8.2]{ILM}.

On the original family localize at the torus of the component
$C$ of the ridge. Take $Z_j=s\theta_j$ and
\[
       X=\widehat\theta_{p_+}/Z^{a_+|_J},\qquad
       Y'=\widehat\theta_{p_-}/Z^{a_-|_J}.
\]
Their central restrictions are the two branch coordinates, since
each maximal label restricts to its monomial on that branch and
to zero on the other. The central open around this torus is the
union of the two coordinate branches glued along the torus.
localizing the face algebra at a label interior to $\rho$ retains
exactly the two cofaces and their common face, with tangential
monomials inverted. This uses the component label in the
localization. The product just calculated gives
$XY'\equiv s^d\kappa Z^e\pmod {s^{d+1}}$, as required.
\end{proof}

The difference $XY'-s^d\kappa Z^e$ is divisible by $s^{d+1}$ there.
Near the central double torus the lifts and $s$ give an analytic
embedding locally, since they generate the cotangent space.
Extend the quotient holomorphically in the ambient coordinates.
The resulting hypersurface is the image germ. Indeed reduction
modulo $s$ gives the same reduced node and flatness of the image
over $s$ gives equality of the ideals by Nakayama. The embedding
and inverse can be used on a neighborhood of the compact central
set by shrinking, as the central coordinates separate its points.
Local extensions of $h$ suffice. The relative residue generator
and the given volume differ by a unit off the central double torus,
by Lemma~\ref{le:old-cones} and smoothness there. The ratio and its
inverse extend across the torus by the $S_2$ property of this
hypersurface, since the torus has codimension two. By the residue formula the relative
volume on the annulus in \eqref{eq:neck} is
\begin{equation}\label{eq:neckvol}
 \omega=(1+O(s))d\log X\wedge d\log Z.
\end{equation}
Indeed the multiplier of the hypersurface residue generator is
one modulo $s$ on both branches by the central volumes. In
eliminating $Y'$ the extra factor is
$X/(X-s^{d+1}h_{Y'})=1+O(s)$ whenever $|X|$ is bounded below by
a positive constant times $|s|^d$. All estimates hold uniformly
with $Z$ on the chosen compact torus.

\subsection{The chain and its constant}
First take $s>0$, $\lambda_i>0$ and $\kappa>0$. The same construction
works with other phases on choosing logarithms, as detailed below.
Use a small fixed radius $r$ for each $Z_j=r\exp(2\pi\mathrm i x_j)$,
$0\le x_j\le1$, and a still smaller fixed radius $a$ for the two
transverse coordinates. The latter choice ensures \eqref{eq:neck}
holds between the following two ends. Construct $B_C(s)$ in three steps,
orienting a path parameter before the angular coordinates.

\emph{First end and passage between cones.}
Start at the root in $X$ of $sW=1$ in the positive chart.
Move $X$ to $a$ with the other ray coordinates fixed. Use linear
interpolation of the logarithms in the chosen branches. In the
central chart the root is
$(1-\sum_{j\in J}\lambda_j Z_j)/\lambda_+$.
Consequently the integral divided by $L^{n-1}$ on this first part is
$\log a+\log\lambda_++o(1)$, by averaging the logarithm at the
root. The adjacent coordinate systems agree at $s=0$ on this
compact overlap. An interpolation of size $O(s)$ there joins the
two tori, at a cost $O(s)$ in the integral.

Next hold $Z$ fixed and let $X$ run logarithmically from $a$ to
$s^d\kappa r^{\sum e_j}/a$. This is a path of logarithmic
length $O(1+|\log s|)$. The solution for $Y'$ is the leading
expression $s^d\kappa Z^e/X$ times $1+O(s)$, uniformly along
this path. Indeed the implicit equation obtained by dividing by $X$
has derivative in $Y'$ of its right side bounded by $O(s)$.
Uniqueness glues the local solutions. At the far end we obtain,
up to a small interpolation in the negative chart, the torus
\[
               Y'=a\exp(2\pi\mathrm i\,e\cdot x).
\]
By \eqref{eq:neckvol} the normalized contribution of the passage is
\[
 d\log s+\log\kappa+\Big(\sum e_j\Big)\log r-2\log a+o(1).
\]
Here and below changes of charts on fixed compact overlaps are
$O(s)$ also in first derivatives by holomorphy.

\emph{Replacing the graph by coordinate tori.}
In the negative chart let $T_0$ have $Y'=a$ and all $Z$ angles
free. Let $T_j$ replace the $j$-th angular variable of $T_0$ by
the angle of $Y'$, keeping $Z_j=r$. Orient it in that slot.
The graph torus just obtained is homologous on the angular torus
to $T_0+\sum_j e_jT_j$ by expansion of its exterior product.
We need the integral of a chain realizing the homology.

On the unit cube take $Y'=a\exp(2\pi\mathrm i b\,e\cdot x)$,
$0\le b\le1$, with the $Z$ angles as above. Its orientation
$-db\wedge dx_1\wedge\cdots\wedge dx_{n-1}$ gives minus the graph
plus $T_0$ at the two ends. Its remaining sides are in the union
of the angular subtori $Z_j=r$. This union is the product of the
$Y'$-circle with the $(n-2)$-skeleton of the $Z$-torus in the
product cell structure. Its homology injects into that of the
angular torus, since the cellular differentials are zero.
We may thus correct the sides to $\sum e_j T_j$ by a chain in
the union. Use a compatible triangulation to take piecewise smooth
chains. The form vanishes on the correction, since one coordinate
is fixed. Using $-d\log Y'\wedge d\log Z$ on the cube gives
\[
        L\int_{[0,1]^{n-1}}e\cdot x\,dx+o(1)
                   =\pi\mathrm i\sum e_j+o(1)
\]
after division by $L^{n-1}$. In dimension one omit this step.

\emph{The remaining ends.}
Move the fixed coordinate on each torus to the root of $sW=1$
in that coordinate, holding the other coordinates fixed. For
$T_0$ the normalized integral is $\log a+\log\lambda_-+o(1)$.
For $T_j$ it is $-\log\lambda_j-\log r+o(1)$, since interchanging
the transverse and $j$-th coordinates reverses the volume sign.
These estimates follow by the same constant-term calculation as
at the first end. Thus all auxiliary radii cancel. The chain
has boundary on $H_s$ and
\begin{equation}\label{eq:constant}
 L^{1-n}\int_{B_C(s)}\eta
 =d\log s+\log\kappa+\log\lambda_++\log\lambda_-
    -\sum e_j\log\lambda_j+\pi\mathrm i\sum e_j+o(1).
\end{equation}
For complex parameters use the chosen logarithms on the paths to
the roots, and use $d\log s+\log\kappa+(\sum e_j)\log r-\log a$
as the final logarithm of $X$. Working on bounded sectors preserves
the estimates. The limiting graph has the same winding. This
constructs locally continuous integral chains at every choice of
nonzero coefficients. The ambient chains may pass through $H_s$
in their interiors, as is allowed in relative homology.

\subsection{The exact period and the suspension}
In the orientation of Lemma~\ref{lem:tube} the boundary multiplicities
are $-1,-1,e_j$. Their sum is $-d$. Thus the derivative in $\log s$
is $d\Pi(s)$ after normalization. Comparing \eqref{eq:constant}
and \eqref{eq:Pi} gives the exact identity
\begin{equation}\label{eq:ridgeint}
 L^{1-n}\int_{B_C(s)}\eta =
 d\log s+\log\kappa+\sum_i(D_i\cdot C)\log\lambda_i+
 \pi\mathrm i(2-d)+d\,g_\chi(s).
\end{equation}
Here the logarithms specify the paths just constructed. One can
add any multiple of $L$ to the answer by adding the compact torus.

We spell out the integral suspension from $H_n(V,H_s;\Z)$ to
$H_{n+1}(Z_{U,t};\Z)$. Use the maps
\[
 j:S^1\times V\longrightarrow Z_{U,t},\quad
 (u,y)\longmapsto(y,u,(U-tW(y))/u),
 \qquad
 k:\overline\Delta\times H_s\longrightarrow Z_{U,t},\quad
 (u,y)\longmapsto(y,u,0)
\]
where $\overline\Delta$ is the closed unit disk. For any compact
integral relative cycle $B$ put
\[
           \Sigma B=j_*(S^1\times B)+k_*(\overline\Delta\times\partial B).
\]
The boundary of the first product is $-S^1\times\partial B$, so
the two boundaries cancel. If $B$ changes by $\partial A$ the
change is $-\partial j_*(S^1\times A)$. Adding a chain $B'$ in
$H_s$ changes $\Sigma B$ by $\partial k_*(\overline\Delta\times B')$.
Thus the formula descends to integral homology. On the cap the form
vanishes by $\eta|_{H_s}=0$ and regularity across $u=0$. It follows
that $\int_{\Sigma B}\Xi=L\int_B\eta$, even if the interior of $B$
passes through $H_s$.

Exponentiating \eqref{eq:ridgeint} gives
\begin{equation}\label{eq:canonical}
 \exp\left(L^{-n}\int_{\Sigma B_C(s)}\Xi\right)
 =(-1)^d\chi([C])\lambda^{\nu(C)}s^d e^{d g_\chi(s)}
 =\chi([C])\lambda^{\nu(C)}(-t/w)^d .
\end{equation}
This proves Theorem~\ref{th:ridge}. Addition of cycles gives the
same formula on the lattice generated by the closed stratum curves.
A relation there gives periods in $L\Z$ after normalization.
We assert no uniqueness of the cycles in the kernel of the period.
In particular there is no division of an integral cycle by a
lattice index.

\topic{The plane and a smooth cubic}
Take the coordinate triangle in $\PP^2$, let $C$ be one of its
lines and set all weights and the character equal to one.
Dehomogenizing the intrinsic mirror of van Garrel, Ruddat and
Siebert \cite[Proposition~3.3 and \S4.5]{vGRS} gives the potential
$t(x+y+1/(xy))$. Write $U$ for its value, as in
Section~\ref{sec:boundary}. On the side of the smooth cubic $E$
we obtain the asymptotic coordinate $w$ by inverting the proper
potential. We specify the point constraint in this expansion.
For $\ell+1=3d$ the coefficient of $t^{\ell+1}w^{-\ell}$ in
\eqref{eq:smoothL} is $\ell N_{\ell,1}$, suppressing the
degree $d$. The point is fixed at the contact of order $\ell$,
as in
Gr\"afnitz \cite[Theorem~5.3 and Example~5.4]{Gra}.
The expansion in \cite[(4.2)]{vGRS} writes $\ell N_{1,\ell}$.
The description immediately following it, read in the order
of the displayed indices, would fix the simple contact.

The distinction is visible for lines. Fixing the double contact
at a general point of $E$ determines the tangent line, so
$N_{2,1}=1$. Fixing the simple contact at a general $P\in E$
requires $\cO_E(2Q+P)\simeq\cO_E(1)$ for the tangency point $Q$.
With a flex as origin this is $2Q=-P$ on $E$, with four
distinct solutions since multiplication by two is \'etale of
degree four.
Thus $N_{1,2}=4$, and the coefficient of $t^3w^{-2}$ in the
proper potential is $2N_{2,1}=2$.

The constant term of $(x+y+1/(xy))^m$ vanishes unless
$m=3a$, when it is $(3a)!/(a!)^3$. Thus the inversion formula
of \cite[Proposition~4.1]{GRZZ} applied to the proper potential
with these moments gives precisely \eqref{eq:wintro},
\[
 w=U\exp\left(-\sum_{a\ge1}\frac{(3a)!}{3a(a!)^3}
                              \left(\frac{t}{U}\right)^{3a}\right).
\]
Here the equality of the moments for the two boundaries also
follows from \eqref{eq:smoothmoment} and \eqref{eq:label}.

The parameter denoted by $s$ in \cite[(4.7)]{vGRS} is the
value of this $w$, whereas our $s$ is $t/U$. On positive real
branches their normalized relative period and ours are
\[
 \Pi_1(w,t)=3\log(t/w)+\pi\mathrm i,\qquad
 L^{-1}\int_{B_C(s)}\eta=3\log(t/w)-\pi\mathrm i
\]
by \cite[Proposition~4.2]{vGRS} and \eqref{eq:ridgeint},
respectively. The difference is one trace period $L$. Both
exponentials give $-(t/w)^3$. This compares the period
functions without choosing an identification of the two cycles.
The suspension above realizes the same coordinate on a compact
three-cycle.

\begin{corollary}\label{cor:match}
With the signs of Section~\ref{sec:euler}, set
$x^\beta=(-s)^{d(\beta)}\chi(\beta)\lambda^{\nu(\beta)}$.
The exponentiated periods of Theorem~\ref{th:ridge} are precisely
$Q^{[C]}$ in \eqref{eq:QRR}. One has
\[
                 \frac Uw=\mathcal U(Q),\qquad
 Q^\beta=(-t/w)^{d(\beta)}\chi(\beta)\lambda^{\nu(\beta)} .
\]
\end{corollary}
\begin{proof}
By \eqref{eq:label}, $g(\sigma x)=g_\chi(s)$, so $G(x)=w/U$.
Substitute into \eqref{eq:QRR} and use \eqref{eq:canonical}.
\end{proof}

Thus the value $U$ expressed in the asymptotic coordinate $w$
has a point-fibre interpretation on $M$. The formula for the ratio
holds even if no stratum curves are used. Since $w/U$ tends to one,
the inverse germ in $t/w$ converges by the analytic inverse function
theorem for each fixed $\chi,\lambda$.

\section{Relative cycles and the quantum connection}\label{sec:two}
The trace torus and the chains of Section~\ref{sec:ridge} determine
classes in a common integral local system. We identify it by its
asymptotic basis and compute the initial classes of the individual
chains. For these computations we first use generation by the
marked divisors. Section~\ref{sec:chi-move} will allow all divisors.

\subsection{Conventions for the quantum connection}
Unless otherwise specified, take $\chi=1$ and assume the boundary
is admissible. We specify separately where divisors must generate
cohomology. Put $L=2\pi\mathrm i$,
$G|_{H^{2j}}=j$, $c=c_1(TM)$,
$b=\dim_\C H^*(M;\C)$ and
\[
 \tau=\sum_i(\log\lambda_i)[D_i],\qquad
 \Psi(E)=\widehat\Gamma(TM)\,(2\pi\mathrm i)^G\operatorname{ch}(E),
 \qquad E\in K^0_{\rm top}(M).
\]
Here $\widehat\Gamma(TM)=\prod_a\Gamma(1+\delta_a)$ for the
ordinary Chern roots $\delta_a$, and the grading acts only on the
Chern character. We use $z=-1$ in the Brieskorn lattice,
so the exponential is $e^{-W}$. With the Poincar\'e
pairing used to identify rows with columns, the corresponding
period vectors solve
\begin{equation}\label{eq:gm-sign}
   \partial_{\log\lambda_i}s=-M_{[D_i]}(\lambda)s,
\end{equation}
where $M_a$ is small quantum multiplication by $a$, specialized by
$Q^\beta=\prod_i\lambda_i^{D_i\cdot\beta}$. Thus the quantum
flat section is taken at parameter $+1$ in the usual convention.
We omit the common factor $(2\pi)^{-n/2}$ of
\cite[(24)]{IriInt} on both sides.

On the universal cover of the weight torus let $s_\alpha$ be the
solution with leading term $e^{-\tau}\alpha$ for the cup product.
More precisely, for $\lambda_i=t u_i$, $t\to0^+$, on a fixed
logarithm branch one has
\begin{equation}\label{eq:gamma-s}
       s_\alpha(tu)=B(t,u)e^{-\tau}\alpha,\qquad B(0,u)=1,
\end{equation}
with $B$ holomorphic in $t$ near zero, locally uniformly in $u$.
These formulas also apply to the quantum connection at any fixed
coefficient character, adding its divisor logarithm to $\tau$
and multiplying the coefficient of each curve class $\delta$
by $\chi(\delta)$. In fact $B(t,u)=P_-(tu,-1)^*$ in the
specialized variables, by Lemma~\ref{le:row} and
\eqref{e:row-matrix}, with adjoint for the Poincar\'e pairing.
It is entire in $t$ by Corollary~\ref{co:row-bound}.
Equivalently, solve $t\partial_t B=-M_c B+B L_c$ with
$L_c=c\smile(-)$. The constant term of $M_c(tu)$ is $L_c$ and
$m+\operatorname{ad} L_c$ is invertible for $m\ge1$, proving
uniqueness by coefficients. The holomorphic factor is therefore
single-valued and the logarithms in $e^{-\tau}$ account for all
monodromy.
In particular a counterclockwise turn of $\lambda_i$ acts on
$s_{\Psi(E)}$ by tensoring $E$ with $\mathcal O(-D_i)$.

The scalar asymptotic
\begin{equation}\label{eq:gamma-poly}
   (s_\alpha(tu),1)_M=\int_M e^{-\tau}\alpha+o(1)
\end{equation}
for $u$ in any nonempty open set of positive real weights determines
the pairings of $\alpha$ against the subalgebra generated by the
marked divisors. If these generate classical cohomology over $\C$,
it determines $\alpha$. Indeed, a polynomial in $\log t$ tending
to zero is zero.
Varying $u$ and comparing coefficients in $\log u_i$ recovers the
pairings of $\alpha$ with all products of the marked divisors.
A single radial expansion need not suffice.

\subsection{Relative homology}\label{ss:relative}
For $R$ sufficiently large locally in $\lambda$, put
\[
 \mathcal R_\lambda=
 H_n(Y,\{\operatorname{Re} W_\lambda\ge R\};\Z).
\]
Write $s_A=s_{\alpha_A}$ for the solution obtained by integration
on a cycle $A$ as in \eqref{eq:gamma-int}. On the chosen sheet we
say that $A$ \emph{frames} $E$ if $\alpha_A=\Psi(E)$. Put
$K_{\rm fr}(M)=K^0_{\rm top}(M)/\operatorname{torsion}$.
The Fano framing is \emph{full} if the initial vectors of integral
cycles form exactly the lattice $\Psi(K_{\rm fr}(M))$.

At infinity on a general ray, the critical values give distinct
exponential rates. Selecting the solutions with these rates and
normalizing their lengths gives the asymptotic classes
$\mathcal A_j$ of Galkin--Golyshev--Iritani \cite{GGI}. We use
the calibration \eqref{eq:stokesrad} and any admissible phase
as in Section~\ref{sec:stokes}.

\begin{theorem}[The full lattice and Gamma framing]\label{th:gamma}
\begin{enumerate}[(i)]
\item The groups $\mathcal R_\lambda$ form an integral local
system of rank $\dim H^*(M;\C)$ over the entire weight torus.
On a logarithmic sheet their image under $A\mapsto\alpha_A$ is
precisely $\mathscr A=\sum_j\Z\mathcal A_j$, independent of the
admissible boundary. For the signed intersection $S$ obtained by transporting the
second cycle through a clockwise half-turn of the weights one has
\[
        S(A,B)=L^{-n}\int_M
            ((-1)^G\alpha_A)e^{\pi\mathrm i c}\alpha_B .
\]
\item The Gamma framing identifies $K_{\rm fr}(M)$ with the full
lattice, and the Euler pairing with $S$, if and only if each
$\Psi^{-1}(\mathcal A_j)$ belongs to $K_{\rm fr}(M)$.
\item The trace torus always frames $\mathcal O_{\pt}$. If
divisors generate classical cohomology over $\C$, the chains
for the closed stratum curves $i:C\hookrightarrow M$ frame
$i_*\mathcal O_C(-1)$ after reversing orientation, adding a
multiple of the point cycle and continuing the ends to infinity.
\end{enumerate}
\end{theorem}

The pairing on $K$-theory here is the index pairing of
$E^\vee\otimes E'$. Part~(ii) isolates the integrality assertion
of Gamma Conjecture~II. The categorical conjecture
\cite[Conjecture~4.6.1]{GGI} assumes the existence of a full
exceptional collection and asks for one realizing the asymptotic
basis. For toric Fano manifolds Galkin--Iritani
\cite[Theorem~6.4 and Remark~6.6]{GI} prove the numerical form
of Gamma Conjecture~II by constructing an integral $K$-basis.
Fang and Zhou \cite[Theorem~6.4]{FangZ} prove the categorical
form for smooth toric Fano manifolds near the large radius limit.
For del Pezzo surfaces Hu--Ke--Li--Yang
\cite[Theorems~1.1--1.2]{HKLY} prove Property~O and Gamma
Conjecture~I, and Hu--Ke--Li--Su \cite[Theorem~1.4]{HKLS}
prove Gamma Conjecture~II. Section~\ref{sec:gamma-pentagon}
will determine explicit integral representatives on the pentagon.

The two finiteness statements for the marked map and the critical
scheme control the ends of the integrals without a simultaneous
resolution of the pencils over the weight torus.

\begin{lemma}\label{le:gamma-top}
The groups $\mathcal R$ form
an integral local system, free of rank $b$. The oriented intersection
number $I$ pairs $\mathcal R_\lambda$ with $\mathcal R_{-\lambda}$
and is unimodular and invariant under simultaneous transport. For any locally flat
$A\in\mathcal R$ the formula
\begin{equation}\label{eq:gamma-int}
 (s_A,v)_M=\int_A e^{-W}\Phi(v)\big|_{z=-1}
\end{equation}
gives a solution of \eqref{eq:gm-sign}, where $\Phi$ denotes the
marked comparison of Theorem~\ref{th:lattice}. The integral uses a
representative with ends continued to $\operatorname{Re}W\to+\infty$.
\end{lemma}

\begin{proof}
\emph{Lifts with bounded speed.}
Use the finite morphism $\Theta=(\theta_i):Y\to\C^r$ and
finiteness of the critical scheme over the weight torus from
Section~\ref{ss:critical}. We claim that on the complement of a compact
set, locally uniformly in the weights, translations in the $W$-plane
can be lifted with
\begin{equation}\label{eq:speed}
         dW(v)=1,\qquad \|d\Theta(v)\|\le B .
\end{equation}
Indeed put $F_y=d\Theta(T_yY)$. If the norm of the restriction
of $\lambda$ to $F_y$ could tend to zero at escaping points, we
could change $\lambda$ by a covector tending to zero so as to
annihilate $F_y$. This would give escaping critical points over a
compact subset of the weight torus. Thus the norm is bounded
below. Lift a vector of bounded norm in $F_y$ on which $\lambda$
takes value one. Extend the lift locally and divide by its
$W$-derivative, enlarging the bound by a fixed factor. A partition
of unity gives \eqref{eq:speed}, with complex tangent vectors
viewed as real velocities. The second lift is $\mathrm i v$.

Translation away from critical values now exists along every
compact path. Indeed $\Theta$ is proper and the speed in its
target is bounded, using ordinary lifts on compact sets. To lift
variation of $\lambda$ while keeping $W$ fixed near infinity
use velocity $-(\dot\lambda\cdot\Theta)v$. Its projected speed
has at most linear growth. Cutting off in the interior gives
local trivializations of the pairs at any sufficiently distant
cutoff, also for the opposite half-plane. This proves the local
system assertion.

Write $f=\operatorname{Re}W$. Lifting real translations retracts
the pairs to the strip $-R\le f\le R$ relative to its respective
ends. This also proves independence of $R$. Compact relative
chains collared at opposite ends have an intersection number by
transversality and the boundary formula. At a general weight
$W$ has $b$ nondegenerate critical points by
Theorem~\ref{th:lattice}.
Relative to the upper end, the strip is obtained by adding one
middle-dimensional handle per point. Indeed, use the Morse
coordinates for $-f$ at the critical points, and off their
neighborhoods use the translation lifts just described. They can
be patched to the normalized gradient near the neighborhoods.
There is no escape in bounded $f$-time by \eqref{eq:speed} and
properness. Thus the Morse deformation and handle arguments
apply also to this open strip. Every index is $n$ by the
holomorphic Morse lemma, with disjoint handles allowed at a common
level. This proves freeness and the rank assertion.

The pairing is unimodular. Near a reduced separating fibre, the
critical points move holomorphically. The differentials of their
critical values are the tuples of theta values, since the vertical
differential vanishes. They are pairwise distinct. Hence one can
choose nearby complex weights for which the imaginary parts of
all critical values are distinct. Continue the two opposite local
Morse discs at each critical point along the horizontal rays until
$f=\pm R$, using the lifts above. Discs with different labels are
disjoint because their imaginary parts differ. For the same label
the two discs meet transversely only at the critical point. This
gives a diagonal matrix with entries $\pm1$ between two lists of
$b$ integral classes. As both groups are free of rank $b$, taking
determinants gives unimodularity, which persists under transport.

\emph{The integral.}
For fixed $W$, choose a smooth proper compactification resolving
the map to $\PP^1$, with normal crossings boundary. Near the poles
$1/W$ is a monomial in the boundary coordinates after absorbing a
unit. The lift of $\dot W=W$ by scaling a pole coordinate preserves
the boundary and extends smoothly to the compactification. Patch
these lifts over the exterior of a disk. Continue the boundary of
a compact chain at $f=R$ by this radial field, with the orientation
cancelling the boundary. At time $s$ one has $f=R e^s$.
Distances from the boundary decrease at most exponentially on each
compact initial chain, by tangency. Derivatives of the flow grow
at most exponentially in $s$ by compactness. Regular forms have
at most poles, so all terminal terms are killed by $e^{-R e^s}$.
Stokes, also applied to a relative homology continued by the same
flow, proves independence of the chain and annihilation of twisted
boundaries. A chain in the face cancels with the initial face of
its radial cylinder. We may put the initial boundary on $W=R$
by vertical translation inside $f=R$. For a regular top form $\alpha$
the tail integral then is
\[
           \int_R^\infty e^{-r}
                 \left(\int_{\delta_r}\alpha/dW\right)dr ,
\]
where $\delta_r$ is the transported boundary. These fibre periods
are intrinsic since the restricted quotient form is closed and
transport on finite intervals is unique on homology. This also
proves independence of compactification and compatibility in $R$.

\emph{Variation in the weights.}
We give details because a resolution chosen for one function need
not work in a family. At any fixed weight choose a representative
ending over the real ray $W=r$ for which the tail is semialgebraic
and $\|\Theta\|\le K r$ for a fixed $K>B$. To see this, first take
a compact semialgebraic representative at one large cutoff, using
triangulation. Carry its boundary by \eqref{eq:speed} to a larger
cutoff $R$ where the strict bound holds. The intervening compact
chain can be replaced by a semialgebraic one in the same relative
class with terminal boundary inside the bound, by triangulation
of the pair. Choose $R$ beyond the last breakpoint of semialgebraic
triviality for the proper family
\[
                W=r,\qquad \|\Theta\|\le K r
\]
over the ray \cite{BCR}. Use this trivialization on the tail.
On finite intervals the resulting cycles give the correct
transport also in the unrestricted fibres.

The terminal chains and the pieces over $r\in[m,m+1]$ have
polynomially bounded volumes in an affine embedding. Indeed the
coordinates are polynomially bounded by finiteness of $\Theta$
and the root bound for their monic equations. On each smooth piece
of a semialgebraic parametrization, estimate the volume by the
sum of the absolute coordinate minors. The area formula bounds
each integral by the volume of the projected box times a uniform
bound on the number of isolated preimages, by semialgebraic
triviality. This argument also handles multiplicities. We use
Stokes on compact semialgebraic chains as in \cite{HLTV}.

The same tail works for all nearby weights $\lambda'$, since
$\operatorname{Re}W_{\lambda'}\ge r/2$ there. It represents the
transported class by truncation at a common sufficiently large
level. To check the integral against the fixed-function definition,
truncate it at $r=m$ and radially continue this terminal boundary
for $W_{\lambda'}$. A terminal boundary with variable real
part at least $m/2$ gives the same prescription. One can move it
by radial flow to the face at $m/2$, since the radial parameters
needed are bounded and the swept finite chain cancels with the
initial part of the added end. Its initial volume in the
compactification and
its inverse distances to the boundary are polynomially bounded
in $m$. For the latter use the semialgebraic minimum distance on
each compact terminal set, and for the former use the same
projection estimate in a projective embedding. Hence the added
integral is bounded by a polynomial in $m$ times
$\int_0^\infty e^{Cs-(m/2)e^s}\,ds$ for a constant $C$, and tends
to zero. This proves agreement. Polynomial bounds on the original
tail allow differentiation under the integral sign to every order,
including vanishing of antiholomorphic derivatives.

Finally at $z=-1$ the comparison intertwines
$-\partial_{\log\lambda_i}+M_{[D_i]}$ with
$-\partial_{\log\lambda_i}+\lambda_i\theta_i$. Differentiating
\eqref{eq:gamma-int} gives \eqref{eq:gm-sign} by self-adjointness.
\end{proof}

\subsection{The half-turn}
Let $h$ be transport along $\lambda\mapsto e^{-\pi\mathrm i s}
\lambda$, $0\le s\le1$, and put
\begin{equation}\label{eq:halfturn}
    S(A,B)=(-1)^{n(n-1)/2}I(A,hB).
\end{equation}
The order of tangent spaces in $I$ is that of its arguments, with
the complex orientation on $Y$. A fixed compact cycle transports
to itself, using a common $R$ along each compact path.

\subsection{The cycles for sheaves on boundary curves}\label{sec:curve}
We return to $Y=Y_1$. Here is a direct link between the absolute
periods of Section~\ref{sec:ridge} and the Gamma framing. It does
not require any prior identification of the structure sheaf.

\begin{theorem}\label{th:curve}
Assume the hypotheses of Theorem~\ref{th:lattice} and suppose the
$D_i$ generate $H^*(M;\C)$ as a cup algebra. For a closed
stratum curve $i:C\hookrightarrow M$, at positive weights with
the real logarithms there is an integral cycle with end over a
positive ray whose period vector is
\[
                     s_{\Psi(i_*\mathcal O_C(-1))}.
\]
Here the forms inserted in the integrals are the representatives
under $\Phi$ at $z=-1$. The compact torus gives
$s_{\Psi(\mathcal O_{\pt})}$. In particular if the stratum curves
span the numerical curve lattice, these constructions supply the
curve and point charges with integral coefficients.
\end{theorem}
\begin{proof}

The scalar asymptotic test \eqref{eq:gamma-poly} needs only complex
generation. For a large positive number $R$ take the compact
relative chain
\[
              A(R)=-B_C(1/R)+(1-d)T,\qquad d=c\cdot C .
\]
Fix $T$ once and use the paths of \eqref{eq:constant}. By
\eqref{eq:ridgeint}, at weights $u_i>0$, writing
$\tau_u=\sum(\log u_i)[D_i]$, we have
\[
 L^{1-n}\int_{A(R)}\eta
   =d\log R-\tau_u\cdot C-\pi\mathrm i d-d g_1(1/R).
\]
The moments in $g_1$ use the weights $u$. The integral multiple of
$T$ has fixed the constant, which would be lost on exponentiating.

Choose a large $R_0$. Append to $A(R_0)$ the sweep of its oriented
boundary on $W_u=R$ for $R_0\le R<\infty$. The resulting integral
chain defines a class relative to any sufficiently distant positive
half-plane by truncation. The end is proper since $W_u=R$. It has
polynomial growth for every regular form and every fixed number
of parameter derivatives. In fact the boundary in each chart is
a compact angular torus given by the implicit root construction
of Section~\ref{sec:boundary}. The lifts of the algebra generators
are holomorphic near these compact tori in $1/R$, and the generators
themselves differ by fixed powers of $R$. Regular forms on the smooth
affine $Y$ are sums of products of functions and their differentials.
This proves the estimate, also for nearby complex weights.
Here $t$ denotes radial scaling of the weights and $u$ their
direction, independent of the coordinates in the conic bundle.

Use the pullback of the quantum connection by $(t,u)\mapsto tu$
on $\operatorname{Re}t>0$ times a small neighborhood of the chosen
positive $u$. For each $u$ move the chain with $u$, keeping its end over
$W_u=R$ and independent of $t$, and integrate $e^{-tW_u}\Phi(v)$ with
$\Phi(v)$ evaluated at $\lambda=tu$, $z=-1$. The estimate just
proved and exponential decay $e^{-\epsilon R}$ locally in this
domain make all terminal boundary terms vanish. Stokes and Cartan's
formula as in \eqref{eq:gamma-int} give the pulled-back equations in
both $u$ and $t$, including vanishing of antiholomorphic derivatives.
Therefore the solution has one constant initial vector $\alpha$
in \eqref{eq:gamma-s} throughout this domain. At $t=1$ this gives the
period vector of the original chain.

Let $P(R)=\int_{A(R)}\eta$. Stokes applied to the moving compact
part shows the sweep integral has density $P'(R)dR$. The scalar
period at weights $tu$ is therefore
\[
 \int_{A(R_0)}e^{-tW_u}\eta+\int_{R_0}^\infty e^{-tR}P'(R)\,dR
              =t\int_{R_0}^\infty e^{-tR}P(R)\,dR+O(t).
\]
Since $g_1(1/R)=O(R^{-2})$, its asymptotic divided by $L^{n-1}$ is
\[
              -d\log t-\tau_u\cdot C-\pi\mathrm i d-\gamma d+o(1),
\]
where $\gamma$ is Euler's constant. Now
$\operatorname{ch}_{n-1}(i_*\mathcal O_C(-1))=[C]$, the lower
components vanish and the top component integrates to $-d/2$
by Riemann--Roch and $\chi(\mathcal O_{\PP^1}(-1))=0$.
Together with $\widehat\Gamma=1-\gamma c+\cdots$ this gives
\eqref{eq:gamma-poly} for the indicated sheaf. The constant for
the point follows from Theorem~\ref{th:period}. This proves the
two identifications.
\end{proof}

The direction here is from compact relative chains to exponential
integrals. Compare Iritani's Laplace argument from the Fano Gamma
identity to local periods \cite[Theorem~4.6]{IriLap}.
The correction by a point class is essential in the reverse
calculation.

\section{The pairing and the rank of a cycle}\label{sec:automatic-pairing}
We show that the comparison of connections already fixes the
pairing of cycles, including its scale. A mixed derivative containing
each of the coordinates at a deepest stratum once will compute the
rank of an arbitrary cycle. This also works when several deepest
strata have the same set of branches.

Continue to assume the boundary admissible, without classical
generation. Write $\alpha^\vee=(-1)^G\alpha$ and $[\alpha]_0$ for
the degree-zero coefficient.

\begin{theorem}\label{th:automatic-pairing}
Integration identifies $\mathcal R\otimes\C$ with the solution
local system. The initial class of the compact torus is $L^n\pt$.
For the clockwise convention of \eqref{eq:halfturn} one has
\begin{equation}\label{eq:intrinsic-pairing}
 S(A,B)=L^{-n}\int_M \alpha_A^\vee\, e^{\pi\mathrm i c}\,\alpha_B,
 \qquad S(A,T)=[\alpha_A]_0 .
\end{equation}
Consequently any two cycles with Gamma framings have intersection
form $S$ given by the Euler form on their framings.
\end{theorem}

\subsection{Rigidity up to a scalar}
We separate the argument at a fixed coefficient character from
the determination of the scalar at the identity. The former
will apply even in families with singular identity fibre.
Put $\mu=G-n/2$ and let $z=1/t$. For a solution of
\eqref{eq:gm-sign} along $\lambda=tu$, set
\begin{equation}\label{eq:stokesrad}
 y_\alpha(z)=(2\pi)^{-n/2}t^\mu s_\alpha(tu),\qquad
 \frac{d}{dt}y_\alpha(1/t)=\big(-M_c(u)+\mu/t\big)y_\alpha(1/t).
\end{equation}
Indeed $t^G M_c(tu)t^{-G}=t M_c(u)$ by homogeneity.
By \eqref{e:moving-row}, with $\sigma$ the divisor logarithm at $u$
including the logarithm of the fixed character,
\[
 (s_\alpha(tu),v)_M=(a,v)_M+
   \sum_{\delta\ne0}t^{d(\delta)} e^{\sigma\cdot\delta}
          \left\langle\frac{a}{-1-\psi},v\right\rangle_{0,2,\delta},
 \qquad a=e^{-\sigma-c\log t}\alpha .
\]
On conjugating the two-point operator by $t^\mu$, dimension
gives total power $t^{l+1}$ for the term with $\psi^l$.
This is the descendant calibration with divisor shift
$e^{-\sigma/z}$ and factor $z^{-\mu}z^{L_c}$ of
\cite[Sections~2 and~4]{GGI}, including the choice at resonance.

For a clockwise turn in $t$, writing $t'=e^{-\pi\mathrm i}t$,
\begin{equation}\label{eq:clockwise-calibration}
 \big(y_\alpha(1/t),y_\beta(1/t')\big)_M
   =L^{-n}\big(s_\alpha(tu)^\vee,s_\beta(t'u)\big)_M
   =L^{-n}\int_M\alpha^\vee e^{\pi\mathrm i c}\beta .
\end{equation}
The first identity uses the isometry $t^\mu$,
$e^{-\pi\mathrm i\mu}=\mathrm i^n(-1)^G$ and
$(x,y^\vee)_M=(-1)^n(x^\vee,y)_M$. The middle pairing is flat
under simultaneous transport, since
$M_{[D_i]}(-\lambda)=-(-1)^G M_{[D_i]}(\lambda)(-1)^G$.
Taking $t\to0$ in \eqref{eq:gamma-s} cancels the divisor logarithms
except for the shift $-\pi\mathrm i c$ and gives the last identity.

\begin{lemma}[Normalization at a fixed character]\label{le:pairing-rigidity}
Let $M$ have only even cohomology and fix a coefficient character.
No admissibility at the identity is required in this lemma.
Suppose integration gives a morphism
from the relative local system to \eqref{eq:gm-sign} over the weight
torus, with unit period $\int_A e^{-W}\eta$. Assume the following
for general $u$.
\begin{enumerate}[(i)]
\item There are $b$ Morse points with distinct values $p_j$,
and $\eta$ is nonvanishing there. Parallel outgoing thimbles
along disjoint rays form a basis and the opposite rays give
a dual basis up to signs for the flat intersection $I$.
\item On each open decay sector the solutions of these thimbles
have differentiable stationary phase expansions
\[
 y_j(1/t)=e^{-tp_j}t^{k_j}(v_j+O(t^{-1})),\qquad
 k_j\in\Z,\quad v_j\ne0,
\]
to all orders on closed subsectors, with the usual Gaussian
leading term in the unit period. Small tilts of the rays give the
same solutions on overlaps.
\end{enumerate}
Then $k_j=0$, the $v_j$ form an eigenbasis for $M_c(u)$ and the
expansions hold on sectors of opening greater than $\pi$. Integration
is an isomorphism over $\C$. For a common $\kappa\in\C^\times$,
possibly depending on the character, one has
\begin{align}
 (-1)^{n(n-1)/2} I(A,B')&=
    \kappa L^{-n}\big(s_A(\lambda)^\vee,s_{B'}(-\lambda)\big)_M,
            \label{eq:opposite-scalar}\\
 \kappa(v_j,v_j)_M&=1 .\label{eq:phase-norm}
\end{align}
\end{lemma}
\begin{proof}
The leading equation in \eqref{eq:stokesrad} gives
$M_c(u)v_j=p_jv_j$. The distinct eigenvalues yield a basis.
Self-adjointness makes its lines orthogonal and nonisotropic.
Pairing the next equation with $v_j$ gives
$k_j(v_j,v_j)_M=(v_j,\mu v_j)_M=0$ by skew-adjointness.
Tilting the parallel rays a little to either side without crossing
other critical values extends the expansions to the union of the
two decay sectors, of opening greater than $\pi$. Independence
of the leading vectors gives invertibility for large $t$,
hence everywhere by flatness.

Thus there is a single-valued holomorphic horizontal endomorphism
$P(\lambda)$ of the quantum bundle given by
\[
 (-1)^{n(n-1)/2} I(A,B')=
 L^{-n}\bigl((P(\lambda)s_A(\lambda))^\vee,s_{B'}(-\lambda)\bigr)_M.
\]
Since $t^{G-n/2}$ preserves the Poincar\'e form, the diagonal
exponentials in the two basis matrices cancel in solving for
$t^G P(tu)t^{-G}$. Here it is essential that the intersection
matrix is diagonal in these opposite bases. Thus this conjugate
is bounded at infinity, by a finite cover by sectors.

At zero the constant action on initial classes commutes with
$L_c$ by single-valuedness and the nilpotent logarithm of radial
monodromy. Thus \eqref{eq:gamma-s} gives
$P(tu)=B(t,u)P_0B(t,u)^{-1}$, absorbing the fixed divisor
exponential into $P_0$. This $P_0$ commutes with $L_c$.
A homogeneous component lowering degree by $l>0$ would send
a primitive class in grade $j$ to grade $j-l$ killed by
$c^{n-2j+1}$, impossible by hard Lefschetz. The primitive
decomposition excludes all negative shifts.

In fact $t^G P(tu)t^{-G}$ is also bounded at zero. Write
$P(tu)=\sum_{m\ge0}t^m P_m(u)$. The radial equation reads
\[
 (m+\operatorname{ad}L_c)P_m
       =-\sum_{a=1}^m[M_{c,a}(u),P_{m-a}],
 \qquad M_c(tu)=L_c+\sum_{a>0} t^a M_{c,a}(u).
\]
Since $M_{c,a}$ shifts by $1-a$ and the inverse on the left
only raises or preserves shifts, $P_m$ has shifts at least $1-m$
for $m>0$. Liouville's theorem gives that the conjugate is constant
in $t$, with value the degree-preserving part of $P_0$. Hence $P$
itself is constant and graded on this line and commutes with
$M_c(u)$ by the radial equation. The unit is cyclic for $M_c(u)$
since its spectral projectors are nonzero multiplication operators,
so each has nonzero value on the unit. As $P1$ is a scalar
multiple of $1$, $P$ is scalar. Horizontality gives the same
scalar on the connected weight torus, proving
\eqref{eq:opposite-scalar}.

In holomorphic Morse coordinates $W_u=p_j+\sum x_a^2/2$, orient
the opposite thimble by multiplying the outgoing tangent basis
by $\mathrm i$. Their signed intersection is one. On a ray of
phase $\phi$ the common Jacobian phase $e^{\mathrm in\phi/2}$
cancels that of $t^{n/2}$ along its central decay direction.
With the clockwise branch $t'=e^{-\pi\mathrm i}t$, the opposite
limit after scaling by $(2\pi)^{-n/2}(t')^\mu$ and removing the
exponential is again $v_j$. Indeed it is in the same eigenline
and has the same nonzero top component, since the Gaussian in
the unit period acquires $\mathrm i^n$ and the top scaling
acquires $\mathrm i^{-n}$. With $t^\mu$ in place of $(t')^\mu$
the opposite limit is therefore $\mathrm i^{-n}v_j^\vee$.
Substitution in \eqref{eq:opposite-scalar}, using
$(v_j^\vee,v_j^\vee)_M=(-1)^n(v_j,v_j)_M$, proves
\eqref{eq:phase-norm}.
\end{proof}

\emph{Application at the identity.}
The torus of Theorem~\ref{th:period} divided by $L^n$ gives the
point row by Corollary~\ref{co:insert}. As all divisors annihilate
$\pt$, \eqref{e:moving-row} gives $\alpha_T=L^n\pt$.

Fix a general direction $u$ with nondegenerate critical points and
distinct critical values $p_j$ of $W_u$. Such directions exist by
the separation argument of Lemma~\ref{le:gamma-top}. On a small
sector about any given direction of $t$ choose parallel rays in the
$W_u$-plane from the $p_j$, disjoint and making an acute angle
after multiplication by $t$ with the positive axis. Use the
corresponding thimbles and the thimbles on the opposite rays at
the opposite parameter. They give bases with diagonal intersection
matrix by the argument of Lemma~\ref{le:gamma-top}.
For the first basis the vectors have asymptotics
\begin{equation}\label{eq:saddle-scaled}
 (2\pi)^{-n/2}t^{G-n/2}s_{A_j}(tu)=e^{-tp_j}\bigl(v_j+O(|t|^{-1})\bigr).
\end{equation}
For an insertion of half-degree $k$ take a homogeneous
representative of $\Phi$.
Its leading term at $(tu,-1)$ is $t^k$ times its specialization
at $(u,0)$, by the grading. Holomorphic Morse coordinates and
Gaussian integration contribute $t^{-n/2}$ times evaluation of
this coefficient at the critical point, multiplied by a nonzero
constant depending only on the point and the orientations. The
linear term integrates to zero on a symmetric disc, and the rest
of the ray outside the Morse neighborhood is exponentially smaller
by the growth estimates of Lemma~\ref{le:gamma-top}. More
precisely, for a ray of phase $\phi$ apply the estimates to
$e^{-\mathrm i\phi}(W_u-p_j)$, an affine change of the target.
After removing the critical exponential, the tail is exponentially
small uniformly for $\Re(te^{\mathrm i\phi})\ge\epsilon |t|$,
$\epsilon>0$. Use the
Poincar\'e dual degree $n-k$ in the vector. The evaluations are
independent by the Jacobian isomorphism at $z=0$. The opposite
basis has the corresponding expansion with $e^{tp_j}$. Further
Taylor terms in Morse coordinates give expansions to all orders
and holomorphy permits differentiation on smaller sectors.
Small tilts give the same solutions on overlaps by continuation
of the compact truncations and the same tail bound.
Lemma~\ref{le:pairing-rigidity} therefore identifies the solution
system and gives \eqref{eq:opposite-scalar}.

\subsection{Computing rank by a deepest stratum}
We compute the scalar without a positivity assumption on real
points of $Y$. Choose $I$ of cardinality $n$ with $D_I$ nonempty
and order it as $1,\ldots,n$. Write $m_I=\#D_I$.

\begin{lemma}\label{le:rank-period}
For a general positive $u$ and any $A$ as above one has
\[
 \lim_{t\to0^+}\int_A e^{-tW_u}
                     \prod_{i\in I}(tu_i\theta_i)\eta
          =m_I S(A,T)=m_I[\alpha_A]_0 .
\]
\end{lemma}
\begin{proof}
The equality of the limit with the last expression follows by
applying the distinct operators $-\partial_{\log u_i}$ to the
unit period. On the quantum side one can differentiate the
convergent expansion \eqref{eq:gamma-s}. All terms with a positive
power of $t$ tend to zero, also after logarithmic differentiation,
and $\int_M\prod_{i\in I}[D_i]=m_I$.

For the geometric calculation put the end over $W_u=R$ as in
Lemma~\ref{le:gamma-top}, and denote the transported boundary
by $\delta_R$, oriented after the radial parameter. Put
\[
 s=R^{-1},\qquad X_i=s u_i\theta_i,\qquad H=\sum_i X_i,\qquad
 d_Y H\wedge\alpha_s=\eta\quad\text{along }H=1 .
\]
The part of the integral over $R\ge R_0$ is
\begin{equation}\label{eq:rank-integral}
 \int_{R_0}^\infty e^{-tR}(tR)^n J(1/R)\frac{dR}{R},
 \qquad J(s)=\int_{\delta_R}\Big(\prod_{i\in I}X_i\Big)\alpha_s .
\end{equation}
Here $d_YH=s\,dW_u$ on each fibre of the Rees family. The compact
part is $O(t^n)$. We will prove
\begin{equation}\label{eq:rank-j-limit}
 \lim_{s\to0^+}J(s)=\frac{m_I}{(n-1)!}S(A,T).
\end{equation}

\emph{Specialization of chains.}
Work in the slice $H=1$ of the original affine Rees space.
We may represent the transported classes by cycles in a fixed
bounded part of that slice. Indeed $|\theta_i|/R$ can be kept
bounded on the ends by Lemma~\ref{le:gamma-top}, and the Rees
space is finite over the coordinates $(s,X_i)$ by the finite
module argument in Section~\ref{ss:critical}. Only the transported
homology class matters since the integrand of $J(s)$ is closed
on the slice. We detail the passage to the limit there.

The central slice has one affine hyperplane
$F_\sigma=\{\sum_{i\in\sigma}X_i=1\}$ per maximal cone, glued
along its coordinate sections. On a log resolution of the family
of slices the form $d\log s\wedge\alpha_s$ has at most logarithmic
poles over zero. Indeed the slice off zero is the open part of $Y$
where $W_u\ne0$, with $s=1/W_u$. On it
$-d\log s\wedge\alpha_s=\eta$. The latter has at most logarithmic
poles at every divisorial valuation by the log canonical projective
compactification in \cite[\S7.1, Lemma~7.6]{ILM}.
Section~\ref{sec:old-tori} identifies its normalized form with
$\eta$ even if the subdivision and ample weights differ.
More explicitly, take a common resolution
of the rational map to this proper compactification. Pullback of its
logarithmic generator has order at least $-1$ along every divisor,
and this tests each divisor on the resolved slice by strict transform.
In dimension one use $d\log x$ on $\PP^1$. Take the resolution to be
an isomorphism off the central fibre near $s=0$ and over the open
parts of the $F_\sigma$ with all coordinates nonzero. By further
blowing up intersections we can and do separate the strict transforms
of the $F_\sigma$.

Take the inverse image under the proper resolution of a closed
bounded coordinate box large enough to contain these representatives,
with $0\le s\le s_0$. In this compact semialgebraic set triangulate
the nonnegative real parameter function
$s$, as in the semialgebraic triangulation theorem \cite{BCR}.
For all small positive $s$ the slices in this triangulation are
identified and the identification extends continuously to a map
to the zero slice. Indeed, below the smallest positive vertex
level, use the segments from the opposite positive faces to the
zero faces in each simplex. The identifications preserve the
transported class in the full smooth fibres, by local triviality
on the positive interval. Thus we may use cycles given by finitely
many fixed simplices with continuous semialgebraic parametrizations
up to $s=0$. They specialize to a cycle, and converge as currents
on smooth test forms by \cite[Theorem~3.5 and Proposition~4.4]{HLTV}.
Let $\delta_0$ be the pushforward of the limit to the central
slice.

\emph{Removing the poles.}
For every $\sigma$ on $I$, let
\[
 \beta_\sigma=\epsilon_\sigma
      \sum_{j=1}^n(-1)^{j-1}X_j\,dX_1\wedge\cdots
            \wedge\widehat{dX_j}\wedge\cdots\wedge dX_n.
\]
On $F_\sigma$ this is $\epsilon_\sigma dX_2\wedge\cdots\wedge dX_n$.
Use a smooth form $\beta$ on the resolution equal to
$\beta_\sigma$ near the strict transform of each such component,
using disjoint cutoffs supported away from all other strict
transforms. In the logarithmic frame the coefficients of
\[
        d\log s\wedge
          \left(\Big(\prod_{i\in I}X_i\Big)\alpha_s-\beta\right)
\]
vanish on the whole reduced central divisor. On a strict transform
this follows generically by Lemma~\ref{le:old-cones}, or by the
vanishing of a missing coordinate, and hence holds everywhere on it.
On any exceptional component some $X_i$, $i\in I$, vanishes.
Both $X_i$ and $dX_i$ then have zero coefficients in the logarithmic
frame along that component.

Here is a bound justifying use of this coefficient calculation under
integration. Locally $s$ is a monomial in normal crossings coordinates
times a unit. By smoothness and the preceding vanishing, the
coefficients are $O(s^\epsilon)$ for some $\epsilon>0$ on the
compact part in question. Indeed they are bounded by a constant
times the distance to the nearest component. Contract with a bounded
logarithmic lift of $s\partial_s$ and restrict to the fibre.
The absolute integrals of products of $n-1$ logarithmic differentials
on our simplices are $O((1+|\log s|)^{n-1})$. To see this, in
semialgebraic coordinate charts split each $dz/z$ into radial and
angular parts. On finitely many sectors the angular differential
is bounded times the differential of a real coordinate of $z/|z|$.
Project onto the resulting lists of radii, angular coordinates and
ordinary coordinates. Regular fibres of these projections on the
parametrizing simplices have uniformly bounded cardinality by
semialgebraic finiteness. The area formula gives the stated bound,
since the radii lie between a fixed power of $s$ times a constant
and a fixed upper bound, and are integrated with $dr/r$.
Thus the difference tends to zero after integration. On exceptional
components the restriction of $\beta$ is zero. The limit of $J$
is therefore the sum of the integrals of $\beta_\sigma$ over the
parts of $\delta_0$ on the $F_\sigma$ indexed by $I$.

\emph{Multiplicity and sign.}
On each such $F_\sigma$ we have a relative cycle modulo the
union $D_\sigma$ of its coordinate sections, by subdividing
$\delta_0$ compatibly with the faces. Its group
$H_{n-1}(F_\sigma,D_\sigma;\Z)$ is generated by the real simplex
$X_i\ge0$, oriented by $\epsilon_\sigma dX_2\wedge\cdots\wedge dX_n$.
Indeed the nonempty proper intersections in the arrangement are
contractible and its nerve is the boundary of a simplex. In
dimension one use the single point. The indicated form integrates
on the generator to $1/(n-1)!$. The signed multiplicity is
$(-1)^{(n-1)(n-2)/2}$ times intersection with the torus of small
fixed radii in $X_2,\ldots,X_n$, oriented by the corresponding
arguments and $\epsilon_\sigma$, as one sees on that simplex.
This intersection is the same on $\delta_R$ with the lifted torus
on the smooth slice. Indeed one can test by a Thom form supported
in a small tubular neighborhood in the smooth chart, continuing it
to a smooth form on the total space, and use the convergence
of currents above.

To compare with $T$, take the circle $|W_u|=R$ followed by those
same angular coordinates, holding $u_i\theta_i/R$ of small fixed
modulus for $2\le i\le n$. Use the chart at $s=1/R$.
This represents $T$ since the first coordinate at $s=0$
runs on the circle translated by $-\sum_{i=2}^n X_i$, which winds
once and can be untranslated without meeting zero. The small
analytic perturbation leaves the homology unchanged. Its orientation
is $\epsilon_\sigma$ times the displayed order. Choose $R$ beyond the image of the compact part and truncate
the end of $A$ farther out. It meets this torus only above the
point $W_u=R$ of the circle.
The positive radial tangent followed by the angular tangent gives
complex orientation in the base. Moving the latter past the
$n-1$ tangents of $\delta_R$ contributes $(-1)^{n-1}$.
Consequently the signed multiplicity is exactly
$(-1)^{n(n-1)/2}I(A,T)=S(A,T)$ on each sheet. This proves
\eqref{eq:rank-j-limit}. Substitution in \eqref{eq:rank-integral},
dominated convergence after setting $v=tR$, and
$\Gamma(n)=(n-1)!$ finish the proof.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:automatic-pairing}]
Since the period map is an isomorphism over $\C$, there is an $A$
with $[\alpha_A]_0\ne0$. Since $\alpha_T=L^n\pt$, testing
\eqref{eq:opposite-scalar} against $T$ and using
\eqref{eq:clockwise-calibration} gives $S(A,T)=\kappa[\alpha_A]_0$.
Lemma~\ref{le:rank-period} forces $\kappa=1$. This proves
\eqref{eq:intrinsic-pairing}. Finally Euler reflection on
each Chern root gives
\[
 \widehat\Gamma(TM)^\vee e^{\pi\mathrm i c}\widehat\Gamma(TM)
     =L^G\operatorname{td}(TM).
\]
Hirzebruch--Riemann--Roch gives the assertion about Gamma framings.
\end{proof}

\section{Full Gamma framing and the asymptotic basis}\label{sec:stokes}
We identify the integral structure intrinsic to the loop mirror.
This gives a test on the Fano variety alone, independent of its
boundary.

\subsection{The normalization of a thimble}
Take $\chi=1$ with an admissible boundary and choose general
weights $u$ and a logarithm. Use \eqref{eq:stokesrad}.
For an admissible phase $\phi$, meaning that no difference of two critical values
is parallel to $e^{\mathrm i\phi}$, let $\Delta_j$ be the thimbles
on the rays $p_j+e^{\mathrm i\phi}\mathbb R_{\ge0}$, transported
to the chosen sheet. Denote by $\mathcal A_j$ the asymptotic
classes in the convention of \cite[Section~4.5]{GGI}. Thus
$e^{p_j/z}y_{\mathcal A_j}$ tends on a sector of opening greater
than $\pi$ about $\phi$ to the corresponding idempotent normalized
to square length one for the Poincar\'e form. Its sign is free.

\begin{theorem}\label{th:stokes}
Up to the individual orientation signs, $\alpha_{\Delta_j}=\mathcal A_j$.
In particular the integral lattice of initial classes is
$\sum_j\Z\mathcal A_j$. The Fano framing is full if and only if
\begin{equation}\label{eq:numerical-gamma}
             \Psi^{-1}(\mathcal A_j)\in K_{\rm fr}(M)
                    \quad\text{for every }j,
\end{equation}
where the inverse is taken over $\C$. In that case the
intersection pairing is the Euler pairing and the identification
is valid on the entire weight torus with the prescribed monodromy.
\end{theorem}
\begin{proof}
By \eqref{eq:saddle-scaled} each leading vector lies on the
corresponding idempotent line, since evaluation is projection
in the Jacobian algebra and distinct idempotents are orthogonal.
Lemma~\ref{le:pairing-rigidity} gives the sector of opening
greater than $\pi$ and \eqref{eq:phase-norm} with $\kappa=1$
gives unit square length. Such a solution is unique for a fixed
leading vector. Express a difference in the basis of thimble
solutions. If a term of rate $q\ne p_j$ occurs,
$e^{(p_j-q)/z}$ grows on some ray in the sector. Perturb this ray
so the fastest growing term is unique. Its leading vector cannot
cancel, contradicting the zero limit of the rescaled difference.
The coefficient at $p_j$ must then vanish as well.

This identifies the initial classes. The thimbles form
an integral basis by the opposite-thimble intersection argument
of Lemma~\ref{le:gamma-top}. If \eqref{eq:numerical-gamma} holds,
their preimages have unimodular Euler matrix by
\eqref{eq:intrinsic-pairing} and Riemann--Roch. In an integral
basis of the free group the determinant of this matrix is the
square of their index times an integer. The index is therefore
one. Conversely, full framing implies the condition immediately.
Transport gives the last assertion by \eqref{eq:gamma-s}.
\end{proof}

\subsection{Changing the boundary}

\begin{corollary}\label{cor:changeD}
For any two admissible boundaries of the same $M$, the lattices
of initial classes coincide in $H^*(M;\C)$. They equal the span
over $\Z$ of the normalized asymptotic classes at \emph{any}
point of the small divisor space with simple spectrum for
$c\star$, for every admissible phase on the logarithmic cover.
Thus full framing for one boundary implies it for the other.
The common lattice is invariant under tensoring in Gamma
coordinates by every line bundle on $M$.
\end{corollary}
\begin{proof}
Work on the logarithmic cover $H^2(M;\C)$ of the small divisor
parameters. The entries of $c\star_\tau$ are finite sums of
exponentials. The locus where its eigenvalues are distinct is
connected, being the complement of the zero set of a nonzero
holomorphic discriminant. It contains the points obtained
from general weights for either boundary by the marked Jacobian
comparison and Lemma~\ref{le:gamma-top}. Join one such point
to any other point of this simple locus by a path in it.

We justify the use of isomonodromy along the path. At each
$\tau$ the spectral projectors of $c\star_\tau$ are polynomials
in that operator, hence are themselves multiplication operators.
Their images are one-dimensional ideals, so the small quantum
algebra is semisimple. Specialize the curve variables to
$q^\beta=\exp(\tau\cdot\beta)$. By
\cite[Remarks~6.3--6.4 and Theorem~6.6]{Cotti} the big quantum
product has a convergent germ at this specialization. Indeed
the finiteness assumption there holds for a Fano variety.
By the divisor equation its divisor slice is our small family
translated by $\tau$, and the Euler field on this slice is $c$.

Shrink this semisimple germ so that a chosen admissible phase
remains admissible. The normalized sectorial frame of
\cite[Proposition~2.5.1]{GGI} is horizontal also in the parameter
directions. Restrict it to the divisor slice. The calibrated
frame \eqref{eq:stokesrad} is horizontal there as well, by the
two-point formula above with arbitrary divisor logarithms.
Hence the transition matrix is constant, so the initial classes
are constant after fixing signs and order. Subdivide the path
into finitely many such segments and change phase at their
common endpoints.

By \cite[Corollary~2.6.6 and Sections~4.3--4.5]{GGI} a simple
crossing gives an adjacent mutation. To treat simultaneous
crossings, keep the two endpoint phases admissible and perturb
the point slightly in the convergent big quantum germ. The
distinct eigenvalues are local canonical coordinates there, so
one can arrange that only one pair crosses at a time. Both
endpoint frames are horizontal along this perturbation. Their
transition matrix is therefore unchanged on returning to the
divisor slice. Up to signs, a
mutation exchanges two vectors and subtracts from one a multiple
of the other given by their ordered pairing. The pairing of
\cite[(3.4.5)]{GGI} is exactly \eqref{eq:intrinsic-pairing}
since $e^{\pi\mathrm i\mu}=\mathrm i^{-n}(-1)^G$.
It is integral on the initial basis by
Theorem~\ref{th:automatic-pairing}. Each mutation is therefore
unimodular and preserves integrality of the pairing on the new
basis. This proves equality of the two lattices.

Finally join $\tau$ to $\tau+LB$ for an integral divisor $B$.
The product matrices agree at the two ends. By the two-point
formula, the calibrated solution with initial class $\alpha$
at the second end is the one with initial class $e^{-LB}\alpha$
at the first. Thus $e^{-LB}$ preserves the common lattice.
In Gamma coordinates this is tensoring by $\mathcal O(-B)$.
\end{proof}

\begin{corollary}\label{cor:orbit}
Suppose $K_{\rm fr}(M)$ is generated additively by line bundles.
Then the full framing holds if and only if
$\widehat\Gamma(TM)\in\mathscr A$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:changeD} the one class supplies all line
bundle translates. Thus $\Psi(K_{\rm fr}(M))\subset\mathscr A$.
The Euler pairing is unimodular on $K_{\rm fr}(M)$ by topological
$K$-theory Poincar\'e duality and the universal coefficient
sequence, whose torsion term vanishes on passing to the free
quotient. Therefore this inclusion is equality.
\end{proof}

\section{From exponential periods to all absolute periods}\label{sec:inverse}

Cut a relative cycle at $W=R=U/t$ and take the circle $|u|=|v|$
in each conic fibre. Its collapse along the boundary gives the
suspension $\Sigma$. For an admissible boundary at $\chi=1$ this
constructs all the absolute periods, including those of higher
logarithmic growth.

\begin{theorem}[Absolute periods of the local mirror]\label{th:fullintro}
For $R=U/t$ sufficiently large positive, cutting and suspending
give an integral isomorphism
\[
               \mathcal R_\lambda\simeq H_{n+1}(Z_{U,t};\Z).
\]
The period of every class is recovered from its exponential
period by the convergent residue formula \eqref{eq:mellin-res}.
When the Fano framing is full, this gives the compactly supported
Gamma framing of $\operatorname{Tot}(K_M)$ modulo torsion, with
periods \eqref{eq:local-charge}. In that case
\[
       Q^\beta=\lambda^{\nu(\beta)}(-t/w)^{d(\beta)}
\]
is the exponential of a normalized absolute integral period for
\emph{every} integral numerical curve class $\beta$. For a given
$\beta$ it suffices that the first Chern characters of all
$\Psi^{-1}(\mathcal A_j)$ pair integrally with $\beta$.
\end{theorem}

The last condition is also necessary for identities of germs in
the weights if the marked divisors generate classical cohomology
over $\C$ (Proposition~\ref{prop:coordobstruction}).
We compute the exact kernel of the period map in the weights
in Theorem~\ref{th:joint-kernel}, and in all the curve characters
in Corollary~\ref{cor:freecharacters}.

For toric mirrors the collapsing circle gives an isomorphism over
$\Q$ in \cite[Proposition~14 and Remarks~15--16]{CLT}. Iritani
\cite{IriInt} established the Gamma integral comparison for toric
orbifolds. His Laplace transform \cite[Theorem~4.6 and Section~5]{IriLap}
passes from a positive real period to the canonical bundle under
a mirror Gamma hypothesis. J.~Wang \cite{JW} computes local
central charges for cycles associated with tropical curves in the
toric setting. Here the integral isomorphism and Mellin inversion
apply to every relative cycle independently of full Gamma framing.
The constant matters since changing the normalized period by $L$
adds the period of the suspended trace torus.

\subsection{Cutting and suspending}
Fix the coefficients of $W$, put $V=(Y_\chi)_{\rm reg}$ and write
$R=U/t$, $H(R)=W^{-1}(R)\subset V$. Take $R$ large positive
at first. There are natural isomorphisms
\begin{equation}\label{eq:cut-suspend}
 H_n(V,\{\operatorname{Re} W\ge R\};\Z)
 \xleftarrow{\ \sim\ } H_n(V,H(R);\Z)
 \xrightarrow[\Sigma]{\ \sim\ }
 \ker\big(H_{n+1}(Z_{U,t};\Z)\longrightarrow H_{n+1}(V;\Z)\big).
\end{equation}
For smooth affine $Y_\chi$ the kernel is the entire group.

Indeed, compactify the graph of this one function and take a
resolution which preserves $V$, with simple normal crossings
boundary. Near the pole divisor one can write
$1/W=\prod y_j^{m_j}$ in local coordinates, by absorbing a unit.
The radial and angular fields lift to smooth fields tangent to all
boundary components by scaling and rotating a pole coordinate.
Partitions of unity give lifts over the whole exterior of a disk.
They give local triviality there and a retraction of the preimage
of the right half-plane to the fibre over $R$, by lifting the
straight-line contraction. This proves the first isomorphism.
In particular it only requires control at infinity for a fixed
function.

For the second, write $Z=Z_{U,t}$ and $Z^*=Z\cap\{u\ne0\}$.
The complement is $H(R)\times\C_v$, with normal coordinate $u$.
Via Thom isomorphism and $Z^*\simeq V\times S^1$ the boundary
$H_{j+2}(Z,Z^*)\to H_{j+1}(Z^*)$ takes a cycle on $H(R)$ to
its product with the circle, with circle first. Indeed the normal
disk may be taken at $v=0$. The projection to $V$ splits by $u=1$.
Removing its summand, the homology sequence in degree $n+1$ is
therefore an extension of
$\ker(H_{n-1}(H(R))\to H_{n-1}(V))$ by
$\operatorname{coker}(H_n(H(R))\to H_n(V))$.
The chain formula of Section~\ref{sec:ridge} maps the relative
sequence for $(V,H(R))$ to this extension, inducing the identity
on both groups by its circle and disk terms respectively. The
projection of a suspension vanishes in homology, as the products
project through their second factors (equivalently use normalized
singular chains). This proves \eqref{eq:cut-suspend} over $\Z$.
Finally the homotopy dimension of a smooth affine $n$-fold is at
most $n$, by Morse theory for a strictly plurisubharmonic exhaustion.

\subsection{The germ at the cutoff}
Represent an integral class $A$ in the first group of
\eqref{eq:cut-suspend} by a compact chain $A(R_0)$ ending on
$H(R_0)$ for a sufficiently large $R_0$. Append the sweep of its
boundary to $R$ to obtain $A(R)$, and continue along the ray for
the exponential integral. Write
\[
 P(R)=\int_{A(R)}\eta,\qquad
 S(a)=\int_A e^{-aW}\eta,\qquad a>0.
\]
In particular $\int_{\Sigma A(R)}\Xi=L P(R)$.
Here $a$ scales the weights and is independent of $t$ in $R=U/t$.

\begin{lemma}\label{le:mellin-cut}
At zero let $S(a)=\sum_{m\ge0}a^m\sum_{k=0}^{N}f_{mk}(\log a)^k$
be convergent.
Then, with a compatible branch of $\log R$,
\begin{equation}\label{eq:mellin-res}
 P(R)=\sum_{m\ge0}\operatorname*{Res}_{z=-m}
 \frac{R^z}{\Gamma(1+z)}
 \sum_{k=0}^{N}\frac{(-1)^k k! f_{mk}}{(z+m)^{k+1}}\,dz .
\end{equation}
The expansion converges for $|R|$ large.
\end{lemma}
\begin{proof}
We first justify recovery of the germ from poles. The relative
period is holomorphic on the cover of the exterior, since its
derivative is the integral of $\eta/dW$ over the transported
boundary. In particular the antiholomorphic derivative vanishes
by the same variation formula. It has polynomial growth on each
bounded sector. Indeed the flows above have bounded first
derivatives of their vector fields on the compactification.
The differentials of the flows grow at most exponentially in
$\log |R|$, and tangency gives the same bound on inverse distances
to the boundary for a compact initial chain. The form has at most
poles there. Integrating over the swept chain preserves polynomial
growth. This argument also applies to every class of a basis of the
relative homology over $\C$, which has finite dimension by algebraic
triangulation.

Form the column of their periods and let $e^{2\pi\mathrm i B}$
be its monodromy on a positive turn. Multiplication by $R^{-B}$
makes the column single-valued of polynomial growth, hence
meromorphic at infinity. Expanding in Jordan form shows that $P$
has a convergent expansion in powers $R^{\rho-j}$ times polynomials
in $\log R$, with finitely many $\rho$ and $j$ integral bounded
below. Collect equal powers. In
$\int_{R_0}^\infty R^{-z-1}P(R)\,dR$ the term
$R^b(\log R)^k$ gives principal part $k!/(z-b)^{k+1}$.
Subtracting successively finite parts of the expansion gives
meromorphic continuation to every half-plane. The principal parts
therefore recover the germ exactly.

Integration by parts gives
\[
 S(a)=E(a)+a\int_{R_0}^\infty e^{-aR}P(R)\,dR,\qquad
 E(a)=\int_{A(R_0)}(e^{-aW}-e^{-aR_0})\eta .
\]
Here $E$ is entire and $E(0)=0$. The difference $S-E$ decays
exponentially at positive infinity. For $\operatorname{Re}z$ large,
absolute convergence gives
\[
 \int_{R_0}^\infty R^{-z-1}P(R)\,dR
   =\frac1{\Gamma(1+z)}
       \int_0^\infty a^{z-1}(S(a)-E(a))\,da .
\]
The principal parts of the last integral come from zero. Those
from $E$ are simple poles at strictly negative integers, annihilated
by $1/\Gamma(1+z)$. The remaining terms give exactly
\eqref{eq:mellin-res}. This proves the lemma.
\end{proof}

\subsection{The local Gamma formula}
Take $\chi=1$ initially and assume the hypotheses of
Theorem~\ref{th:lattice}. For an integrally framed $K$-class $E$
write $A_E$ for its framed cycle. Thus $\alpha_{A_E}=\Psi(E)$ on
the chosen logarithmic sheet, with all insertions. The radial
integral on $A_E$ computes the section at $a\lambda$, since
rescaling by $a>0$ changes only the cutoff in the same half-plane
direction. For the period formula alone it suffices to know that
the scalar period is $(s_{\Psi(E)}(a\lambda),1)_M$ for small
positive $a$. This weaker property need not characterize a cycle.
We will see the loss of four independent periods on the
unit-weight pencil of the pentagon in Section~\ref{sec:roots}.

Write $K=\operatorname{Tot}(K_M)$ and $i:M\to K$ for the zero
section. The class $i_!E$ belongs to compactly supported topological
$K$-theory. Let $\operatorname{ch}_L=L^G\operatorname{ch}$
and write $\operatorname{td}_L$ for the Todd class with roots
multiplied by $L$. Keep $\tau=\sum_i(\log\lambda_i)[D_i]$ fixed and set
\[
 x^\delta=\lambda^{\nu(\delta)}(-1/R)^{d(\delta)},\qquad
 \tau_Q=\tau-c\log(w/t)+\pi\mathrm i c,\qquad
 Q^\delta=e^{\tau_Q\cdot\delta}.
\]
Here $w/t=R G(x)$ with $G(x)$ as in Theorem~\ref{th:euler}.
Write $J^K(Q,-1)$ for $J^{\rm tw}(Q,-1)$ in
\eqref{eq:QRR} at $\ell=0$. This specialization exists by that
equation and the inverse change of variables. We pull ordinary
cohomology on $M$ back to $K$ without changing notation.

\begin{theorem}\label{th:all-local}
For each such framed class,
\begin{equation}\label{eq:local-charge}
 \int_{\Sigma A_E(R)}\Xi
  =\int_K e^{-\tau_Q} J^K(Q,-1)\,
             \widehat\Gamma(TK)\operatorname{ch}_L(i_!E).
\end{equation}
If the Fano framing is an isomorphism on the free lattices and
$Y$ is smooth, $i_!E\mapsto\Sigma A_E(R)$ is an isomorphism
$K^0_{\rm top,c}(K)/\operatorname{tors}\simeq H_{n+1}(Z_{U,t};\Z)$.
\end{theorem}
\begin{proof}
Applying the unit evaluation \eqref{e:moving-unit} to
$\Psi(E)$ at $z=-1$ and weights $a\lambda$ gives
\begin{equation}\label{eq:scalar-desc}
 S(a)=\int_M e^{-\tau}a^{-c}\Psi(E)
        \sum_{\delta}a^{d(\delta)}\lambda^{\nu(\delta)}J_\delta(-1).
\end{equation}
The logarithmic germ converges by \eqref{eq:gamma-s}.

Apply Lemma~\ref{le:mellin-cut}. For $m=d(\delta)$ the factor
$a^{m-c}$ gives the finite nilpotent expansion of $1/(z+m-c)$
in the Mellin principal part. Taking its residue against
$R^z/\Gamma(1+z)$ substitutes $z=c-m$. Thus
\[
 P(R)=\int_M e^{-\tau}R^c\Psi(E)
     \sum_{\delta}\frac{\lambda^{\nu(\delta)}R^{-m}J_\delta(-1)}
                          {\Gamma(1+c-m)} .
\]
Use $\Gamma(1+c)/\Gamma(1+c-m)=\prod_{l=0}^{m-1}(c-l)$.
Together with the sign in $x^\delta$, this gives the
hypergeometric modification of \eqref{eq:QRR} at $\ell=0$, $z=-1$.
Consequently
\[
 P(R)=\int_M e^{-\tau}(R G(x))^c\,
           \frac{\Psi(E)}{\Gamma(1+c)} J^K(Q,-1).
\]
All identities hold coefficientwise in $R^{-1}$ with logarithms.
Convergence of the resulting scalar germ follows from the lemma.
The reflection identity reads
\[
 \frac{1}{\Gamma(1+c)}
   = e^{-\pi\mathrm i c}\,
        \frac{\Gamma(1-c)}{\operatorname{td}_L(K_M)} .
\]
Since $i^*TK$ has class $TM+K_M$, the Riemann--Roch formula
$\operatorname{ch}_L(i_!E)=
 L i_*(\operatorname{ch}_L(E)/\operatorname{td}_L(K_M))$
gives \eqref{eq:local-charge} after multiplication by $L$.
The lattice assertion follows from freeness in Lemma~\ref{le:gamma-top},
the Thom isomorphism for $i$
and \eqref{eq:cut-suspend}.
\end{proof}

\begin{corollary}\label{cor:all-local-coordinates}
Suppose the Fano framing is available for the classes of curves
of Euler characteristic zero. Then for every integral numerical
curve class $\beta$ there is a compact integral cycle $B_\beta$
on $Z_{U,t}$ with
\[
      \exp\left(L^{-n}\int_{B_\beta}\Xi\right)
        =\lambda^{\nu(\beta)}(-t/w)^{d(\beta)} .
\]
No connectedness or generation by stratum curves is required.
If the boundary divisors span $H^2(M;\C)$, the formula holds
for every $\chi$, with the additional factor $\chi(\beta)$ and
the corresponding $w$.
\end{corollary}
\begin{proof}
For an integral curve take its structure sheaf minus its Euler
characteristic times the point class and extend by linearity.
The resulting $E$ has Chern character $\operatorname{PD}(\beta)
-\tfrac12 d(\beta)\pt$ by Riemann--Roch. In the formula for
$P(R)$, $\widehat\Gamma(TM)/\Gamma(1+c)$ has no degree-two term.
The degree-zero part of $J^K$ is one and its degree-two part
vanishes. Indeed in \eqref{eq:QRR} the degree-two part of the
hypergeometric series at $\ell=0,z=-1$ is
$c\log G(x)$ by the unit coefficients of $J_\delta$, and this
term cancels in passing to $J^K$. Hence
\[
  L^{1-n}P(R)=d(\beta)\log(w/t)-\tau\cdot\beta
                                      -\pi\mathrm i d(\beta).
\]
Take $B_\beta=-\Sigma A_E(R)$. This calculation recovers the
entire correction $-d(\beta)g_1(1/R)$ and fixes the sign.
The formula continues from large positive $R$ to the exterior
on taking branches.

For the last assertion $\nu$ is injective on the numerical
lattice, so $\chi(\beta)=\mu^{\nu(\beta)}$ for some
$\mu\in(\C^\times)^r$, by divisibility of $\C^\times$.
Balancing identifies $\mathcal O(Y_\chi)$ with $\mathcal O(Y)$
by $\theta_p\mapsto\mu^{v(p)}\theta_p$ where $v(p)$ is the
boundary vector. It preserves the chamber volume, since it scales
the ray coordinates by constants on the central torus and the
relative generators have weight zero. Apply the formula at
weights $\lambda_i\mu_i$.
\end{proof}

The basis requirement in \cite[Conjecture~2]{CLT} has a simple
test here. Suppose the Fano framing is full and the integral
curve classes $\beta_j$ admit integral divisors $H_i$ with
$H_i\cdot\beta_j=\delta_{ij}$. Then the cycles $B_{\beta_j}$
just constructed extend to an integral basis. Indeed, under the
framing and suspension they correspond to $-E_j$, where $E_j$
is the class of Euler characteristic zero in the proof.
Riemann--Roch gives
\[
      \chi_M(\mathcal O(H_i),-E_j)=H_i\cdot\beta_j=\delta_{ij}.
\]
These integral functionals split off the span of the cycles.

\subsection{Moving the independent curve parameters}\label{sec:chi-move}
We now vary the character in the complete period formula near the
identity and at general characters, without a spanning assumption. The argument differentiates compact periods.
It does not require a relative comparison of noncompact ends in the
character directions.

\begin{theorem}\label{th:chi-move}
Assume the hypotheses of Theorem~\ref{th:lattice} at the identity
character. Fix the weights $\lambda$ and let $A$ be any integral
class at the identity. Put $E=\Psi^{-1}(\alpha_A)$ in complex
$K$-theory. On the logarithmic cover set
$\tau_\chi=\tau+\log\chi$ and replace $\tau$ by $\tau_\chi$ in
\eqref{eq:local-charge}, with
$x^\delta=e^{\tau_\chi\cdot\delta}(-1/R)^{d(\delta)}$. Then
the resulting expression is the period of a compact integral
cycle on the suspension of $(Y_\chi)_{\rm reg}$ in both of the
following senses.
\begin{enumerate}[(i)]
\item For sufficiently large fixed positive $R$ it is the analytic
germ at the lift $\log\chi=0$ of $\chi=1$ obtained by deforming
$\Sigma A(R)$.
\item For every character in a dense Zariski open subset of the
coefficient torus and each chosen logarithm it holds for $|R|$
sufficiently large, by continuation. The bound may depend on the
character and weights.
\end{enumerate}
In particular, for every numerical curve class $\beta$ whose
Euler characteristic zero charge admits an integral framing at
the identity, we obtain
\[
 \exp\left(L^{-n}\int_{B_\beta}\Xi\right)
       =\chi(\beta)\lambda^{\nu(\beta)}(-t/w)^{d(\beta)} .
\]
\end{theorem}
This is a statement about periods of transported classes. We do
not assert that these classes exhaust the homology of a different
coefficient fibre.

\begin{proof}
Write $R=U/t$ and vary $\chi=\exp(hD')$, with $D'\in H^2(M;\C)$
and $h$ near zero. These directions suffice since divisors span
$H^2$ on a Fano. Put $\tau_h=\tau+hD'$. Use the algebraic family
of \cite[Theorem~E]{ILM}. Its chamber volume is relative algebraic
on the smooth locus. Indeed with a fixed connected refinement the
Rees algebra is flat over the parameter torus times the Rees line
and its fibres are Gorenstein, by \cite[proofs of Theorems~8.2
and~8.3]{ILM}. The graded relative dualizing module restricts
at Rees parameter zero to that of the fixed face algebra with its
chosen generator of degree zero. Lift this generator homogeneously.
The lift generates by induction on degree, since the grading is
bounded below. It is a basis, by flatness in the Rees parameter
and the same reduction. Its restriction is the normalized volume
by the calculation on the central tori.

On an affine open neighborhood of the whole identity fibre lift
the invariant character derivative to an algebraic vector field
$V'$ of the total space. In fact the family is smooth along this
fibre by flatness. A function in the ideal of the nonsmooth locus
equal to one modulo the ideal of the fibre gives a smooth principal
open, and there the tangent map splits by affineness. For a
relative top form $\omega$ use the operator
\[
        \mathcal D_a\omega=
            \mathcal L_{V'}\omega-a(V'W)\omega .
\]
The Lie derivative here uses the projectable field, so it acts
on relative forms. For any $j\ge0$ put
$\sum_k a^k\omega_{jk}=(\mathcal D_a^j\eta)|_{h=0}$.

We claim that the exponential period of this polynomial form on
the cycle $A$ equals the $j$-th derivative at zero of
\eqref{eq:scalar-desc} with $\tau$ replaced by $\tau_h$ and
$\lambda^{\nu(\delta)}$ replaced by
$e^{\tau_h\cdot\delta}$. First take $a=1$ and variable weights.
On the compact torus $T$, normalized by $L^{-n}$, the equality
holds with initial class $\pt$ by differentiating
\eqref{eq:label} and the exponential series. Indeed the trace
tori deform in the chamber chart, and variation of a closed
integral over compact cycles gives exactly the indicated operator.
On the quantum side differentiation of the scalar with a fixed
initial class gives insertion of
$(\partial_h-M_{D'})^j1$ evaluated at zero, by the divisor
equation as in \eqref{eq:scalar-desc}. This insertion is a finite
Laurent polynomial in the weights since each small multiplication
matrix is. Therefore equality on the trace torus for all weights
identifies the two classes under $\Phi$ at $z=-1$, by injectivity
of the period map in Section~\ref{ss:words}. To see the specialization
explicitly, replace each weight in the two representatives at
$z=-1$ by $-\lambda_i/z$. This gives the localized twisted complex
at $z$ with exponential $e^{W_\lambda/z}$, so the identical
vanishing specializes back after applying that injectivity.
Pairing with $A$ and putting the weights equal to $a\lambda$
proves the claim. The differentiated series is convergent at
small $a$ with logarithms, by the radial recursion
\eqref{eq:gamma-s} applied to the full divisor parameters.

Cut $A$ at $R$ as before. Its compact representative deforms
locally in $(h,R)$ by smoothness near its image, including
smoothness of the level set near the boundary. Such deformations
are unique up to local homology by transporting compact homotopies.
For the resulting period $P(h,R)$, Cartan's formula gives
\[
 \partial_h^j P(0,R)=\sum_k \partial_R^k
                            \int_{A(R)}\omega_{jk}.
\]
Indeed one derivative contributes the Lie derivative and a
boundary term. Relative to $V'$ the boundary velocity has
$W$-derivative $-V'W$, so the extra term is
$-\partial_R\int_{A(R)}(V'W)\omega$. The two derivatives
commute on these holomorphic germs.

Formula \eqref{eq:mellin-res} applies to this sum with input the
polynomial-form exponential period just computed. For clarity,
write $P_k(R)=\int_{A(R)}\omega_{jk}$ and use the Mellin
argument in Lemma~\ref{le:mellin-cut} term by term in a right
half-plane. The factor $a^k$ replaces the transformed integral by
\[
 \frac{\Gamma(1+z+k)}{\Gamma(1+z)}
                 \int_{R_0}^\infty R^{-z-k-1}P_k(R)\,dR .
\]
Up to entire endpoint terms this is the transform of
$\partial_R^kP_k$ by integration by parts. The compact correction
is still entire in $a$ and zero at zero. The same convergent
power-log expansions at infinity justify recovery from the poles.

For normal convergence use \eqref{eq:gamma-s} at the full
divisor parameter $\tau_\chi$. By \eqref{e:row-est} the adjoint
two-point matrix $B(a)$ satisfies
$\|[a^m]B(a)\|\le C_2^{m+1}/m!$ uniformly on compact sets of
logarithms. Multiplication by
$e^{-\tau_\chi}a^{-c}$ introduces only bounded logarithmic
degree. On $|z+m|=1/3$ the reciprocal of $\Gamma(1+z)$ is bounded
by $C_3^{m+1}m!$ by the Gamma recurrence. Hence \eqref{eq:mellin-res}
converges normally for large $|R|$ on bounded angular sectors,
uniformly on the compact parameter sets. This estimate works
for every initial class. The local charge expression is read via
its series in $R^{-1}$ with logarithms, as in the proof of
Theorem~\ref{th:all-local}.

It follows that all the character derivatives just computed
coincide with those of the indicated substitution in
\eqref{eq:local-charge}. The calculation for each derivative,
initially at sufficiently large $R$, extends to a common exterior
on the chosen sheet by continuation in $R$. Indeed any compact
transport at the identity extends locally in the character and
the expression on the quantum side converges there by the preceding
bound. Polarization in $D'$ proves the germ assertion. For the
curve charge in particular,
\[
 L^{1-n}P(h,R)
  =d(\beta)\big(\log R-g_\chi(1/R)\big)
                  -\tau_h\cdot\beta-\pi\mathrm i d(\beta).
\]
Exponentiation and the negative suspension give the formula.

Finally over a dense Zariski open in the parameters $(\chi,R)$,
the smooth-locus pairs with their level sets are locally
topologically trivial. Compactify and resolve the pair over
the generic point, then shrink the base so the compactification
is smooth and all strata of the normal crossings divisor formed
by the complement and the level set are smooth over the base.
Properness and lifts tangent to the divisor give the asserted
triviality. For each character in a dense open, the exceptional set of
$R$ on its vertical line is finite. Choose a connected relatively
compact neighborhood of a path of logarithms from zero to the
chosen logarithm of this character. Take $R$ large positive,
outside the exceptional set on that line and large enough for
normal convergence throughout the neighborhood. In this slice
the inverse image of the exceptional set is a proper analytic
subset, so its complement in the neighborhood is path connected.
Starting inside the identity germ, continue along such a path
and use the identity theorem on compact transported periods.
Continuation in $R$ in the exterior for the fixed character proves
the result.
\end{proof}

\begin{corollary}\label{cor:curve-beyond}
The framing statement of Theorem~\ref{th:curve} holds under the
hypotheses of Theorem~\ref{th:lattice} if the ring $H^*(M;\C)$ is
generated by all divisors. The marked divisors themselves need
not generate.
\end{corollary}
\begin{proof}
The calculation with $\mathcal D_a$ applied to any initial class
$\alpha$, using the corresponding complex cycle from
Theorem~\ref{th:automatic-pairing}, computes every Taylor
coefficient in the character of its cutoff period at the identity.
It uses the scalar formula with initial class $\alpha$ and
$\tau_h$ in place of $\tau$, followed by \eqref{eq:mellin-res}.
In particular the term of order $R^0$ is
\[
           \int_M e^{-\tau_h}R^c\frac{\alpha}{\Gamma(1+c)} .
\]
Take the corrected chain $-B_C(1/R)+(1-d)T$ of
Section~\ref{sec:curve}. Its construction varies locally with
the character, with one choice of branches, by
Section~\ref{sec:ridge}. The exact formula \eqref{eq:ridgeint}
therefore gives the same Taylor coefficients as the formula for
$\Psi(i_*\mathcal O_C(-1))$ in
Corollary~\ref{cor:all-local-coordinates}. Comparing the terms of
order $R^0$ for all directions $D'$ tests the difference of the
two initial classes against every product of divisors after
multiplication by the unit $e^{-\tau}/\Gamma(1+c)$. Polarization,
generation and Poincar\'e duality prove equality.
\end{proof}

\subsection{When absolute periods distinguish cycles}
\label{sec:joint-kernel}
Continue to assume the hypotheses of Theorem~\ref{th:lattice}.
Write $H=H^*(M;\C)$ and $cH=c\smile H$. Let $B\subset H$ be
the unital subalgebra generated by the marked divisors under cup
product. Orthogonality refers to the
Poincar\'e pairing. On a fixed logarithmic sheet identify the
complexified cycles with their initial classes by
\eqref{eq:cut-suspend} and Theorem~\ref{th:automatic-pairing}.
For a locally flat cycle with initial class $\alpha$, let
$\mathcal P(\alpha)$ be the germ of its absolute period in the
independent weights and $1/R$, allowing powers of $\log R$.
We retain the constant term and take the period before exponentiation.

\begin{theorem}[Kernel of the joint period map]\label{th:joint-kernel}
At $\chi=1$ one has
\begin{equation}\label{eq:joint-kernel}
 K_{\rm inv}:=\ker\mathcal P
   =\ker(c\smile-)\cap B^\perp
   =(B+cH)^\perp\simeq \big(H/(B+cH)\big)^* .
\end{equation}
Thus $\mathcal P$ is injective if and only if $B=H$.
Its complex nullity is determined by the weighted moments of
Theorem~\ref{th:finite-integral} already at the level of the
marked cup product. The integral kernel is
$\mathscr A\cap K_{\rm inv}$, where $\mathscr A=\sum_j\Z\mathcal A_j$.
\end{theorem}
\begin{proof}
Write $S_\alpha(a)=(s_\alpha(a\lambda),1)_M$ for the exponential
period, by \eqref{eq:gamma-int}. Its logarithmic expansion at
$a=0$ is convergent by \eqref{eq:gamma-s}. The absolute period
is $L$ times \eqref{eq:mellin-res}. At $z=-m$ a term
$a^m(\log a)^k$ contributes a pole of order $k+1$ before
multiplication by $1/\Gamma(1+z)$. For $m=0$ the latter factor is
a unit. For $m>0$ it has a simple zero. Thus at a fixed $m$ the
highest nonzero logarithmic power contributes a nonzero leading
term in $\log R$ of degree $k$ if $m=0$, and of degree $k-1$
if $m>0$ and $k\ge1$. For $m>0$ the term with $k=0$ disappears.
Uniqueness of the convergent expansion in $R^{-1}$ with logarithms
therefore gives
\[
 \mathcal P(\alpha)=0
 \quad\Longleftrightarrow\quad
 S_\alpha(a)\text{ is holomorphic at }0\text{ and }S_\alpha(0)=0
\]
as an identity in the weights.

Suppose first that $\mathcal P(\alpha)=0$. Continue the vector
$s_\alpha(a\lambda)$ once around $a=0$ and subtract the original
vector. For each small fixed $a\ne0$ the difference $s$ is flat
in the weights and $(s,1)_M=0$ on an open set. For a varying
insertion $v$, \eqref{eq:gm-sign} and self-adjointness give
\[
 -\partial_{\log\lambda_i}(s,v)_M
  =\big(s,(-\partial_{\log\lambda_i}+M_{[D_i]}(a\lambda))v\big)_M .
\]
Iteration gives zero against every word applied to $1$. These
words span by Lemma~\ref{le:cyclic} at $z=-1$, so $s=0$.
By \eqref{eq:gamma-s} the radial turn sends $\alpha$ to
$e^{-Lc}\alpha$. Since $e^{-Lc}-1$ is $c$ times a unit in the
cup algebra, this is equivalent to $c\smile\alpha=0$.

Conversely, for $c\smile\alpha=0$, the factor $a^{-c}$ acts
trivially on $\alpha$. Formula \eqref{eq:gamma-s} now gives a
holomorphic vector at zero, with scalar constant term
$\int_M e^{-\tau}\alpha$. This polynomial in the independent
$\log\lambda_i$ vanishes exactly when $\alpha\in B^\perp$.
This proves the first equality in \eqref{eq:joint-kernel}.
Cup multiplication by $c$ is self-adjoint. Poincar\'e duality
therefore gives the remaining identifications.

If the kernel vanishes, then $H=B+cH$. Since $c=\sum_i[D_i]\in B$,
substitution gives $H=B+c^jH$ for every $j\ge1$, and $c^{n+1}=0$
gives $H=B$. The converse follows at once. The dimension of the
quotient uses only the marked cup product, determined by
Theorem~\ref{cor:recon}. Restricting the map to the lattice in
Theorem~\ref{th:stokes} gives the integral assertion.
\end{proof}

Quantum multiplication enters the proof through the words on
the unit. The ordinary cup product controls the constant term
left by the Mellin transform. This explains the different
generation conditions. The theorem concerns joint germs. The
kernel can grow upon restricting the weights, as it does in
Section~\ref{sec:roots}.

\subsection{The obstruction for a single coordinate}
We can now test a proposed coordinate even in the absence of the
full framing. Write
$E_\beta$ for the virtual curve class of Euler characteristic
zero used in Corollary~\ref{cor:all-local-coordinates}.

\begin{proposition}\label{prop:coordobstruction}
At $\chi=1$ the monomial $Q^\beta$ is the exponential of a
normalized absolute integral period if and only if
\begin{equation}\label{eq:curve-criterion}
                 \Psi(E_\beta)\in \mathscr A+K_{\rm inv}.
\end{equation}
When the marked divisors generate classical cohomology over
$\C$, this is equivalent to
\[
      \int_\beta \operatorname{ch}_1
        \big(\Psi^{-1}(\mathcal A_j)\big)\in\Z
                         \qquad\text{for all }j .
\]
In general the displayed integrality is still sufficient.
\end{proposition}
\begin{proof}
Apply the local formula by complex linearity to $E_\beta$.
The minus sign in Corollary~\ref{cor:all-local-coordinates} just
reverses orientation. Equality after exponentiating allows addition
of an integer multiple of $L$ to the normalized period. Such a
change comes from the suspension of $T$. After making this
adjustment the two periods agree precisely when their initial
classes differ by an element of $K_{\rm inv}$, by
Theorem~\ref{th:joint-kernel}. This proves
\eqref{eq:curve-criterion}. Finally $\mathscr A$ is self-dual
for \eqref{eq:intrinsic-pairing}. For any complex $K$-class $V$,
Riemann--Roch gives
$\chi(V,E_\beta)=-\int_\beta\operatorname{ch}_1(V)$.
Testing on the basis therefore characterizes
$\Psi(E_\beta)\in\mathscr A$. Under classical generation
$K_{\rm inv}=0$ by Poincar\'e duality.
\end{proof}

In particular if the marked divisors generate over $\C$, the
constant-corrected chains of Section~\ref{sec:curve} are determined
in relative homology by their cutoff periods. For all the coordinates
it suffices to control the first Chern characters of the asymptotic
classes. Full framing asks for integral $K$-classes.

\begin{corollary}\label{cor:freecharacters}
For germs in all the characters as well as the weights,
the exact test for the coordinate including $\chi(\beta)$ is
\eqref{eq:curve-criterion} with $K_{\rm inv}$ replaced by
\[
 K_{\rm all}=\left\{\alpha:c\alpha=0,\quad
        \int_M\alpha P=0\text{ for every product of divisors}\right\}.
\]
The germs are taken by deforming an integral cycle at the identity.
For the complexified period map this kernel is
$(B_{\rm all}+cH)^\perp$, where $B_{\rm all}$ is the cup-subalgebra
generated by all divisors. The map is injective exactly when
$B_{\rm all}=H$.
In particular the first Chern character test is necessary and
sufficient if all divisors together generate $H^*(M;\C)$.
\end{corollary}
\begin{proof}
Restriction to the identity gives $c\alpha=0$ for a difference
with vanishing period. By Theorem~\ref{th:chi-move} and linearity
the remaining constant is $\int_M e^{-\tau_\chi}\alpha$. Indeed
all positive-degree terms are annihilated by the reciprocal Gamma
factor, and $\Gamma(1+c)^{-1}$ acts as one on $\alpha$. Varying
$\log\chi$ tests precisely all products of divisors. Conversely
these two conditions give a zero germ by the same formula.
The duality and nilpotence argument in
Theorem~\ref{th:joint-kernel} applies since $c\in B_{\rm all}$.
As before a change of logarithm by an integral period of the point
can be absorbed by changing the cycle.
\end{proof}

Theorem~\ref{th:automatic-pairing}, Theorem~\ref{th:stokes} and
Corollaries~\ref{cor:changeD} and
\ref{cor:curve-beyond} prove Theorem~\ref{th:gamma}.
Combining \eqref{eq:cut-suspend}, Lemma~\ref{le:mellin-cut},
Theorem~\ref{th:all-local}, Corollary~\ref{cor:all-local-coordinates}
and Proposition~\ref{prop:coordobstruction} proves
Theorem~\ref{th:fullintro}.

\section{The positive minimum of the loop potential}\label{sec:positive}
The mirror Gamma conjecture of Iritani
\cite[(3.3) and Remark~3.5]{IriLap} uses the positive real locus
of a Laurent polynomial mirror for the structure sheaf. Here the
theta basis supplies a real form of $Y$ and a distinguished set
\[
 P=\{y\in Y(\mathbb R):\theta_p(y)\ge0\text{ for all }p\}.
\]
Work at the identity character with an admissible boundary
and positive weights, and put $W=W_\lambda$. Use the connected
refinement of Section~\ref{sec:trace} and the corresponding
normalization of $\eta$, with consistent orientations on maximal
cones.

\begin{theorem}[The positive cycle]\label{th:posmain}
All the defining inequalities of $P$ are strict on $P$.
The restriction of $W$ to $P$ is proper and has a unique
minimum at a point $y$ in the interior of $P$ in $Y(\mathbb R)$.
Its Hessian is positive definite and
\[
 p=W(y)=\limsup_{m\to\infty}\eps(W^m)^{1/m},\qquad
 h(y)=\lim_{a\to+\infty}\frac{\eps(h e^{a W})}{\eps(e^{a W})}
                         \quad(h\in\mathcal O(Y)).
\]
Start with the small real sublevel disc at $y$ and continue
its boundary along the outgoing ray, passing any further real
critical values above or below. The resulting primitive integral
cycles $C_\pm$ have rank one,
\[
                  S(C_\pm,T)=[\alpha_{C_\pm}]_0=1 .
\]
If a positive Laurent chamber is proper for $W$, both are
represented by the entire real component through $y$.
\end{theorem}

At unit weights the minimum is the A-model conifold value.
For the distinction between the general eigenvalue statement
and the geometric assertion for a mirror see
Corollary~\ref{cor:conifold} and \cite[Remark~5.22]{GHIKLS}.
Here we need the entire point and its cycle for variable weights.
We first recover the point, then compare the small real disc
there with the trace torus.

\subsection{Positive characters and analytic chambers}
\label{sec:positivecharacters}
For the analytic assertions it suffices that $Y$ be smooth at
the identity character. The marked comparison enters when we
identify the cycles and their initial classes.
Every inequality on $P$ is strict. Indeed for every $p$ there
exists $q$ with $\eps(\theta_p\theta_q)>0$ by nondegeneracy
and positivity. Evaluating the product on $P$ gives the assertion.
In particular $P$ is closed, and for positive weights $W$ is proper
on $P$ by finiteness of $\Theta$. Fix a finite list $g_i$ of theta
functions generating the algebra, for instance the rays of a
connected refinement. In this subsection take
\[
 F=b+\sum_i b_i g_i+\sum_p c_p\theta_p,\qquad
 b,b_i>0,\quad c_p\ge0
\]
with the last sum finite. Define
$\rho(F)=\limsup_{m\to\infty}\eps(F^m)^{1/m}$.

\begin{lemma}\label{le:positivechamber}
Each compatible choice of chambers at a general direction in
a maximal cone of a connected refinement gives nonnegative
Laurent series $\theta_p(z)$ in $n$ variables. They converge
normally on a common nonempty open logarithmically convex
Reinhardt domain. They define a holomorphic local isomorphism
to $Y$ there with pullback of $\eta$ equal to the oriented
logarithmic volume. The constant term is the trace. The support
of $F$ generates $\mathbb Z^n$ as a group and $\mathbb R^n$ as
a cone.
\end{lemma}
\begin{proof}
For $n=1$ use $\theta_m=z^m$ in Section~\ref{sec:trace}.
For $n\ge2$ use the nonnegative formal expansions of
Lemma~\ref{le:formal-positive} in the compatible charts of
\cite[Lemma~7.3]{ILM}. If $k$ denotes the weights of the ample
polarization $A'$ on the selected cone, write
$z_i=x_i s^{-k_i}$. The chamber containing the general direction
can be used at each finite order, since cancellation of the
auxiliary large contact in Lemma~\ref{lem:laurent} gives the
same exponent rule. For a term of exponent $m$ in $\theta_p$
coming from order $a$ of the lift,
\[
 k\cdot m=w_{A'}(p)-a,\qquad |m|\le C_p+C a.
\]
Indeed its exponent is the restriction of the input vector minus
the intersection vector of an effective class of $A'$-degree $a$,
so the bound follows by ampleness.

Every $\theta_p$ occurs in a power of $F$, because the $g_i$
generate the algebra and all products are nonnegative. In
particular the support group contains the basis vectors from the
leading terms of the theta functions of our cone. Likewise every
exponent of $W$ belongs to the cone spanned by the support of $F$.
This cone is $\mathbb R^n$ by Lemma~\ref{le:formal-positive},
or directly from the two exponents $\pm1$ in dimension one.

To prove convergence first take $F_0=1+\sum g_i$. A fixed finite
subset of its support spans the entire real cone. Indeed the open
half-spheres on which an exponent is negative cover the sphere of
linear functionals of norm one. Consequently for some positive
integer $d$ each $\pm d e_i$ is a nonnegative integral sum of
this finite set. For an exponent $m$ of $F_0$ write $-dm$ as
such a sum of length at most $C|m|$. If the coefficient of $z^m$
is $a_m$, positivity and integrality give
\[
           a_m^d\le\eps(F_0^{d+l}),\qquad l\le C|m|.
\]
The right hand side is at most $C_1^{d+l}$, by integration on
the compact trace torus of Theorem~\ref{th:period}. The displayed
exponent estimates now give normal convergence for
$\log|z|=R k+u$ with $u$ bounded and $R$ large. Take the
interior of the region of absolute convergence of $F_0$ in
the logarithms. In fact all $F$ have the same finite domain,
by the lower bound by a positive multiple of $F_0$ and the upper
bound by a multiple of a power of $F_0$. The domain is convex by H\"older's inequality. All the
theta series converge there by comparison with powers of $F_0$.
On compact subsets convergence is normal, by using the finitely
many corners of slightly larger boxes. Thus all formal identities
hold analytically there as well, including the volume identity.
This gives the asserted local isomorphism.
\end{proof}

\begin{theorem}\label{th:positivemin}
For every $F$ as above the minimum of $F$ on $P$ is $\rho(F)$.
It is attained at a unique point $y_F$, a nondegenerate critical
point of $F$ on $Y$ with positive definite real Hessian.
All these points form a connected open subset $P^\circ_{\min}$
of $Y(\mathbb R)$ contained in $P$. Every positive chamber
parametrization of Lemma~\ref{le:positivechamber} contains
$P^\circ_{\min}$ in its image.
\end{theorem}
\begin{proof}
Allow $F(e^x)$ to take value $+\infty$ at logarithms $x$ where
its nonnegative series diverges. It is lower semicontinuous,
strictly convex on its finite domain and coercive, by a finite
subset of its support spanning the whole cone. It therefore has a
unique minimizer $x_F$. At any finite point the other theta
series converge by comparison with powers, hence give an element
of $P$. This holds also at boundary points by absolute convergence
and the formal product identities. For every $y\in P$ one has
$\eps(F^m)\le F(y)^m$ by positivity.

We check the reverse bound at $x_F$. For a finite truncation $G$
containing a fixed cone-spanning subset, the minimum of $G(e^x)$
equals $\limsup_m([z^0]G^m)^{1/m}$. At its minimizer normalize
the terms to probabilities. Their mean exponent is zero by
differentiation. Approximate by rational probability vectors with
the same constraint, possible by rational linear algebra. For
such a vector $(q_j)$ and $m$ running through multiples of a
common denominator the words with frequencies $(m q_j)$ all give
zero exponent. By Stirling's formula the $m$-th root of their
total normalized weight tends to
$\prod_j(p_j/q_j)^{q_j}$ where $p_j$ are the true probabilities.
This tends to one as the approximation improves. Increasing the
truncations gives the claim for $F$, since their minimizers remain
in a fixed compact set by coercivity of the first truncation.
Any limit point has every truncated value at most the limiting
minimum, and one takes the supremum over truncations there.
Thus $\rho(F)=F(e^{x_F})$. Write $y_F$ for the corresponding
character.

The constant term of $F^m$ is the angular average of its
absolutely convergent Fourier series at $x_F$, even at a
boundary point. We will integrate differential forms only on
nearby smooth tori. The constant summand and the support
group give $|F(e^{x_F+\mathrm i\theta})|<\rho(F)$ off the zero
angle. Suppose $dF(y_F)\ne0$. Push the continuous angular torus
in $Y$ by a small smooth flow supported near $y_F$ decreasing
$|F|$ strictly there. The resulting torus has maximum strictly below
$\rho(F)$, by compactness. This uses strict decrease on a smaller
neighborhood and nonincrease throughout the support.
Take the same flow on a nearby smooth angular torus from the
interior of the domain, which has the same strict upper bound
up to an arbitrarily small error. Indeed the tori converge
uniformly along the segment from an interior point by domination
of each Laurent term by the sum of its two endpoint values.
Integration of $F^m\eta$ on the deformed smooth torus gives the
same constant term times $L^n$ by homotopy, and contradicts the
definition of $\rho(F)$ as $m$ tends to infinity.
Thus $dF(y_F)=0$.

For varying strictly positive generator coefficients, logarithmic
minimizers depend continuously on the coefficients by uniform
coercivity, lower semicontinuity and the two-sided multiplicative
comparison of the series. The characters also vary continuously.
Convergence of the minima and nonnegativity give convergence in
the sum of absolute values of the terms, and hence convergence
of the individual generators. The derivative of the minimum in
the direction $g_i$ is $g_i(y_F)$ by comparing the values at the
old and new minimizers in both directions. Any minimizer on $P$
must have these same derivatives as its $g_i$ values by the same
two inequalities. Thus it is $y_F$.

To prove that this point belongs to an open set of minimizing
points, use
\[
        F+F^2+\delta\sum_i (g_i-g_i(y_F))^2 .
\]
For sufficiently small $\delta>0$ this is a polynomial of our
class, with the same minimum point on $P$. Its Hessian there is
invertible for general small $\delta$, since $\sum_i dg_i^2$ is
positive definite on the real tangent space. Vary the generating
coefficients of this polynomial. Its minimizing characters are
critical, and continuity and the implicit function theorem
identify them with the local critical-point branch. Its
differential is onto by the spanning property of the $dg_i$.
Thus a real neighborhood of $y_F$ consists of minimizing points,
with a continuous choice of the polynomials from a local section.

Their logarithmic minimizers in our chart give a continuous
injection of this neighborhood into $\mathbb R^n$, since a
logarithm determines its character. At the original point this
logarithm is $x_F$ by strict convexity of $F$ and the choice of
the perturbation. By invariance of domain $x_F$ is an interior
point of convergence. There the Hessian of $F(e^x)$ is positive
definite by the support assertion and termwise differentiation.
The volume identity now proves positive definiteness on the real
locus of $Y$. Finally the family of polynomials is convex.
Continuity along any closed segment follows as above in its
interior and at the endpoints by lower semicontinuity and the
finite value of each added series at the old minimizing point.
For the latter use the lower bound by $(1-t)$ times the original
polynomial and the upper bound by evaluating at that point.
This proves connectedness.
\end{proof}

\begin{corollary}\label{cor:positiveW}
The potential $W=W_\lambda$ for any positive weights has a unique
minimum $p$ on $P$, at a point $y$ of $P^\circ_{\min}$. In every
chamber of Lemma~\ref{le:positivechamber} it is realized by an
interior logarithm $x_*$ and has positive definite real Hessian.
The angular torus at this logarithm satisfies $\Re W\le p$ with
equality only at angle zero. In particular for every regular $h$
\[
 \eps(h e^{a W})=
  \frac{e^{ap}}{(2\pi a)^{n/2}\sqrt{\det H}}
                 \big(h(y)+O(a^{-1})\big)
      \qquad(a\to+\infty),
 \qquad H=\operatorname{Hess}_{x_*} W(e^x).
\]
Write $\ell=\gcd\{m>0:\eps(W^m)\ne0\}$. The moments vanish off
multiples of $\ell$ and satisfy
\[
 \eps(W^m)=
    \frac{\ell\,p^{m+n/2}}{(2\pi m)^{n/2}\sqrt{\det H}}
                  (1+O(m^{-1}))
    \qquad(m\to\infty,\ \ell\mid m).
\]
Consequently $1/p$ is the radius of the ordinary moment series,
and $g_1$ converges there.
\end{corollary}
\begin{proof}
Every $\theta_q$ occurs in a power of $W$ by the face algebra
argument of Lemma~\ref{le:formal-positive}, even with repeated
component labels. Hence $(1+W)^N$ for $N$ sufficiently large
satisfies all the hypotheses of Theorem~\ref{th:positivemin}. Since $W>0$ on $P$
the assertions about the minimum and Hessian follow. The exponents
of $W$ generate the whole lattice, since those of $(1+W)^N$ do.
Hence equality in $\Re W\le p$ requires angle zero. The Taylor
expansion there in the angular coordinates has quadratic part
$-\theta^t H\theta/2$. Local Gaussian integration of the constant
term over this torus gives the exponential formula. Indeed the real
part has a strict quadratic maximum, the odd terms vanish on a
symmetric neighborhood, and the complement gives exponentially
smaller terms.

For the ordinary moments, let $B$ be the subgroup generated by
the differences of exponents of $W$. The exponents span the
whole cone by the same property for $(1+W)^N$. Thus $B$ has
finite index, and the quotient is cyclic generated by their
common class. The angles at which $|W|=p$ are exactly the
characters of this quotient, since all phases must agree. At such
an angle the whole angular series is translated from the origin
up to its common phase. The Hessian of the logarithm at zero is
$-H/p$, so the same Gaussian calculation gives the displayed
formula with the index in place of $\ell$ for multiples of the
index. All other moments vanish, since the sum of $m$ exponents
has class $m$ times the generator. In particular all sufficiently
large multiples of the index have positive moment, proving the
gcd assertion and the last conclusions.
\end{proof}

\subsection{The integral cycle at the positive minimum}
Keep the hypotheses of Theorem~\ref{th:gamma}, including the
identity character, and choose positive weights $u=(u_i)$.
Let $y$ and $p$ be as in Corollary~\ref{cor:positiveW} for
$W=W_u$. We use the real logarithms. In particular
\begin{equation}\label{eq:positive-character}
           h(y)=\lim_{a\to+\infty}
              \frac{\eps(h e^{aW})}{\eps(e^{aW})}.
\end{equation}
Thus extracting the character involves only fusion and the
unit coefficient. It is independent of all chamber choices.

Start with the small real Morse ball of $W$ at $y$, oriented by
$\eta>0$. Continue its boundary sphere as a vanishing cycle over
the positive real ray from $p$ up to a large cutoff. Detour around
any further real critical values by small upper semicircles, or
by small lower semicircles, and denote the resulting classes by
$C_+$ and $C_-$ respectively. A value repeated at another point
over $p$ causes no difficulty, since we start in a Morse chart
at $y$ and leave the fibre immediately. When the open ray is
regular we denote the resulting single class by $C$.
The two choices record the possible Stokes ambiguity.

\begin{theorem}\label{th:positive-thimble}
Both classes are primitive integral classes of rank one. More precisely,
\begin{equation}\label{eq:positive-index}
                S(C_\pm,T)=[\alpha_{C_\pm}]_0=1.
\end{equation}
For weights with distinct critical values and reduced critical
scheme they are the normalized asymptotic classes at $p$ on the
two sides of the positive ray, with signs fixed by
\eqref{eq:positive-index}. Their initial classes are complex conjugates.
\end{theorem}
\begin{proof}
Use the lifts in Lemma~\ref{le:gamma-top} on the compact part
of the path outside the ball. Homologous choices of the sphere
give the same relative class, by sweeping a homology. The angular
torus of Corollary~\ref{cor:positiveW}, oriented by the chamber
volume, represents $T$ in relative homology. Indeed it has the same
integrals of all regular top forms by termwise integration.
Algebraic de Rham comparison gives equality over $\C$ on the
smooth affine variety and relative homology is torsion free.
Equivalently one may move the radii in the common domain.

This torus meets the thimble only at $y$, since everywhere else
on the thimble $\Re W>p$, and it has just one preimage of $y$.
In logarithmic coordinates the tangent spaces at that point are
the real and imaginary spaces, with the same orientation sign in
the two bases. Their ordered intersection is
$(-1)^{n(n-1)/2}$. Since the compact torus transports to itself,
Theorem~\ref{th:automatic-pairing} gives \eqref{eq:positive-index}.
This proves primitivity as well. For simple spectrum the paths
are homotopic to rays of sufficiently small positive and negative
phase with end in the cutoff half-plane. Apply
Theorem~\ref{th:stokes}. Finally complex conjugation interchanges
the paths and preserves the oriented initial real disc.
The marked identification respects real structures by its
uniqueness in Theorem~\ref{th:lattice}, so the solutions are conjugate.
\end{proof}

\subsection{When the real locus itself is the cycle}
\begin{proposition}\label{prop:proper-real}
Use any chamber of Lemma~\ref{le:positivechamber}, and write
$\mathcal D\subset\mathbb R^n$ for its open logarithmic domain.
Suppose $W_u(e^x)$ is proper on $\mathcal D$ for one positive $u$.
Then the real chamber maps diffeomorphically onto the connected
component of $Y(\mathbb R)$ containing the minimum, and this
component represents both $C_+$ and $C_-$. It is contained in $P$.
The properness hypothesis holds in particular if the series of
$W_u$ in that chamber is Laurent polynomial.
\end{proposition}
\begin{proof}
Positive linear combinations of the marked functions are mutually
comparable on $P$, so properness persists for all positive weights.
On the open domain the chamber is a local diffeomorphism, and
its real map is proper since $W_u$ is proper there. Its image is
open and closed in the real locus, and it covers that component.
The covering degree is one since the preimages of the minimizing
point are minimizers of a strictly convex function. In the Laurent
case all theta series converge everywhere by comparison with
powers of $1+W_u$, and the cone assertion gives properness.

The real levels are compact spheres above the minimum, by properness
and strict convexity with positive Hessian. Their sweep is the
real component. Even if there are critical points elsewhere with
the same values as regular levels on this sweep, the compact spheres
have smooth complex neighborhoods for the map to the base there.
Lift local homotopies of the real interval to those neighborhoods
by submersion charts and a partition of unity. Compactness makes
this possible for sufficiently small detours, with endpoints
unchanged up to homology inside their fibres. The swept relative
classes thus coincide. Finally truncation computes the integral
over the entire component by the estimates in Lemma~\ref{le:gamma-top},
since the component is semialgebraic and $\|\Theta\|=O(W_u)$ there.
\end{proof}

We distinguish this global hypothesis from the interior assertion
in Corollary~\ref{cor:positiveW}. The latter is enough for the
thimble construction. Convergence at the minimum alone does not
prove divergence at finite boundary points of $\mathcal D$.

Corollary~\ref{cor:positiveW}, Theorem~\ref{th:positive-thimble}
and Proposition~\ref{prop:proper-real} prove Theorem~\ref{th:posmain}
about the positive cycle.

The rank computation singles out one component of the initial
class. We expect an identification of the entire class and lattice.

\begin{conjecture}\label{conj:framing}
At positive weights with real logarithms,
$\alpha_{C_+}=\alpha_{C_-}=\widehat\Gamma(TM)$. On logarithmic
sheets the lattice $\mathscr A$ of Theorem~\ref{th:gamma} is
$\Psi(K_{\rm fr}(M))$.
\end{conjecture}

If line bundles generate $K_{\rm fr}(M)$ additively, the first assertion
implies the second by Corollary~\ref{cor:orbit}. In general,
identifying the positive cycle still leaves the other classes to
be determined. For the curve coordinates alone the first Chern
character test in Theorem~\ref{th:fullintro} suffices.

\subsection{Recovering the anticanonical volume}
\label{sec:recover-volume}
We use the rank of the thimble to recover the scale of integration
on $M$. Throughout this subsection $D$ is admissible unless only
its existence is specified. In particular odd cohomology vanishes
by the Jacobian comparison of Theorem~\ref{th:lattice}.

\begin{proof}[Proof of Theorem~\ref{th:finite-integral}]
\emph{The calibrated system.}
The coefficient of degree $m$ in the weighted quantum period is
$\eps(W_\lambda^m)/m!$ by Theorem~\ref{th:period}. Keep the entire
Laurent polynomial in each degree. By Theorems~\ref{th:finite} and~\ref{cor:recon}
the given truncation determines all the weighted moments and the
graded rational space with its unit, the classes $[D_i]$, the
cup product and the small quantum product by numerical class.
We can thus work on a single marked space when comparing two
sets of geometric data giving the same truncation. We know
$c=\sum_i[D_i]$, the grading and the matrices $M_{[D_i]}(\lambda)$.

Since $H^{2n}(M;\Q)=\Q c^n$ by connectedness and ampleness,
there is a unique integration functional $\int_0$
vanishing off the top degree and sending $c^n$ to $1$. Put
\[
     (v,w)_0=\int_0 v\smile w,\qquad
     V=\int_M c^n>0,\qquad (v,w)_M=V(v,w)_0 .
\]
No choice of $V$ enters the construction of the column solution
$s_\alpha(tu)$ in \eqref{eq:gamma-s}. In fact the recursion for
its holomorphic factor uses only $M_c(tu)$ and $c\smile(-)$.
The grading and the factor $(2\pi)^{-n/2}$ in \eqref{eq:stokesrad}
then fix $y_\alpha$ with the same normalization for both forms.

\emph{Selecting the critical value.}
Simple spectrum occurs at general positive weights $u$. Indeed
Lemma~\ref{le:gamma-top} and the marked Jacobian comparison give a
nonzero discriminant Laurent polynomial for $M_c$, and the positive
orthant is Zariski dense. Choose such $u$ and the real logarithms.
The spectrum is the set of critical values of $W_u$ and the
critical scheme is reduced. Among the eigenvalues we can identify
\[
        p=\limsup_{m\to\infty}\eps(W_u^m)^{1/m}
\]
by Corollary~\ref{cor:positiveW}, since the whole sequence is
determined. This singles out the value of the positive minimum
even if some other eigenvalues have the same modulus.

\emph{The scale.}
Let $e_p$ be the primitive idempotent given by applying the
spectral projector of $M_c(u)$ at $p$ to the unit. Its line is
nonisotropic for $(\, ,\,)_0$ since the distinct eigenspaces
are mutually orthogonal and the form is nondegenerate.
Choose an admissible phase just above or just below the positive
ray, close enough to meet no intervening exceptional direction.
Denote by $\mathcal A^0_{p,\pm}$ the initial class whose solution
$e^{p/z}y_{\mathcal A^0_{p,\pm}}(z)$ tends on the corresponding
sector to $e_p/\sqrt{(e_p,e_p)_0}$. The sector has opening greater
than $\pi$ as in Section~\ref{sec:stokes}. The uniqueness argument in
Theorem~\ref{th:stokes} determines the class up to sign.

Replacing $(\, ,\,)_M$ by $(\, ,\,)_0$ multiplies the unit-length
vector on this line by $\sqrt V$ up to sign. By linearity,
Theorems~\ref{th:stokes} and~\ref{th:positive-thimble} therefore give
\[
           \mathcal A^0_{p,\pm}=\sigma_\pm\sqrt V\,\alpha_{C_\pm},
                   \qquad \sigma_\pm\in\{1,-1\}.
\]
Taking degree zero and using \eqref{eq:positive-index} proves
\begin{equation}\label{eq:volume-recovery}
       \boxed{\displaystyle
          \int_M c^n=\big([\mathcal A^0_{p,\pm}]_0\big)^2 .}
\end{equation}
The square removes the sign, and the rank is one on either side.
Only the degree-zero component of the positive class is used.

\emph{The integral and enumerative data.}
We now know the Poincar\'e form. Apply the same sectorial
normalization with this form at every eigenvalue, using a common
admissible phase. By Theorem~\ref{th:stokes} the integral lattice
of initial classes is exactly the $\Z$-span of the resulting
basis. Ordering and orientation signs do not affect it. Formula
\eqref{eq:intrinsic-pairing} gives $S$. For each $\alpha$ in this
lattice the exponential period at radial parameter $a$ is
$(s_\alpha(a\lambda),1)_M$ by \eqref{eq:gamma-int}, since
$\Phi(1)=[\eta]$. Its convergent expansion \eqref{eq:gamma-s}
determines $P(R)$ by \eqref{eq:mellin-res} and hence the absolute
period $L P(R)$. By \eqref{eq:cut-suspend} this gives the period
map on the entire integral homology group. These identifications
are on compatible logarithmic sheets, with transport given by
the reconstructed connection. They do not require injectivity
of the scalar period map.

Finally \eqref{eq:volume-recovery} supplies the top intersection
required in Theorem~\ref{cor:recon}. Its reconstruction of the stable
classes and numerical descendants now applies in every genus.
This proves determination from the finite input. The proof uses
analytic asymptotics and gives no finite step bound for evaluating
the sectorial limits.
\end{proof}

\begin{corollary}[Ordinary moments]\label{cor:finite-ordinary}
Assume that $Y$ is smooth and that at unit weights the critical
points are nondegenerate with pairwise distinct critical values.
With the same $n,b$ and bound as in Theorem~\ref{th:finite-integral},
the ordinary moments suffice for its conclusions with only $c$
marked and the period map restricted to the diagonal of equal weights.
\end{corollary}
\begin{proof}
Distinct values separate the tuples, so the boundary is admissible.
Apply Theorem~\ref{th:finite} and Corollary~\ref{co:test} with the single
marking $c$. We obtain every ordinary moment and the product with
its numerical coefficients. Take $u=\mathbf 1$ in the preceding
proof. The radial recursion uses $\tau=c\log t$ and the known
matrix $M_c(t\mathbf 1)$. Thus the same identification of $p$ and
\eqref{eq:volume-recovery} recover the scale. The rest of the proof
uses only this one ray for the lattice, the diagonal germs and
the all-genus conclusion. No individual $[D_i]$ is required.
\end{proof}

\begin{corollary}[From two contacts to the closed theory]
\label{cor:finite-closed}
Under the hypotheses of Theorem~\ref{th:finite-contacts}, assume
in addition that $M$ admits an admissible maximal boundary.
The same finite list of numerically labelled birational counts
determines the Poincar\'e pairing, all stable Gromov--Witten classes
in cohomology and all numerical descendants in every genus, by
numerical class. If the markings of such a boundary are given,
it also determines the integral period data of
Theorem~\ref{th:finite-integral} for that boundary.
\end{corollary}
\begin{proof}
Theorem~\ref{th:finite-contacts} recovers the numerical period,
and $b_{\rm ev}=b$ here. If the classes $[D_i]$ are specified,
group the recovered coefficients by \eqref{eq:label} at $\chi=1$.
This gives the weighted moments, so Theorem~\ref{th:finite-integral}
applies.

For the closed theory we can dispense with the choice of boundary.
The divisor basis in Section~\ref{sec:finite-contacts} gives the
entire small divisor parameter space. Somewhere on it $c\star$
has simple spectrum, by the existence of an admissible boundary
and the perturbation above. Thus Theorem~\ref{th:finite} recovers
the marked products for this basis. At any simple point on the
logarithmic cover, take an admissible phase and form the lattice
$\mathscr A^0$ spanned by the initial classes normalized with
$(\, ,\,)_0$. These classes are determined up to signs and order
by the recovered products, using the radial line through this
point obtained by adding $c\log t$ to its logarithm.

With the true pairing the corresponding lattice is $\mathscr A$
by Corollary~\ref{cor:changeD}, applied from a general point
supplied by an admissible boundary. Rescaling each normalized
vector gives
$\mathscr A^0=\sqrt V\,\mathscr A$. By \eqref{eq:intrinsic-pairing}
every element of $\mathscr A$ has integral degree-zero component,
and \eqref{eq:positive-index} realizes $1$. Hence
\[
        \{[\alpha]_0:\alpha\in\mathscr A^0\}=\sqrt V\,\Z .
\]
Its positive generator determines $V$. The last assertion of
Theorem~\ref{th:finite} now gives the closed theory.
\end{proof}

\subsection{The disk coordinates for toric canonical bundles}\label{ss:clt}

For a toric canonical bundle we can compare the cycles of
Section~\ref{sec:ridge} with the disk counts in the original
proposal of Chan, Lau and Leung \cite{CLL}. The correction in
\cite[Conjecture~2 and Remark~3]{CLT} asks that the coordinate
cycles extend to a basis over $\Z$. The extra point here is to
exhibit integer-valued functions on \emph{all} cycles that read
off the coefficients of the coordinate cycles. A turn of one
coefficient of the potential measures one divisor intersection.

Let $M$ be a smooth projective toric Fano $n$-fold, $n\ge1$,
with invariant prime divisors $D_1,\ldots,D_r$ and primitive
fan generators $v_i$. Put $X=\operatorname{Tot}(K_M)$.
Choose a nef integral basis $p_1,\ldots,p_\rho$ of $H^2(M;\Z)$
and write $\beta_a$ for the dual basis of $H_2(M;\Z)$, also
using these bases on $X$ by retraction. Set
$\nu_i(\beta)=D_i\cdot\beta$, $d(\beta)=c\cdot\beta$,
$d_a=d(\beta_a)$. Use the family
\[
 \check X_x=\left\{uv=1+\sum_{i=1}^r A_i z^{v_i}\right\}
 \subset\C^2\times(\C^\times)^n,\qquad
 x^\beta=\prod_i A_i^{\nu_i(\beta)},\qquad x_a=x^{\beta_a}.
\]
These are the coordinates $y_a$ of \cite{CLT} with constant
coefficient $A_0=1$. Take $\eta=\bigwedge_j d\log z_j$
with the chamber orientation and $\Xi=d\log u\wedge\eta$.
Write $\phi$ for the SYZ map of \cite[Definition~1]{CLT}
from the K\"ahler coordinates $Q_a=Q^{\beta_a}$ to $x_a$.

\begin{corollary}[The corrected Chan--Lau--Leung basis assertion
for $K_M$]\label{cor:clt}
Near large radius there are locally flat compact integral cycles
$\Gamma_0,\Gamma_1,\ldots,\Gamma_\rho$ forming part of a basis of
$H_{n+1}(\check X_x;\Z)$. The first is the invariant suspended
trace torus. With $\Omega_{\rm log}=L^{-n}\Xi$, $L=2\pi\mathrm i$,
one has
\begin{equation}\label{eq:clt-coordinate}
 \int_{\Gamma_0}\Omega_{\rm log}=L,\qquad
 Q_a=\exp\left(-\int_{\Gamma_a}\Omega_{\rm log}\right)
                  \quad\text{at }x=\phi(Q).
\end{equation}
\end{corollary}

The factor in the exponential matters. Up to orientation $\Xi$
is the residue in \cite[\S1]{CLT}. For the unit-period convention
of \cite[\S5.2]{CLT} take $\Omega_0=L^{-n-1}\Xi$.
Then $\int_{\Gamma_0}\Omega_0=1$ and
$Q_a=\exp(L\int_{-\Gamma_a}\Omega_0)$.
Thus a logarithm with leading term $\log x_a$ uses $L$ times
a unit-normalized period. Formula~\eqref{eq:clt-coordinate}
uses the minus sign of their Conjecture~2 and specifies the
rescaling of the residue required with that sign.

\begin{proof}
The toric loop presentation \cite[Theorem~H]{LMP} at $\chi=1$
gives the torus with $\theta_i=z^{v_i}$ and constant-term trace.
The ray monomials of a maximal cone give torus coordinates,
so their ordered logarithmic volume is $\eta$ with the chosen
orientation. This fixes the normalization. A unit multiplying
this volume on the torus is a scalar times a monomial, and the
trace formula of Theorem~\ref{th:period} forces the monomial
to be constant and the scalar to be one.
The fan is complete and smooth, so every lattice point is a
nonnegative integral combination of the rays of some cone.
Thus the $\theta_i$ give a closed immersion and the boundary is
admissible by the argument preceding Proposition~\ref{pr:separate}.
Recall also the integral fan sequence
\[
 0\longrightarrow H_2(M;\Z)\xrightarrow{\nu}\Z^r
 \xrightarrow{e_i\mapsto v_i}\Z^n\longrightarrow0 .
\]
Indeed the dual presentation takes invariant divisors modulo
divisors of characters. The integral homology is free and
generated by orbit closures. To see this, the attracting cells
of a generic one-parameter subgroup give an affine paving of
the projective toric variety. In a smooth fixed-point chart each
cell is a coordinate subspace, so its closure is an orbit closure.
The successive relative groups of the paving are free in even
degrees and the closures lift their generators. Orbit closures
are transverse intersections of the corresponding divisors.
In particular the $D_i$ generate cohomology and the invariant
curves generate $H_2(M;\Z)$. The fan sequence also shows that
different lifts $A$ of $x$ differ by torus translation, which
preserves $\Xi$.

First put $U=1$, $t=s>0$ small and $A_i=-s\lambda_i$ near
$\lambda_i=1$. Express $\beta_a$ as an integral combination
of invariant curves and take the same combination $B_a$ of
their \emph{suspended} cycles in Theorem~\ref{th:ridge}.
The paths in \eqref{eq:ridgeint} give locally flat choices.
By \eqref{eq:canonical} and \eqref{eq:wintro},
\begin{equation}\label{eq:clt-series}
 \exp\int_{B_a}\Omega_{\rm log}=x_a\exp(d_a h(x)),\qquad
 h(x)=
 \sum_{\substack{\beta\ne0\\ \nu_i(\beta)\ge0\ \forall i}}
 \frac{(-1)^{d(\beta)}(d(\beta)-1)!}
      {\prod_i\nu_i(\beta)!}\,x^\beta .
\end{equation}
Indeed a constant term in $W^m$ has multiplicities
$k_i\ge0$ with $\sum k_iv_i=0$, hence $k=\nu(\beta)$ uniquely
and $m=d(\beta)$. Its multinomial coefficient is divided by
$m$ in $g_1(s)$ and $s^m\lambda^k=(-1)^m x^\beta$.
These classes are effective. For distinct complex numbers
$b_{ij}$ the torus-valued map
$w\mapsto\prod_i\prod_{j=1}^{k_i}(w-b_{ij})^{v_i}$
extends over each $b_{ij}$ transversely to $D_i$ in its open
orbit, and over infinity in the torus since $\sum k_iv_i=0$.
Its pushforward class is $\beta$ by the fan sequence.

We verify that these germs reach a whole punctured polydisc
in the $x_a$. The dual classes $\beta_a$ need not be effective.
For $b$ large use the connected domain
\[
 H(x)-bc\text{ ample},\qquad H(x)=-\sum_a\log|x_a|\,p_a .
\]
Its logarithmic image is convex. It contains the initial point
for $s$ sufficiently small and all sufficiently small nonzero
$x_a$, since a strictly positive combination of a nef basis
is ample. To see that one can choose $|A_i|\le e^{-b}$ on this domain,
represent $H(x)-bc$ by an effective real invariant divisor
using the convex support function of a nef divisor, and add
$b\sum_iD_i$. The resulting coefficients give $-\log|A_i|$
by the fan sequence. The degree $m$ absolute sum for $h$ is
therefore at most $(r e^{-b})^m/m$.

We verify smooth transport on this domain.
The rays on each proper face of the convex hull of the $v_i$
form a subset of a fan basis, by smoothness
and ampleness of $c$. Thus the face polynomials have smooth
zero sets on the torus. For the full polynomial a singular
zero would give $w_i=A_i z^{v_i}$ with
$\sum w_i=-1$ and $\sum w_iv_i=0$. If such zeros exist for
$b\to\infty$, divide the $w_i$ by $m_*=\max |w_i|\ge1/r$
and pass to a convergent subsequence. The support $I$ of the
limit lies in no cone, by linear independence in each cone.
Write $\sum_{i\in I}v_i=\sum_{j\in J}a_jv_j$ in a cone $J$,
with $a_j$ nonnegative integers. The relation
$\nu(\delta)=\mathbf 1_I-\sum_{j\in J}a_je_j$ has
$H(x)\cdot\delta\ge b\,d(\delta)$ and
$d(\delta)=|I|-\sum a_j>0$. Indeed for a nef divisor choose
its invariant representative vanishing on a maximal cone
containing $J$ and nonnegative elsewhere. For an ample
divisor it is strictly positive off that cone. But
\[
 \prod_{i\in I}|w_i|=|x^\delta|\prod_{j\in J}|w_j|^{a_j}
 \le e^{-b d(\delta)}m_*^{\sum a_j},
\]
contradicting the definition of $I$. This proves smoothness
for large $b$. In a smooth projective toric refinement of
the normal fan of the convex hull, the equation on each
boundary orbit, after division by a vertex monomial, is the
corresponding face equation. Thus the compactified zero sets
are smooth and transverse to all boundary strata. Proper
smooth transport preserving the boundary (lift parameter
fields tangent to these strata and to the zero sets)
gives a local system of relative homology groups.
The suspension in \eqref{eq:cut-suspend} identifies it with
the absolute middle homology of the conics. Consequently
\eqref{eq:clt-series} continues throughout the domain.

For $X$ the charge of the zero section on $\beta$ is
$-d(\beta)$, and the remaining charges are $\nu_i(\beta)$.
Thus $h$ is exactly $\Xi_0$ of \cite[\S3]{CLT}, including
the factor $(-1)^{d(\beta)}$. By \cite[Proposition~10 and
Theorem~11]{CLT} the coordinates $x_a\exp(d_a h(x))$ invert
the disk map
\[
        \phi(Q)_a=Q_a(1+\delta_0(Q))^{-d_a}.
\]
Here $1+\delta_0(Q)=\sum_{\alpha} n_{\mathfrak b_0+\alpha}Q^\alpha$
in their notation for the disk counts, where $\mathfrak b_0$
is the basic disk class for the zero section and $\alpha$
runs over effective classes of $M$, including zero.
This proves the coordinate identity for $\Gamma_a=-B_a$.

It remains to prove the basis assertion. At the initial
positive weights put $\Gamma_0=\Sigma T$ and let $N_i$ be
transport around a counterclockwise turn of $\lambda_i$.
For $s$ sufficiently small the unit torus stays away from the
zero set throughout each such turn, since $sr<1$ there. Its
suspension therefore returns to itself and has the stated
period by circle integration and the trace normalization.
These turns generate monodromy on the domain above. Indeed,
the logarithmic image is convex, and the induced map
$\Z^r\to\Z^\rho$ on argument lattices is surjective by the
split fan sequence. The logarithm in \eqref{eq:clt-series} gains
$L\nu_i(\beta_a)$, since $h$ is single valued. Hence
\[
               (N_i-\id)B_a=\nu_i(\beta_a)\Gamma_0 .
\]
Indeed the two sides have the same unexponentiated period as
germs in \emph{all} weights and $s$. Theorem~\ref{th:joint-kernel}
applies by divisor generation, and the homology is free by
Theorems~\ref{th:gamma} and~\ref{th:fullintro}.
Write $\iota$ for cutting and suspending in
Theorem~\ref{th:fullintro}. By \eqref{eq:positive-index}
the integral functional $\ell(C)=S(C_+,\iota^{-1}C)$
satisfies $\ell(\Gamma_0)=1$. Choose integers $u_{bi}$ with
$p_b=\sum_i u_{bi}D_i$. Then
\[
 f_b(C)=\sum_i u_{bi}\ell((N_i-\id)C),\qquad
 f_b(B_a)=\delta_{ba},\qquad f_b(\Gamma_0)=0 .
\]
Together with $\ell-\sum_b\ell(B_b)f_b$ these give an integral
left inverse on the listed generators. Their span is a direct
summand of a free abelian group. Reversing the $B_a$ and
transporting preserves the conclusion.

Finally, the raw residue cannot replace $\Omega_{\rm log}$
in \eqref{eq:clt-coordinate}. Suppose $\exp(-\int_C\Xi)=Q_a$
for a locally flat integral cycle. Continue back to the initial
weights and pull the equality back to the family in $\lambda,s$.
Taking the turns above and using injectivity gives
\[
      \sum_i u_{ai}(N_i-\id)C=-L^{-n}\Gamma_0 .
\]
Indeed the change of the integral on the left is $-L$ after
taking this combination of turns, and the raw period of
$\Gamma_0$ is $L^{n+1}$. Applying $\ell$ would give a nonzero
integer of absolute value less than one. With $\Omega_0$ in
place of $\Xi$ the multiplier would instead be $-L$, again
impossible. This explains both exponential conventions above.
\end{proof}

Chan, Lau and Tseng supply the disk calculation and the
complex-cycle statement \cite[Theorem~5]{CLT}. The proof here
uses the loop comparison for the integral cycles and for the
step from monodromy of functions to monodromy of classes.
For canonical bundles of total dimension three see
Doran--Kerr \cite[\S5.3]{DK}, \cite[Problem~4.4 and
Remark~4.5]{DKlocal} and \cite[footnote~1]{CCLT}.
For curves cut out by generic ample divisors with transversely
intersecting tropical hypersurfaces, J.~Wang
\cite[Theorems~1.2 and~1.3]{JW} obtains logarithmic periods
with the same power of $2\pi\mathrm i$ on piecewise Lagrangian
cycles along sufficiently small positive ample rays.
For related integral comparisons see \cite[Theorem~1.5]{Han}
and, in dimension three, \cite[Theorem~1.2]{FLYZ}. Here the
coordinate cycles and the trace torus together span a direct
summand for every smooth projective toric Fano base.

\section{Variation of the logarithmic coordinate}\label{sec:jump}
We work at positive weights and the identity character, under the
marked hypotheses of Theorem~\ref{th:gamma}. We compute the change
of a logarithm after a counterclockwise turn about $p$. This
determines the multiplicity of the vanishing period. In
Section~\ref{sec:mon} that multiplicity will be essential to an
integral generation argument.

\subsection{The density at the minimum}\label{sec:morse-density}
Choose oriented real analytic Morse coordinates $v$ at $y$ with
$W=p+|v|^2/2$ on the real locus. Write $\eta=b(v)\,dv_1\cdots dv_n$.
Denote the positive density of the pushforward of the small real
disc by $\sigma(p+s)\,ds$. For small positive $s$,
\begin{equation}\label{eq:morse-density}
 \sigma(p+s)=(2s)^{n/2-1}
   \int_{S^{n-1}} b(\sqrt{2s}\,\xi)\,d\xi
      =s^{n/2-1}\sum_{j\ge0} b_j s^j .
\end{equation}
Here $d\xi$ is Euclidean area, with counting measure in dimension
one. The last series is convergent by analytic expansion and
symmetry. The density is independent of the coordinates.

\begin{lemma}\label{le:density}
As $a\to+\infty$, the point period has the complete expansion
\begin{equation}\label{eq:pointcoeff}
 \eps(e^{a W})\sim
  \frac{e^{ap}}{(2\pi)^n}
       \sum_{j\ge0}(-1)^j b_j\Gamma(n/2+j)a^{-n/2-j}.
\end{equation}
Thus the point period determines the density germ, including
its normalization. The exponential periods on $C_\pm$ are
\[
                \int_{\gamma_\pm}e^{-a w}\sigma(w)\,dw,
                      \qquad a>0,
\]
where $\gamma_\pm$ are the paths used to construct the classes,
continued to positive infinity, and the germ is continued along
the path of integration.
\end{lemma}
\begin{proof}
The angular torus has its unique maximum of $\Re W$ at $y$,
with imaginary tangent space in the complexified Morse
coordinates. On a small ball it is the graph $v=\mathrm i x+O(|x|^2)$
over the imaginary plane. Straighten the graph on a smaller ball
using a cutoff. Along this homotopy $\Re W\le p-|x|^2/4$
there after shrinking. The period does not change since the form
is closed. Up to an exponentially smaller error the result is
the integral on the imaginary disc. The Jacobian $\mathrm i^n$
divided by $L^n$ gives $(2\pi)^{-n}$. The even homogeneous parts
of $b(\mathrm i x)$ contribute the signs $(-1)^j$ in the angular
average. Integrate the Taylor expansion with a remainder bound
against $e^{-a s}s^{n/2-1}ds$ to obtain \eqref{eq:pointcoeff}.

On the positive interval near $p$ the density is the period of
$\eta/dW$ on the oriented boundary sphere. This fibre period
continues holomorphically by transporting compact cycles over
regular values, using Lemma~\ref{le:gamma-top}. Its exterior
growth is polynomial by the compactification estimates there.
Integration over the sweep of the spheres proves the last formula.
\end{proof}

\subsection{The jump}
Write $\operatorname{Var}_p$ for counterclockwise continuation
minus the original germ, starting just to the right of $p$. Set
\[
 \ell(R)=\log(w/t)=\log R-g_1(1/R),\qquad
 h(R)=\ell'(R)=\sum_{m\ge0}\frac{\eps(W^m)}{R^{m+1}} .
\]
The logarithm is real for $R>p$. For $R$ just above $p$ denote
the oriented small real sublevel disc by $C(R)$ and its suspension
in $uv=R-W$ by $\Sigma C(R)$. Here and below we absorb $t\ne0$
by rescaling $v$.

\begin{theorem}[Variation of the coordinate]\label{th:jump}
The germs from $R>p$ satisfy
\begin{align}
 \operatorname{Var}_p h(R)&=(-1)^n L^{1-n}\sigma(R),\label{eq:jump-h}\\
 \operatorname{Var}_p\ell(R)&=(-1)^n L^{-n}
                          \int_{\Sigma C(R)}\Xi .\label{eq:jump-ell}
\end{align}
The second identity has no additive ambiguity. In particular
the variation of $\log Q^\beta$ is $-d(\beta)$ times
\eqref{eq:jump-ell}. These are identities of periods.
Passing to an equality of homology classes requires an additional
argument.
\end{theorem}
\begin{proof}
For $|R|>p$ the angular integral of $(R-W)^{-1}$ with measure
$L^{-n}\eta$ is $h(R)$ by the constant term formula and
$|W|\le p$. Straighten the angular torus as in
Lemma~\ref{le:density}. For real $R>p$ the denominator never
vanishes in this homotopy. Away from the imaginary Morse disc
the image has real part strictly less than $p$, so the omitted
integral is holomorphic near $p$. Write $s=R-p$ and $\nu=n/2$.
Up to this holomorphic germ the integral is
\[
 (2\pi)^{-n}\int_0^\delta
       \frac{v^{\nu-1}B(-v)}{s+v}\,dv,\qquad B(s)=\sum_{j\ge0}b_j s^j.
\]
Take $\delta$ inside the radius of convergence. Replacing $B(-v)$
by $B(s)$ changes the integral by a holomorphic germ since the
divided difference is holomorphic. For
$I_a(s)=\int_0^\delta v^{a-1}/(s+v)\,dv$ we have
$I_{a+1}=\delta^a/a-sI_a$. The singular terms of $I_1$ and
$I_{1/2}$ are respectively $-\log s$ and $\pi s^{-1/2}$,
by elementary integration. Thus for $n=2k$ the singular part of
$h$ is $L^{-n}\sigma(p+s)\log s$. For $n=2k+1$ it is
$(-1)^k\pi(2\pi)^{-n}\sigma(p+s)$. This gives
\eqref{eq:jump-h} in both parities.

The singular terms are integrable at zero, with integrals on a
circle of radius $r$ bounded by $O(r^\nu(1+|\log r|))$.
Hence the change of the primitive tends to zero there. Integrating
\eqref{eq:jump-h} from $p$ and using
$\int_{\Sigma C(R)}\Xi=L\int_p^R\sigma(w)\,dw$ proves
\eqref{eq:jump-ell}. A change in the initial logarithm adds a
constant and leaves the variation unchanged.
\end{proof}

The small spheres and their periods may be continued back to
a large cutoff along the paths defining $C_\pm$. Even when the
critical value $p$ is shared, the calculation concerns the one
Morse ball selected by the angular maximum.

\section{Intersection on the local mirror}\label{sec:suspair}
We explain which pairing on compact cycles survives suspension.
In particular the symmetric lattice in Section~\ref{sec:roots}
will come from the relative pairing before suspension.

\begin{locallemma}[Boundary intersection]
Let $W\colon V\to\C$ be a holomorphic function on a smooth complex
$n$-fold. Suppose that over the exterior of a disk $W$ is a smooth
fibre bundle. For $R$ large and positive let $A,B$ be compact
cuts at $H=W^{-1}(R)$ of classes in $H_n(V,\{\Re W\ge R\})$.
Orient their boundaries by the outward direction first and write
$I_H$ for intersection on $H$. Let $h_+,h_-$ denote transport
as the outgoing ray makes a counterclockwise and a clockwise
half-turn, respectively, in the $W$-plane. With
$S(A,B)=(-1)^{n(n-1)/2}I(A,h_+B)$ as in \eqref{eq:halfturn},
\[
 S(A,B)-(-1)^n S(B,A)
     =(-1)^{(n-1)(n-2)/2}I_H(\partial A,\partial B).
\]
\end{locallemma}
\begin{proof}
Simultaneous transport and interchange of the two cycles give
$I(A,h_-B)=(-1)^n I(B,h_+A)$. Represent the cuts by chains
with collars over the positive ray, extending them well past the
images of the compact cores. In the original $W$-plane bend the
end of $B$ at a larger radius over the upper semicircle for $h_+$
and the lower one for $h_-$. Then continue leftwards. These
represent the transports by local triviality over the exterior,
using the same lift near the positive ray. Keep the common initial
part fixed and increase the terminal radius as necessary for the
half-plane condition during the rotation.

In the difference the common part cancels. The joined collar
at the positive ray has orientation given by the positive angular
direction followed by $\partial B$. Extend $A$ beyond this crossing.
The ordered intersection directions are radial, $\partial A$,
angular, $\partial B$, after transverse perturbation within the fibre.
Moving the angular direction through $\partial A$ gives
\[
 I(A,h_+B)-I(A,h_-B)=(-1)^{n-1}I_H(\partial A,\partial B).
\]
Fibre transport back to the common cutoff preserves orientations.
Multiplication by $(-1)^{n(n-1)/2}$ gives the identity.
\end{proof}

\begin{proposition}\label{prop:abs-pairing}
Under the hypotheses of Theorem~\ref{th:fullintro}, denote by
$I_Z$ the oriented middle intersection on the smooth conic
bundle and by $I_H$ that on $H(R)$. At a common large positive
cutoff, with boundaries oriented by the outward direction first,
\begin{align}
 I_Z(\Sigma A,\Sigma B)
 &=-I_H(\partial A,\partial B)\notag\\
 &=(-1)^{n(n+1)/2}\big(S(A,B)-(-1)^nS(B,A)\big).
 \label{eq:abs-pair}
\end{align}
For Gamma-framed classes the quantity in parentheses is the
Euler pairing of their zero-section pushforwards to $K_M$.
\end{proposition}
\begin{proof}
The boundary intersection lemma applies by Section~\ref{sec:inverse}.
Since $n(n+1)/2-(n-1)(n-2)/2=2n-1$ is odd, the second equality
of \eqref{eq:abs-pair} follows from the first.

For the first equality replace $v$ by $v/t$, so that
$uv=R-W$ in the new coordinates. This preserves the complex
orientation and $\Xi$. Use shrinking circles over the two chains,
with $|v|=a|u|$ over $A$ and $|v|=b|u|$ over $B$, for distinct
positive $a,b$. These represent the suspension of
Section~\ref{sec:ridge}. Indeed, with $f=R-W$, use the interpolating
radii $|u|=(1-q)+q\sqrt{|f|/a}$ for $0\le q\le1$ and shrink the
cap over the boundary to radius $1-q$. The expression $v=f/u$
extends continuously by zero at collapse, by $|v|=O(\sqrt{|f|})$
near $q=1$. At the endpoint the cap has degenerated into the
boundary and contributes zero in normalized chains.

The two cycles can meet only at $u=v=0$. Use smooth relative
chains with the boundary collared in a tubular neighborhood of
$H(R)$, taking $f$ along a fixed ray in each collar. One obtains
these by pushing the boundary off the divisor in the trivial
normal coordinate $f$ and adjoining a short normal cylinder.
Perturb the interiors transversely to $H(R)$, and make the
resulting chains there mutually transverse between the two
representatives, face by face. Interior hits have dimension at most
$n-2$ in $H(R)$, so miss both the other interior hits and the
other boundary of dimension $n-1$. Hence all crossings lie on
the smooth parts over the boundary crossings.
Locally a collar with $f$ on the ray of argument $\theta$ suspends
to the plane $v=a e^{\mathrm i\theta}\bar u$ times the boundary.
The circle-first convention puts the argument of $u$ before the
negative radial direction, hence orients the plane by complex $u$.
The two graph planes in $(u,v)$ have intersection sign $-1$,
since their difference is multiplication by a nonzero scalar
after complex conjugation. Moving a two-plane past the tangential
directions has positive sign. This proves the first equality.
Finally, for the compactly supported index pairing of the
pushforwards by $i:M\to K_M$, the projection formula and the
Thom self-intersection formula $i^*i_!E=E(1-K_M^{-1})$ give
$\chi_M(E,F)-\chi_M(E,F\otimes K_M)$. Apply Serre duality.
\end{proof}

\section{The period lattice of the pentagon}\label{sec:gamma-pentagon}
Return to the degree-five del Pezzo surface with the cyclic
pentagon of Section~\ref{sec:pentagon}. Its sides $D_i$ form
an integral divisor basis, consecutive products give the point
and the marked comparison applies with $b=7$. Keep all five
weights in $W_\lambda=\sum_i\lambda_i x_i$ on the surface
\eqref{eq:pentagon-relations}. On the chart $x=x_1$, $y=x_2$,
$xy\ne0$ we have $\eta=d\log x\wedge d\log y$.
The coordinates for the five sides are
\[
 Q_i=Q^{D_i}=-\frac{t}{w}\frac{\lambda_{i-1}\lambda_{i+1}}{\lambda_i}.
\]
Absorb $t\ne0$ by rescaling $v$. We use the labelled family over
all regular values
\[
 \mathcal B^{\rm reg}=\{(\lambda,R)\in(\C^\times)^5\times\C:
                       R\text{ is a regular value of }W_\lambda\},
 \qquad Z_{\lambda,R}=\{uv=R-W_\lambda\}.
\]
At unit weights and $R=R_0$ large positive put
$H=H_3(Z_{\lambda,R},\Z)$ and $\mathcal N=\operatorname{rad} I_Z$.
Write $\mathsf T$ for the suspension of the trace torus and
$\mathsf C$ for the suspension of the cut positive component.
The latter is a vanishing sphere at the positive critical value.

\begin{theorem}[The pentagon]\label{th:pentmain}
At all positive weights with real logarithms the positive component
frames $\mathcal O_M$. Both the Fano and the local Gamma framings
are full. The group $H$ is free of rank seven, $\mathcal N$ has
rank five, and the monodromy image is exactly
\[
 \mathcal G=\{g\in\operatorname{Aut}(H,I_Z):g\mathsf T=\mathsf T,\quad
                      g|_{\mathcal N/\Z\mathsf T}=1\}.
\]
The five coordinate turns and one turn about the positive
critical value generate this group. Under the identification
with $K^0_{\rm top}(M)$ by suspension and Gamma framing, the
orbit of $\mathsf C$ consists of the classes $V$ with
$\gcd(\operatorname{rk}V,c\cdot c_1(V))=1$.
The branches of $\log Q_i$ for any one side generate all
normalized absolute periods over $\Z$.

Fix any weights for which $W_\lambda$ has seven distinct
critical values. After identifying the homology by transport,
the image for variation of $R$ alone is precisely
\[
        \{g\in\operatorname{Aut}(H,I_Z):g|_{\mathcal N}=1\}.
\]
The same generation statement holds for the periods of this
fixed pencil.

At unit weights the kernel of the scalar period map to germs in
$R$ is the root lattice $A_4$ for the pairing $S$ before suspension.
The differences of the five vanishing spheres over $R=-3$
generate it. Four transverse derivatives recover it integrally.
\end{theorem}

We identify the structure sheaf using reality, intersections
with the five integral curve classes and one self-intersection.
Fang--Wang--Zhou \cite[Conjectures~1.1, 1.2 and Theorem~1.5]{FWZ}
prove the leading asymptotic formula for del Pezzo surfaces of
degree at least three. In a relative mirror construction You
\cite[Theorems~1.7, 1.9 and~1.10]{YouG} proves period identities
for the sheaves of a point and of the whole variety, including
insertions, and proposes obtaining sums of line bundles from the
structure sheaf by monodromy \cite[Remark~1.11]{YouG}. Here the
positive component, its five weight translates and the trace
torus give a basis with the exact Gamma periods of all classes.

\begin{theorem}\label{th:gamma-pentagon}
The Gamma framing is full over the five-dimensional weight torus
on logarithmic sheets. At positive weights with real logarithms
the relative cycles of $\mathcal O_M$ and $\mathcal O_{\pt}$ are
\[
 C=\{x,y>0\},\qquad T=\{|x|=|y|=1\},
\]
oriented by ordered logarithms and ordered arguments. Write $N_i$
for counterclockwise transport in $\lambda_i$. An integral basis is
\[
       C,\quad (1-N_i)C-T\quad(1\le i\le5),\quad T .
\]
The five middle classes frame $\mathcal O_{D_i}(-1)$, extended
by zero. Their cut suspensions, together with those of $C,T$,
give a basis of the absolute third homology with the corresponding
local Gamma periods.
\end{theorem}

\subsection{The family and its ends}
Homogenize the five equations using a coordinate $s$ in $\PP^5$.
At $s=0$ they give the five lines spanned by consecutive coordinate
points. In the chart $x_i=1$ put $a=x_{i-1}$ and $b'=x_{i+1}$.
The remaining coordinates are $x_{i-2}=s(s+a)$ and
$x_{i+2}=s(s+b')$, and the single equation is $a b'=s(1+s)$.
Substitution verifies the other equations. Thus the closure is
smooth with a normal crossings boundary. The pencil
$[\sum_i\lambda_i x_i:s]$ has one simple base point in the interior
of each line, since both endpoint coefficients are nonzero.
Blow up the five disjoint sections in the family. Each exceptional
curve maps isomorphically onto $\PP^1$, and the strict transforms
of the five lines form the reduced pole divisor. This gives an explicit
compactification for the radial lifts of Lemma~\ref{le:gamma-top}.

The hyperplane
$Rs-\sum\lambda_i x_i=0$ on the closure meets the five lines
transversely away from their vertices. It is smooth there for
every parameter. Consequently the locus of singular sections
is closed by properness, and $\mathcal B^{\rm reg}$ is connected.

For clarity, the open threefolds form a differentiable fibre
bundle on this base. On the projective closure $\bar Y$ take the
bundle of lines in $\mathcal O\oplus\mathcal O(1)\oplus\mathcal O$
with coordinates $[u':v':z']$. The equation
\[
                  u'v'=(Rs-\textstyle\sum_i\lambda_i x_i)(z')^2
\]
is well defined, with the middle coordinate valued in
$\mathcal O(1)$. Off $s=0$ use $s$ as its frame. Removing the inverse
image of the boundary and the two disjoint sections at $z'=0$
gives $Z_{\lambda,R}$. Over $\mathcal B^{\rm reg}$ the compact
family is smooth, and the removed divisors have relative normal
crossings. Indeed at a puncture of the hyperplane section use
its equation and the boundary parameter as coordinates, eliminating
the first by the conic equation in the chart $z'=1$. At the
vertices the conic is smooth, and near either infinity section
the projection is a submersion with the section a coordinate
divisor. Properness and local lifts tangent to all these divisors
give the assertion. In particular the homology used below is
ordinary integral homology and its monodromy preserves intersection.
Periods of the holomorphic form on compact cycles are holomorphic
on local sheets, by differentiation in submersion charts and
Stokes' theorem. The same transport of compact chains, or the
circle and cap construction, makes suspension compatible with
variation of the pair. At large cutoff, along a compact path in
the weight torus, one can use one cutoff by
Lemma~\ref{le:gamma-top}. The translations on the exterior used
there identify the half-plane and level-set descriptions along
the path.

\subsection{Determining the structure sheaf}
\begin{proof}[Proof of Theorem~\ref{th:gamma-pentagon}]
Section~\ref{sec:pentagon} identifies $T$ as the trace torus.
On the real chart $W$ is a positive
sum of exponentials of linear functions of $\log x,\log y$, with
exponents surrounding the origin. In particular it is proper
with positive definite Hessian. The exchange equations exclude
limits with a zero coordinate in the closure of the positive
locus in $Y$. The chart is the positive component, and the
compact sublevels give the cycle of its minimum as in
Proposition~\ref{prop:proper-real}. In detail, the minimum lies
in $P$ since its character on any theta function is the limit
\eqref{eq:positive-character}, computed by ordinary constant
terms on this chart. Indeed the angular maximum at the positive
minimizer is strict by the monomials $x,y$, so the same Gaussian
calculation gives that limit there. The two tori of arguments
at the minimizing and the unit radii are homologous.
The cycles are locally flat for positive weights, by transport
of compact cuts. The single intersection at $(1,1)$ gives
$S(C,T)=1$.

We record the unit-weight critical points for later use.
On the chart the critical equations are
\[
 (y+1)(x^2-y-1)=(x+1)(y^2-x-1)=0.
\]
If either variable is $-1$, both are $-1$. Otherwise subtraction
gives $(x-y)(x+y+1)=0$, and $x+y+1=0$ is impossible since it
would force $x=0$ or $-1$. Thus $x=y=(1\pm\sqrt5)/2$. The
cyclic charts cover $Y$. The two diagonal solutions have all five
coordinates equal, and the remaining points are the five cyclic
shifts of $(-1,-1,0,-1,0)$. All are Morse, by the Jacobian of the
two equations (at the diagonal the relevant determinant is a
nonzero multiple of $4x^2-1$). Their values are
\[
              p=5(1+\sqrt5)/2,\quad 5(1-\sqrt5)/2,\quad -3
\]
with the last value shared by five points. This is the pencil
of \cite[pp.~22--23]{Ducat}. Its compact elliptic fibres have
monodromy group $\Gamma_1(5)$ up to conjugacy \cite{Beukers}.
We return to this quotient of the period lattice in
Section~\ref{sec:roots}.

At unit weights the entire positive component is the thimble over
$[p,\infty)$, by strict convexity and real transport of its level
circles. Rotate its ray from $p$ through the upper half-plane to
angle $\pi-\epsilon$ for small $\epsilon>0$. All other critical
values are real and smaller, so the rotation gives the clockwise
half-turn transport of the weights, keeping the last chain fixed
for the remaining angle and using a sufficiently long end.
In Morse coordinates the two planes at the only intersection are
$\mathbb R^2$ and $e^{\mathrm i(\pi-\epsilon)/2}\mathbb R^2$,
with respective orientations. Thus $S(C,C)=1$. This and the
rank computation persist for every positive weight.

Put $v=\Psi^{-1}(\alpha_C)$ in complexified $K$-theory.
Theorem~\ref{th:automatic-pairing} gives $\operatorname{rk}v=1$.
There is also a direct check of the normalization in this case.
Put $t=e^{-h}$, $x=e^{ha}$, $y=e^{hb}$ with $h\to+\infty$.
Then
\[
 h^{-2}\int_C e^{-t W_{\mathbf 1}}\eta
   \longrightarrow
 \operatorname{area}\{(a,b): |a|,|b|,|a-b|\le1,\ a+b\ge-1\}
   =\frac52 .
\]
Indeed the integrand after substitution converges almost everywhere
to the indicator of the displayed polygon, by the seven Laurent
monomials of $W_{\mathbf 1}$. Outside the unit square in the
supremum norm it is bounded for $h\ge1$ by
$\exp(-\exp(\max(|a|,|b|)-1))$ since $x^{\pm1},y^{\pm1}$ occur.
The polygon cuts three triangles of area $1/2$ from $[-1,1]^2$.
As $c^2=5$, the coefficient of $h^2$ in \eqref{eq:gamma-poly}
is $5[\alpha_C]_0/2$. This gives $[\alpha_C]_0=1$ directly
and, with $S(C,T)=1$, fixes the scalar in the rigidity argument
of Section~\ref{sec:automatic-pairing}.

The initial class $\alpha_C$ is real. Indeed for all positive
directions the scalar integral is real, and \eqref{eq:gamma-poly}
detects every component since the $D_i$ generate. The Gamma class
is real, so $\operatorname{ch}_1(v)$ is purely imaginary.
On the other hand Theorem~\ref{th:curve} supplies integral cycles
for the five curve sheaves independently of $C$. The bilinear
extension of Riemann--Roch and \eqref{eq:intrinsic-pairing} give
\[
  -\operatorname{ch}_1(v)\cdot D_i
     =\chi_M(v,\mathcal O_{D_i}(-1))\in\Z .
\]
The five pairings vanish, so $\operatorname{ch}_1(v)=0$. In
dimension two we now have
\[
           1=S(C,C)=\chi_M(v,v)=1+2\int_M\operatorname{ch}_2(v).
\]
This proves $v=[\mathcal O_M]$.

The weight monodromy of Section~\ref{sec:two} identifies
$(1-N_i)C$ with $[\mathcal O_{D_i}]$. Subtracting the point
gives the asserted curve sheaf. These seven classes have a
unimodular Euler matrix. In the order of the theorem it is
block antitriangular with outer antidiagonal entries one and
middle block $-(D_i\cdot D_j)$. They are therefore a basis on
both sides, by the rank and integrality of the two pairings.
Continuation gives the full relative framing. Apply
Theorem~\ref{th:fullintro} for the absolute statement.
\end{proof}

\subsection{The joint period germs}\label{sec:joint-germs}
Use the base point $(\mathbf 1,R_0)$ fixed above. Denote the
suspensions of the five middle cycles by $A_{D_i}$.
Extend $D\mapsto A_D$ additively on $\Lambda=\operatorname{Pic}(M)$,
using $D$ now for a divisor class. Write $d_D=c\cdot D$ and
$\tau=\sum_i\log\lambda_i\,D_i$ with logarithms zero at the base
point. By \eqref{eq:abs-pair} and Riemann--Roch we have
\begin{align}
 H&=\Z\mathsf C\oplus A_\Lambda\oplus\Z\mathsf T,\qquad
 X=r\mathsf C+A_D+k\mathsf T,\label{eq:pcoords}\\
 I_Z(X,X')&=d_D r'-r d_{D'},\qquad
 \mathcal N:=\operatorname{rad} I_Z=A_{c^\perp}\oplus\Z\mathsf T .
 \label{eq:prad}
\end{align}
Indeed the antisymmetrization of the surface Euler form on
classes of ranks $r,r'$ and first Chern classes $D,D'$ is
$r d_{D'}-d_D r'$. In particular $H/\mathcal N$ is the full
$\Z^2$ with coordinates $(r,d_D)$ since $d_{D_1}=1$.

The quotient is the first homology of the compact elliptic
level curve, as we verify in Section~\ref{sec:roots}.
Harder--Thompson \cite[Theorem~5.1]{HT} identify the numerical
Grothendieck group of a quasi del Pezzo surface with a relative
lattice with Seifert pairing, matching restriction to a smooth
anticanonical curve with the asymptotic charge map.
Hanany--Iqbal \cite[Sections~3 and~5, (3.2)--(3.7), (5.2)--(5.3)]{HI}
constructed spheres over paths to degenerate elliptic fibres,
described their sum as a torus and gave the seven charges with
their intersection matrix for this local surface.

For comparison, write a Chern character as $(r,D,s\pt)$.
Its coordinates in \eqref{eq:pcoords} are $(r,D,s+d_D/2)$,
since each $A_{D_i}$ corresponds to $(0,D_i,-\pt/2)$.
Applied to the seven classes for local $B_4$ in
\cite[(5.3)]{HI}, in their order and with $D$ written in the
ordered basis of sides, this gives the columns
\[
 \begin{pmatrix}
 -1&0&0&1&1&0&-1\\
  0&0&1&-1&0&0&0\\
  0&1&0&-1&0&0&0\\
  0&1&0&0&-1&-1&1\\
  0&0&0&1&-1&0&0\\
  1&-1&0&0&0&0&0\\
  1&0&0&-1&-1&-1&1
 \end{pmatrix}.
\]
Denote these columns by $b_1,\ldots,b_7$. Their determinant
is one and they sum to $-\mathsf T$, fixing the sign of the
torus in the comparison with \cite[(3.7)]{HI}. The convention
$(p,q)=(d_D,r)$ of \cite[(3.5)]{HI} becomes $(d_D+r,r)$ in
the list of \cite[Section~5]{HI}. Indeed the first column has
$(d_D,r)=(1,-1)$ and the list starts with $(0,-1)$. The same
integral shear works for all seven columns. It preserves the
determinant pairing \eqref{eq:prad}, giving exactly the matrix
of \cite[(5.2)]{HI}.
To compute monodromy we must also distinguish classes with
the same elliptic charge. We do so by retaining the weights.

Let $\Pi_X=L^{-2}\int_X\Xi$ be the germ in $(\lambda,R)$. By
Section~\ref{sec:curve} and Corollary~\ref{cor:all-local-coordinates},
\begin{equation}\label{eq:pentlog}
 \Pi_{\mathsf T}=L,\qquad
 \Pi_{A_D}=d_D(\ell(R)-\pi\mathrm i)-\tau\cdot D .
\end{equation}
In particular $\exp(-\Pi_{A_D})=Q^D$ with the class on the
surface identified with its curve class. Also
\begin{equation}\label{eq:pentquad}
 \Pi_{\mathsf C}=\frac{5}{2L}(\log R)^2+O(\log R)
       \qquad(R\to+\infty),
\end{equation}
by the term of degree zero in $R^{-1}$ in the proof of
Theorem~\ref{th:all-local}, using $c^2=5$.
Thus the map $X\mapsto\Pi_X$ on $H\otimes\C$ is injective as a
map to \emph{joint germs}. The quadratic and linear coefficients
first give $r=d_D=0$ for a relation. The five logarithmic weight
derivatives then give $D=0$, and the constant gives $k=0$.

\subsection{The weighted elliptic pencil}\label{sec:weighted-pencil}
We compare the compactified level curves with the mass-deformed
$E_4$ Seiberg--Witten curve in \cite[Appendices~A and~C]{CM}.
At unit weights this is the massless curve of Closset--Magureanu
\cite[Section~8.1.1]{CM}, with five states of the same
electromagnetic charge. Their enlarged period vector permits
shifts by mass periods and a constant at fixed masses, and they
describe integral $B$-field shifts at large volume
\cite[(2.26)--(2.29), (2.53)--(2.60)]{CM}. Del Monte
\cite[Appendix~A.2, (A.7)--(A.9)]{DM} gives generators of the affine
$A_4^{(1)}$ flavour lattice of the quiver, including its null root.

The five weights of the loop potential give a scale and four
independent ratios. On the cover on which the scale is chosen put
\begin{equation}\label{eq:pent-masses}
 h^5=\prod_{i=1}^5\lambda_i,\qquad a_i=\lambda_i/h,\qquad
 \widehat U=R/h,\qquad z_i=a_{i+2}a_{i+4}.
\end{equation}
Thus $\prod_i a_i=\prod_i z_i=1$. Write $e_j$ for the elementary
symmetric polynomials in the five $z_i$. For $F_i=D_i+D_{i+1}$
the intersection matrix of the pentagon gives
\begin{equation}\label{eq:pent-rootchars}
 Q^{F_i-F_j}=\exp\big(\tau\cdot(F_i-F_j)\big)=z_i/z_j .
\end{equation}
Indeed $d_{F_i}=2$ and $F_i$ meets the sides indexed by $i+2$
and $i+4$ once and has zero intersection with the others.
Thus the common correction in \eqref{eq:pentlog} cancels.

\begin{proposition}\label{prop:weighted-pencil}
For a regular value $R$, the smooth compactification of the
level curve of $W_\lambda$ has the Weierstrass equation
\begin{equation}\label{eq:pent-wei}
 \upsilon^2=4\xi^3-g_2\xi-g_3,\qquad
 g_2=\frac{A^2}{12}-2B,\qquad
 g_3=-\frac{A^3}{216}+\frac{AB}{6}+C_0 ,
\end{equation}
where
\[
 A=\widehat U^2-4e_1,\qquad B=e_4\widehat U+2e_2,\qquad
 C_0=4(\widehat U+e_3)-e_4^2 .
\]
The differential $d\xi/\upsilon$ is the restriction of the
relative form $\omega$ specified by
$\omega\wedge d(W_\lambda/h)=\eta$.
These are the $E_4$ coefficients of \cite{CM} with fundamental
characters $(\chi_1,\chi_2,\chi_3,\chi_4)=(e_1,e_2,e_4,e_3)$.
The discriminant $g_2^3-27g_3^2$ is the characteristic polynomial
in $\widehat U$ of multiplication by $W_\lambda/h$ on the
critical algebra.
\end{proposition}

\begin{proof}
The hyperplane sections of $\bar Y$ are anticanonical. In fact,
in the chart $x_i=1$ used above the form
$d\log(1/s)\wedge d\log(b'/s)$ equals
$-\frac{1+s}{1+2s}d\log a\wedge d\log b'$ near $s=0$.
Thus the divisor of $\eta$ is the negative of the boundary.
Each hyperplane section is connected by ampleness, and a
smooth one has genus one by adjunction.

\emph{From the potential to a cubic.}
Multiply $W_\lambda/h-\widehat U$ by $xy$ on the torus chart.
The result is
\[
 (a_2x+a_3)y^2+P(x)y+(x+1)(a_5x+a_4),\qquad
 P(x)=a_1x^2-\widehat Ux+a_3+a_4 .
\]
Putting $\rho=2(a_2x+a_3)y+P(x)$ gives
\begin{equation}\label{eq:pent-quartic}
 \rho^2=P(x)^2-4(a_2x+a_3)(x+1)(a_5x+a_4)
       =a_1^2x^4+b x^3+c' x^2+d x+e .
\end{equation}
For a smooth section this is birational, since $x$ has a pole
at a puncture on a boundary line where $x_1\ne0$. Along the
level, $\rho=xy\,\partial_y(W_\lambda/h)$, so the differential
is $dx/\rho$.

For the normalization of the cubic put
\[
 \beta=b/(2a_1),\qquad \gamma=c'-\beta^2,\qquad
 Z=\rho+a_1x^2+\beta x,\qquad
 V=(2a_1Z+\gamma)x+\beta Z+d/2.
\]
The quartic becomes
$(2a_1Z+\gamma)x^2+(2\beta Z+d)x+e-Z^2=0$, whence
\[
 V^2=2a_1Z^3+c' Z^2+(\beta d-2a_1e)Z+d^2/4-\gamma e .
\]
We recover $x$ from $Z,V$ by the displayed linear formula
for $V$. Differentiating the quadratic gives $dZ/V=dx/\rho$.
Now $\xi=a_1Z/2+c'/12$, $\upsilon=a_1V/2$ put the cubic in
Weierstrass form with $d\xi/\upsilon=dZ/V$. Its coefficients
satisfy
\begin{align*}
 12g_2&=12a_1^2 e-3bd+(c')^2=A^2-24B,\\
 432g_3&=72a_1^2c'e+9bc'd-27a_1^2d^2-27b^2e-2(c')^3\\
       &=-2A^3+72AB+432C_0 .
\end{align*}
For the last equalities expand \eqref{eq:pent-quartic}, using
$e_1=\sum z_i$, $e_4=\sum z_i^{-1}$,
$2e_2=e_1^2-\sum z_i^2$ and $2e_3=e_4^2-\sum z_i^{-2}$.
The cubic is smooth since a singular Weierstrass cubic has
rational normalization. The birational map therefore extends
to an isomorphism of smooth projective curves.

\emph{Character conventions.}
In the numbering of \cite[(A.2), (A.8)--(A.13)]{CM} the $A_4$
chain has order $1,2,4,3$. Identify its simple roots, in that
order, with $F_i-F_{i+1}$ for $1\le i\le4$. This is a marking
of the root lattice by the calculation in
Theorem~\ref{th:rootker}. By \eqref{eq:pent-rootchars} the
successive root characters are $z_i/z_{i+1}$. The characters
of the exterior powers of the defining representation of
$\mathrm{SL}_5$ are $e_1,e_2,e_3,e_4$ along the chain, giving
the stated order in the numbering of \cite{CM}.

For clarity, in the successive limits of
\cite[(C.8)--(C.11)]{CM}, for $n=8,7,6,5$ give $\widehat U$
weight one and $(\chi_1,\ldots,\chi_n)$ the first $n$ weights
of $(2,4,3,6,5,4,3,2)$. Keep terms of weight four in $g_2$
and six in $g_3$, then put $\chi_n=1$. The weights at each
step follow also by multiplying this truncated column by the
$E_n$ Cartan matrix, obtaining $(9-n)$ times the last unit
vector. The surviving terms of $g_2$ are
$\widehat U^4/12-2\chi_1\widehat U^2/3-2\chi_3\widehat U+
4\chi_1^2/3-4\chi_2$. In $g_3$ the term
$4\chi_5\widehat U$ gives $4\widehat U$ in the last limit,
and collecting terms gives
\[
 -\frac{(\widehat U^2-4\chi_1)^3}{216}
 +\frac{(\widehat U^2-4\chi_1)(\chi_3\widehat U+2\chi_2)}6
 +4(\widehat U+\chi_4)-\chi_3^2 .
\]
This proves the comparison. Replacing $h$ by $\zeta h$ with
$\zeta^5=1$ scales $\widehat U,z_i,\xi,\upsilon$ by
$\zeta^{-1},\zeta^{-2},\zeta^{-2},\zeta^{-3}$ respectively.
The root characters are independent of this choice.

\emph{The discriminant.}
Directly from \eqref{eq:pent-wei},
\[
 g_2^3-27g_3^2
   =\tfrac14(A^3 C_0+A^2B^2)-8B^3-9ABC_0-27C_0^2
\]
is monic of degree seven in $\widehat U$. It vanishes at
every singular section. Indeed, if the cubic were smooth,
the inverse formulas would give a nonconstant $x$ since $V$
is not affine linear in $Z$. They would then give a generically
nonzero $y$ by the quadratic in $y$. Since the formulas are
inverse on this open set, the section would have a component
$C'$ of geometric genus one. Write the section as $C'+E'$.
By adjunction $-C'\cdot E'=2p_a(C')-2\ge0$, and
$(C')^2\ge(-K_{\bar Y})\cdot C'>0$. If $E'\ne0$,
connectedness and positivity of this self-intersection imply
$C'\cdot E'>0$, a contradiction. Thus the section would be
integral of arithmetic and geometric genus one, hence smooth.

The critical algebra is finite flat of rank seven over the
weight torus by Section~\ref{ss:critical}. At unit weights its seven
points are Morse. Their value differentials in the original
weights are the seven distinct tuples $(x_j)$ at those points.
Hence nearby general weights give seven distinct critical
values. Since the boundary is transverse, the two monic
polynomials have the same seven roots there. Equality extends
to all weights on the cover by regularity of the coefficients.
\end{proof}

At unit weights take $h=1$. Then $\widehat U=R$ and the
characters are $(5,10,5,10)$. We obtain exactly
\cite[(8.1)--(8.2)]{CM},
\begin{align*}
 12g_2&=R^4-40R^2-120R-80,\\
 -216g_3&=R^6-60R^4-180R^3+480R^2+2736R+3160,\\
 g_2^3-27g_3^2&=(R+3)^5(R^2-5R-25).
\end{align*}
The elliptic curve accounts for the rank-two quotient of $H$
as explained in Section~\ref{sec:roots}. To determine the
action on lifts of its two generators we return to the
absolute periods.

\section{Monodromy on the period lattice}\label{sec:mon}
Lvovski \cite[Proposition~6.1]{Lv} obtains $\mathrm{SL}_2(\Z)$
on the first cohomology of smooth anticanonical hyperplane
sections of a del Pezzo surface. Here we compute the action on
the entire lattice above that quotient, first in the labelled
family, then in any pencil with distinct critical values.

\begin{theorem}\label{th:mon}
The image of $\pi_1(\mathcal B^{\rm reg})$ on $H$ is $\mathcal G$
of Theorem~\ref{th:pentmain}.
Five coordinate turns at large $R_0$ and one counterclockwise
meridian about $p$ at unit weights generate the image.
The orbit of $\mathsf C$ consists of all $X$ in
\eqref{eq:pcoords} with $\gcd(r,d_D)=1$.
\end{theorem}
\begin{proof}
\emph{The upper bound.}
Every transport preserves $I_Z$. For $D\in c^\perp$ the two
germs in \eqref{eq:pentlog} reduce to the constant $L$ and
$-\tau\cdot D$. These expressions continue along every path on
the logarithmic cover of the weight torus independently of $R$.
Thus on a loop of winding class $B=\sum_i m_iD_i$ the joint
germs transform as
\[
 \mathsf T\longmapsto\mathsf T,\qquad
 A_D\longmapsto A_D-(B\cdot D)\mathsf T
                       \quad (D\in c^\perp).
\]
Joint injectivity proves these are equalities in $H$. This
establishes the upper bound on the entire parameter space.

\emph{The six transformations.}
For $B=\sum_i m_iD_i$ write $N_B=\prod_i N_i^{m_i}$ for the
action on the cut suspensions. Choose $R_0$ large enough for
the compact torus $|\lambda_i|=1$ so that the five turns commute.
By Theorem~\ref{th:gamma-pentagon} this is tensoring by
$\mathcal O(-B)$ before suspension. In our basis it reads
\begin{equation}\label{eq:turns}
 \begin{split}
 N_B\mathsf C&=\mathsf C-A_B+
                  \tfrac12(B^2-d_B)\mathsf T,\\
 N_B A_D&=A_D-(B\cdot D)\mathsf T,\qquad
 N_B\mathsf T=\mathsf T .
 \end{split}
\end{equation}
Indeed $A_D$ has Chern character $(0,D,-d_D\pt/2)$ before the
Gamma and suspension maps. Multiply by $e^{-B}$ and use
Riemann--Roch, which also gives $B^2-d_B\in2\Z$.

Let $P$ be the turn reached from $R_0$ down the real interval
towards $p$, going counterclockwise once about $p$ and returning.
At the positive minimum the shrinking circle model of
Proposition~\ref{prop:abs-pairing} over the real sublevel disc
gives a vanishing three-sphere. In real Morse coordinates, for
$s=R-p>0$ small it has equation
\[
              |u|^2+(z_1^2+z_2^2)/2=s,\qquad v=\bar u ,
\]
where $z_1,z_2$ are the two real Morse variables on $Y$.
It transports outwards to $\mathsf C$. Its normalized period is
$L^{-1}\int_p^R\sigma(w)\,dw$ near $p$, hence single-valued there.
The point period is constant. Theorem~\ref{th:jump} and
\eqref{eq:pentlog} therefore give
\begin{equation}\label{eq:ptr}
                P X=X+d_D\mathsf C .
\end{equation}
To justify equality on cycles, perform the same calculation
for all real positive weights near $\mathbf 1$. The separated
largest value persists there by the Morse calculation and the
compactification in Section~\ref{sec:gamma-pentagon}. The other
five points over $-3$ may split without affecting the path to
the minimum. One can take a common small circle enclosing just
the moving largest value and a common access path. The period
calculation is therefore an equality of holomorphic germs in
all the variables, by uniqueness on a real open set. Apply
joint injectivity. In particular a multiple of a cycle invisible
at unit weights cannot be added to \eqref{eq:ptr}. The factor
one for a side follows from $d_{D_i}=1$ and the normalization
in \eqref{eq:jump-ell}. With \eqref{eq:prad} this is
$P X=X+I_Z(X,\mathsf C)\mathsf C$.

\emph{The quotient and the radical.}
Let $\mathcal G_0$ be generated by these six transformations.
For any $B\in\Lambda$ its subgroup fixing $\mathcal N$ pointwise
contains
\[
 P_B=N_B P N_B^{-1},\qquad
 P_B X=X+(d_D+r d_B)N_B\mathsf C.
\]
For $B=D_1$, the images of $P$ and $P P_B P^{-1}$ on the
quotient in the ordered coordinates $(r,d_D)$ are
\[
        \begin{pmatrix}1&1\\0&1\end{pmatrix},
        \qquad
        \begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
They generate $\mathrm{SL}_2(\Z)$ by the Euclidean algorithm.
On $\mathcal N$ the transformations \eqref{eq:turns} realize
all homomorphisms $\mathcal N/\Z\mathsf T\to\Z\mathsf T$
added to the identity. In fact $c^\perp$ is a primitive sublattice
of $\Lambda$ since $d_{D_1}=1$. Every functional on it extends
integrally to $\Lambda$, and the intersection matrix on $\Lambda$
is unimodular.

\emph{Translations into the radical.}
An automorphism trivial on both $\mathcal N$ and $H/\mathcal N$
has the form $X\mapsto X+f(r,d_D)$ with
$f\in\operatorname{Hom}(\Z^2,\mathcal N)$. These transformations
compose by addition. For $B\in c^\perp$ we have
\[
       P_B P^{-1}X=X+d_D\,v_B,\qquad
       v_B=-A_B+\tfrac12 B^2\mathsf T .
\]
The differences $v_{B+B'}-v_B-v_{B'}=(B\cdot B')\mathsf T$
include $\mathsf T$ itself. Take $B=E_1-E_2$ and $B'=E_2-E_3$.
Thus all translations $X\mapsto X+d_D v$, $v\in\mathcal N$,
occur integrally. Conjugating by lifts of $\mathrm{SL}_2(\Z)$
fixing $\mathcal N$ pointwise supplies $X\mapsto X+r v$ as well.

For $g\in\mathcal G$, first cancel its action on $\mathcal N$
by a weight turn. Cancel the remaining quotient action by an
element fixing $\mathcal N$ pointwise. What remains is precisely
a translation of the form just obtained. This proves
$\mathcal G_0=\mathcal G$. Finally $\mathrm{SL}_2(\Z)$ acts
transitively on primitive pairs and preserves their primitivity.
For a primitive pair, B\'ezout's identity allows $f(r,d_D)$ to
be any prescribed element of $\mathcal N$. This proves the
orbit statement.
\end{proof}

\subsection{Monodromy with the weights fixed}\label{sec:fixed-weights}
The proof used turns of the weights to conjugate one meridian.
We show that the resulting conjugates can all be realized by
loops in a single general pencil.

Let $\mathcal U\subset(\C^\times)^5$ consist of weights for
which the seven critical points are Morse with pairwise distinct
values. This is a nonempty connected Zariski open set. Indeed,
by Proposition~\ref{prop:weighted-pencil} the condition is that
the characteristic polynomial there have simple roots. A
multiple point of the critical scheme contributes its local
length to the multiplicity of its value, and a reduced isolated
critical point is Morse. Simplicity is independent of the
choice of $h$, and we proved nonemptiness above.

\begin{proposition}[A general fixed-weight pencil]\label{prop:fixed-weights}
For every $\lambda\in\mathcal U$, transport the homology of
a regular fibre to $H$ along a path in $\mathcal B^{\rm reg}$.
The image of monodromy obtained by varying $R$ alone is
\[
 \mathcal K
 =\{g\in\operatorname{Aut}(H,I_Z):g|_{\mathcal N}=1\}
 \simeq\operatorname{Hom}(\Z^2,\mathcal N)\rtimes
                     \mathrm{SL}_2(\Z).
\]
Its orbit of $\mathsf C$ is the same as in Theorem~\ref{th:mon}.
\end{proposition}
\begin{proof}
Over $\mathcal U$ the projection of $\mathcal B^{\rm reg}$
to the weights is a locally trivial bundle of planes with
seven points removed. Locally the critical values move in
disjoint discs, and isotopies supported in those discs
trivialize the complement. By the homotopy exact sequence
the image of the fundamental group of a fibre is normal in
the fundamental group of this restricted total space. The
inclusion of the latter space in $\mathcal B^{\rm reg}$
induces a surjection on fundamental groups. A loop based in
the open set can be perturbed relative to its base point to
avoid the omitted complex algebraic subset of positive
codimension, by transversality to a smooth stratification.
Consequently the fixed-weight monodromy image $K$ is normal
in $\mathcal G$. Connectedness and normality make the image
in $H$ independent of the fibre and the transport path.

By \eqref{eq:pentlog} and joint injectivity, a loop with
constant weights fixes $\mathcal N$ pointwise, so
$K\subseteq\mathcal K$. Choose weights in $\mathcal U$ close
to $\mathbf 1$ and transport along a short path at $R_0$.
The positive critical value at $\mathbf 1$ is simple and
isolated from the other values. Its access path and meridian
deform along this short path as in the proof of \eqref{eq:ptr}.
Thus $P\in K$, even though $\mathbf 1\notin\mathcal U$.
By normality $P_B=N_BPN_B^{-1}\in K$ for every $B\in\Lambda$.

The proof of Theorem~\ref{th:mon} used just the $P_B$,
including $P_0=P$, to generate $\mathrm{SL}_2(\Z)$ on the
quotient and every translation into $\mathcal N$. These
generate $\mathcal K$, so $K=\mathcal K$. Splitting the
quotient by $\mathsf C,A_{D_1}$ gives the displayed product,
with $g$ acting on $f$ by $f\circ g^{-1}$. The transitivity
argument for primitive projected pairs used only this subgroup.
\end{proof}

\begin{remark}\label{rem:HI}
One can now say precisely what the seven charges of
Hanany--Iqbal already give algebraically. For $b\in H$ set
$T_bX=X+I_Z(X,b)b$. The seven columns $b_i$ of
Section~\ref{sec:joint-germs} satisfy
\[
                    \langle T_{b_1},\ldots,T_{b_7}\rangle
                    =\mathcal K .
\]
Indeed $I_Z(b_1,b_2)=1$, so $H=U_0\oplus\mathcal N$ with
$U_0=\Z b_1+\Z b_2$. Write $b_i=u_i+n_i$ in this splitting
for $3\le i\le7$. The $u_i$ are primitive in $U_0$ by the
list of elliptic charges, and the $n_i$ form a basis of
$\mathcal N$ by unimodularity of the seven columns.
The first two transvections generate $\mathrm{SL}(U_0)$ acting
trivially on $\mathcal N$, hence give every $T_{u_i}$. Now
\[
      T_{b_i}T_{u_i}^{-1}X=X+I_Z(X,u_i)n_i .
\]
Conjugating by $\mathrm{SL}(U_0)$ gives all translations.
This calculation alone leaves open which transformations
are realized by loops of the pencil. Transport the meridian
near $\mathbf 1$ along a path in $\mathcal U$. The isotopies
of the punctured planes carry it to a meridian in the chosen
pencil. By Proposition~\ref{prop:fixed-weights} its vanishing
class and all the $b_i$ lie in the same $\mathcal K$-orbit.
Hence each $T_{b_i}$ is realized by conjugating that meridian
within the pencil. We make no simultaneous identification
of the seven columns with a prescribed system of vanishing paths.
\end{remark}

\begin{corollary}\label{cor:generate}
For $|d_D|=1$ the analytic continuations of any branch of
$\log Q^D$ generate, by integral linear combinations of germs,
all normalized absolute periods. For $|d_D|\ne1$ they do not.
The same criterion holds for germs in $R$ and continuation
in $R$ alone at each fixed $\lambda\in\mathcal U$.
\end{corollary}
\begin{proof}
At the exterior base point an initial choice of logarithm
represents $-A_D+k\mathsf T$ by \eqref{eq:pentlog}. Further
continuation preserves the orbit.
For $|d_D|=1$ its orbit contains the entire basis of
\eqref{eq:pcoords} except possibly $\mathsf T$, and contains
both $\mathsf C$ and $\mathsf C+\mathsf T$. Otherwise its
projection stays in $d_D\Z^2$. Use joint injectivity again.

For fixed $\lambda\in\mathcal U$ transport at a common large
cutoff, choosing logarithms along the path. The primitive
orbit is unchanged by Proposition~\ref{prop:fixed-weights}.
For the converse we need only that the kernel on germs in $R$
lies in $\mathcal N$. Indeed the coefficient of $(\log R)^2$
in $\Pi_{\mathsf C}$ is still $5/(2L)$ by the degree-zero
term of \eqref{eq:local-charge}, and the coefficient of
$\log R$ in $\Pi_{A_D}$ is $d_D$ by \eqref{eq:pentlog}.
Thus a vanishing period forces first $r=0$ and then $d_D=0$.
Relations among the restricted germs cannot remove the
obstruction in the quotient.
\end{proof}

Primitivity alone is insufficient. The pencil of conics through
the four centres is primitive of degree two. For a side,
a single branch of $\log Q_i$ suffices. Multiplication of theta
functions determines its convergent expansion by \eqref{eq:wintro}.

\section{The four periods lost at equal weights}\label{sec:roots}
We finish Theorem~\ref{th:pentmain}. All identifications refer to
the large positive base point and real logarithms. First restrict
the period germs to $\lambda_i=1$ and vary $R$. We then identify
the kernel by the vanishing spheres over $-3$ and compute its
first derivatives in the weight directions. We finish by reading
the periods of the roots and their pairing from a single fusion
product.

\begin{theorem}\label{th:rootker}
The integral kernel of $X\mapsto\Pi_X(\mathbf 1,R)$ as germs in $R$ is
$A_{c^\perp}$. With the form $S$ before suspension it is the
positive root lattice $A_4$. Its classes are generated integrally
by the differences of the five vanishing spheres over $-3$,
transported along a common path. More precisely, put
$F_i=D_i+D_{i+1}$ and number the points $P_i$ by taking their
successive coordinates starting at $i$ to be $(-1,-1,0,-1,0)$.
With the orientations below the corresponding spheres $\Delta_i$
satisfy
\begin{align}
 \Delta_i-\Delta_j&=A_{F_j-F_i},\label{eq:spheres}\\
 \Pi_{\Delta_i}-\Pi_{\Delta_j}
     &=\log\frac{\lambda_{i+2}\lambda_{i+4}}
                     {\lambda_{j+2}\lambda_{j+4}} .
                     \label{eq:split}
\end{align}
The logarithm in \eqref{eq:split} is zero at the base point.
\end{theorem}
\begin{proof}
The three distinct orders in $\log R$ in
\eqref{eq:pentlog}--\eqref{eq:pentquad} first force $r=0$,
then $d_D=0$, then $k=0$. Conversely these conditions suffice.
The same calculation works on the diagonal of equal weights,
since then $\tau$ is a multiple of $c$. For $D\in c^\perp$ the
full germ of the period is $-\tau\cdot D$. In particular the
map of the kernel to $\Z^4$ given by
\begin{equation}\label{eq:transverse}
  A_D\longmapsto
  \left(\left.\partial_{\log\lambda_k}\Pi_{A_D}\right|_{\lambda=\mathbf 1}
  \right)_{1\le k\le4}
    =-(D_k\cdot D)_{1\le k\le4}
\end{equation}
is an integral isomorphism. Indeed $\nu$ identifies $\Lambda$
with $\Z^5$ and $c^\perp$ with the sublattice of coordinate sum
zero. We use the transverse slice $\lambda_5=1$.

The columns $F_i$ in the basis $D_i$ give the identity plus a
cyclic shift, of determinant two. Each has degree two. They
therefore generate exactly the classes of even degree in
$\Lambda$. In this basis $c^\perp$ consists precisely of
$\sum_i m_i F_i$ with $\sum_i m_i=0$. Since
$F_i\cdot F_j=1-\delta_{ij}$, the negative of the intersection
form on $c^\perp$ becomes the ordinary dot product on the
sum-zero sublattice of $\Z^5$. This is the form $S$ on the
relative curve classes by Riemann--Roch. The alternating
intersection of their suspensions vanishes by \eqref{eq:prad}.

We identify the spheres, including their signs. On the first
chart at unit weights,
\[
 W+3=\frac{(1+x)(1+y)(1+x+y)}{xy}.
\]
Write $x=-e^a,\ y=-e^b$ at $P_1$. The quadratic term is $-ab$.
Choose holomorphic Morse coordinates with
$W+3=(z_1^2+z_2^2)/2$ and linear terms
\[
           z_1=(a-b)/\sqrt2,\qquad z_2=\mathrm i(a+b)/\sqrt2 .
\]
Then $\eta=-\mathrm i\,dz_1\wedge dz_2$ at the origin. For
$s=R+3>0$ small orient the real disc in the order $(z_1,z_2)$
and suspend it with circle first. The collapsing circle gives
a vanishing sphere in the threefold. Its normalized period is
\[
        L^{-1}\big(-\mathrm i\,2\pi s+O(s^2)\big)
                           =-s+O(s^2).
\]
Use cyclic translates of this choice at the other four points,
in disjoint Morse neighborhoods. Cyclic shift preserves $\eta$
since $(x,y)\mapsto(y,(1+y)/x)$ preserves the logarithmic
two-form. Thus the five periods agree identically at unit
weights. Transport them from $-3+s$ to $R_0$ along one fixed
path avoiding the critical values. Their differences lie in
the kernel already computed.

Write $\Delta_i-\Delta_j=A_D$, $D\in c^\perp$. The equality
of joint germs with $-\tau\cdot D$ continues back along that
path for nearby weights. At the moving Morse point let $p_i(\lambda)$
denote the critical value. The local period is of the form
\[
       (R-p_i(\lambda))\,b_i(R,\lambda),\qquad
       b_i(-3,\mathbf 1)=-1,
\]
with $b_i$ holomorphic. Indeed the critical point and Morse
coordinates depend holomorphically on the parameters, and
integration over the real disc annihilates the odd terms in
the Taylor expansion of the volume. For fixed small $s>0$
the path stays regular after shrinking the weight neighborhood.
The displayed local germs extend across their respective critical
graphs, so their difference can be differentiated at fixed $R$
and evaluated at $R=-3$. Criticality eliminates the derivative
of the point itself, giving
\[
 -\nu(D)=
   \left.\partial_{\log\lambda}(p_i-p_j)\right|_{\mathbf 1}
          =P_i-P_j=\nu(F_i)-\nu(F_j).
\]
The last identity follows from $\nu(F_i)=\mathbf 1+P_i$.
Unimodularity gives \eqref{eq:spheres}, and
\eqref{eq:pentlog} gives \eqref{eq:split}. The differences
$F_j-F_i$ generate the entire sum-zero lattice by the index-two
calculation above. Explicitly, $\Delta_i-\Delta_{i+1}$ for
$1\le i\le4$ give a basis. Its Gram matrix for $S$ is
\[
  \begin{pmatrix}
    2&-1&0&0\\
    -1&2&-1&0\\
    0&-1&2&-1\\
    0&0&-1&2
  \end{pmatrix},
  \qquad \det=5 .
\]
The determinant measures the discriminant of the pairing.
The derivative map \eqref{eq:transverse} has determinant $\pm1$
because it pairs the roots with classes in the full Picard lattice.
\end{proof}

There is a further distinction between the pencil and the labelled
family. The cyclic permutation of the five weights acts at unity
by fixing $\mathsf C,\mathsf T$ and permuting the $A_{D_i}$,
by the geometric cycles or joint period injectivity. Its invariant
lattice projects to $\Z\oplus5\Z$ in the quotient of
\eqref{eq:prad}. A loop varying only $R$ commutes with the
permutation and fixes the radical pointwise by \eqref{eq:pentlog}.
For its action $g$, both $g\mathsf C$ and $gA_{D_i}-A_{D_i}$
are invariant, the latter because it is independent of $i$.
Hence its quotient matrix has lower row $(0,1)$ modulo five,
and determinant one gives upper left entry one modulo five.
This proves containment in $\Gamma_1(5)$ directly.

One can identify the quotient action with the known elliptic
monodromy. Take the boundary of the relative cut and fill in
the five punctures of $H(R)$ to obtain a class in the first
homology of the compact elliptic fibre. This commutes with
transport by the right isomorphism in \eqref{eq:cut-suspend},
valid at every regular level, and the compactification in
Section~\ref{sec:gamma-pentagon}. Filling punctures preserves
intersection numbers. By \eqref{eq:abs-pair} and \eqref{eq:prad}
the images of $\mathsf C,A_{D_1}$ have intersection one, so
they form an integral basis and the kernel is exactly $\mathcal N$.
By Beukers \cite{Beukers}, as recalled in \cite[p.~23]{Ducat},
the elliptic monodromy is conjugate to $\Gamma_1(5)$.
Since this group has finite index in
$\mathrm{SL}_2(\Z)$, the containment is equality.

Thus the equal-weight pencil has quotient image $\Gamma_1(5)$.
Separating the critical values and then fixing the weights
gives every lift of $\mathrm{SL}_2(\Z)$ fixing $\mathcal N$
pointwise by Proposition~\ref{prop:fixed-weights}. Varying
the labelled weights also gives the translations on $\mathcal N$
of Theorem~\ref{th:mon}. Finally \eqref{eq:split} and
\eqref{eq:pent-rootchars} identify
$\exp(\Pi_{\Delta_i}-\Pi_{\Delta_j})=z_i/z_j$.
Thus the root characters of the elliptic model record the
period differences of these specific spheres, and
\eqref{eq:transverse} recovers their integral lattice at
equal weights.

\subsection{The root pairing from the second fusion moment}
\label{sec:second-moment}
The general bound in Theorem~\ref{th:finite-integral} for the
pentagon is $7(14-1-2)=77$. For the four periods above there
is a much shorter calculation. Write
\begin{equation}\label{eq:pent-second}
 f(\lambda)=\tfrac12\eps(W_\lambda^2)
      =\sum_{i=1}^5 m_i,\qquad
 m_i=\lambda_{i+2}\lambda_{i+4}=h^2 z_i .
\end{equation}
Here the $m_i$ denote monomials, and $h,z_i$ are as in
\eqref{eq:pent-masses}. Indeed the trace of a product of two
simple-contact functions vanishes on the same or adjacent sides,
and is one on nonadjacent sides by $\theta_j\theta_{j+2}=1+\theta_{j+1}$
and the trace calculation of Section~\ref{sec:pentagon}. Each unordered
pair occurs twice in the square.

Let $K$ be the integral kernel in Theorem~\ref{th:rootker}.
Use $\ell_k=\log\lambda_k$ for $1\le k\le4$ with $\lambda_5=1$,
and write $f_\ell=f(e^{\ell_1},\ldots,e^{\ell_4},1)$. Put
\[
       H_2=\operatorname{Hess}_{\ell=0}\log f_\ell,\qquad
       JX=\left.\big(\partial_{\ell_k}\Pi_X\big)_{k=1}^4
                                      \right|_{\ell=0}
       \quad(X\in K),
\]
where $JX$ is a column and the period is varied before taking
derivatives.

\begin{corollary}\label{cor:pent-hessian}
The roots have period germs
$\Pi_{\Delta_i-\Delta_j}=\log(m_i/m_j)$ with logarithms zero at
the base point. The matrix $5H_2$ is positive definite and
for $X,Y\in K$ one has
\begin{equation}\label{eq:pent-hessian}
             S(X,Y)=(JX)^{\mathsf T}(5H_2)^{-1}JY .
\end{equation}
In particular the inverse of $5H_2$ is an integral Gram matrix
of determinant five in the derivative coordinates.
\end{corollary}
\begin{proof}
The period formula follows from \eqref{eq:split} and
\eqref{eq:pent-second}. Let $\mathbf 1$ now denote the column
of five ones and put
\[
   \Lambda_0=\{a\in\Z^5:\mathbf 1^{\mathsf T}a=0\},\qquad
   P_0=I_5-\tfrac15\mathbf 1\mathbf 1^{\mathsf T}.
\]
By \eqref{eq:spheres} the map
$X(a)=\sum_i a_i\Delta_i=-A_{\sum_i a_iF_i}$ identifies
$\Lambda_0$ with $K$. Indeed the $F_i$ are independent and
their differences generate $c^\perp$ as proved above.
Since $F_i\cdot F_j=1-\delta_{ij}$ we have
$S(X(a),X(b))=a^{\mathsf T}b$ on $\Lambda_0$.

Write $m_i=\exp(v_i^{\mathsf T}\ell)$ on the slice and let
$U=(v_1\ \cdots\ v_5)$. The period formula gives $JX(a)=Ua$,
so $U$ restricts to an integral isomorphism
$\Lambda_0\to\Z^4$ by \eqref{eq:transverse}. Since
$f_0=5$, differentiating the logarithm of the sum gives
\[
  5H_2=\sum_i v_i v_i^{\mathsf T}
             -\tfrac15\Big(\sum_i v_i\Big)\Big(\sum_i v_i\Big)^{\mathsf T}
       =UP_0U^{\mathsf T}.
\]
Let the columns of $E$ be an orthonormal basis of
$\Lambda_0\otimes\mathbb R$. Then $P_0=EE^{\mathsf T}$ and $UE$
is invertible. Hence $5H_2=(UE)(UE)^{\mathsf T}$ is positive
definite. Writing $a=E a'$ and $b=E b'$ gives
\[
 (Ua)^{\mathsf T}(5H_2)^{-1}Ub
       =(a')^{\mathsf T}b'=a^{\mathsf T}b .
\]
This proves \eqref{eq:pent-hessian}. Since $J$ is unimodular,
the Gram matrix in these coordinates is integral and has the
same determinant as the $A_4$ matrix in the basis of consecutive
differences, namely five.
\end{proof}

For example, in the order of the four derivatives used above,
\[
 (5H_2)^{-1}=
 \begin{pmatrix}
 2&2&1&0\\2&4&3&1\\1&3&4&2\\0&1&2&2
 \end{pmatrix}.
\]
This follows by substitution of the five exponent columns in
$UP_0U^{\mathsf T}$ and inversion. Thus after the geometric
identification of the vanishing spheres,
the five terms of the second fusion moment give both the missing
periods and the positive form on their lattice. This is the form
before suspension. The alternating intersection form of the
threefold vanishes on these classes.

\articlepart{part:compact}{Compact mirror symmetry}

\section{Incidence and the equations of a section}\label{sec:inc}
Let $M$ be a smooth connected complex projective Fano variety of
dimension $n$. Put $c=c_1(TM)$. Let $i:Z\hookrightarrow M$ be
the nonempty smooth connected zero locus of a regular section of
$\bigoplus_{j=1}^k\mathcal L_j$, where
\[
 l_j=c_1(\mathcal L_j)\text{ is nef},\qquad
 \sum_j l_j=c,\qquad d=\dim Z=n-k>0 .
\]
We use Calabi--Yau in the sense of trivial canonical bundle in this
setting. The equalities involving divisors are in cohomology.
On a Fano variety equality here for integral line bundles implies
the corresponding linear equivalence, by the exponential sequence
and simple connectivity. Curve labels are numerical. On $Z$ we
first group them by pushforward to $M$. Put
$m_j(\beta)=l_j\cdot\beta$ and $m(\beta)=c\cdot\beta$.

A section has its own incidence matrix. Quantum Lefschetz gives
a second way to compute its invariants, using only the ambient
theory and the classes of its equations. We first compare the
two procedures, keeping track of which entries of the matrices
are needed.

\subsection{Incidence on a projective variety}
Let $X$ be smooth connected projective. Choose a reduced simple
normal crossings divisor $D'$ supporting a very ample divisor
$H=\sum k_aD'_a$ with $k_a>0$. One can use a smooth very ample
section. Write $h=[H]$ and $D_v Q^\gamma=(v\cdot\gamma)Q^\gamma$.
Complete in $h$-degree. Only finitely many numerical labels occur
in bounded degree, by bounding pairings with a divisor basis using
ample classes $Nh\pm v$. The numerical label determines the
rational homology class by hard Lefschetz and the Hodge index
theorem, as in the proof of \cite[Proposition~11.2]{Big}.
We sum over torsion lifts.

Use the pole and evaluation marks for the polarization $H$.
At a point of pole bound $b$ and contact vector $(v_a)$, the
unused order $b-\sum k_a v_a$ is the ample degree of a curve
label. Incidence brings a pole mark to the evaluation mark.
In the normalized evaluation frame at the canonical parameter
of \cite[Theorem~C]{LMP}, its matrix part $C_H$ gives
\[
 (zD_h+L_h)P_-=P_-(zD_h+C_H),\qquad
 P_-=\id+\sum_{\gamma>0}Q^\gamma P_\gamma,\qquad
 P_\gamma\in z^{-1}\operatorname{End}(H^*X)[z^{-1}].
\]
Here $L_h$ is cup multiplication and $z$ the rotation parameter.
By \cite[Theorem~D, \S8.1 and Corollary~8.2]{LFP}, $C_H=M_h$
on full cohomology. Its normalized solution $P_-$ restricts on
the even block to the matrix of \eqref{e:row-matrix}. We recall
the formulas on all of $H^*X$ to specify the order of the insertions.
\begin{align}
 (([Q^\gamma z^{-b-1}]P_-)\xi,\zeta)_X
   &=\langle \xi,\tau_b(\zeta)\rangle_{0,2,\gamma},
        &&\gamma\ne0,\ b\ge0, \label{eq:inc}\\
 J^X(Q,z)=P_-\one
   &=\one+\sum_{\gamma>0} Q^\gamma
       (\ev_1)_*\frac{[\overline{\mathcal M}_{0,1}(X,\gamma)]^{\rm vir}}
                             {z(z-\psi_1)} .\label{eq:J}
\end{align}
We use Poincar\'e duality for the pushforward. The second identity
is the string equation. The coefficient recursion of
\cite[(8.1)]{LFP}
\begin{equation}\label{eq:section-recursion}
 (z(h\cdot\gamma)+\ad L_h)P_\gamma
   =\sum_{0<\delta\le\gamma}P_{\gamma-\delta}[Q^\delta]C_H
\end{equation}
has a finite inverse on the left by nilpotence of $\ad L_h$.
One may use any ample class for this recursion with its quantum
multiplication matrix.

For a product of Fano varieties the three-point product formula
\cite[Theorem~9]{Beh} gives the sum of the two divisor operators
on the corresponding tensor factors. Applying uniqueness to
the sum polarization and taking unit columns gives
\begin{equation}\label{eq:section-product}
 P_-^{M_1\times M_2}=P_-^{M_1}\otimes P_-^{M_2},\qquad
 J^{M_1\times M_2}=J^{M_1}\otimes J^{M_2}.
\end{equation}
Curve labels split by the projections since $H^1(M_i)=0$.
The scalar component therefore multiplies before regularization.

\begin{lemma}\label{lem:low}
Let $c_1(X)$ be numerically trivial, $U_\gamma=[Q^\gamma z^{-1}]P_-$
and $b_\gamma=h\cdot\gamma>0$. In dimension three one has
\begin{equation}\label{eq:three}
 N_\gamma=\langle\,\rangle_{0,0,\gamma}
 =\frac{(U_\gamma h,h)_X}{b_\gamma^2}
 =\frac{([Q^\gamma z^{-2}]J^X,h)_X}{b_\gamma}.
\end{equation}
In dimension four the required positive-degree primary data reduce to
\[
 \langle v\rangle_{0,1,\gamma}
    =\frac{(U_\gamma h,v)_X}{b_\gamma}\quad(v\in H^4(X)),\qquad
 \langle x,y\rangle_{0,2,\gamma}=(U_\gamma x,y)_X
                    \quad(x,y\in H^3(X)).
\]
These data and classical cohomology determine all descendants.
\end{lemma}
\begin{proof}
The formulas follow by applying the divisor equation to
\eqref{eq:inc} and \eqref{eq:J}. For primaries in positive degree,
the sum of the excesses $|\xi|-2$ is $2\dim X-6$, with real degrees.
Units vanish and divisors are removed. Multiplication by a
degree-one class in the big product is classical by
\cite[Proposition~11.1 and Theorem~E]{Big}, using conjugation
for the antiholomorphic summand. Differentiation gives the
vanishing in positive degree for at least three marks. Insert
ample divisors for smaller arities.
The remaining excesses are positive, giving the stated list.

For any dimension, genus-zero topological recursion for three or
more marks reduces total cotangent power. For one or two marks
in nonzero degree, add ample divisors to reach three marks. The
divisor equation recovers the original invariant after division
by a nonzero degree, with corrections of smaller cotangent power.
For zero marks there are no descendants. Degree zero uses the
classical pairing and genus-zero cotangent integrals. These are
the usual equations of \cite{KM,OscKM}.
\end{proof}

\subsection{Quantum Lefschetz with the output retained}
Let $J^M_\beta(z)$ be the coefficient of the small $J$-function
with leading term $\one$ and classical exponential removed.
It is the unit column of the normalized solution $P_-$ recovered
from formal loop incidence \cite[Theorem~D]{LFP}. Define
\begin{equation}\label{eq:Imain}
 I(y,z)=\sum_{\beta\ge0} y^\beta J^M_\beta(z)
                   \prod_{j=1}^k\prod_{b=1}^{m_j(\beta)}(l_j+bz),
 \qquad
 I(y,z)=A(y)+B(y)/z+C(y)/z^2+\cdots .
\end{equation}
The coefficients displayed have cohomological degrees $0,2,4$.
Write $u=\log y$, $f=B/A$, $T=u+f$ and $Q^\beta=y^\beta
\exp(f\cdot\beta)$. Quantum Lefschetz gives
\begin{equation}\label{eq:mainQL}
 A^{-1}i^*(e^{u/z}I(y,z))=e^{i^*T/z}J^Z(Q,z).
\end{equation}
In particular the logarithmic correction is a divisor-valued
series. It can have contributions in degrees where $A$ has none.

Here the projective loop comparison \cite{LMP,LFP} supplies
the incidence data on the ambient variety. The variables $y,Q$
in this part refer to the section, with the correction $f$ above
in place of the scalar change for the canonical bundle.

The period calculation of Candelas, de la Ossa, Green and Parkes
\cite{CdOGP} and the proofs of the quintic mirror theorem
\cite{GivQuintic,LLY} are basic precedents. Ganatra and Sheridan
\cite[p.~11 and Remark~1.18]{GanSh} explain how the cyclic
open--closed map and homological mirror symmetry also give the
genus-zero predictions for the quintic. For the homological
comparison for a class of Batyrev mirror pairs see
\cite[Theorem~B]{GHHP}. We use quantum
Riemann--Roch and Lefschetz \cite{CG,Co} for
\eqref{eq:mainQL}. In particular the hypergeometric modification
and its divisor correction are classical. The lifting to one
arbitrary output in \cite{Co} is important for
Theorem~\ref{th:jets}.

We use the input convention
\[
 \mathcal J_X(t,z)=z\one+t+
 \sum_{\gamma,a}\frac{y^\gamma}{a!}(\ev_{a+1})_*
 \left(\frac{\prod_{j=1}^a\ev_j^*t}{z-\psi_{a+1}}
                 \cap[\overline{\mathcal M}_{0,a+1}(X,\gamma)]^{\rm vir}\right)
\]
with stable terms in the sum. Thus $\mathcal J_X(0,z)=zJ^X(y,z)$
and its first differential is $P_-$. We use graded variables.
For $X=M$ put
\[
 R_\beta(z)=\prod_j\prod_{b=1}^{m_j(\beta)}(l_j+bz),\qquad
 F(t,z)=i^*\sum_\beta y^\beta R_\beta(z)[y^\beta]\mathcal J_M(t,z).
\]
By the hypergeometric modification theorem \cite[Theorem~2 and
\S9]{CG} followed by the nonequivariant restriction
\cite[Theorem~1.1]{Co}, $F(t,-z)$ lies on the genus-zero cone of
$Z$ with curve variables pushed to $M$. Indeed nefness gives
convexity on every rational tree by normalization and generation
at one point on each irreducible component. In the equivariant
Euler modification every factor has the additional equivariant
parameter, so the displayed series has a regular limit. Restriction
is taken before using the cone of $Z$. This is why one can pair
the result with a class of $Z$ which need not extend.

Here and below an identity with odd inputs can alternatively be
read using only even inputs to the cone theorem. To extract a
coefficient with $a$ odd slots replace $M$ by $M\times E^a$ for
an elliptic curve $E$, and tensor the successive odd classes with
nonzero one-classes on distinct factors. Use independent scalar
variables and take the multilinear coefficient. Every genus-zero
map is constant on the new factors and $H^1(\cO)$ of its source
vanishes. Thus the moduli space and virtual class are products
with $E^a$, the twist pulls back and the output acquires the
ordered product of the one-classes, with the K\"unneth sign.
Taking that coefficient recovers the graded identity. The same
argument applies to the cone operations below since cup products
and the contraction at a node give precisely the product on
these factors.

By dimension $J^M_\beta(z)$ has degree-$2a$ part proportional
to $z^{-m(\beta)-a}$, including the possible zero coefficient.
Hence $F(0,z)=i^*(zA+B+O(z^{-1}))$, with $A(0)=1$, $B(0)=0$.
The cone is conical and the point with expansion
$z\one+t'+O(z^{-1})$ in our sign convention is uniquely
$\mathcal J_Z(t',z)$. Division by $A$ and the divisor equation
prove \eqref{eq:mainQL}. All changes of curve variables have
identity leading term and are inverted degree by degree.

For $d=3$ and any ambient divisor $v$ this gives
\begin{equation}\label{eq:ratio}
 \int_Z i^*\!\left[v\left(\frac CA-\frac{B^2}{2A^2}\right)\right]
   =\sum_{\beta>0}(v\cdot\beta) N_\beta Q^\beta .
\end{equation}
Here $N_\beta$ is summed over the indicated pushforward. Indeed
the expression in parentheses is the second coefficient of
$e^{-f/z}I/A$, and we apply \eqref{eq:three}. Apply two further
flat derivatives to get the positive-degree Yukawa tensor.
For the period interpretation, the terms of degrees zero, two
and four of $i^*(e^{-u}I(y,-1))$ are $A,-Ai^*T$ and
$i^*(C-B^2/(2A)+AT^2/2)$. Their pairings with ambient classes
are obtained by choosing $\alpha$ in Theorem~\ref{th:periods}.
If the pairing on the ambient image is degenerate one uses
these pairings directly. For the coordinates on the image of
$H^2(M)$ the pairing with an ample class to power $d-2$ and
a second ambient divisor is nondegenerate for $d\ge2$ by the
Hodge index theorem. In particular the required logarithmic
coordinates are recovered modulo the kernel of restriction.

\subsection{A bound on the number of inputs}
There is an independent way to use loops on the complete intersection
itself. The projective comparison \cite{LMP,LFP} recovers a matrix
$P_-$ from incidence at one marked point. Its unit column is $J$.
With the classical cohomology, pairing, restrictions and curve
labels understood, we obtain the following bounds. A jet here is
a Taylor polynomial in the primary inputs, with \emph{all} curve
degrees retained.

\begin{theorem}[Reconstruction]\label{th:jets}
Suppose all $\mathcal L_j$ are ample and $d\ge3$.
The big genus-zero $J$-function of $M$ through input order
$\max(0,2d-7)$ determines all ordinary genus-zero primary and
descendant invariants of $Z$. If $H^3(M)=0$ the bound is
$\max(0,d-4)$. In particular the small unit column suffices for
threefolds and the small matrix $P_-$ suffices for fourfolds.
For an arbitrary smooth projective variety with numerically
trivial first Chern class of dimension three or four its own
matrix $P_-$ suffices.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:jets}]
Weak Lefschetz identifies cohomology below degree $d$ and
degree-two homology since $d\ge3$. To include ample equations
without choosing intermediate smooth sections, observe that the
complement of the
incidence hyperplane in the projective bundle of one-dimensional
quotients of $\bigoplus_j\mathcal L_j$ is affine by ampleness,
and is an affine-space bundle of rank $k-1$ over $M\setminus Z$.
Its homotopy dimension is at most $n+k-1$. Duality gives
$H_b(M,Z;\Z)=0$ for $b\le d$, which gives the required assertions.
In particular $H^1(Z)=0$ and the numerical labels on $Z$ are
separated.

Remove units and divisors in a positive-degree primary invariant.
If $a$ inputs remain, each contributes at least one to the total
excess $2d-6$, and at least two if $H^3(M)=0$ and $d>3$.
For $d=3$ none remain. Two inputs outside the ambient image
would contribute at least $2(d-2)>2d-6$. Thus at most one such
input occurs. Choose it for the output pairing, or choose any one
if all are ambient. At most $2d-7$ other inputs are needed,
or $d-4$ in the even bound. If none remain use \eqref{eq:three}
when $d=3$ and dimension otherwise.

We give the order check for passing from $F$ to this jet of
$\mathcal J_Z$. Choose lifts of a homogeneous basis of
$H_{\rm amb}=i^*H^*(M)$ and let $t$ vary in those directions.
Write $G=F/A$. Its coefficients are ambient. We seek polynomials
in $z$ coefficientwise in the input and curve variables, $C_a$,
such that
\[
         H=G+z\sum_a C_a\partial_{t_a}G
                    =z\one+\sigma(t,y)+O(z^{-1}).
\]
At zero curve degree $G=z\exp(i^*t/z)$. Thus the map from a
polynomial column to the nonnegative part of $\sum C_a\partial_aG$
is invertible there, with inverse multiplication by
$\exp(-i^*t/z)$ followed by nonnegative truncation. In both
compositions discarded negative powers stay negative. The same
map is invertible by induction on ample degree. Apply it to
$-[(G-z\one)/z]_{\ge0}$. It follows that $C_a$ vanish at zero
input for every degree and at zero curve degree for every input.
The overruled cone property \cite[\S\S6--9]{CG} places $H$ on
the same cone in our sign convention. More explicitly the
derivatives are tangent at $G$ and the ruling through $G$ is
$z$ times that tangent space. The slice characterization gives
$H=\mathcal J_Z(\sigma,z)$.

Modulo input order $b+1$, the system for the $C_a$ uses only
$G$ through order $b$, since every $C_a$ has positive input
order. The same holds for $H$ and $\sigma$. Subtract the constant
$\sigma(0,y)=i^*f$ and invert the resulting input map, which
is the identity in the chosen basis modulo positive curve degree.
The translation by $i^*f$ is removed by the divisor equation
and the change $y\mapsto Q$. Equivalently
$\mathcal J_Z(t'+i^*f,z;y)=e^{i^*f/z}\mathcal J_Z(t',z;Q)$
for primary $t'$. Pairing the coefficient of $z^{-1}$ with the
last insertion recovers the primaries above. The descendant
argument of Lemma~\ref{lem:low} finishes the proof, and that lemma
also proves the assertion for a variety presented without an ambient
space.
\end{proof}

\begin{corollary}[A finite primary input]\label{cor:prim}
Under the ample hypotheses of Theorem~\ref{th:jets}, let $b$
be the input order there and $j=\max(0,b-1)$. It suffices to
know the classical data and the genus-zero primary invariants
of $M$ with one insertion $c$, two further insertions and at
most $j$ additional insertions, in degrees
\[
             1\le m(\beta)\le n+1+j(n-1).
\]
There is no spectral hypothesis for this assertion.
\end{corollary}
\begin{proof}
Put $P(t)=d_t\mathcal J_M$ and let $M_c(t)$ be big quantum
multiplication by $c$. By the formula with the descendant at
the last mark in \cite[\S15]{Big}, $P(t)$ is the normalized
fundamental solution. Its Novikov and primary equations
\cite[Theorems~D and~E]{Big} give
\[
     (zD_c+L_c)P(t)=z\partial_c P(t)=P(t)M_c(t).
\]
In curve degree zero $M_c=L_c$ and $P(t)=\exp(L_t/z)$.
Thus \eqref{eq:section-recursion}, with constant coefficient
$\exp(L_t/z)$, recovers $P(t)$ through order $j$ in all curve degrees.
For a term of order $k\le j$ in the multiplication, dimension
gives $n+m(\beta)+k\le 1+(2+k)n$, which is the claimed bound.
The value $\mathcal J_M(0,z)$ is $zP(0)\one$ by the string
equation. Integrate the differential in the input variables
to recover the required jet.
\end{proof}

\begin{corollary}\label{cor:finite}
Under the spectral condition of Theorem~\ref{th:periods}, with
$b=\dim H^{\rm ev}(M)$, the labelled moments through order
$b(2b-1-n)$ and the classical data determine all genus-zero
invariants of any such ample complete intersection of dimension
at least three.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:finite} with the full numerical divisor list
and classical scale $\int_M c^n$. At unit weights, read the
moments as Laurent polynomials in $\chi$ and divide by $m!$ in
degree $m$ to obtain the labelled exponential period. Supply the
$l_j$, section cohomology and restriction map on the recovered
marked ambient algebra. Theorem~\ref{th:jets} gives the conclusion
up to compatible marked isomorphism.
\end{proof}

\section{From two contacts with a hypersurface to its curve counts}
\label{sec:inside}

\subsection{Positive-degree theory on the hypersurface}
Write $E=Z$ for a smooth anticanonical hypersurface in a Fano
$n$-fold $M$, $n\ge2$. We use rational cohomology. Each list
of counts is finite in bounded degree by Section~\ref{sec:inc},
with omitted labels in range understood to have count zero.
Recall the inverse coordinate $F$ and the regularized moment
$m_\beta$ with its numerical label. For $m=m(\beta)\ge2$,
\begin{equation}\label{eq:two-to-moment}
 [q^\beta]F=(m-1)h_{m-1,1,\beta},\qquad
                 m_\beta=[q^\beta]F^m .
\end{equation}
The constant coefficient of $F$ is one and it has no degree-one
term. These identities of Theorem~\ref{th:openmap} apply through
any truncation in anticanonical degree.

\begin{proof}[Proof of Theorem~\ref{th:inside}(i)--(iii)]
Part (i) is Theorem~\ref{th:finite-contacts}. For (ii), under
admissibility Corollary~\ref{cor:finite-closed} gives the result
and the classical algebra of $M$ with its pairing. The intersection
scale comes from the rank of a thimble, so this determination uses
sectorial limits. Under the alternative hypothesis divide the
moments of \eqref{eq:two-to-moment} by $m!$ and apply
Theorem~\ref{th:finite} with the full divisor list, the simple
spectrum and the given volume. For (iii) assume from now on
$d=n-1\ge3$.

\emph{The ambient quotient.}
By weak Lefschetz as in Theorem~\ref{th:jets}, the given
divisors separate numerical classes on $E$ and $i^*$ is an
isomorphism below degree $d$. Above $d$ it is surjective by
hard Lefschetz on $E$ for $i^*c$. Put $A_E=i^*H^*(M)$.
In degree $d$ the form $(x,y)\mapsto\int_M cxy$ is nondegenerate
on $H^d(M)$ by hard Lefschetz. Hence the pairing on $A_E$ is
nondegenerate in all degrees. Since $i_*i^*x=cx$, we have
\begin{equation}\label{eq:ambient-quotient}
 \begin{gathered}
 A_E\simeq H^*(M)/\operatorname{Ann}(c),\qquad
 (\bar x,\bar y)_E=\int_M cxy,\\
 H^*(E)=A_E\oplus V,\qquad
 V=\ker\big(i_*:H^d(E)\longrightarrow H^{d+2}(M)\big).
 \end{gathered}
\end{equation}
Indeed a class annihilated by $c$ restricts orthogonally to all
of $A_E$, and the projection formula identifies $V$ with its
orthogonal complement. In particular $V$ times a positive-degree
ambient class is zero, by the projection formula and injectivity
of $i_*$ above the middle. We use this particular complement,
since even a class in $A_E$ can be primitive for $i^*c$.

\emph{Primary invariants.}
The entire input change and output calculation in the proof of
Theorem~\ref{th:jets} take place in \eqref{eq:ambient-quotient}.
In particular $\mathcal J_E$ with ambient inputs takes values in
$A_E$ by quantum Lefschetz with the output retained \cite{Co}.
Pairing the output with $V$ gives zero, even if this is the only
mark. The excess bound in that proof excludes two insertions
from $V$ after removing primary units. All ambient pairings are
known. With no marks the invariant vanishes by dimension for
$d>3$. For $d=3$ take $v=c$ in \eqref{eq:ratio} to obtain
\begin{equation}\label{eq:inside-three}
 \sum_{\beta>0}m(\beta)N^E_\beta Q^\beta
       =\int_M c^2\left(\frac CA-\frac{B^2}{2A^2}\right).
\end{equation}
Here both the integrand and the invertible change $y\mapsto Q$
are determined by the ambient theory and $c$.

\emph{Descendants.}
Induct on the total cotangent power, simultaneously proving
vanishing in the presence of an insertion in $V$ and computing
the ambient invariants. First remove any primary unit by the
string equation. The sum of the excesses $|\xi|+2j-2$ of the
remaining marks $\tau_j(\xi)$ is $2d-6$, so again at most one
external insertion belongs to $V$. For fewer than three marks
use the divisor step of Lemma~\ref{lem:low}. The corrections
have smaller cotangent power and multiplying a class of $V$
by an ambient divisor gives zero.

Apply genus-zero topological recursion to a positive cotangent
power and split the inverse pairing at the node according to
\eqref{eq:ambient-quotient}. Each factor has smaller cotangent
power. A contraction through $V$ vanishes, since at least one
factor has positive curve degree and an insertion in $V$.
With an ambient contraction, an external insertion in $V$ gives
zero on a positive-degree factor by induction and on a degree-zero
factor by orthogonality to the ambient cup product. Thus only
ambient contractions with ambient inputs remain. Their degree-zero
factors use just the pairing and products of $A_E$ and the usual
cotangent integrals on moduli spaces of curves. This proves (iii).
For $d=3$ the excess after removing primary units is zero. Only
divisors and $\tau_1(\one)$ can occur, so the divisor and dilaton
equations alone reduce the calculation to \eqref{eq:inside-three}.
\end{proof}

\subsection{Two contact types and the divisor operators of a surface}
\begin{proof}[Proof of Theorem~\ref{th:vertical}]
Consider first classes constant on the second factor. Write
$S=S_1$, $a=c_1(TS)$, $s=\int_S a^2$ and abbreviate the input
$h_{i,j,(\delta,0)}$ by $h_{i,j,\delta}$. Identify curve classes
and divisor classes on $S$ by duality. Set
\[
 H_2=\sum_{a\cdot\delta=2}h_{1,1,\delta}q^\delta,\qquad
 H_3=\sum_{a\cdot\beta=3}h_{2,1,\beta}q^\beta .
\]
Restriction to this axis in the completed curve ring is
multiplicative. Indeed a sum of effective classes projects to
zero on $S_2$ only if each summand does, by positivity of the
anticanonical degree there. Apply this restriction to
\eqref{eq:two-to-moment} for the pair $(S_1\times S_2,E)$.
The exponential period of the product restricts to that of
$S$ by \eqref{eq:section-product}. Thus the exponential period
$P(t)$ of $S$ with curve factors
$t^{a\cdot\delta}q^\delta$ satisfies
\[
     P(t)=1+t^2H_2+t^3H_3+O(t^4).
\]
In fact the regularized coefficients are $2H_2$ and $6H_3$,
since $F$ has no term of degree one. Division by $2!$ and $3!$
gives the formula. This step uses the period of the ambient
product before the modification for its hypersurface.

\emph{Degree one.}
The lattice determines the finite set
\[
       \mathcal E=\{e\in\operatorname{Pic}(S):a\cdot e=1,\
                                                   e^2=-1\},
\]
since $a^\perp$ is negative definite. Each such class is effective
by Riemann--Roch, since $\chi(\cO_S(e))=1$ and $K_S-e$ has
negative anticanonical degree. Ampleness makes its representative
integral, adjunction gives a smooth rational curve, and negative
self-intersection gives uniqueness. Conversely every effective
class of degree one is represented by an integral curve, with
$e^2\le 1/s<1$ by the index theorem and $e^2=2p_a(e)-1$ by
adjunction. Thus it belongs to $\mathcal E$. A stable unmarked
map of this class is the inclusion up to reparametrization.
There are no contracted tails, and the normal bundle $\cO(-1)$
has zero cohomology. Its invariant is one.

\emph{Degrees two and three.}
Let $R_t$ be the point row of Lemma~\ref{le:row} at $z=1$
with the above curve factors, and put $\Theta=t\partial_t$.
Thus
\[
 R_t(\one)=P(t),\qquad R_t(v)=D_v P(t),\qquad
 \Theta^2 P(t)=R_t(a\star a)
\]
for a divisor $v$, where $D_v q^\delta=(v\cdot\delta)q^\delta$.
The last identity follows by applying $\Theta$ to $R_t(a)$.
By dimension the degree-two term of $R_t(v)$ uses just
$\langle\pt,v\rangle^S_{0,2,\delta}$. Taking $v=a$ and using
the divisor equation gives
\[
 \langle\pt\rangle^S_{0,1,\delta}=h_{1,1,\delta},\qquad
 [t^2]R_t(v)=\sum_{a\cdot\delta=2}
              (v\cdot\delta)h_{1,1,\delta}q^\delta .
\]
Similarly $[t^3]R_t(\pt)$ is the sum of the primary
$\langle\pt,\pt\rangle^S_{0,2,\beta}q^\beta$ in degree three.
The divisor equation and the degree-one calculation give
\[
       a\star a=s\pt+t\sum_{e\in\mathcal E}q^e e
                         +4t^2H_2\one .
\]
There are no other terms by dimension and the unit axiom.
Compare the coefficients of $t^3q^\beta$ in $\Theta^2P=R_t(a\star a)$.
The term $4t^2H_2 P$ has zero coefficient there. This proves
the classwise formula
\begin{equation}\label{eq:surface-contacts}
 s\,\langle\pt,\pt\rangle^S_{0,2,\beta}
 =9h_{2,1,\beta}
 -\sum_{\substack{e\in\mathcal E,\ e+\delta=\beta\\a\cdot\delta=2}}
                      (e\cdot\delta)h_{1,1,\delta}.
\end{equation}

\emph{Reconstruction.}
A del Pezzo surface has cohomology spanned by the unit, divisors
and the point. In the three-point tensor with one divisor,
a unit gives only classical terms. With no unit, the two other
entries are divisors or points, so positive degrees one, two
and three exhaust the possibilities. The divisor equation
expresses all these coefficients through the three computations
above. This gives the full divisor operators on $S$. Repeat for
$S_2$ with the other axis.

Use \eqref{eq:section-recursion} for $h=a$ and $C_H=M_a$ on
each factor. Only sums of the finitely many positive labels of
$M_a$ occur and their lengths are bounded in each requested
degree. Form the unit column of the product by
\eqref{eq:section-product}, apply \eqref{eq:Imain} with
$c=c_1(T(S_1\times S_2))$, invert the divisor change of variables
and use \eqref{eq:inside-three}. The integrations use only the
given intersection lattices. All operations respect the filtration
by total anticanonical degree. The final step of the preceding
proof for $d=3$ recovers every positive-degree descendant.
\end{proof}

\begin{example}[The exceptional correction]
Take $S$ to be the blowup of the plane at $p$, with $e$ the
exceptional curve and $L$ the pullback of a line. A general
fibre of $E$ over $S_2$ is a smooth anticanonical curve by
generic smoothness. It meets $e$ once and blows down to a smooth
plane cubic through $p$. At a general point of that cubic the
line through $p$ and the tangent line give, respectively,
$h_{1,1,L-e}=1$ and $h_{2,1,L}=1$. Indeed the tangent avoids $p$
and has one simple residual contact, while the line through $p$
has two simple contacts after blowing up. As $e\cdot(L-e)=1$,
\eqref{eq:surface-contacts} gives
$8\langle\pt,\pt\rangle^S_{0,2,L}=9-1=8$.
\end{example}

\subsection{The bicubic}\label{ss:bicubic}
Let $E\subset M=\PP^2\times\PP^2$ be smooth of bidegree $(3,3)$.
The fibres of the two projections of $E$ through a general point
are smooth plane cubics by generic smoothness. The point is a
nonflex on each. In either plane the unique tangent there has
one further simple intersection. Thus
\[
 h_{2,1,(1,0)}=h_{2,1,(0,1)}=1 .
\]
There are no classes of anticanonical degree two. We compute the
first mixed invariant of $E$ from these two counts.

In each plane the anticanonical square is nine and there are no
exceptional curves. Hence \eqref{eq:surface-contacts} gives
$\langle\pt,\pt\rangle^{\PP^2}_{0,2,\mathrm{line}}=1$.
For the hyperplane class $H$ and line variable $y_1$, dimension
and the divisor equation now give
$H\star H=H^2$ and $H\star H^2=y_1\one$.
Writing $J_a=P_a\one$ for the coefficient of $y_1^a$ in the
unit column, apply \eqref{eq:section-recursion} successively to
$\one,H,H^2$. This gives $(H+az)^3J_a=J_{a-1}$ for $a>0$,
with $J_0=\one$. Write $K$ for the other hyperplane class and
$c=3(H+K)$. By \eqref{eq:section-product} and \eqref{eq:Imain},
\[
 I_{ab}:=[y_1^a y_2^b]I=
 \frac{\prod_{j=1}^{3(a+b)}(c+jz)}
 {\prod_{j=1}^a(H+jz)^3\prod_{j=1}^b(K+jz)^3}.
\]
The integrand in \eqref{eq:inside-three} is $c^2[z^{-2}]\log I$.
Modulo $(y_1^2,y_2^2)$ the mixed coefficient of $\log I$ is
$I_{11}-I_{10}I_{01}$. Expanding the products gives
\[
\begin{aligned}
 [z^{-1}]I_{10}&=15H+33K,\\
 [z^{-2}]I_{10}&=-9H^2+9HK+54K^2,\\
 [z^{-2}](I_{11}-I_{10}I_{01})&=2295(H^2+K^2)+2538HK .
\end{aligned}
\]
Interchange $H,K$ for $I_{01}$. Since $\int_M H^2K^2=1$,
the right side of \eqref{eq:inside-three} is
$567(y_1+y_2)+86994y_1y_2$ modulo the same ideal.
In this quotient the divisor change $B/A$ gives
$Q_1=y_1+33y_1y_2$ and $Q_2=y_2+33y_1y_2$.
Comparison with the left side yields
\[
 N^E_{1,0}=N^E_{0,1}=\frac{567}{3}=189,\qquad
 N^E_{1,1}=\frac{86994-2\cdot33\cdot567}{6}=8262 .
\]
The counts in these primitive bidegrees agree with the table
of Hosono--Klemm--Theisen--Yau \cite[\S7]{HKTY}.

\section{Realization of the periods}\label{sec:fourier}
For the nef splitting of Section~\ref{sec:inc}, choose a maximal
boundary $D$ on $M$, with the conventions for $Y_\chi,\theta_a,
\lambda_a$ and $\eta$ of Theorem~\ref{th:period}.

Set
\[
 \tau=\log\chi+\sum_a(\log\lambda_a)[D_a],\qquad
 u=\tau-\sum_j l_j\log s_j,\qquad
 \Iper_\alpha=\int_Z i^*\left(
 \frac{\alpha}{\prod_j\Gamma(1+l_j)}e^{-u}I(y,-1)\right).
\]
The parameters $s_j$ are large. The functions are germs on
logarithmic sheets. A period means integration over a locally
transported compact cycle, with complex coefficients unless
integrality is specified.

\begin{theorem}[Complete intersection periods]\label{th:periods}
Suppose some divisor has simple spectrum on the even small
quantum cohomology of $M$ at some choice of numerical parameters.
For each $\alpha\in H^{\rm ev}(M;\C)$ the germ $\Iper_\alpha$
has the following realizations at general parameters.
\begin{enumerate}[(i)]
\item If the indices of $D$ admit a partition $B_1,\dots,B_k$
with $l_j=\sum_{a\in B_j}[D_a]$, put
$W_j=\sum_{a\in B_j}\lambda_a\theta_a$. Then $\Iper_\alpha$
is a period of
\[
            \left(\prod_j s_j\right)
            \frac{\eta}{dW_1\wedge\cdots\wedge dW_k}
 \quad\text{on}\quad
      \{W_j=s_j\}_{j=1}^k\subset (Y_\chi)_{\rm reg}.
\]
\item For arbitrary $\mathcal L_j$ introduce $r_1,\ldots,r_{k-1}
\in\C^\times$ and use the fibre $Y_{\chi\prod_{j<k}r_j^{l_j}}$,
where $r_j^{l_j}(\beta)=r_j^{m_j(\beta)}$. Put
$G=W-\sum_{j<k}s_jr_j$. On the smooth open of this family with
$G=s_k$ one has, for a flat cycle $\Delta$,
\[
 \Iper_\alpha=
  \left(\prod_j s_j\right)\partial_{s_k}^{\,k-1}
    \int_\Delta\frac{dr_1\wedge\cdots\wedge dr_{k-1}\wedge\eta}{dG}.
\]
Here the dimension of the hypersurface is $n+k-2$.
\end{enumerate}
In both cases $A$ itself is among these functions. Independently
of the spectral condition, in case (i) it equals the loop trace of
$\prod_j(1-W_j/s_j)^{-1}$.
\end{theorem}

The quotient of forms uses the indicated differentials first.
In (ii) the derivative is the Gauss--Manin derivative. The
hypersurface gives a period construction with a dimension shift
of $2k-2$. We do not identify its full cohomology with a quantum
system. The proof uses the point period to transfer \emph{relations}
on an affine open of the loop mirror. The Fourier transform in
the level parameters then produces solutions on actual fibres.
This argument allows singularities of $Y_\chi$ away from the cycles.

Iritani \cite{Ir,IriLap} compares integral
periods for toric complete intersections and develops the Laplace
transform from Fano Gamma identities to sections, including the
positive real cycle for nef partitions. Lee
\cite[Theorems~A and~B]{Lee} proves the
hyperplane conjecture and relates the extended hypersurface
series to compact periods for Batyrev mirrors. Bleau and Sheridan
\cite{BS} distinguish two candidate mirror maps for nef partitions.
We use the full degree-two coefficient throughout.

For a different passage from wall functions to
closed invariants on local $\PP^2$ see van Garrel--Siebert
\cite[Theorem~B, Assumption~3.1]{vGS}. Liu \cite{LiuCon} studies the radius of a regularized period
in relation to the Fano spectrum. We use spectral separation to
pass from one solution to all initial classes, independently of
any radius criterion.

\subsection{The point trace and convergence}
Return to the nef splitting $c=\sum_j l_j$ on $M$ and the loop
mirror $Y_\chi$ with numerical lattice $\Lambda$. We identify
logarithms of characters with $H^2(M;\C)$ by pairing.
In the algebraic family of \cite[Theorem~E]{ILM}, the point
period and the integral trace give, with
$\tau=\log\chi+\sum_a(\log\lambda_a)[D_a]$,
\begin{equation}\label{eq:moment}
 \eps_\chi(W^m)=\sum_{m(\beta)=m}m!\,a_\beta e^{\tau\cdot\beta},
 \quad a_0=1,\quad a_\beta=
 \begin{cases}
 \langle\tau_{m-2}(\pt)\rangle_{0,1,\beta}&m\ge2,\\
 0&m=1
 \end{cases}
 \quad(\beta>0).
\end{equation}
In a partition, replace $\lambda_a$ by $t_j\lambda_a$ for
$a\in B_j$. Compare coefficients of $\prod t_j^{m_j}$ by the
multinomial theorem. Summing the resulting identities gives
\begin{equation}\label{eq:ct}
 \eps_\chi\left(\prod_j(1-W_j/s_j)^{-1}\right)
       =\sum_\beta y^\beta a_\beta\prod_j m_j(\beta)!=A .
\end{equation}
It is an integral on the torus of Theorem~\ref{th:period}, divided
by $L^n$, for $|s_j|$ large.

There is also a scalar formula with no partition. Let
$\sigma_j\ge0$, $\sum\sigma_j=1$ and use Lebesgue measure in the
first $k-1$ variables. With $\Theta=t\partial_t$,
\[
 \prod_{b=1}^{k-1}(\Theta+b)
 \int_{\sum\sigma_j=1}
 \eps_{\chi\prod_j(\sigma_j/s_j)^{l_j}}\big((1-tW)^{-1}\big)\,d\sigma
  =\sum_\beta y^\beta t^{m(\beta)}a_\beta\prod_j m_j(\beta)! .
\]
In fact the polynomial trace coefficients extend to the faces
by nefness, and the simplex integral of $\prod\sigma_j^{m_j}$
is $\prod m_j!/(m+k-1)!$. This formula at $t=1$ distinguishes
the operation of inserting several factorials from one total
factorial.

Here is the convergence estimate for the modified series.
By \eqref{e:row-est} at $z=-1$, each numerical coefficient of $P_-$
of anticanonical degree $m$ has norm at most $C^{m+1}/m!$.
The number of such labels is polynomially bounded in $m$
by the divisor bounds of Section~\ref{sec:inc}. Each product of
modifying factors at $z=-1$ is bounded by $\prod m_j!$ times
a polynomial in $1+\log(m+1)$, by expanding in the nilpotent
classes $l_j$. Since $\prod m_j!\le m!$, all the modified series
converge normally for large $|s_j|$ on bounded logarithmic
sectors. The same argument gives normal convergence for the
simplex calculation and permits differentiation locally.

\subsection{Lifting relations from a single period}\label{ss:lift}
We use the spectral condition of Theorem~\ref{th:periods}.
Allow an independent character $\xi$ of $\Lambda$ and put
$w=\log\xi+\sum_a(\log\lambda_a)[D_a]$ on a fixed sheet.
Specialize \eqref{e:moving-row}--\eqref{e:moving-unit} to
$z=-1$ and this logarithm. For $\alpha\in H^{\rm ev}(M)$,
\[
 \mathcal S_\alpha(v)=\int_M\alpha e^{-w}P_-(e^w,-1)v,\qquad
 \partial_v\mathcal S_\alpha(b)
   =\mathcal S_\alpha((\partial_v-M_v)b)
\]
in a divisor direction $v$, with $M_v$ small quantum multiplication.
Thus a differential operator applied to the scalar
$\mathcal S_\alpha(\one)$ gives evaluation on a rational vector
independent of $\alpha$ whenever its coefficients are rational
in the parameters. For $\alpha=\pt$ the scalar is
$\eps_\xi(e^{-W})$ by \eqref{eq:moment}.

\begin{lemma}\label{lem:lift}
Every homogeneous linear differential equation with rational
coefficients in the parameters satisfied by $\mathcal S_{\pt}(\one)$ is satisfied by all
$\mathcal S_\alpha(\one)$. This remains true after monomial
substitution with extra independent parameters, provided one
retains a free character variable.
\end{lemma}
\begin{proof}
On the full numerical torus the kernel of
$b\mapsto\mathcal S_{\pt}(b)$ over its rational function field
is stable under all the quantum operators. It is proper by the
unit term. Choose an integral divisor basis $p_a$ and write
the character as $\beta\mapsto\prod_a x_a^{p_a\cdot\beta}$.
This gives a finite surjective isogeny from the weight torus,
since the numerical pairing has full rank. The pullback has
the directions of Proposition~\ref{prop:osc-jet-simple}, with $c$ an integral
linear combination of them. A nonzero proper stable subspace
would remain so after this extension of function fields, contrary
to that proposition at $z=-1$. Thus the kernel is zero.
For a monomial change as in the statement take
$e^w$ itself and the remaining independent variables as coordinates
(the free character occurs multiplicatively with exponent one).
Clearing denominators and comparing coefficients of the extra
variables preserves injectivity. Apply this to the rational
vector obtained by differentiating the unit. Identities on
analytic open sets suffice by continuation, or by the convergent
radial expansion above.
\end{proof}

To allow singular mirrors, we need a smooth affine chart of
the family over the character torus carrying chamber tori near
one character. In the affine Rees family of Section~\ref{sec:trace},
the open torus of a maximal cell lies in the relative smooth
locus over the Rees parameter and character. Take a principal
open in that locus meeting the cell torus. On the torus the
defining function is a nonzero Laurent polynomial. Choose radii
on which one monomial dominates, by a general one-parameter
scaling. The compact torus at these radii remains in the open
under small deformations. Fix a small nonzero Rees parameter and
use the trivialization there. This gives the asserted affine
open, smooth over the base, with the relative form of
Sections~\ref{sec:trace} and~\ref{sec:inverse}. The same open need only carry the trace
on a Euclidean open in parameter space. For each level family
used below, shrink the parameter and level base so that the
inclusion of the chart level into the smooth level is locally
topologically trivial as a pair. Indeed compactify the family
over the base, take a Whitney stratification compatible with
both opens and restrict to a dense open of stratified regular
values. The first isotopy lemma applies to the proper map.
Thus inclusion sends compact cycles to compact cycles and
commutes with their local transport.

\subsection{The graph module and compact cycles}
Use the graph calculation of Proposition~\ref{pr:fourier}
with the parameters retained. For $V$ smooth affine of relative
dimension $N$ over an affine parameter torus $P_0$, let
$F=(F_1,\ldots,F_k)$ be regular functions with target coordinates
$s$. Write $p$ for the parameters. The degree-zero direct image is
\begin{equation}\label{eq:graph}
 \mathcal N=
 \frac{\Omega^N(V/P_0)[\partial_s]}
 {(d-\sum_j dF_j\wedge\partial_{s_j})
                         \Omega^{N-1}(V/P_0)[\partial_s]} .
\end{equation}
Here forms denote global sections, $d$ is relative and
$s_j$ acts by $F_j-\partial/\partial(\partial_{s_j})$.
A parameter derivative acts by the Lie derivative along a lift
minus $\sum_j(\partial_p F_j)\partial_{s_j}$ with that lift
used on the functions. Lifts exist by smoothness and affineness.
Cartan's formula gives independence modulo the relations.
In the Fourier convention appropriate to $z=-1$ the substitution
\[
                  \partial_{s_j}\mapsto a_j,\qquad
                  s_j\mapsto-\partial_{a_j}
\]
gives the top exponential de Rham quotient for
$\exp(-\sum a_j F_j)$, with its parameter derivatives.

To pass from annihilators to periods, first identify the generic
connection.
Over a dense smooth open of $(p,s)$, \eqref{eq:graph} is the
Gauss--Manin connection of $H^{N-k}(F^{-1}(s))$, and a form
$\theta$ maps to $\theta/(dF_1\wedge\cdots\wedge dF_k)$.
One can first restrict the graph to the locus of smooth fibres.
In relative coordinates starting with the $F_j$, elimination
of the graph variables gives the relative de Rham complex of
the fibre, with the displayed quotient of volume forms. Generic
base change follows by taking a smooth compactification with
normal crossings complement over a smaller open and using the
relative logarithmic de Rham complex. Equivalently these are the
smooth direct image and generic comparison theorems for algebraic
$\mathcal D$-modules \cite{HTT,Del}. If the image is not dense
the generic module is zero.

Let $v$ be any element of this module. A holomorphic germ killed
by every polynomial differential operator annihilating $v$
defines a horizontal functional on the cyclic submodule generated
by $v$. Indeed send $Pv$ to $P$ applied to the germ. On shrinking
the base, rational relations are obtained by clearing denominators
and killing any localization torsion. The cyclic submodule there
is a subconnection. A functional on its local system extends to
the full local system on a simply connected neighborhood by
extending at one point and transporting. De Rham comparison and
duality with ordinary singular homology realize it by a compact
complex cycle. This argument gives a local existence statement,
without a specified integral extension.

\subsection{Inverse transform and a partition}
For a complex exponent $v$ use the rule
\begin{equation}\label{eq:inverse}
          \mathfrak L^{-1}(a^v)=\frac{s^{-v-1}}{\Gamma(-v)} .
\end{equation}
Logarithms are derivatives in $v$. Nilpotent increments of $v$
are interpreted by Taylor expansion. The recurrence of the
Gamma function shows that multiplication by $a$ becomes
$\partial_s$ and $-\partial_a$ becomes $s$. These assertions
hold even at nonnegative integral exponents because $1/\Gamma$
is entire. In particular a vanishing constant term at such
an exponent must be differentiated before discarding logarithms.

In case (i) of Theorem~\ref{th:periods} use the smooth chart
above with $F_j=W_j$. Every graph relation on $[\eta]$ becomes
an exponential relation. Integrate on the compact torus divided
by $L^n$. Exact forms integrate to zero and derivatives are
computed by the indicated lifts because the cycles are compact.
The resulting relation is satisfied by
$\mathcal S_{\pt}(\one)$ at $w=\tau+\sum l_j\log a_j$.
By Lemma~\ref{lem:lift} it holds for
\begin{equation}\label{eq:allrows}
 \int_M \alpha e^{-\tau}\sum_\beta e^{\tau\cdot\beta}
              J^M_\beta(-1)\prod_j a_j^{m_j(\beta)-l_j}.
\end{equation}
Apply \eqref{eq:inverse} in all variables. This is legitimate
coefficientwise in the power-log expansion, since each total
degree has finite support and a fixed differential operator has
bounded shifts. The resulting germ converges by the preceding
estimates, using
\begin{equation}\label{eq:gamratio}
 \frac{1}{\Gamma(l-m)}=\frac{l}{\Gamma(1+l)}
                              \prod_{b=1}^{m}(l-b).
\end{equation}
It solves every relation of $[\eta]$. After multiplication by
$\prod s_j$ its value is $\Iper_\alpha$, since
$\prod l_j=i_*\one$. This proves (i). Taking $\alpha$ to be
a multiple of $c^d$ with $\int_Z i^*\alpha=1$ gives $A$.
In particular the generic module cannot be zero.

\subsection{An arbitrary nef splitting}\label{ss:cayley}
The issue in (ii) is that the coefficient fibre varies with $r$.
Expanding a general form on that fibre in Laurent monomials in
$r$ need not give a finite sum. We first eliminate the level
variables in the graph quotient. Only the known quantum
solutions will be expanded.

Take the base change of the smooth affine chart by
$(\chi,r)\mapsto\chi\prod_{j<k}r_j^{l_j}$. Regard the $r_j$
initially as parameters. With $a$ invertible denote by $E$
the top relative exponential de Rham quotient of the chart for
$e^{-aW}$. Write $\nabla_a,\nabla_{r_j}$ for its commuting
derivatives, including the exponential terms. Now regard $r$
as fibre coordinates, $s'=(s_1,\ldots,s_{k-1})$ as parameters
and apply the graph calculation to $G=W-\sum s_j r_j$ with
target $s_k$. Fourier transform in $s_k$ and invert
$a=\partial_{s_k}$. In top degree the result is
\begin{equation}\label{eq:elim}
     E[s']\Big/\sum_{j<k}(\nabla_{r_j}+as_j)E[s'] .
\end{equation}
Indeed a top form is written with the $dr_j$ first. Quotienting
by differentials in the old fibres gives $E[s']$, and contracting
a top form with lifts of $\partial_{r_j}$ gives the remaining
relations. The lifts and vertical vector fields generate the
tangent module. At this stage use the entire affine space in $s'$.
The quotient is a $\C[s']$-module, although multiplication by
the fibre coordinates $r_j$ need not descend.

The reduction
\[
         e(s')^\nu\longmapsto(-a)^{-|\nu|}\nabla_r^\nu e
\]
induces an isomorphism of vector spaces to $E$. It kills the
relations by commutativity and is inverse to inclusion of
constants by successive reduction of degree. On this space
the operators are
\begin{equation}\label{eq:operators}
 s_j=-a^{-1}\nabla_{r_j},\qquad
 \partial_{s_j}=a r_j,\qquad
 \partial_a^{\,\rm new}=\nabla_a-a^{-1}
                         \sum_{j<k}\nabla_{r_j}(r_j\,\cdot).
\end{equation}
For example $\partial_a$ before reduction contributes
$\sum s_j r_j$ in addition to $\nabla_a$. Including the
derivative of $r_j$ in the last formula accounts for the
Jacobian of the change of variables.

Put $\theta=dr_1\wedge\cdots\wedge dr_{k-1}\wedge\eta$. Consider
a polynomial graph relation on the element
$\partial_{s_k}^{\,k-1}[\theta]$. After transformation it is a
relation on $a^{k-1}[\eta]$ under \eqref{eq:operators}.
Every term belongs to the differential submodule generated by
$[\eta]$ over the Laurent parameter ring. Consequently we may
test this relation by the compact trace, then replace the point
row by any row by Lemma~\ref{lem:lift}. The scalar assigned to
$[\eta]$ is \eqref{eq:allrows} with
$a_j=ar_j$ for $j<k$ and $a_k=a$.

For precision, on a scalar expression $H(a,r)$ make the change
\[
      H\longmapsto a^{-(k-1)}
                H(a,a_1/a,\ldots,a_{k-1}/a).
\]
This intertwines \eqref{eq:operators}, on replacing the covariant
derivatives by ordinary ones, with
$-\partial_{a_j},a_j,\partial_a$ respectively. The last equality
is just the product rule on the prefactor. Thus the element
$a^{k-1}[\eta]$ gives exactly \eqref{eq:allrows}. Any original
polynomial relation gives its full Fourier relation on this
series. Inverting $a$ in the verification causes no loss here. After intertwining we have the original polynomial Weyl operator
in the Fourier variables acting on a power-log germ, and the germ
vanishes if it vanishes off $a=0$. No inverse differential
operator occurs in the return to $s$. Apply \eqref{eq:inverse}
as in (i) and use the horizontal extension argument for
$\partial_{s_k}^{\,k-1}[\theta]$. This proves (ii) and finishes
Theorem~\ref{th:periods}.

\subsection{A nef splitting without a boundary partition}
Take $M=\PP^2\times\PP^4$ with hyperplane classes $h,p$.
Use a line and a transverse conic in the plane and the five
coordinate hyperplanes in the other factor. The product boundary
satisfies the hypotheses of Theorem~\ref{th:periods}. Indeed
the two hyperplane multiplications have joint spectrum the
pairs of cube and fifth roots of the respective nonzero
parameters, by the projective space relation and the product
formula. A general linear combination separates the pairs.
Use three equations of classes
\[
                  h+p,\quad h+p,\quad h+3p .
\]
General sections give a smooth connected Calabi--Yau threefold
by Bertini and ampleness. A partition would need three disjoint
blocks of plane degree one. Only one plane component has that
degree. Thus part (ii) gives second derivatives of periods on a
sevenfold. Changing the plane boundary to three lines gives
instead periods on a common three-dimensional level by part (i).
The two constructions give the same $\Iper_\alpha$ as functions
of $u$, with the chosen logarithms.

For clarity the coefficient of bidegree $(a,b)$ in $I(y,1)$ is
\[
 \frac{\prod_{\ell=1}^{a+b}(h+p+\ell)^2
       \prod_{\ell=1}^{a+3b}(h+3p+\ell)}
      {\prod_{\ell=1}^a(h+\ell)^3\prod_{\ell=1}^b(p+\ell)^5}.
\]
This follows from the projective space recurrence proved in
Section~\ref{sec:counts} and the product formula. Its quadratic
terms for $(1,0),(0,1)$ are $7p^2-5hp$ and
$34h^2+21hp-9p^2$, respectively. In these first degrees
$C/A-B^2/(2A^2)$ has the same coefficients and the change of
variables has no effect. Multiplication by $h$ and $p$ respectively
and integration with the class $(h+p)^2(h+3p)$ gives
$N_{1,0}=34$ and $N_{0,1}=204$ by \eqref{eq:ratio}.

\section{Boundaries, intersection and the Yukawa tensor}\label{sec:pair}
For $k=1$ take an admissible boundary.
Here $s$ denotes the level, the reciprocal of the parameter in
Section~\ref{sec:boundary}. Write $\ch_L=L^{\deg/2}\ch$ for the
Chern character scaled by $L^j$ in degree $2j$.
Write $H_s=W^{-1}(s)$ and $\omega=s\eta/dW$. Cut a relative
cycle $A'$ of $\mathcal R_\lambda$ at $s$ and take its boundary on $H_s$.
Let $\alpha_{A'}$ be its initial class at large radius and
$L=2\pi\mathrm i$. Use the middle intersection pairing $I_H$
on $H_s$ with the two tangent spaces in the order of the arguments.

\begin{theorem}[Boundary cycles]\label{th:boundary}
At $\chi=1$ the period of $\omega$ over $\partial A'$ is
$\Iper_{\alpha_{A'}}$. On the span of these boundary cycles
modulo the radical of intersection the map
\[
       \partial A'\longmapsto b_{A'}=i^*
                    \big(\alpha_{A'}/\Gamma(1+c)\big)
\]
identifies the complex space with $i^*H^{\rm ev}(M;\C)$ and
identifies the form $B_H=(-1)^{d(d-1)/2}I_H$ with
$L^{-d}\int_Z b_{A'}^\vee b_{B'}$, where
$v^\vee=(-1)^jv$ on $H^{2j}$. If the Fano Gamma framing is full,
the free quotient lattice is the Gamma image of the restrictions
of topological $K$-classes of $M$.

Take a basis of the quotient, let $p$ be the column of its
periods divided by $A(y)$ and use the same basis for $B_H$.
In flat divisor coordinates, for $d$ constant directions $v_i$
on $Z$ induced from $M$, one has
\begin{equation}\label{eq:Yukmain}
 \int_Z v_1\star_Q\cdots\star_Q v_d
      =(-1)^d L^{-d}\,p^{\mathsf t} B_H^{-1}
                        \partial_{v_1}\cdots\partial_{v_d}p .
\end{equation}
The formula uses the full character germ if the boundary weights
alone do not supply the directions. In other coordinates it pulls
back as a tensor.
\end{theorem}

For $d=3$ the left side is the classical triple intersection plus
$\sum_{\beta>0}N_\beta Q^\beta\prod_j(v_j\cdot\beta)$, with
$N_\beta$ the unmarked genus-zero invariant. Theorem~\ref{th:periods}
also gives this tensor in higher codimension from ratios and
second derivatives of periods, by \eqref{eq:ratio} below. There
we make no identification of the integral pairing on the common
level. The distinction is relevant even in codimension one.

\subsection{Taking the boundary}
Assume the hypotheses of Theorem~\ref{th:boundary}. We use
$H_s$ at $s$ large positive and then continue. By
Theorems~\ref{th:gamma} and~\ref{th:fullintro} the group
$\cR=H_n(Y,\{\Re W\ge s\};\Z)$ is identified with $H_n(Y,H_s;\Z)$,
and its complexification is identified with the Fano initial
classes. In particular the cohomology of $M$ here is even.
For a cut $A'(s)$ the Mellin formula of Section~\ref{sec:inverse} gives
\[
 \int_{A'(s)}\eta
   =\int_M\alpha_{A'}e^{-\tau}s^c
      \sum_\beta \frac{e^{\tau\cdot\beta}s^{-m(\beta)}
                           J^M_\beta(-1)}{\Gamma(1+c-m(\beta))}.
\]
The derivative $s\partial_s$ on the left is integration of
$s\eta/dW$ on the boundary, by sweeping the boundary outwards.
On the right it replaces $1/\Gamma(1+c-m)$ by $1/\Gamma(c-m)$.
Equation \eqref{eq:gamratio} proves the period assertion. There
is no canonical-bundle sign $(-1)^m$ in the curve variables.
The top class of $M$ gives zero after restriction, as it must
for the closed trace torus.

For variations of $\chi$ the character theorem in
Section~\ref{sec:chi-move}
applies to the suspension, whose period is $L$ times the
cut integral. Deform the compact cut and its boundary as in
that theorem and differentiate in $s$. This gives the formula
with $\tau$ including $\log\chi$. All the finitely many chains
and homologies needed for a basis and its intersections can be
transported in neighborhoods of their compact supports.
Thus a paired basis continues as a germ. This statement
does not require all homology of a varying affine fibre to be
locally constant at the identity character.

\subsection{The intersection sign}
\begin{lemma}\label{lem:seifert}
For cuts at the same large positive value one has
\[
 (-1)^{(n-1)(n-2)/2}I_H(\partial A',\partial B')
             =S(A',B')-(-1)^nS(B',A').
\]
\end{lemma}
\begin{proof}
Apply the boundary intersection lemma of Section~\ref{sec:suspair}
to $H_s=W^{-1}(s)$, using the exterior lifts of
Section~\ref{sec:inverse}. The clockwise half-turn of the weights
rotates the outgoing ray counterclockwise in the $W$-plane,
giving the upper bend for $h_+$ in that proof. In particular
the sign multiplying $I_H$ is $+1$ for the surface pencils
and $-1$ for their four-dimensional products.
\end{proof}

By Theorem~\ref{th:gamma},
$S(A',B')=L^{-n}\int_M\alpha_{A'}^\vee e^{\pi\mathrm i c}\alpha_{B'}$.
The skew combination in the lemma replaces the exponential by
\[
       e^{\pi\mathrm i c}-e^{-\pi\mathrm i c}
             =\frac{Lc}{\Gamma(1+c)\Gamma(1-c)}.
\]
Restriction gives the stated pairing. Nondegeneracy on the
ambient image follows as in \eqref{eq:ambient-quotient}, using
weak Lefschetz below the middle degree, hard Lefschetz on $Z$
above it and hard Lefschetz for $c$ on $M$ in the middle. This
argument also applies in dimensions one and two.
Since the initial classes span, a relative cycle with zero
boundary has zero image under $b$, and the kernel on the
boundary space is precisely the radical. Its periods vanish by
the formula already proved. Adjunction gives
$\Ga(TZ)=i^*(\Ga(TM)/\Gamma(1+c))$, proving the integral
statement on the quotient. Indeed the kernel on the integral
lattice is saturated and the Chern character is injective
modulo torsion. The Gamma normalization gives
\begin{equation}\label{eq:euler}
 L^{-d}\int_Z(\Ga(TZ)\ch_L(E))^\vee\Ga(TZ)\ch_L(F)
       =\chi_Z(E,F)
\end{equation}
by reflection and Riemann--Roch since $c_1(Z)=0$.

\subsection{Normalization of the tensor}
Put $R(T,z)=e^{i^*T/z}P_-^Z(Q,z)$ and $J=R(T,-1)\one$.
Suppress $i^*$ on ambient directions. By \eqref{e:row-matrix},
\[
 z\partial_v R(T,z)=R(T,z)M_v^Z,\qquad
 R(T,-z)^*R(T,z)=1
\]
on even cohomology, since the cup exponentials cancel in the
second identity. Both identities persist after grouping classes.
By \eqref{eq:mainQL} the vector $J$ and its derivatives are
ambient. Since $c_1(Z)=0$, $J^\vee=R(T,1)\one$ by grading.

In a basis $b_i$ of the ambient space put $P_{ij}=\int_Z b_ib_j$
and let $D$ be the matrix of $\vee$. Then $p=P[J]$ and
$B_H=L^{-d}D^{\mathsf t}P$. Thus
\[
 p^{\mathsf t} B_H^{-1}\partial^a p
       =L^d\int_Z J^\vee\partial^a J
\]
for any ordered list of $a$ derivatives. Write
$\partial^aJ=R(T,-1)b$. Successive differentiation starts with
$b=\one$ and applies $\partial_v-M_v^Z$. Pairing with
$J^\vee$ leaves $\int_Z b$. Each multiplication raises half-degree
by one and a parameter derivative preserves it. For $a<d$ this
integral vanishes. For $a=d$ only the term with $d$
multiplications contributes, with sign $(-1)^d$. This proves
\eqref{eq:Yukmain}. The vanishing for fewer derivatives removes
all lower terms in the chain rule and proves tensoriality.
It also explains the factor $A^{-2}$ if unnormalized periods
are used. This completes the proof of Theorem~\ref{th:boundary}.

\hypersetup{bookmarksdepth=2}
\section{Marked periods and genus one for projective complete intersections}\label{sec:counts}
\subsection{Three divisibility statements}
For $X$ as in Lemma~\ref{lem:low}, take $N_\gamma$ to be the
unmarked invariant on a threefold, the one-point invariant with
an integral degree-four insertion on a fourfold, or the two-point
invariant with integral degree-three insertions on a fourfold.
In these cases set $r=3,2,1$ respectively. The multiple-cover
conventions are those of \cite{AMcover,GV,KPCY,IPGV}. Put
$Y_\gamma=b_\gamma^r N_\gamma$. Then
\begin{equation}\label{eq:mob}
 n_\gamma=\sum_{k\delta=\gamma}\frac{\mu(k)}{k^r}N_\delta,\qquad
 \sum_{k\delta=\gamma}\mu(k)Y_\delta
                 = b_\gamma^r n_\gamma\in b_\gamma^r\Z .
\end{equation}
Indeed the multiple-cover relation has summands $k^{-r}n_\delta$
by \cite[(9.9)]{IPGV}. Grouping integral classes by numerical
class commutes with the sum, since each pair $(k,\tilde\delta)$
contributes to $k[\tilde\delta]$. Apply M\"obius inversion and
$b_{k\delta}=kb_\delta$. Integrality uses
\cite[Theorem~9.2]{IPGV} for semipositive targets, including
odd inputs. See also \cite[Theorem~1.1]{ChouGV} for even
insertions.

For a smooth projective Calabi--Yau threefold $X$, consider
ordinary genus-zero quantum $K$-theory with insertions in
$K^0_{\rm top}(X)$ and descendants given by integral powers of
the cotangent line bundles. Given the classical $K$-ring, its
Euler pairing and the Chern characters of the insertions, the
Jockers--Mayr formula \cite{JM}, proved in
\cite[Theorem~1.2 and Proposition~1.4]{ChouLee}, recovers the
positive-degree virtual Euler characteristics from the
$n_\gamma$. Grouping by numerical class commutes with the
products and cover sums, since the map on curve classes is
additive and preserves divisor evaluations.

\subsection{The quintic series in the marked frame}\label{ss:quintic-frame}
Let $Z$ be a smooth quintic in $M=\PP^4$, with $h$ the
hyperplane class on both spaces. Write $y$ for the variable
of the ambient line class $\beta$. The grading and unit
give $h^{\star j}=h^j$ for $j<5$ and
$h^{\star5}=\kappa y\,\one$ for some scalar $\kappa$.
We first determine the series in terms of $\kappa$ and
then compute it in two ways.

Put $D_h=y\,d/dy$ and $R=e^{(\log y)L_h/z}P_-$ as in
Section~\ref{ss:row}. By \eqref{e:row-matrix},
$zD_hR=RM_h$. Applying this identity to the constant columns
$\one,h,\ldots,h^4$ in succession gives
$(zD_h)^5(R\one)=\kappa y R\one$. Removing the exponential
gives
\[
 J^M_0=\one,\qquad
 J_a^M=\frac{\kappa J_{a-1}^M}{(h+az)^5}\quad(a\ge1).
\]
For $\kappa=1$ this is the unit column of the solution already
computed by incidence with a single hyperplane in
\cite[Proposition~17.3]{LMP}. Here we recover its normalization
from tangencies to the quintic. Indeed, by \eqref{eq:J} and
\eqref{eq:Imain},
\[
 [y]A=5!\kappa
     =5!\,\langle\tau_3(\pt)\rangle^M_{0,1,\beta}=m_\beta .
\]
Since the line class does not split into positive classes,
\eqref{eq:two-to-moment} gives
\[
          5!\kappa=5\cdot4\,h_{4,1,\beta}.
\]

For a general quintic at a general point, the directions of
contact at least four in $\PP^3$ are cut out by the first three
homogeneous terms of the local equation. At a fixed point these
forms vary freely, so the intersection is transverse of degree
$1\cdot2\cdot3$ and the fourth term misses it. Each line has
one residual simple intersection. The six tangencies therefore
give $\kappa=1$ and determine the series in all degrees.

This is the osculating-line count $(s-1)!$ in $\PP^s$
for $s=4$ \cite[Proposition~3.4 and its proof]{CiMo}.
Muratore \cite[\S6, Proposition~6.1 and the preceding discussion]{Mur}
already used such lines for a hypersurface of sufficiently
high degree to recover the degree-one point descendant.
For the quintic itself the numerical relation also follows
from You \cite[Theorem~1.6 and (36)]{You}. Here the factor
four in the relation is the ramification index of the unique
collision branch over each line, by Theorem~\ref{th:smoothfusion}.

Alternatively use the coordinate boundary. At unit weights
the toric potential is $x_1+\cdots+x_4+1/(x_1x_2x_3x_4)$.
Its constant terms in powers vanish outside multiples of
five, with value $(5a)!/(a!)^5$ in order $5a$. With the
product of the weights equal to $y$, the five weighted
monomials agree in the Jacobian ring and have product $y$.
Thus the toric loop presentation \cite[Theorem~H]{LMP} with
the marking of \cite{LFP} also gives $\kappa=1$.

Either calculation followed by \eqref{eq:Imain} gives
\[
 I=\sum_{a\ge0}y^a
   \frac{\prod_{j=1}^{5a}(5h+jz)}{\prod_{j=1}^a(h+jz)^5}.
\]
In particular
\[
 A=1+120y+\cdots,\qquad B=770yh+\cdots,\qquad
 C=575yh^2+\cdots .
\]
For the last two coefficients expand
$120\prod_{j=1}^5(1+5h/(jz))(1+h/z)^{-5}$.
Equation \eqref{eq:ratio} gives $5\cdot575=2875$. In degree
two the same expansion gives $[y^2]A=113400$,
$[y^2]B=810225h$ and $[y^2]C=\frac{4208175}{4}h^2$.
After division and the substitution $Q=y\exp(770y+\cdots)$,
\eqref{eq:ratio} and \eqref{eq:mob} give $n_2=609250$.
These are checks of the normalization against \cite{CdOGP}.

\subsection{From the marked period to genus one}\label{ss:marked-one}

Bershadsky, Cecotti, Ooguri and Vafa \cite[(23)--(24)]{BCOV}
predicted a formula for the genus-one series of the quintic
in terms of periods. Zinger proved the prediction
\cite[Theorem~1]{Zinger} and obtained the formula for
Calabi--Yau hypersurfaces in all dimensions
\cite[Theorem~2]{ZingerStd}. Popa \cite[Theorem~1]{Popa}
extended it to complete intersections in projective space.
A second proof combines
the quasimap calculation of Kim and Lho
\cite[Theorem~1.1]{KimLho} with the wall-crossing formula of
Ciocan-Fontanine and Kim \cite[Corollary~1.9]{CFKim}.
We explain how to pass from the contact calculation to the
inputs of these mirror theorems.

Let $Z\subset\PP^{N-1}$ be a smooth Calabi--Yau complete
intersection of multidegree $\mathbf a=(a_1,\ldots,a_r)$, with
$a_j\ge1$, $\sum_j a_j=N$ and $m=N-1-r\ge3$. Write $h$ for the
hyperplane class and $d$ for the degree against $h$. Work in
the variable $y$ for this degree, before the mirror change of
coordinates. As in Section~\ref{ss:quintic-frame}, the marked
loop comparison gives $h^{\star N}=y$ on the ambient space.
Indeed the $N$ weighted torus monomials coincide in the
Jacobian algebra and have product $y$. The same recurrence
with exponent $N$ gives $J^{\PP^{N-1}}_d(z)=
\prod_{\nu=1}^d(h+\nu z)^{-N}$. The classical modification
\eqref{eq:Imain} for the equations of $Z$ thus gives
$I(y,z)=\mathcal I(h/z,y)$, where
\begin{equation}\label{eq:one-marked}
 \mathcal I(w,y)=\sum_{d\ge0}y^d
   \frac{\prod_{j=1}^r\prod_{\nu=1}^{a_jd}(a_jw+\nu)}
        {\prod_{\nu=1}^d(w+\nu)^N}
   =A(y)+b(y)w+O(w^2).
\end{equation}
Here $w$ is a formal variable. We keep the displayed
rational functions of $w$ before substituting $h/z$, which
retains only the terms modulo $w^N$ on the ambient space. In the notation of
Section~\ref{sec:inc}, $B=bh$ and $f=\varphi h$, where
\[
       \varphi=b/A,\qquad Q=y e^\varphi,\qquad
       \delta=y\,d/dy .
\]
In particular $1+\delta\varphi=d\log Q/d\log y$. With
$H_k=\sum_{\nu=1}^k1/\nu$, expansion to first order gives
\begin{equation}\label{eq:one-coeff}
 A=\sum_{d\ge0}c_d y^d,\qquad
 c_d=\frac{\prod_j(a_jd)!}{(d!)^N},\qquad
 b=\sum_{d\ge1}c_d\sum_j a_j(H_{a_jd}-H_d)y^d .
\end{equation}

Batyrev and van Straten \cite[\S5.1 and Proposition~5.2.2]{BvS}
gave the factorial series for $A$ and its torus integral.
Their partition of the monomials gives the blocks below,
with coefficient $1/s_j$ in block $j$. Batyrev and Materov
\cite[Proposition~5.2]{BMatCI} computed the discriminant
even for weighted projective space. We use the loop trace
to recover the period. For the discriminant, the relation between
the differentials at a singular point singles out one
weighted sum on the ambient torus. The determinant of
multiplication by one minus this sum follows from the critical
values computed in
\cite[proof of Theorem~7.2]{BMatT}.

\begin{proposition}[The point period and the discriminant on the loop mirror]
\label{prop:one-trace}
For the coordinate boundary of $\PP^{N-1}$ at the trivial
character, write the loop mirror as
$Y=\{x_1\cdots x_N=1\}\subset(\C^\times)^N$. Group the simple
contacts $x_i$ into blocks $B_j$ of sizes $a_j$. For nonzero
levels $s_j$ put
\[
 W_j=\sum_{i\in B_j}x_i,\quad y=\prod_j s_j^{-a_j},\quad
 \widetilde W=\frac1N\sum_j\frac{a_j}{s_j}W_j,\quad
 C_{\mathbf a}=\prod_j a_j^{a_j}.
\]
Let $M_{\widetilde W}$ be multiplication by $[\widetilde W]$
in $\Jac(Y,\widetilde W)$. Then
\[
 A(y)=\eps\!\left(\prod_j(1-W_j/s_j)^{-1}\right),\qquad
 \det(1-M_{\widetilde W})=1-C_{\mathbf a}y .
\]
The trace identity is formal at $s_j^{-1}=0$. For all
nonzero levels the determinant vanishes exactly when the
common level $W_j=s_j$ in $Y$ is singular. In that case
there is a unique singular point, an ordinary double point.
\end{proposition}

\begin{proof}
Here the trace of Theorem~\ref{th:periods} is constant term.
A monomial has constant restriction to $Y$ exactly when all
$N$ exponents coincide, say with $d$. Block $j$ then contributes
$(a_jd)!/(d!)^{a_j}$ and $s_j^{-a_jd}$, giving \eqref{eq:one-coeff}.

The only relation among the $d\log x_i$ is their sum.
Hence in any nontrivial relation $\sum_j b_j\,dW_j=0$,
all $b_jx_i$ with $i\in B_j$ share one value. This value
cannot be zero since every $x_i$ is nonzero. On the common
level we therefore have $x_i=s_j/a_j$ for $i\in B_j$.
Conversely these values give a relation and lie in $Y$
exactly when $C_{\mathbf a}y=1$.

To check the singularity, impose the block sums first
in $(\C^\times)^N$. On this smooth slice the remaining
equation is $\prod_i x_i=1$. At the point just found,
a local logarithm of the product vanishing there has zero
differential on the slice and Hessian
\[
 -\sum_j (a_j/s_j)^2\sum_{i\in B_j} (dx_i)^2,\qquad
                \sum_{i\in B_j}dx_i=0\quad\text{for every }j.
\]
In each block the sum-zero space is the orthogonal complement
of the nonisotropic vector $(1,\ldots,1)$. Thus the restricted
Hessian is nondegenerate, also when a block contributes the
zero space. This proves the assertion about the singularity.

The coefficients of the relation explain the choice of
$\widetilde W$. Its logarithmic critical equations identify
all $a_jx_i/(Ns_j)$, $i\in B_j$, with a common $v$. Eliminating
the $x_i$ gives
\[
 \Jac(Y,\widetilde W)=
 \C[v^{\pm1}]/(v^N-C_{\mathbf a}y/N^N),\qquad
 [\widetilde W]=Nv .
\]
Hence the characteristic polynomial of $M_{\widetilde W}$ is
$t^N-C_{\mathbf a}y$. Evaluating at $t=1$ proves the determinant
identity.
\end{proof}

\topic{The genus-one formula}
Write $N_{g,d}$ for the standard unmarked Gromov--Witten
invariant of genus $g$ and degree $d>0$ whenever the virtual
dimension is zero. For $m=3$, Popa's formula
\cite[Corollary~2]{Popa} reads
\begin{equation}\label{eq:one-popa}
 \sum_{d>0} N_{1,d}Q^d
 =\left(\frac{\chi(Z)}{24}-2\right)\log A
   +\frac{\int_Z h\,c_2(TZ)}{24}\varphi
   -\frac1{12}\log(1-C_{\mathbf a}y)
   -\frac12\log(1+\delta\varphi).
\end{equation}
Indeed Popa's $I_0,J,I_1$ are $A,\varphi,1+\delta\varphi$,
respectively, by \cite[(1.2)--(1.6)]{Popa}. The two characteristic
numbers follow by expanding $c(TZ)=(1+h)^N/\prod_j(1+a_jh)$
and using $\int_Z h^3=\prod_j a_j$. In particular $\chi(Z)$
denotes the topological Euler characteristic.

For the quintic $\chi(Z)=-200$, $\int_Z h\,c_2(TZ)=50$ and
$C_{\mathbf a}=3125$. The determinant in
Proposition~\ref{prop:one-trace} is the product of
$1-5\zeta/s_1$ over $\zeta^5=1$. To compare directly with
Zinger \cite[(0.1)--(0.5)]{Zinger}, put $t=\log y$ and restore
the factor $e^{tw}$ in \eqref{eq:one-marked}. His denominator
factors $(w+\nu)^5-w^5$ agree with ours modulo $w^5$. Thus
his $I_0,I_1$ are $A,tA+b$, and $J_1=\log Q$ has derivative
$1+\delta\varphi$ with respect to $t$. His (0.5) gives twice
the series on the left of \eqref{eq:one-popa}.

\topic{Three counts on the quintic}
The standard invariant includes contributions from contracted
elliptic components. For the quintic the comparison with
the reduced virtual class is \cite[(0.13)]{Zinger}
\[
 N^{\rm red}_{1,d}=N_{1,d}-\frac{N_{0,d}}{12}.
\]
Here $N_{0,d}$ is the standard genus-zero invariant. In
particular it includes multiple covers. With $n_{0,d}$ as
in \eqref{eq:mob}, define $n_{1,d}$ by the Gopakumar--Vafa
expansion \cite[(3.2)]{GV}, \cite[(0.1)]{IPGV}
\begin{equation}\label{eq:one-gv}
 N_{0,d}=\sum_{k\mid d}\frac{n_{0,d/k}}{k^3},
 \qquad
 N_{1,d}=\sum_{k\mid d}\frac1k
              \left(n_{1,d/k}+\frac{n_{0,d/k}}{12}\right).
\end{equation}
Indeed $(2\sin(x/2))^{-2}=x^{-2}+1/12+O(x^2)$, so the
genus-zero term of that expansion contributes at genus one
as well. Subtracting the reduced correction leaves
\[
 N^{\rm red}_{1,d}
   =\sum_{k\mid d}\frac{n_{1,d/k}}{k}
     +\frac1{12}\sum_{k\mid d}
         \left(\frac1k-\frac1{k^3}\right)n_{0,d/k}.
\]
The last sum explains how a reduced invariant can be nonzero
even when all the genus-one Gopakumar--Vafa numbers in the
formula vanish.

For example, \eqref{eq:one-coeff} gives
$\varphi=770y+717825y^2+\frac{3225308000}{3}y^3+O(y^4)$.
Writing $G(y)$ for the right side of \eqref{eq:one-popa},
Lagrange inversion gives
$N_{1,d}=d^{-1}[y^d]e^{-d\varphi}\delta G$.
Together with \eqref{eq:ratio}, which gives
$N_{0,1}=2875$, $N_{0,2}=4876875/8$ and $N_{0,3}=8564575000/27$,
this yields
\[
\begin{array}{c|rrr}
 d&N_{1,d}&N^{\rm red}_{1,d}&n_{1,d}\\ \hline
 1&2875/12&0&0\\
 2&407125/8&2875/32&0\\
 3&243388750/9&49355000/81&609250
\end{array}
\]
In particular the reduced entry in degree two is
$(1/2-1/8)\,2875/12$. The last column agrees with
\cite[Table~2]{HKQ}. As observed in \cite[after Table~1]{BCOV},
the plane of a smooth elliptic cubic on a general quintic
cuts out the cubic and a residual conic. This explains the
equality $n_{1,3}=n_{0,2}$.

\topic{Conventions for elliptic covers}
Write $e_r$ for the primitive elliptic coefficient denoted
by $d_r$ in \cite[(24)]{BCOV} and by $n_{1,r}$ in
\cite[Appendix~B]{Zinger}. We use $n_{1,r}$ exclusively for
\eqref{eq:one-gv}. In the notation of \cite{BCOV}, the flat
variable is $t_{\rm BCOV}=-\log Q$, so $q_{\rm BCOV}=Q$.
With $\sigma_1(k)=\sum_{j\mid k}j$, Zinger's comparison
\cite[(B.10)--(B.13)]{Zinger} gives
\[
 N_{1,d}=\sum_{k\mid d}\frac1k
       \left(\sigma_1(k)e_{d/k}+\frac{n_{0,d/k}}{12}\right).
\]
The weight $\sigma_1(k)$ counts the subgroups of index $k$
in $\Z^2$, hence the connected unramified covers of degree
$k$ of a fixed elliptic curve up to isomorphism over the
curve. To convert, observe that
\[
 \sum_{k\mid d}\frac1k\sum_{r\mid d/k}e_r
   =\sum_{r\mid d}e_r\sum_{k\mid d/r}\frac1k
   =\sum_{j\mid d}\frac{\sigma_1(j)}{j}e_{d/j}.
\]
The two triangular expansions therefore give
$n_{1,d}=\sum_{r\mid d}e_r$.
Since $e_1=e_2=0$ and $e_3=609250$, the first discrepancy
on the quintic is in degree six. The entry $31147299732677250$
in \cite[Table~1]{BCOV} and \cite[Table~1]{Popa} is $e_6$.
The entry $31147299733286500$ in \cite[Table~2]{HKQ} is
$n_{1,6}=e_6+e_3$. This is a change of coefficients in the
same standard Gromov--Witten series.

\topic{Marked points}
For Calabi--Yau threefolds with $H^1=0$ the reduction of
positive-degree numerical descendants to unmarked invariants
works in every genus
\cite[Proposition~1.6 and the preceding discussion]{FanLee},
\cite[\S1.1]{ChouLee}. In genus one the same dimension
argument works in any target dimension under the hypotheses
below. We record also what it gives before integration on
the moduli space of curves, including the case where every
insertion is the unit.

\begin{proposition}[Genus one with arbitrary insertions]\label{prop:one-marks}
Let $X$ be a smooth connected complex projective variety with
$H^1(X;\Q)=0$ and let $\beta$ be a nonzero effective class with
$c_1(TX)\cdot\beta=0$. Give the graded rational cohomology
with its unit and the functional $D\mapsto D\cdot\beta$ on
$H^2(X;\Q)$. Then the standard unmarked invariant $N_{1,\beta}$
determines all numerical genus-one descendants in class $\beta$
and, for $k\ge1$, the primary Gromov--Witten classes
$\Omega_{1,k,\beta}(\alpha_1,\ldots,\alpha_k)$ in
$H^*(\overline{\mathcal M}_{1,k};\Q)$. These are the
pushforwards by stabilization of the virtual class with
evaluation insertions.
\end{proposition}

\begin{proof}
With $k$ marks the virtual complex dimension is $k$.
For descendants use the cotangent lines of the maps. Apply
the string equation until no primary unit remains. For a
nonzero term with homogeneous insertions we must have
\[
             \sum_{i=1}^k(\deg_{\mathbb R}\alpha_i+2e_i-2)=0
                 \qquad\text{for }\prod_i\tau_{e_i}(\alpha_i).
\]
Every summand is nonnegative since $H^1(X;\Q)=0$. Only
primary classes in $H^2(X;\Q)$ and $\tau_1(\one)$ can
remain. Apply the dilaton equation first and then the
divisor equation
\cite[Lemmas~1.5.2--1.5.3]{OscKM}. For $r$ divisors and $s$
dilaton insertions this gives
\[
 \left\langle D_1,\ldots,D_r,\tau_1(\one)^s\right\rangle_{1,\beta}
 =\left(\prod_{j=0}^{s-1}(r+j)\right)
   \left(\prod_{i=1}^r (D_i\cdot\beta)\right)N_{1,\beta}.
\]
Empty products are one. In particular the answer is zero
for $r=0$ and $s>0$. Positive degree permits the last mark
to be forgotten on the space of stable maps.

For the stable classes on $\overline{\mathcal M}_{1,k}$,
$k\ge1$, take homogeneous inputs and remove unit insertions
by pullback along the forgetful maps as long as the remaining
curve is stable. If $l\ge1$ positive-degree insertions remain, their class has real degree
$\sum_i\deg_{\mathbb R}\alpha_i\ge2l$, since the virtual
dimension equals $\dim_\C\overline{\mathcal M}_{1,l}=l$.
It vanishes unless all are divisors. In that case it is
the top class of integral one multiplied by
$N_{1,\beta}\prod_i(D_i\cdot\beta)$.

If all insertions are units we reach
$\Omega_{1,1,\beta}(\one)\in H^0(\overline{\mathcal M}_{1,1};\Q)$.
Its pullback by gluing two marks of a three-pointed rational
curve is the contraction of $\Omega_{0,3,\beta}(\one,-,-)$.
This tensor vanishes by the unit axiom in nonzero degree
\cite[(2.6), (2.7), (2.12)]{KM}. Pullback is injective in
degree zero by connectedness. This proves the last case.
\end{proof}

\newpage
\begin{corollary}[Six tangencies and two genera]\label{cor:one-six}
Given the classical cohomology of $\PP^4$ with its hyperplane
class, the count $h_{4,1,\beta}=6$ for the line class $\beta$
at a general point of a general quintic determines the
positive-degree genus-zero and genus-one primary and descendant
invariants of every smooth quintic threefold, and its stable
genus-one classes in positive degree up to transport.
\end{corollary}
\begin{proof}
The six tangencies give the marked ambient solution in
Section~\ref{ss:quintic-frame}. Weak Lefschetz gives
$H^1(Z;\Q)=0$, $H^2(Z;\Q)=\Q h$ and identifies $H_2(Z;\Z)$
with $\Z$ by degree. In genus zero apply \eqref{eq:ratio}
with $v=h$. Its left side requires only $\int_Z h^3=5$
in addition to the marked series. The coefficient of $Q^d$
on the right is $dN_{0,d}$.

On a Calabi--Yau threefold the genus-zero virtual complex
dimension with $k$ marks is again $k$. The string and degree
argument of Proposition~\ref{prop:one-marks} therefore leaves
only $h$ and $\tau_1(\one)$, up to scalar multiples. Apply
the genus-zero dilaton equation, with factor $k-3$ when
forgetting one of $k$ marks, and then the divisor equation.
In particular every term with a middle cohomology insertion
vanishes, so no choice of primitive basis or pairing is needed.

In genus one Zinger's formula \eqref{eq:one-popa} for the
quintic gives the unmarked invariants. Apply
Proposition~\ref{prop:one-marks}. Deformation invariance
in the connected family of smooth quintics proves the claim.
\end{proof}

Maulik and Pandharipande \cite[\S3.2.2]{MPquint} gave a
degeneration scheme for the quintic in every genus. Fan and
Lee \cite[Corollary~1.4]{FanLee} recover the quintic invariants
with ambient insertions through genus three from those of
$\PP^4$. The contribution of Corollary~\ref{cor:one-six} is to
trace both mirror calculations back to one contact count on
the quintic itself, via the marked ambient solution.
Theorem~\ref{cor:cy-quintic} starts from the same six lines.
It reaches higher genera by first recovering the pairing on
$\PP^4$ and then using the full ambient theory.

\subsection{Finite reconstruction for projective complete intersections}
\label{ss:one-finite}

Proposition~\ref{prop:one-trace} uses the multidegree to
compute a single series. To reverse the calculation, recall
that Bober \cite[Lemma~4.4 and Remark~4.5]{Bober} proved
uniqueness of the factorial data from the whole series after
cancellation, and described their recovery from the
hypergeometric parameters. Here cancellation removes the
linear equations. Since the remaining $a_j-1$ form a partition
of $m+1$, there are only finitely many possibilities in each
dimension. Thus some finite bound follows already.

We give an explicit bound without comparing the possible
partitions. The recurrence of Batyrev and van Straten
\cite[\S5.1, following (14)]{BvS} involves a polynomial of
degree $m+1$. Its roots occur in pairs reflected about
$-1/2$, apart from a possible unpaired root there. This
reduces the number of values needed for interpolation from
$m+2$ to $\lfloor(m+1)/2\rfloor+1$.

\begin{theorem}[Finite recovery from the point period]\label{th:one-finite}
Let $Z$ be a smooth Calabi--Yau complete intersection of
known dimension $m\ge3$ in a single projective space. Use the
point period $A(y)$ of \eqref{eq:one-coeff} in the variable
for the primitive hyperplane degree, with $c_0=1$, before the
mirror change and with no rescaling of $y$. Then
\[
              c_1,\ldots,c_{\lfloor(m+1)/2\rfloor+1}
\]
determine the multidegree up to permutation and removal of
linear equations, the entire series $\mathcal I(w,y)$ of
\eqref{eq:one-marked} and the mirror coordinate $Q$.
In each positive degree they determine the standard
genus-one invariant, all its numerical descendants and all
stable primary genus-one Gromov--Witten classes in cohomology,
up to parallel transport in the family with the recovered
degrees. For $m=3$ the single coefficient $c_1$ suffices.
\end{theorem}

\begin{proof}
Write $Z\subset\PP^{N-1}$ with degrees $a_1,\ldots,a_r$
as in Section~\ref{ss:marked-one}. Since $\sum_j(a_j-1)=m+1$,
the polynomial
\[
      P(x)=C_{\mathbf a}
            \prod_{j=1}^r\prod_{\nu=1}^{a_j-1}(x+\nu/a_j)
\]
has degree $m+1$. Cancelling consecutive factorials in
\eqref{eq:one-coeff} gives
\[
      P(d)=(d+1)^{m+1}\frac{c_{d+1}}{c_d}\qquad(d\ge0).
\]
Replacing $\nu$ by $a_j-\nu$ gives
$P(-1-x)=(-1)^{m+1}P(x)$. Put $u=\lfloor(m+1)/2\rfloor$
and $e=m+1-2u$. Then
\[
            P(x)=(x+1/2)^e\,R\big((x+1/2)^2\big),
                     \qquad \deg R=u .
\]
Since $c_0=1$ and every $c_d$ is positive, the indicated
coefficients give $P(0),\ldots,P(u)$. After division by
$(d+1/2)^e$ we know $R$ at the $u+1$ distinct points
$(d+1/2)^2$, $0\le d\le u$. Interpolation determines $P$.

This already recovers the marked series. Indeed the same
cancellation in \eqref{eq:one-marked}, with the variable
shifted by $w$, gives
\begin{equation}\label{eq:one-shift}
 [y^d]\mathcal I(w,y)
    =\prod_{i=0}^{d-1}\frac{P(w+i)}{(w+i+1)^{m+1}}.
\end{equation}
For each $i$ the factors with indices $a_j(i+1)$ cancel
one denominator factor $w+i+1$ per equation, leaving the
constants $a_j$ in the numerator. Thus the recovered
polynomial gives every coefficient as a rational function
of $w$, including its first derivative at zero, which gives
$b$ and hence $Q$.

For $k\ge2$ the root multiplicity at $-1/k$ counts exactly
the indices $j$ for which $k\mid a_j$. Indeed the required
factor has $\nu=a_j/k$. No $a_j$ exceeds $m+2$. Starting at
$k=m+2$ and decreasing to two, subtract the already known
numbers of degrees $2k,3k,\ldots$ from this multiplicity to
obtain the number of equations of degree $k$. A linear
equation can be eliminated by restricting to its hyperplane.
Its factors in \eqref{eq:one-marked} cancel. In particular
$\mathcal I$ is independent of the number of such equations,
although the dimension of the original ambient space need
not be recovered.

For the genus-one assertion use Popa's theorem in arbitrary
dimension \cite[Theorem~1]{Popa}. Its series are obtained
from \eqref{eq:one-marked} by iterating
\[
    \mathcal M G(w,y)=
        \left(1+\frac{\delta}{w}\right)
                      \frac{G(w,y)}{G(0,y)}
\]
and evaluating at $w=0$. Each step is regular there since
the normalized constant term in $w$ is one and $\delta$
annihilates it. The value of $\mathcal M^p\mathcal I$ at
$w=0$ uses only the terms through $w^p$ of $\mathcal I$.
Popa's formula uses $p\le\lfloor(m-1)/2\rfloor$, so these
terms survive even in the ambient truncation modulo $w^N$.
The remaining inputs are the multidegree and the mirror
change already recovered. This determines all $N_{1,d}$.

Weak Lefschetz gives $H^1(Z;\Q)=0$, $H^2(Z;\Q)=\Q h$ and
identifies $H_2(Z;\Z)$ with $\Z$ by hyperplane degree.
Thus the only degree-two pairing needed in
Proposition~\ref{prop:one-marks} is $h\cdot\beta=d$.
All insertions from the primitive middle cohomology give
zero by its proof. For fixed degrees the smooth complete
intersections form a connected family,
parametrized by a nonempty open subset of a product of
projective spaces of equations. Parallel transport identifies
their rational cohomologies with the hyperplane class, and
deformation invariance identifies the Gromov--Witten classes.

For $m=3$, the partitions of four into the positive integers
$a_j-1$ give the five rows below. The values of
$c_1=\prod_j a_j!$ are distinct. We include the characteristic
numbers and the first standard genus-one invariant for comparison.
\[
\begin{array}{c|r|r|r|r}
 \mathbf a & [y]A & \chi(Z) & \int_Z h\,c_2(TZ) & N_{1,1}\\ \hline
 (5)       &120&-200&50&2875/12\\
 (2,4)     &48 &-176&56&320/3\\
 (3,3)     &36 &-144&54&351/4\\
 (2,2,3)   &24 &-144&60&60\\
 (2,2,2,2) &16 &-128&64&128/3
\end{array}
\]
Indeed, with $p=\prod_j a_j$ the two characteristic numbers
are $p(N-\sum_j a_j^3)/3$ and $p(\sum_j a_j^2-N)/2$.
In \eqref{eq:one-popa} use $[y]\varphi=c_1\sum_j a_j(H_{a_j}-1)$
and $Q=y+O(y^2)$ for the last column.
\end{proof}

The five periods are classical \cite[Table~3.1]{Berg}.
In the normalization of \eqref{eq:one-coeff} even their
linear terms distinguish them. Multiplication of the last
column by twelve recovers the line counts $2875,1280,1053,720,512$
of \cite{CdOGP} and \cite[Table~1]{LibTei}, as expected from
the vanishing of the degree-one elliptic contribution
\cite[discussion after Table~3]{Popa}.

Here $(3,3)$ is the intersection of two cubics in $\PP^5$.
The bicubic of Section~\ref{ss:bicubic} is a hypersurface in
$\PP^2\times\PP^2$ and lies outside Popa's formula.
Section~\ref{ss:cy-bicubic} will treat it by a different method.

Arg\"uz, Bousseau, Pandharipande and Zvonkine
\cite[Theorem~D, \S5.3 and proof of Theorem~5.4]{ABPZ}
give an algorithm for smooth complete intersections in
projective space in every genus, including primitive insertions
and classes on the moduli space of curves. The degrees recovered
by Theorem~\ref{th:one-finite} can also be used as input to
their algorithm. The advantage in genus one is that Popa's
formula gives the unmarked series directly from the period
calculation, and Proposition~\ref{prop:one-marks} then
accounts for all insertions.

\topic{The number of coefficients}
Theorem~\ref{th:one-finite} gives a sufficient bound.
The first coefficient alone no longer suffices in general.
In dimension six, $(2,2,6)$ and $(4,5)$ give the same first
coefficient $(2!)^2\,6!=4!\,5!=2880$ but second coefficients
$269438400$ and $285768000$, respectively.

The general bound allows an unknown constant rescaling.
For $\widetilde c_d=[y^d]A(\lambda y)$ with $\lambda\ne0$,
\[
 (d+1)^{m+1}\frac{\widetilde c_{d+1}}{\widetilde c_d}
      =\lambda P(d).
\]
Interpolation now gives $\lambda P$, with the same roots
and multiplicities. Once we know the nonlinear degrees,
$\lambda=\widetilde c_1/\prod_j a_j!$. The threefold shortcut
requires the specified scale. For example, $A_{(5)}(y)$ and
$A_{(2,4)}(5y/2)$ both begin with $1+120y$. Under arbitrary
invertible formal changes of variable all these periods become
equivalent to $1+y$, since $A-1$ is itself a formal coordinate.

\begin{proposition}[Why the bound depends on dimension]\label{prop:one-limit}
Fix an integer $t\ge1$. In every sufficiently large dimension there
are two smooth Calabi--Yau complete intersections in the
same projective space, of the same codimension and distinct
multidegrees without linear equations, whose normalized
periods agree through degree $t$ but differ as series.
\end{proposition}

\begin{proof}
We seek two lists with the same length and sum, and with
the same product of factorials $\prod_j(a_jd)!$ for each
$1\le d\le t$. For $2\le a\le L$ form the integer vector
\[
 \left(1,\ a,\ \big(\operatorname{ord}_p((ad)!)\big)_{
          1\le d\le t,\ p\ {\rm prime},\ p\le tL}\right).
\]
There are $L-1$ vectors and $2+t\pi(tL)$ coordinates, where
$\pi(x)$ counts the primes up to $x$. For fixed $t$ the
latter number is $o(L)$. Indeed, apart from finitely many
exceptions, primes avoid all multiples of the primes up to
any fixed $B$. The integers avoiding those multiples have
density $\prod_{p\le B}(1-1/p)$ by periodicity, and its
reciprocal is at least $\sum_{n\le B}1/n$ by geometric
expansion.

For large $L$ take a nonzero rational relation and clear
denominators. The first coordinate forces both signs.
Using the positive and negative parts as multiplicities
gives two distinct lists with common length $r$ and sum $N$.
Unique factorization gives the required factorial equalities
since every prime factor is at most $tL$. Thus the coefficients
in \eqref{eq:one-coeff} agree through degree $t$.

Appending a two to each list preserves these equalities and
raises the common dimension $N-1-r$ by one. Repeating this
step realizes every sufficiently large dimension. For each
resulting list take general hypersurfaces of those degrees in
$\PP^{N-1}$ with $N$ the new sum. Their intersection is smooth
by Bertini, connected by weak Lefschetz and has trivial
canonical bundle by adjunction. Theorem~\ref{th:one-finite}
distinguishes the full periods.
\end{proof}

\subsection{Incidence on the quintic and the marked divisor}
\label{ss:quintic-divisor}
Return to the quintic. Both the genus-zero calculation and
the application of Zinger's theorem used the hyperplane
class in a specified coordinate. We explain what is lost
if one keeps only the abstract quantum algebra.

Use a smooth hyperplane section as polarized boundary of $Z$.
The unnormalized degree-one residue for this boundary was
isolated in \cite[Example~8.10]{LMP}. We now evaluate the
combination that enters the quantum product under the marked
comparison \cite[Theorem~D]{LFP}. Let $C_{\rm in}$ be the
initial evaluation matrix at zero insertion parameter before
normalization in \cite[\S8]{LMP}, and set
\[
      B_1=[z^{-1}]\left((z+\ad L_h)^{-1}([Q]C_{\rm in})\right).
\]
The degree-one normalization gives $[Q]t^{\can}=-B_1(\one)$.
The first variation in the proof of \cite[Theorem~C]{LMP}
then changes $B_1$ by $-L_{B_1(\one)}$, since this operator
commutes with $L_h$. Thus the ambient calculation gives
\[
    \int_Z\big(B_1(h)-hB_1(\one)\big)h=2875 .
\]
It evaluates the indicated combination. It leaves the separate
entries of $[Q]C_{\rm in}$ on the unnormalized principal graph
undetermined. Positive powers of $z$ there can contribute to $B_1$.

Writing $h\star h=F(Q)h^2$ we get
$5F=5+\sum_{a>0}a^3N_a Q^a$. The entire series disappears
from the abstract Frobenius algebra if one forgets the divisor.
Indeed $h\star h^2=h^3$ by the unit and pairing, $h\star H^3=0$
and the pairing product of two middle odd classes is classical.
The map from the cup algebra to the deformed algebra taking
$h\mapsto F^{-1/3}h$, $h^2\mapsto F^{1/3}h^2$ and fixing
$\one,H^3,h^3$ is therefore a Frobenius isomorphism. The roots
are taken with constant term one. The marked incidence solution
prevents this change of basis.

\hypersetup{bookmarksdepth=2}
\section{Multiple covers and higher-genus reconstruction for Calabi--Yau threefolds}
\label{sec:multiple}

The two tangent lines of Section~\ref{ss:bicubic} lie outside the
bicubic except at the prescribed contacts. We will use them to
recover counts of maps into the bicubic through genus $36$.
The link is the theory of the ambient fourfold in every genus.
We first reconstruct from that theory and a finite list of
numbers on the hypersurface for each genus bound. On the
quintic we recover the missing numbers from lower degrees,
reaching genus $60$. On the bicubic a genus bound eliminates
them through genus $36$.

\subsection{Reconstruction from the ambient fourfold}\label{ss:two-orders}

Let $i:E\hookrightarrow M$ be a smooth anticanonical divisor
in a smooth connected complex projective Fano fourfold. Write
$c=c_1(TM)$ and $m(\beta)=c\cdot\beta$. By adjunction and weak
Lefschetz, $K_E$ is trivial, $H^1(E;\Q)=0$ and the divisor
and curve labels on $E$ are the ambient ones. Write
$N_{g,\beta}$ for the standard connected unmarked Gromov--Witten
invariant of $E$ in positive degree. Define the Gopakumar--Vafa
coefficients $n_{h,\beta}$ by
\begin{equation}\label{eq:all-gv}
 \sum_{g\ge0}N_{g,\beta}u^{2g-2}
  =\sum_{k\delta=\beta}\frac1k
      \sum_{h\ge0}n_{h,\delta}\big(2\sin(ku/2)\big)^{2h-2}.
\end{equation}
The sum is over positive integral curve labels $\delta$ and
integers $k\ge1$. We use the convention of \cite{GV,IPGV},
with \eqref{eq:mob} and \eqref{eq:one-gv} as its first two
terms. Grouping integral homology classes by numerical label
commutes with multiplication by $k$, so the identity survives
this grouping. It is the \emph{support} in bounded positive
degree that is finite. Indeed for an integral divisor basis
$D_i$ take $a$ so large that $ac\pm D_i$ are ample. An
effective class then satisfies $|D_i\cdot\beta|\le a m(\beta)$.
These integral coordinates have only finitely many possibilities,
and the same bounds hold for sums and positive multiples.
We use zero at omitted labels throughout.

\begin{lemma}[Restoring the marked points]\label{le:cy-marks}
On a smooth connected projective threefold $E$ with trivial canonical
bundle and $H^1(E;\Q)=0$, the number $N_{g,\beta}$, the graded
rational cohomology with unit and the divisor evaluations on
$\beta\ne0$ determine every numerical descendant in that class
and every primary class on $\overline{\mathcal M}_{g,k}$ in the
stable range $2g-2+k>0$.
\end{lemma}

\begin{proof}
By Serre duality $H^2(E,\cO_E)=0$, so degree-two classes
are spanned by divisors. The virtual complex dimension is $k$.
The numerical argument of
Proposition~\ref{prop:one-marks} applies verbatim, since this
dimension is independent of $g$. After applying string, only
divisors and first descendants of the unit can occur in a nonzero
term. By dilaton followed by divisor the answer is
\[
 \left\langle D_1,\ldots,D_r,\tau_1(\one)^s\right\rangle_{g,\beta}
  =N_{g,\beta}\prod_{a=1}^r(D_a\cdot\beta)
                  \prod_{j=0}^{s-1}(2g-2+r+j).
\]
For the numerical reduction see also \cite[\S1.3]{FanLee}.
The equations apply down to the unmarked space of maps since
the degree is positive.

For a class on the space of curves take homogeneous inputs and
remove primary units by pullback while the remaining curve is stable. If a unit is left
on $\overline{\mathcal M}_{0,3}$, the coefficient vanishes by the
unit axiom in positive degree. The case of the single unit on
$\overline{\mathcal M}_{1,1}$ is Proposition~\ref{prop:one-marks}.
Otherwise let $l$ be the number of remaining marks, possibly zero
for $g\ge2$. The real degree of the class is
\[
             6g-6+\sum_{j=1}^l\deg_{\mathbb R}\alpha_j
                    \ \ge\ 6g-6+2l .
\]
The right hand side is the top degree. Equality requires all
inputs to be divisors. The class is then the top class of integral
one times $N_{g,\beta}\prod_j(\alpha_j\cdot\beta)$, also for
the empty list. Pulling back restores all forgotten units.
\end{proof}

\topic{Constant maps}
One linear functional on the marked divisor space will suffice,
\begin{equation}\label{eq:cy-functional}
       \kappa_E(D):=\int_E c_2(TE)i^*D=\int_M c\,c_2(TM)D .
\end{equation}

\begin{lemma}\label{le:cy-zero}
The full ambient theory and $\kappa_E$ determine the classical
rational cohomology of $E$ with pairing up to marked isomorphism
and its stable degree-zero theory. The functional itself follows
from the ambient theory if we are given integral divisors $x$
with $\chi(\cO_M(-x))=0$ for which the span of $x(c-x)$ contains
$c H^2(M;\Q)$. In particular it suffices to have a basis of integral
divisors $D$ with $\int_M c^3D>0$ and $c-2D$ ample.
\end{lemma}

\begin{proof}
The normal sequence gives $c_2(TE)=i^*c_2(TM)$ and
$c_3(TE)=i^*(c_3(TM)-c\,c_2(TM))$. Thus
\begin{equation}\label{eq:cy-euler}
 \chi_{\rm top}(E)=-24\langle c\rangle^M_{1,1,0}-\kappa_E(c).
\end{equation}
Indeed the obstruction bundle for stable constant maps to $X$
on $X\times\overline{\mathcal M}_{g,k}$ is
$TX\otimes\mathbb E^\vee$, with $\mathbb E$ the Hodge bundle
\cite[(5.2)--(5.3)]{ILLW}. For $(g,k)=(1,1)$ and $X=M$
the term after insertion of $c$ is
$-c\,c_3(TM)c_1(\mathbb E)$ and $\int_{\overline{\mathcal M}_{1,1}}
c_1(\mathbb E)=1/24$.

The even algebra with pairing is the even part of the ambient quotient described
in Section~\ref{sec:inside}. The only odd group is $H^3(E;\Q)$,
of dimension $2+2b_2(M)-\chi_{\rm top}(E)$. On $i^*H^3(M)$
the form $\int_M cxy$ is known and nondegenerate by hard
Lefschetz. On its orthogonal complement the nondegenerate
alternating form is unique up to isomorphism. This gives its
products, since products with positive even classes vanish.
By duality $\kappa_E$ specifies $c_2(TE)$ and \eqref{eq:cy-euler}
specifies $c_3(TE)$. Hence the top Chern class of the obstruction
bundle for $X=E$ is known in every stable arity. Integration
over $E$ gives the desired classes, and cotangent classes are
pulled back from the space of curves. This argument also supplies
the degree-zero terms with an equivariant twist by the normal
line or a trivial line, whose indices are the corresponding
lines tensored with $\one-\mathbb E^\vee$ in $K$-theory.
There is no unmarked constant elliptic stable map.

For the last assertion put $v(x)=x(c-x)$. Expanding
$\int_M e^{-x}\operatorname{td}(TM)$ through degree eight and
using $\chi(\cO_M)=1$ gives
\[
  24\chi(\cO_M(-x))=24+\int_M\big(v(x)^2-c_2(TM)v(x)\big).
\]
Thus each vanishing supplies the value of pairing $c_2(TM)$
with $v(x)$. In the stated basis take $x=D,2D$.
Both $c-x$ are ample, so higher cohomology vanishes by Kodaira,
and $-x$ has no sections by its negative intersection with $c^3$.
Now $4v(D)-v(2D)=2cD$. Explicitly,
\begin{equation}\label{eq:cy-rr}
 \kappa_E(D)=36+2\int_M D^2\big((c-D)^2-(c-2D)^2\big).
\end{equation}
\end{proof}

For the quintic, Fan and Lee \cite[\S1.2, Corollary~1.3]{FanSecond}
package the initial data in a genus-$g$ polynomial of degree
at most $\lfloor(2g-2)/5\rfloor$ for $g\ge2$.
Guo, Janda and Ruan \cite[Remark~2.6]{GJRstruct} use effective
constants in the same range, defined by a different moduli
problem. Guo \cite[Appendix~A, before Theorem~A.1]{LRbound}
already uses the triangular change between Gromov--Witten and
Gopakumar--Vafa invariants to exploit the quintic genus bound.
Here we combine that change with the ambient recursion, keeping
each numerical class separate. We can then eliminate entries
by a genus bound or determine them from smaller degrees.

\begin{theorem}[Reconstruction by degree and genus]\label{th:cy-window}
Suppose the Gromov--Witten theory of $M$ by numerical class and
$\kappa_E$ are known. Fix $G\ge0$. It suffices to give the
finite list of nonzero Gopakumar--Vafa coefficients in the range
\begin{equation}\label{eq:cy-window}
          2\le h\le G,\qquad 0<m(\beta)\le 2h-2
\end{equation}
to determine, for $0\le g\le G$ in every positive class of $E$,
all $N_{g,\beta}$ and $n_{g,\beta}$, numerical descendants and
stable primary Gromov--Witten classes in cohomology.
The same assertion holds with any upper bound on $m$ imposed on
both positive-degree input and output. The reconstruction respects the marking.
\end{theorem}

\begin{proof}
Fan and Lee \cite[Convention~1, Theorem~1.1 and Corollary~1.4]{FanLee}
apply since $E$ is ample and has dimension three. We use their
result only for the unmarked invariant. When $m>2g-2$ it expresses
$N_{g,\beta}$ in terms of the ambient theory and threefold
invariants of smaller degree and genus at most $g$.
Lemma~\ref{le:cy-zero} treats constant vertices separately.

We detail the degree comparison, since retaining the different
classes of the same degree will matter below. On the blowup of
$M\times\PP^1$ along $E\times\{0\}$, act by scaling the second
factor. Use the lift of $\beta$
on the fixed copy $E_0$ disjoint from the strict transform $M_0$
of $M\times\{0\}$. The unmarked virtual dimension is
$2-2g+m>0$. Apply virtual localization \cite{GPvirtual}
to the vanishing integral of one. The term entirely on $E_0$ is
$(-1)^{1-g}\lambda^{2g-2-m}N_{g,\beta}$ in the convention
of \cite[(2)]{FanLee}. Here $\lambda$ is the equivariant
parameter. A graph supported on $M_\infty$ contributes only
ambient data. The degree over $\PP^1$ is zero, so the only
possible moving edges cover exceptional fibres. We keep every
positive-degree fixed vertex, including rational vertices with
one or two special points and unmarked genus-one vertices.
Here we apply localization directly to stable maps. The
pointed-curve inequality in \cite[Definition~2.8]{FanLee}
is needed for contracted components only. We use a bare flag
or node only when there is no component at that vertex.
Since $M_0$ has normal bundle $\cO_M(-E)$,
a map entirely in $M_0$ would have intersection $-m$ with it,
whereas the chosen lift has intersection zero. In a graph with
edges the same intersection gives
\[
       0=\sum_e k_e-\sum_{v\ {\rm on}\ M_0} c\cdot\beta_v ,
\]
where $k_e>0$ are the covering degrees. Thus some positive
degree lies on $M_0$. Projection to $M$ adds the vertex labels
to $\beta$, so every $E_0$ vertex has strictly smaller degree.
The genus formula for a connected graph bounds each vertex genus
by $g$.

For clarity, a moving edge of degree $k$ is the totally ramified
cover of a fibre over a point of $E$. Its automorphism factor is
$1/k$. The exceptional divisor is the projectivization of
$\cO_E(E)\oplus\cO_E$ with the scaling action on the second
summand. Its normal bundle is the tautological line.
Consequently all the moving terms on a fibre are determined
by these two summands. The tangent weight at a ramification
point is the corresponding fibre weight divided by $k$.
The edge and flag factors in \cite[\S2]{FanLee} therefore
involve only $i^*c$, the equivariant parameter, the covering
degrees and the cotangent classes.
The two evaluations match over $E$ by its diagonal. At the
ambient end one uses $i^*$, or equivalently its adjoint $i_*$
after contraction. Both are determined by the marked pairings
of Lemma~\ref{le:cy-zero}. The same diagonal contractions apply
to flags without a contracted component.

The ambient twists by lines $L$ are determined by quantum
Riemann--Roch \cite{CG}, as in \cite{FanLee}. In particular
the genus-one scalar involving $\int_M c_1(L)c_3(TM)$ is known,
since this integral equals $-24\langle c_1(L)\rangle^M_{1,1,0}$
by the constant-map calculation in Lemma~\ref{le:cy-zero}.
That lemma also gives the twisted constant vertices on $E$.
At a positive threefold vertex the index bundles in
\cite[Lemma~1.3]{FanLee} pull back under forgetting marks.
Apply string to remove the primary units. The remaining
insertions already exhaust the virtual dimension, as in
Lemma~\ref{le:cy-marks}, so only the degree-zero part of the
equivariant factor contributes. It is fixed by the ranks,
hence by the genus and degree.

Finally the integral weak Lefschetz isomorphism
$H_2(E;\Z)\simeq H_2(M;\Z)$ identifies the torsion subgroups.
For the blowup $\mathfrak X$ above, the blowup formula gives
\[
 H_2(\mathfrak X;\Z)\simeq H_2(M;\Z)\oplus\Z^2 .
\]
The three coordinates can be taken to be projection to $M$,
degree over $\PP^1$ and intersection with $M_0$. Indeed the
exceptional fibre generates the extra summand and meets $M_0$
once. The selected lift has last two coordinates zero. Thus
after summing over its torsion translates the only remaining
conditions on vertex labels are their numerical sum and the
displayed intersection equation. Each choice of integral vertex
lifts contributes to exactly one total lift before grouping.
The sums over lifts therefore factor at the vertices. Equivalently
one can first label all vertices and flags and then divide by
graph symmetries. Empty moduli spaces contribute zero to the
same vanishing identity. Finiteness in bounded degree shows
that no list of effective classes of $E$ is needed.

Order the pairs $(m,g)$ first by increasing $m$, then by
increasing $g$. In \eqref{eq:all-gv}, the coefficient of
$u^{2g-2}$ is
\begin{equation}\label{eq:cy-triangle}
 N_{g,\beta}=n_{g,\beta}
 +\sum_{\substack{k\delta=\beta,\ 0\le h\le g\\(k,h)\ne(1,g)}}
 \frac{n_{h,\delta}}{k}
          [u^{2g-2}]\big(2\sin(ku/2)\big)^{2h-2}.
\end{equation}
Every term in the sum is already known. Proper covers lower
$m$, and the terms with $k=1$ lower the genus. When $m>2g-2$
we have just obtained the left side, so this gives $n_{g,\beta}$.
In the complementary range the supplied $n_{g,\beta}$ gives
the left side. This proves both assertions about truncation.
Apply Lemma~\ref{le:cy-marks} to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:inside}(iv)]
Write $b=\dim H^{\rm even}(M;\Q)$. For $2\le m\le b(2b-5)$
the smooth-boundary collision gives
\[
 [q^\beta]F=(m-1)h_{m-1,1,\beta},\qquad
            m_\beta=[q^\beta]F^m .
\]
The factor $m-1$ is the index of one branch in
Theorem~\ref{th:smoothfusion}. We keep the numerical labels.
Theorem~\ref{th:finite-contacts} recovers the entire period.

Here the second use of loops is decisive. The auxiliary maximal
boundary gives simple spectrum through the marked Jacobian
comparison. The products alone would allow the provisional
normalization $\int_0 c^4=1$. To obtain the actual integration
map we use the boundary independence of Corollary~\ref{cor:changeD}
and the intersection of the positive thimble with the trace torus.
As proved in Corollary~\ref{cor:finite-closed}, the degree-zero
components of the lattice computed using $\int_0$ form
$\sqrt{\int_M c^4}\,\Z$. The intersection one supplies the
primitive generator. This recovers the Poincar\'e pairing
without an intersection number as input. No counts on the
auxiliary boundary are needed. The homogeneous reconstruction
of \cite{OscTel} now applies to $M$ as in Section~\ref{sec:all}.
Under the alternative hypothesis of the theorem, part~(ii)
instead supplies the same ambient theory from the simple
spectrum and the given volume, with the numerical marking
unchanged. In either case
Lemma~\ref{le:cy-zero} supplies $\kappa_E$ under the stated
basis condition if it was not given. Theorem~\ref{th:cy-window}
gives the assertion on $E$.
\end{proof}

In place of the tangencies one can start with the loop trace
moments $\eps(W_\lambda^m)$, $1\le m\le b(2b-5)$, at the trivial
curve character with all boundary weights retained.
Theorem~\ref{th:finite-integral} gives the same ambient theory.
One keeps the additional inputs of (iv) in the corresponding
marking. In either formulation the semisimple theory is the one
on the fourfold. The passage to its anticanonical divisor uses
Fan and Lee's theorem. In particular the argument constructs no
higher-genus operation on formal loops.

\begin{corollary}[Eliminating the additional positive-degree data]
\label{cor:cy-vanish}
Fix positive integers $s,D$ and suppose $m(\beta)=s d$
for a positive integral degree $d$. If $n_{h,\beta}=0$ for
$1\le d\le D$ and $h\ge 1+sd/2$, the ambient theory and
$\kappa_E$ suffice in every genus for $d\le D$ and in every
degree for $2g-2<s(D+1)$. The same holds if all exceptions
to this vanishing in the stated degrees are supplied.
\end{corollary}
\begin{proof}
For the first assertion apply Theorem~\ref{th:cy-window} with
degree bound $sD$ and arbitrary finite $G$. For the second take
$G=g$. Every positive degree in \eqref{eq:cy-window} then has
$d<D+1$. In both cases the specified values fill the entire
required range.
\end{proof}

\subsection{From the arithmetic genus to a vanishing criterion}
\label{ss:cy-pt}

A genus bound on smooth embedded curves alone would leave out
both multiple covers and more general schemes supporting stable
pairs. We give the precise version of the argument of Liu and
Ruan \cite[\S5.2, Proposition~5.3]{LRbound} that we use.
It only needs a bound in the degrees under consideration.

For this argument let $E$ be a smooth projective Calabi--Yau
threefold with $H^1(E;\Q)=0$ satisfying the Gromov--Witten/stable-pairs correspondence
without insertions. This holds for both examples by
Pandharipande and Pixton \cite[Corollary~2]{PPpairs}. Take
$d$ to be degree for an ample integral class and $D$ a positive integer. Write
\[
 Z_{\rm P}=1+\sum_{\beta\ne0}\sum_{j\in\Z}P_{j,\beta}q^j Q^\beta
\]
for the stable-pair partition function, with $j$ the Euler
characteristic of the sheaf. For the expansion of its logarithm
and the successive extraction of the coefficients see
Pandharipande--Thomas \cite[\S3.4, Lemmas~3.11--3.12]{PT}.
In the convention $-q=e^{\mathrm i u}$ the correspondence gives
\begin{equation}\label{eq:cy-pt}
 [Q^\beta]\log Z_{\rm P}
  =\sum_{k\delta=\beta}\frac1k\sum_{h\ge0}n_{h,\delta}
          R_h\big(-(-q)^k\big),\qquad
             R_h(q)=q^{1-h}(1+q)^{2h-2}.
\end{equation}
Indeed $4\sin^2(ku/2)=2-(-q)^k-(-q)^{-k}$.
The logarithm takes connected contributions. The genus sum for
each label is finite by Doan, Ionel and Walpuski \cite{DIW}.
The correspondence identifies the two sides as rational functions,
so we can expand at $q=0$ even though the change of variables
originally expands at $q=-1$.

\begin{proposition}[A finite degree criterion]\label{pr:cy-pt}
Suppose every pure one-dimensional subscheme $C\subset E$
of degree $1\le d\le D$ satisfies
\[
                    p_a(C)-1\le L(d),
\]
where $L$ is superadditive for sums at most $D$. Then
$n_{h,\beta}=0$ for $h>1+L(d)$ in that range. In particular,
when $m=sd$, a strict bound $p_a(C)<1+sd/2$ throughout this
range suffices for the vanishing in Corollary~\ref{cor:cy-vanish}.
\end{proposition}
\begin{proof}
In a stable pair the image of the section is $\cO_C$ for a
pure curve and the cokernel has finite length. Thus
$j\ge\chi(\cO_C)\ge-L(d)$. In the expansion of the logarithm
each product in degree $d$ still has order at least $-L(d)$,
by superadditivity. Induct on $d$. For $k>1$ in \eqref{eq:cy-pt}
the order is at least $-kL(d/k)\ge-L(d)$ by induction.
After subtracting these terms, the largest $h$ with nonzero
$n_{h,\beta}$ supplies the unique lowest power $q^{1-h}$,
with coefficient $n_{h,\beta}$. This proves the assertion.
For the strict bound take $L(d)=(s/2-1/(2D))d$, using the
half-integrality of $sd/2$ and integrality of $p_a$.
\end{proof}

\subsection{The quintic}\label{ss:cy-quintic}

\begin{theorem}[From six osculating lines to higher genus]\label{cor:cy-quintic}
For a smooth quintic threefold, the count of six lines in
Corollary~\ref{cor:one-six} and the marked graded cup algebra
$\Q[h]/(h^5)$ of $\PP^4$ determine all positive-degree invariants
and classes of Theorem~\ref{th:cy-window} in the union of the ranges
\[
       g\le60\ \text{in every degree},\qquad
       d\le23\ \text{in every genus}.
\]
Here $d$ is hyperplane degree. Neither the value of $\int_{\PP^4}h^4$
nor any positive-degree invariant of the threefold is required as input.
\end{theorem}

We use the inversion and twisting procedure of
\cite[\S4.2, (4.16)--(4.19) and Appendix~A.2, (A.10)]{AFKPS}.
For each target degree $d$ through $23$ we show that every
auxiliary inversion uses stable-pair coefficients in degrees
strictly below $d$. In such a degree we know the curve counts
and can solve the wall-crossing identity
for an invariant of sheaves on a hyperplane section. Twisting
the sheaves by a line bundle transports this answer to the
degree we need. There the formula recovers the missing curve counts.

\begin{proof}
\textbf{The ambient theory and the missing coefficients.}
Section~\ref{ss:quintic-frame} gives $h^{\star5}=y\one$
from the six contacts. The entry of $J$ along the unit and its
recurrence are independent of the scale of integration. Hence
we know the numerical period. The coordinate boundary is
admissible, since its torus potential has five nondegenerate
critical points distinguished by the common value of the five
monomials at unit weights. Invert the period by
Theorem~\ref{th:openmap} and apply Corollary~\ref{cor:finite-closed}.
This recovers the pairing and all genera on $\PP^4$.
Formula~\eqref{eq:cy-rr} now gives $\kappa_E(h)=50$.

Write $H=h|_E$ and set
\[
                C(t)=\frac{t(t+5)}{10}.
\]
By Liu and Ruan \cite[Theorems~1.1 and~1.9]{LRbound},
$n_{h,d}=0$ for $h>1+C(d)$, and a pure curve of degree $d$
has arithmetic genus at most $1+C(d)$. Consequently
$P_{j,d}=0$ for $j<-C(d)$, since the cokernel of the section
of a stable pair has finite length. As $m=5d$, the possible
nonzero entries of \eqref{eq:cy-window} have
\[
                  1+5d/2\le h\le1+C(d).
\]
This interval is empty through $d=19$. Theorem~\ref{th:cy-window}
therefore starts the induction in degree, for arbitrary genus.

Suppose we have determined all lower degrees. Their entire
stable-pair functions are known by exponentiating
\eqref{eq:cy-pt}. This is a finite calculation with rational
functions, since each lower degree needs only the finitely many
genera allowed by Liu and Ruan. At degree $d$ we need only
\begin{equation}\label{eq:cy-pt-strip}
              -\lfloor C(d)\rfloor\le j\le-\lceil5d/2\rceil .
\end{equation}
Indeed the logarithm subtracts products from lower degrees and
the terms for $k>1$ in \eqref{eq:cy-pt} are known. What remains
is $\sum_h n_{h,d}R_h(q)$. Starting with $h=1+\lfloor C(d)\rfloor$
and proceeding downwards, read $[q^{1-h}]$ after subtracting
the terms for larger genera. The leading coefficient of each
$R_h$ is one. This finds all entries of \eqref{eq:cy-window}
at degree $d$. Theorem~\ref{th:cy-window} then runs upwards in
genus at this degree. For the next induction step it suffices
to run up to $1+\lfloor C(d)\rfloor$.

\medskip
\noindent\textbf{The wall-crossing identity in the required region.}
We give the details also for the extensions below. For an integer
$r$ and $C(r)-\Delta\in\Z$, let $\Omega(r,\Delta)$ denote the
Gieseker invariant of pure sheaves with Chern character
\[
         (0,H,B,n),\qquad H\cdot B=5/2+r,\qquad
                         n=5/6+C(r)-\Delta .
\]
Since $\operatorname{Pic}(E)=\Z H$, the support cycle is integral
of multiplicity one. The ideal of the support kills the sheaf
generically and hence everywhere by purity. It is thus the
pushforward of a torsion-free rank-one sheaf on that surface.
A proper nonzero subsheaf has quotient of smaller dimension
with positive Hilbert polynomial, so stability is automatic.
Twisting by $\cO_E(kH)$ preserves stability and sends
$r$ to $r+5k$, increasing $n$ by $k(5/2+r)+5k^2/2$.
This is $C(r+5k)-C(r)$. In particular
\begin{equation}\label{eq:cy-twist}
                  \Omega(r+5k,\Delta)=\Omega(r,\Delta).
\end{equation}

Let $t\ge15$, $j\in\Z$ and put
\[
       \Delta=C(t)+j,\qquad L(t)=\frac{t(t-5)}{30}.
\]
For $0\le\Delta<L(t)$, Feyzbakhsh's Theorem~1 in
\cite[Appendix~A, (A.1)--(A.7)]{AFKPS} gives
\begin{equation}\label{eq:cy-wc}
    P_{j,t}=\sum_{e,\ell}(-1)^a a\,P_{\ell,e}
                    \Omega(t-e,\Delta'),\qquad a=t+e+j-\ell-5,
\end{equation}
where $P_{\ell,0}=\delta_{\ell,0}$ and
\begin{align*}
 0\le e&\le t+5/2+15j/(2t),&
 -\lfloor C(e)\rfloor\le\ell&\le C(t-e)+e+j,\\
 \Delta'&=C(t-e)+e+j-\ell
       =\Delta-\frac{e(t-e-5)}5-(\ell+C(e)).
\end{align*}
Indeed $H^3=5$, $c_2(TE)H=50$, and the sheaf in the summand
has $H\cdot B=5/2+t-e$ and $n=5/6+\ell-j-e$.
The small-degree bound in (A.1) has the same integer parts
as $C(e)$ for $e=0,\ldots,4$, namely $0,0,1,2,3$.
With $x=t/5\ge3$ and $\alpha=-3j/(2t)$, the strict condition
(A.3) is precisely $\alpha>1+x/2$, or $\Delta<L(t)$.

We spell out why the available stability inequality suffices
here, following \cite[(2.40) and Appendix~A, Remark~3]{AFKPS}. In the
$(b,w)$ coordinates of that appendix, C.~Li's inequality
\cite[Theorem~2.8]{CLiStab} applies at integral $b$ for every
$w>b^2/2$. For the class $(-1,0,\beta,-j)$, $H\cdot\beta=t$,
(A.26) requires $w\ge\alpha b-x$ for semistability.
Descend from large $w$ at $b=2$ to any $w$ strictly between
$2$ and $2\alpha-x$. At $b=2$ no object of this class can be
semistable in that interval. Every wall crossed on this path
has equation $w=sb-x$ with $s\ge\alpha$, and every such line
meets the path. In particular the argument needs no assertion
about semistability below the final line away from this path.

To check the possible factors, their positive twisted first
degrees divided by $5$ are integers summing to two at $b=2$,
so both equal one. If the factor of nonnegative rank has rank
$p$ and first class $a_0H$, this gives $a_0=2p+1$. The right
endpoint $b_2$ of the final line in $w>b^2/2$ satisfies
$b_2>x\ge3$, since $\alpha x-x>x^2/2$. Thus (A.29) gives
$b_2p\le a_0$, forcing $p=0$ and $a_0=1$. The two factors
have minimal positive twisted first degree along $b=2$,
so they have no further walls there. By (A.35) the slopes
of the crossed walls are
$s=1/2+(t-e)/5$, giving exactly the upper bound on $e$.
Thus the wall analysis of Appendix~A.7, Lemmas~1 and~2 and
(A.43)--(A.47), uses the rank minus one inequality only
where it is available.

For the other bound, (A.38), take a pure sheaf of character
$(0,H,B,n)$, put $s=H\cdot B/5$, and choose a nearest integer
$b$ to $s$. Its twisted first degree divided by $5$ is one,
the least positive value in the tilted heart. A subobject is
a sheaf by the cohomology sequence. Its torsion-free part, if
nonzero, has slopes greater than $b$, and a subobject of twisted
degree zero would have dimension at most one and inject into
the given sheaf, contrary to purity. Thus every nonzero subobject
has quotient of twisted degree zero and hence infinite tilt slope
when nonzero. This proves tilt semistability for every $w>b^2/2$.
Taking $w$ down to $b^2/2$ in \cite[(2.38)]{AFKPS} gives
\[
              n\le\frac{5s^2}{2}+\frac{5(b-s)^2}{6}
               \le\frac{(H\cdot B)^2}{10}+\frac5{24}.
\]
Together with the stable-pair support bound above, these are
the inequalities needed for \eqref{eq:cy-wc}.

\medskip
\noindent\textbf{Solving the identity in lower degrees.}
The term $e=\ell=0$ occurs since the upper bound on $e$ is
$(t-5)/4+15\Delta/(2t)$ and that on $\ell$ at $e=0$ is
$\Delta$. Its coefficient of $\Omega(t,\Delta)$ is nonzero,
since
\[
             a=t+j-5=\Delta-t(t-5)/10-5<0 .
\]
For $e>0$ one has $e<(t-5)/2$, and $\ell+C(e)\ge0$. Hence
$0\le\Delta'<\Delta$. We also have
\begin{equation}\label{eq:cy-secondary}
 \Delta'-L(t-e)
 \le\Delta-L(t)+\frac{e(5e+25-4t)}{30}<0 .
\end{equation}
The last sign follows from $e<(t-5)/2$ and $t\ge15$.

Fix $20\le d\le27$. For every $j$ in \eqref{eq:cy-pt-strip}
the strict formula applies at $t=d$, since
$1+d/10\le37/10<15/4\le-3j/(2d)$.
For a required $\Omega(r,\Delta)$ choose the largest integer
$t<d$ congruent to $r$ modulo five. Then $d-5\le t<d$, so
$t\ge15$. If $\Delta<L(t)$, use \eqref{eq:cy-twist} and solve
\eqref{eq:cy-wc} at $(t,\Delta-C(t))$ for this invariant.
The new Euler characteristic is integral by the twist calculation.
All stable-pair entries on both sides are known in lower degrees.

Every secondary term with $e>0$, whether from the original
formula or an inversion, admits this procedure. Indeed its new
representative is at least $t-e$ since $t-e<d$, and $L$ is
increasing there. Thus \eqref{eq:cy-secondary} gives the strict
inequality at the new representative. Each inversion decreases
$\Delta$ in the secondary terms, and $5\Delta$ is a nonnegative
integer. This proves termination. Only the original term
$\Omega(d,\Delta)$ can still require an input, and only when
$\Delta\ge L(d-5)$.

For $d=20,21,22,23$ the comparison is
\[
\begin{array}{c|rrrr}
 d&20&21&22&23\\ \hline
 C(d)-\lceil 5d/2\rceil &0&8/5&22/5&32/5\\
 L(d-5)&5&88/15&34/5&39/5
\end{array}
\]
so every required coefficient is recovered. This closes the
induction through degree $23$ in all genera. For $g\le60$ one
has $2g-2<5\cdot24$, so \eqref{eq:cy-window} asks for no further
degrees. This proves the theorem.
\end{proof}

\topic{The first exceptional number}
At $\Delta=0$ only the leading term contributes. This is also
a special case of the one-term formula of Z.-Z.~Wang
\cite[Proposition~3.1]{ZZW}. We obtain
\[
 P_{-30,15}=-20\,\Omega(0,0),\qquad
 P_{-50,20}=35\,\Omega(0,0).
\]
In both cases the displayed coefficient equals the top
Gopakumar--Vafa coefficient. Indeed $C(a+b)>C(a)+C(b)$ for
$a,b>0$ and $C(k a)>k C(a)$ for $k>1$, so neither logarithmic
products nor proper covers reach this power. In particular
$n_{51,20}=-7n_{31,15}/4$. The degree-$15$ entry is already
determined by the ambient calculation. As a check, taking
$m=3,4$ in \cite[(4.1)--(4.2)]{HKMT} for degree
$5m$ gives $-100$ and $175$. Liu and Ruan
\cite[Theorem~1.3]{LRbound} proved these values.
Independently, Y.~Li \cite[Theorem~1.3, (1.1), (1.5)]{YLiWall}
gives $G(21)=54$, $M(21)=37$ and $\Omega_{1,0}=8625$ in the
notation there. At $j=0$ this gives $n_{54,21}=319125$ and
the bound gives $n_{55,21}=0$. All four values also appear
among the modularity predictions of \cite[\S5.2, Table~2]{AFKPS}.
None of these checks enters the induction.

\topic{The genus-two normalization}
Guo, Janda and Ruan \cite[Theorem~1.2]{GJRtwo} gave the
genus-two mirror formula. We can check the first terms without
that formula. Every degree-one or degree-two pure curve has
$p_a\le0$. Indeed the general hyperplane section has length
one or two and imposes independent conditions on linear forms,
so the genus estimate \eqref{eq:cy-hilbert} below gives zero.
Proposition~\ref{pr:cy-pt} with $L=-1$ in these two degrees
kills all positive-genus coefficients there. Since
$[u^2](2\sin(u/2))^{-2}=1/240$, \eqref{eq:all-gv} yields
\[
      N_{2,1}=\frac{2875}{240}=\frac{575}{48},\qquad
      N_{2,2}=\frac{609250+2\cdot2875}{240}=\frac{5125}{2}.
\]
These are standard connected invariants. The double cover
has weight $2/240$ at genus two.

\topic{Further degrees and the inputs for strict inversion}
We record separately what follows from two additional results
on sheaves. This also specifies the finite amount of information
needed from a generating series.

\begin{proposition}\label{pr:cy-quintic-more}
With the data of Theorem~\ref{cor:cy-quintic}, assume the
reflection identity
\begin{equation}\label{eq:cy-reflect}
             \Omega(r,\Delta)=\Omega(-r-5,\Delta).
\end{equation}
Then the two bounds increase to genus $63$ in every degree
and degree $24$ in every genus. If in addition the following
nine values of $\Omega(d,\Delta)$ are given, the bounds
increase to genus $70$ and degree $27$, respectively.
\[
\begin{array}{c|l}
d & \Delta\\ \hline
25&10,\ 11,\ 12\\
26&78/5\\
27&72/5,\ 77/5,\ 82/5,\ 87/5,\ 92/5
\end{array}
\]
The reflection follows from \cite[Theorem~6.6]{SheshII}.
For the nine values it suffices to assume the corresponding
coefficients of the period identity of
\cite[Corollary~12.28]{SheshIII}.
\end{proposition}

\begin{proof}
The symmetry is described after (2.56) of \cite{AFKPS}
and recalled in \cite[p.~6, charge conjugation]{SheshIII}.
The reflection of the second Chern character in
\cite[Theorem~6.6]{SheshII} sends $H\cdot B$ to $-H\cdot B$
and preserves $n$. Since $C(-r-5)=C(r)$, this gives precisely
\eqref{eq:cy-reflect}. Together with \eqref{eq:cy-twist} it
allows us to choose the largest $t<d$ congruent to either $r$
or $-r$ modulo five. In particular $C(t)-C(r)$ is still integral.
For secondary terms this can only enlarge the representative,
so the strict estimate \eqref{eq:cy-secondary} continues to apply.

For the leading term $r=d$, the test is as follows.
\[
\begin{array}{c|r|r|r|c}
d&C(d)-\lceil5d/2\rceil&t&L(t)&
 \#\{\Delta\text{ requiring input}\}\\ \hline
24&48/5&21&56/5&0\\
25&12&20&10&3\\
26&78/5&24&76/5&1\\
27&92/5&23&69/5&5
\end{array}
\]
Indeed $\Delta$ runs downwards in unit steps from the second
column, and only $\Delta\ge L(t)$ remain. This gives the list
in the statement. Without reflection the same test at $t=d-5$
would leave respectively $1,3,5,6$ entries, starting at
$48/5,10,58/5,67/5$ and increasing by one up to the second
column. Applying the degree induction of
Theorem~\ref{cor:cy-quintic} through $24$ and then $27$ gives
the all-genus assertions. The inequalities $2g-2<5\cdot25$ for
$g\le63$ and $2g-2<5\cdot28$ for $g\le70$ give the other assertions.

Finally put $v=-H\cdot B$. In the notation of
\cite[\S2.1, Corollary~12.28]{SheshIII} the required index
and exponent are
\[
 v-5/2\equiv-d\pmod5,\qquad
 \frac{v^2}{10}-n-\frac{25}{12}=\Delta-\frac{55}{24}.
\]
The stability check in the preceding proof identifies the
invariant with the stable one. Thus the asserted period identity
supplies precisely
$[q^{\Delta-55/24}]Z^{\rm GSY}_{-d\bmod 5}$ for each entry,
where the explicit series of Gaiotto, Strominger and Yin
\cite{GSY} is given in \cite[(5.7)]{AFKPS}. One may make these
calculations on a very general quintic and transport the resulting
Gromov--Witten invariants by deformation.
\end{proof}

\topic{The equality case}
If one also uses the special equality formula
\cite[Appendix~A.4, Proposition~1, (A.16)]{AFKPS} at
$(t,j)=(20,-40)$, eight of the nine values suffice.
Indeed $\Delta=L(20)=10$ and the coefficient of
$\Omega(20,10)=\Omega(25,10)$ is $25$. The extra wall adds
$\binom{15}{2}=105$ to the right side of \eqref{eq:cy-wc},
since $\chi(\cO_E(2H))=15$. For $0<e\le15/2$ the correction
$e(5e+25-4t)/30$ in \eqref{eq:cy-secondary} is still strictly
negative. Hence all secondary terms are recovered by strict
inversion from smaller degrees than $25$. Subtracting them
and $105$ from the known $P_{-40,20}$ and dividing by $25$
recovers this entry. The proposition uses only the strict formula.

\topic{Relation to earlier calculations}
The algorithms of \cite{MPquint,ABPZ} already treat the quintic
in arbitrary genus. The genus-$53$ range occurs in direct
integration of the holomorphic anomaly equations
\cite{HKQ,LRbound}, in particular in Guo's Appendix~A to
\cite{LRbound}. See also the conifold gap theorem
\cite[Theorem~2]{CGYZ}. Alexandrov, Feyzbakhsh, Klemm, Pioline
and Schimannek \cite[\S5.2, Tables~2 and~3]{AFKPS} use modularity
to predict invariants near the Castelnuovo bound. They report
direct integration through genus $64$ and expect their boundary
data to suffice through genus $69$. The numerical cutoff $70$
for direct integration with rank-one data was also observed
by Hecht \cite[discussion following (3.12)]{Hecht}. We mention
that withdrawn preprint only for the history of the bound.
For the extension of the
wall-crossing formula to two units of D4-brane charge see
\cite[Appendix~A, Theorem~1]{AFKP}. The CYCLOPS collaboration
\cite[\S5]{Cyclops} announces a determination of the polar
coefficients for this charge on the quintic.

Z.-Z.~Wang \cite[Proposition~3.1, (3.5)--(3.7)]{ZZW} gives
a range in which each stable-pair coefficient comes from one
sheaf invariant and the passage to Gopakumar--Vafa coefficients
requires neither products of smaller degrees nor proper covers.
For the quintic his inequalities in our notation are
\[
 t\ge15,\qquad
 0\le\Delta<\min\{L(t),(t-3)/5\}.
\]
Outside this sufficient range there can still be just one
sheaf invariant. On the quintic Y.~Li \cite[Theorems~1.1--1.3,
(1.1) and (1.4)]{YLiWall} gives the sharp genus bound $G(d)$
and, for $d\ge20$, the first value $T(d)$ of the defect at
which stable pairs can occur outside hyperplanes. Write $u$ for the residue of $d$
in $\{0,\ldots,4\}$. Then
\[
 \epsilon_u=\frac{2u(5-u)}5,\qquad
 G(d)=1+C(d)-\epsilon_u,\qquad T(d)=G(d)-G(d-1).
\]
For $P_{j,d}$ the defect is $i=G(d)-1+j=\Delta-\epsilon_u$.
A stable pair has Euler characteristic at least that of its
underlying curve, so $i<0$ gives zero. For $d\ge20$ and
$0\le i<T(d)$, Li identifies the stable-pair scheme as an
\'etale locally trivial projective space bundle over a moduli
space of sheaves on hyperplane sections. Its invariant is
therefore determined by one sheaf invariant. In our notation
this is $\Omega(d,\Delta)$. Indeed, twist to $r=u-5$ in
\eqref{eq:cy-twist}. The rank-one sheaf on the supporting
surface has degree $H\cdot B+5/2=u$ and, by Riemann--Roch,
Euler characteristic
\[
 n+\frac{50}{12}=5+C(u-5)-\Delta
   =5-\frac{u(5-u)}2-i=h_u-i
\]
with $h_u$ as in \cite[Table~1]{YLiWall}. These are the data
of Li's $\Omega_{u,i}$. In the degrees needed for
Theorem~\ref{cor:cy-quintic}, \eqref{eq:cy-pt-strip} gives
\[
\begin{array}{c|rrrr}
 d&20&21&22&23\\ \hline
 G(d)&51&54&58&63\\
 T(d)&6&3&4&5\\
 \max i=G(d)-1-\lceil5d/2\rceil&0&0&2&4
\end{array}
\]
Thus Li's description covers every potentially nonzero entry
we seek in these four degrees. Our contribution is to determine
the required sheaf invariants, all with first Chern class $H$,
from the ambient theory normalized by loop cohomology.
In the inversion procedure of
\cite[\S4.2]{AFKPS}, estimate~\eqref{eq:cy-secondary} keeps all
auxiliary degrees below the original target $d$. They may
increase from one inversion to the next, but $5\Delta$ decreases
strictly along every sequence of secondary terms. The proof of
Theorem~\ref{cor:cy-quintic} uses neither Li's sharper bound nor
any modularity or gap assumption.

\topic{A nonzero correction in the inversion}
We use Li's bounds here to isolate the correction.
For $P_{-58,23}$ we have $\Delta=32/5>4=(23-3)/5$.
For $r=17,22$ we can twist $\Omega(r,\Delta')$ to $r=-3$.
The sheaf on the surface then has degree two and Euler
characteristic $22/5-\Delta'$. Li's surface inequality
\cite[Theorem~2.3]{YLiWall} bounds this by $h_2=2$.
Hence $\Omega(r,7/5)=\Omega(r,2/5)=0$ for both $r$.

At $(t,j)=(23,-58)$ the only secondary terms allowed in
\eqref{eq:cy-wc} have $e=1$ and $\ell=0,1,2$.
The first vanishes since $P_{0,1}=0$ and the other two by
the surface inequality. Twisting the leading term gives
\[
 P_{-58,23}=-40\,\Omega(23,32/5)=-40\,\Omega(18,32/5).
\]
To recover the latter invariant we use $(t,j)=(18,-35)$,
since $32/5<L(18)$. Now the possible secondary pairs
$(e,\ell)$ are
\[
 (1,0),\ (1,1),\ (1,2),\ (1,3),\ (2,-1),\ (2,0),\ (3,-2).
\]
Since $G(1)=G(2)=0$ and $G(3)=1$, the bound
$\ell\ge1-G(e)$ leaves only $e=1$ and $\ell=1,2,3$.
The last two again give $7/5$ and $2/5$. For $\ell=1$ we
obtain $\Delta'=12/5$ and $a=-22$. Using
\eqref{eq:cy-pt} in degree one, where only genus zero
contributes, gives $P_{1,1}=n_{0,1}=2875$. Thus
\[
 P_{-35,18}=-22\,\Omega(18,32/5)
             -22\cdot2875\,\Omega(17,12/5).
\]
At $\Delta'=12/5$ both degrees $17$ and $22$ lie in Wang's
one-term range. Equation~\eqref{eq:cy-wc} and twisting give
\[
 P_{-35,17}=23\,\Omega(17,12/5),\qquad
 P_{-57,22}=-40\,\Omega(17,12/5).
\]
Eliminating the two sheaf invariants yields
\[
 \begin{aligned}
 P_{-58,23}
   &=\frac{20}{11}P_{-35,18}+5000P_{-35,17}\\
   &=\frac{20}{11}P_{-35,18}-2875P_{-57,22}.
 \end{aligned}
\]
The second expression uses the largest representative below
$23$, as in the proof. To check that the correction is nonzero,
at $\Delta'=12/5$ the degree-two sheaf above has Euler
characteristic $2$, so $\Omega(17,12/5)$ is Li's $\Omega_{2,0}$.
By \cite[Proposition~7.3]{YLiWall} it equals $-1\,218\,500$,
in agreement with \cite[(5.8)]{AFKPS}. The secondary term in
$P_{-35,18}$ is therefore $77\,070\,125\,000$. Neither
expression for $P_{-58,23}$ requires this value as input.

\subsection{Curves on the bicubic}\label{ss:cy-bicubic}

Let $E\subset\PP^2\times\PP^2$ be smooth of bidegree $(3,3)$.
Write $H_1,H_2$ for the two hyperplane classes and
$H=H_1+H_2$. The Segre embedding has hyperplane class $H$.
A curve of bidegree $(a,b)$ has degree $d=a+b$ for this
embedding and $m=3d$ for the reconstruction. We will keep
$(a,b)$ throughout the reconstruction, using $d$ only to
bound the genus.

For Calabi--Yau threefolds of Picard number one, Z.~Liu
\cite[Theorem~1.2]{ZLiu} gives an explicit vanishing bound for
Gopakumar--Vafa invariants in sufficiently large degree.
The bicubic has Picard number two. Here we need a bound for
the arithmetic genus of every pure curve starting in degree one.

\begin{theorem}[A genus bound for the bicubic]\label{th:cy-bigenus}
For every pure one-dimensional closed subscheme $C\subset E$
of Segre degree $1\le d\le23$,
\[
                      p_a(C)<1+\frac{3d}{2}.
\]
There are smooth connected curves of degree $24$ and genus $37$
on $E$.
\end{theorem}

The estimate is tailored to the inequality in
\eqref{eq:cy-window}. We use the Picard group of a very general
surface section, even when $E$ itself is special. This gives
enough control over how a possibly nonreduced curve meets
hyperplanes. We give the details in three steps.

\topic{Separation of finite schemes}
Fix $C$ first. Take a very general hyperplane $\Pi$ in the
Segre space $\PP^8$ avoiding the associated points of $C$.
Put $F=(\PP^2\times\PP^2)\cap\Pi$, $S=E\cap\Pi$ and
$A=H|_S$. Then $F$ and $S$ are smooth,
$K_S=A$, and
\begin{equation}\label{eq:cy-pic}
 \operatorname{Pic}(S)=\Z H_1|_S\oplus\Z H_2|_S,\qquad
 \big(H_iH_j|_S\big)_{ij}=
 \begin{pmatrix}3&6\\6&3\end{pmatrix}.
\end{equation}
Indeed weak Lefschetz gives the assertion on $E$.
For the restriction to $S$ apply the Noether--Lefschetz
theorem of Ravindra and Srinivas \cite{RSNL} to the embedding
of $E$ by $H$. Its adjoint bundle is $H|_E$ and is globally
generated. The matrix follows by intersecting with $3H^2$.
In particular $A^2=18$, every curve on $S$ has degree divisible
by nine, and every divisor has square divisible by three.

\begin{lemma}\label{le:cy-separation}
Every finite subscheme of $S$ of length at most $23$ imposes
independent conditions on quartics in $\Pi$.
\end{lemma}
\begin{proof}
The Segre ring is generated in degree one, and restriction
from the product to $S$ is onto for the line bundles $tH$,
$t\ge0$. Indeed use the Koszul resolution for $H,3H$ and
the vanishing of intermediate cohomology of $\cO(j,j)$ by
K\"unneth. We can therefore work on $S$.

We use the instability argument for higher order embeddings
of \cite{BFS}. Let $L=3A$ and let $Z$ have length $l\le23$.
A failure of surjectivity for $K_S+L$ would give a nonzero element of
$H^1(S,\mathcal I_Z(K_S+L))$. By Serre duality there would be
a nonsplit extension
\[
     0\longrightarrow\cO_S\longrightarrow V
       \longrightarrow\mathcal I_Z(L)\longrightarrow0 .
\]
The torsion-free rank-two
sheaf $V$ has $c_1=L$, $c_2=l$ and $L^2>4l$. By the
Bogomolov inequality it is slope unstable for $A$.
Write its saturated destabilizing subsheaf and quotient as
$\mathcal I_U(L-B)$ and $\mathcal I_{U'}(B)$ for finite schemes $U,U'$.
The slope inequality gives $A\cdot B<A\cdot L/2$. The subsheaf
cannot map into $\cO_S$ by its positive slope. Its map to
$\mathcal I_Z(L)$ therefore gives a nonzero section of $\cO_S(B)$
by taking double duals. Moreover
\[
                    l=(L-B)B+\ell(U)+\ell(U').
\]
If this section has no zeros, the map is a scalar inclusion
$\mathcal I_U(L)\subset\mathcal I_Z(L)$. Hence $\ell(U)\ge l$, forcing
$U=Z$ and splitting the extension. Thus $B$ is a nonzero
effective divisor. Since $AB$ is divisible by nine, we have
$AB=9$ or $18$, since $AB<27$.
In the case $AB=18$ the Hodge index theorem gives
$B^2\le18$, hence $(3A-B)B\ge36$, which is impossible.
For $AB=9$ one has $B^2\le81/18$ and so $B^2\le3$ by
\eqref{eq:cy-pic}. Consequently $(3A-B)B\ge24$, again a
contradiction.
\end{proof}

\topic{Linear spans}
Let $\Gamma=C\cap\Pi$, of length $d$, and let $r$ be
the dimension of its scheme-theoretic linear span.
The following restrictions will also control schemes
supported at very few points.
\begin{lemma}\label{le:cy-spans}
One has $r\ge4$ for $d\ge13$.
If $r=4$ and $d\ge19$, then $\Gamma$ lies on an integral
curve $B\subset S$ of class $H_1|_S$ or $H_2|_S$.
\end{lemma}
\begin{proof}
The threefold $F$ is cut out in $\Pi$ by quadrics, the Segre
minors. The surface $S$ is cut out on $F$ by a cubic.
Every surface on $F$ is a divisor, and its degree is divisible
by three since $\operatorname{Pic}(F)$ is generated by $H_1,H_2$
by Lefschetz and $H_iH^2|_F=3$. Hence there is no plane or
quadric surface on $F$. On a $\PP^3\subset\Pi$ two general
quadrics from the ideal of $F$ therefore meet properly in a
curve of degree four. A general cubic in the ideal of $S$
avoids all its components. Indeed the common zeros of these
cubics are exactly $S$ by taking also linear multiples of
the quadrics, and $S$ has no curve of degree at most four.
B\'ezout gives length at most $12$ on the $\PP^3$.

Now let the span be a $\PP^4$, cut by three independent
hyperplanes in $\Pi$. If the corresponding linear system
on $F$ has no fixed divisor, two general members intersect
in a curve of degree $H^3|_F=6$. As before a cubic cuts
length at most $18$. Otherwise take a fixed prime divisor
of class $xH_1+yH_2$. Both $x,y$ are nonnegative by restricting
to general fibres of the two projections of $F$, which are
lines. The moving residual classes have the same nonnegativity,
so $(x,y)$ is $(1,0)$ or $(0,1)$, since $(1,1)$ would leave
only a one-dimensional space of sections. In the first case
the three equations are the equation of that divisor times
the full space of sections of $H_2$ on $F$. Indeed $H_2$ has
three sections by the restriction sequence from the product,
and they have no common zero. Thus the base scheme is exactly
the fixed divisor, the inverse image of a line. Its intersection
with $S$ is the required $B$. It is integral since it is a
Cartier divisor of degree nine on $S$ and every curve has
degree divisible by nine. The other case interchanges the factors.
\end{proof}

\topic{The Hilbert function}
Write $H_\Gamma(t)$ for the dimension of the restrictions
of degree-$t$ polynomials to $\Gamma$. We use the elementary
hyperplane section estimate
\begin{equation}\label{eq:cy-hilbert}
             p_a(C)\le\sum_{t\ge1}\big(d-H_\Gamma(t)\big).
\end{equation}
Indeed a general linear form is regular on the homogeneous
coordinate ring of $C$. Its quotient maps onto the homogeneous
coordinate ring of $\Gamma$ after saturation. Thus the first
differences of the Hilbert function of $C$ dominate
$H_\Gamma(t)$. Sum from $1$ to $T\gg0$, using
$H_C(0)=1$ and $H_C(T)=dT+1-p_a(C)$. This argument holds in
any projective space and uses neither irreducibility nor
reducedness.

\begin{proof}[Proof of Theorem~\ref{th:cy-bigenus}]
By Lemma~\ref{le:cy-separation}, $H_\Gamma(4)=d$.
Multiplication by a linear form missing the support shows
that the Hilbert function is nondecreasing, so $H_\Gamma(t)=d$
for $t\ge4$. Write its successive differences, starting at
degree zero, as
\[
                 (1,r,x,y,z,0,\ldots).
\]
These are the dimensions of a standard graded algebra obtained
by dividing the coordinate ring of $\Gamma$ by such a linear
form. In particular $d=1+r+x+y+z$ and
\[
        p_a(C)\le x+2y+3z=2(d-1-r)-x+z .
\]
We need only two small cases of Macaulay's growth theorem
\cite{MacHilb}. For $x=0,1,2,3,4$ the respective upper
bounds on $y$ are $0,1,2,4,5$. For $y=0,1,2,3,4,5$ the
bounds on $z$ are $0,1,2,3,5,6$. These follow by raising
each $\binom{a}{j}$ in the degree-two or degree-three binomial
expansion to $\binom{a+1}{j+1}$.

Set $v=z-x$. Failure of the asserted strict bound would imply
\begin{equation}\label{eq:cy-failure}
                       d+2v\ge4r+6 .
\end{equation}
We exclude this first in the only case requiring more geometry.

Suppose $r=4$ and $d\ge19$. By Lemma~\ref{le:cy-spans},
$\Gamma$ lies on the integral curve $B$ of degree nine.
After interchanging factors if necessary, $B$ is the cubic
section of the surface
$T=(\PP^1\times\PP^2)\cap\Pi$ in the Segre embedding.
A quadric vanishing on $\Gamma$ vanishes on $B$, since a
nonzero section there has zero scheme of length $18<d$.
It then vanishes on $T$, since the kernel of restriction
to the cubic section is $H^0(T,\cO_T(-H))=0$.
All forms of bidegree $(2,2)$ on $\PP^1\times\PP^2$ are
restrictions of ambient quadrics, by factoring monomials.
The kernel of their restriction to $T$ consists of the
equation of $\Pi$ times the forms of bidegree $(1,1)$.
Thus $H_\Gamma(2)=3\cdot6-2\cdot3=12$ and $x=7$.
Now $y+z=d-12\le11$. If $y\le5$ the growth bounds give
$z\le6$, and if $y\ge6$ then $z\le5$. Hence $d+2v\le21$,
contrary to \eqref{eq:cy-failure}.

For $r\le1$ the graded algebra is generated by at most one
linear form, so $x,y,z\le r$ and \eqref{eq:cy-failure} is
impossible. For $r=2,3$ one has $d\le12$ by
Lemma~\ref{le:cy-spans}. Thus \eqref{eq:cy-failure} forces
$v\ge1$. The growth bounds then give $x\ge3$, $z\ge4$ and
$y\ge4$, whence $d\ge r+12>12$.

It remains that $r=4$ with $d\le18$, or $r\ge5$ with $d\le23$.
In both cases \eqref{eq:cy-failure} requires $v\ge2$.
If $x\ge5$ then $z\ge7$, so $y\ge6$ and $d\ge r+19$,
impossible in either range. If $x\le4$, the growth bounds
force $x\in\{3,4\}$, $y=x+1$ and $z=x+2$. Substitution in
\eqref{eq:cy-failure} gives $d=r+4+3x\ge4r+2$,
so $x\ge r$ by integrality. This leaves only $x=r=4$ and
$d=20$, already excluded. This proves the strict bound.

Finally cut $E$ by general divisors of classes $H_1$ and
$3H-H_1$. By Bertini the first section is a smooth ample hypersurface
of bidegree $(3,3)$ in $\PP^1\times\PP^2$, hence connected.
The second divisor is very ample, giving a smooth connected
curve. Its degree is $3\cdot9-3=24$ and its canonical class
is $3H$ by adjunction. Thus $2p_a-2=72$.
\end{proof}

\begin{corollary}[Two tangent lines on the bicubic]\label{cor:cy-bicubic}
For every smooth bicubic, the two counts
$h_{2,1,(1,0)}=h_{2,1,(0,1)}=1$ and the marked graded
cup algebras of the planes, even without their integration
maps, determine all the positive-degree invariants
and classes of Theorem~\ref{th:cy-window} in the union of the
ranges
\[
       g\le36\ \text{in every bidegree},\qquad
       a+b\le23\ \text{in every genus}.
\]
\end{corollary}
\begin{proof}
We make explicit how to dispense with the intersection
numbers used in Section~\ref{ss:bicubic}. On factor $j$,
grading gives $H_j^{\star3}=a_j y_j\one$.
As in Section~\ref{ss:quintic-frame}, applying
\eqref{eq:section-recursion} three times gives
$(H_j+lz)^3 J_l=a_j J_{l-1}$. Thus its first regularized
moment is $3!a_j$. Restricting the product period to the
corresponding axis as in the proof of Theorem~\ref{th:vertical}
gives $3\cdot2\cdot1=6$ from the simple contact. Hence
$a_j=1$ for both factors. The recurrences and
\eqref{eq:section-product} determine the full labelled period,
and Theorem~\ref{th:openmap} recovers the list of tangencies.
The coordinate boundary has the product of two torus mirrors.
Each factor has three nondegenerate critical points separated
by its monomials, so the tuples separate all nine points.
Corollary~\ref{cor:finite-closed} gives the pairing and ambient
theory. For both $j$, $c-2H_j$ is ample and \eqref{eq:cy-rr} gives
$\kappa_E(H_j)=36$. Theorem~\ref{th:cy-bigenus} and
Proposition~\ref{pr:cy-pt} imply $n_{h,(a,b)}=0$ for
$1\le a+b\le23$ and $2h-2\ge3(a+b)$. Apply
Corollary~\ref{cor:cy-vanish} with $s=3$ and $D=23$.
The first excluded degree has $m=72$, giving the strict
condition $2g-2<72$.
\end{proof}

In these two examples the classical intersection numbers are
of course available independently. Supplying them gives a shorter
route to the same ambient theory by Section~\ref{sec:all}.
The general proof explains why the scale can be omitted.

\topic{A mixed bidegree in every genus}
A pure curve of Segre degree at most two has arithmetic genus
at most zero by \eqref{eq:cy-hilbert}. As for the quintic,
Proposition~\ref{pr:cy-pt} with $L=-1$ shows that only
genus-zero Gopakumar--Vafa coefficients can occur in these
degrees. There is no proper cover of bidegree $(1,1)$.
Consequently the calculation of Section~\ref{ss:bicubic}
gives the entire series
\[
 \sum_{g\ge0}N_{g,(1,1)}u^{2g-2}
 =\frac{8262}{(2\sin(u/2))^2}
 =8262u^{-2}+\frac{1377}{2}+\frac{1377}{40}u^2+O(u^4).
\]

\topic{The limit of the estimate}
The degree-$24$ curve shows that the strict arithmetic genus
estimate cannot be continued one more degree. Its existence
alone does not imply nonvanishing of a virtual invariant. The
geometric estimate and the multiple-cover argument arose
from the attempt to use the two contact counts in higher
genus. Both arguments also apply when the ambient theory is
obtained by other means.

\hypersetup{bookmarksdepth=1}
\section{The surface pencils and their periods}\label{sec:compact}
Let $S_1,S_2$ be smooth del Pezzo surfaces of degrees $d_1,d_2\ge2$
and put $\rho=20-d_1-d_2$. Choose on each surface any reduced
simple normal crossings anticanonical divisor with a crossing.
Use smooth fibres of the two loop mirrors, allowing independent
curve characters. We call a character smooth when its
fibre is smooth. General characters are smooth even when the
identity character is not. Write $w_i$ for the weighted sums
of the simple-contact functions. Each $w_i$ compactifies to a
rational elliptic surface with a cycle of $d_i$ rational curves
at infinity. Identify the bases by $w_1+w_2=s$. For large $s$
the finite singular sets are disjoint after this identification.
Resolve the compact fibre product by successively blowing up the
component surfaces at infinity and call the result $V$. Write
$\omega=s(\eta_1\wedge\eta_2)/d(w_1+w_2)$ on the affine level.
Use $\tau$ from the two factors together and $u=\tau-c\log s$.

\begin{theorem}[The compact comparison over $\Z$]\label{th:pent}
Let $i:Z\hookrightarrow S_1\times S_2$ be a smooth anticanonical
member.
\begin{enumerate}[(i)]
\item The construction gives a smooth projective Calabi--Yau
threefold $V$ and a locally complete family at general parameters.
The Hodge numbers $(h^{1,1},h^{2,1})$ of $Z$ and $V$ are
$(\rho,\rho+d_1d_2)$ and $(\rho+d_1d_2,\rho)$, respectively.
The form $\omega$ extends to a volume form. On logarithmic sheets
near large radius there is an isomorphism of integral lattices
\[
       K^0_{\rm top}(Z)\ \xrightarrow{\ \sim\ }\ H_3(V,\Z),
       \qquad E\longmapsto \delta_E ,
\]
taking the Euler form to minus intersection. Both groups are free.
For every class one has
\begin{equation}\label{eq:pentcentral}
   \frac{1}{A}\int_{\delta_E}\omega
       =\int_Z \Ga(TZ)\ch_L(E)e^{-i^*T}J^Z(Q,-1),
       \qquad \ch_L=L^{\deg/2}\ch .
\end{equation}
The comparison respects transport, and \eqref{eq:Yukmain} uses
the full compact period vector in all divisor directions.
If the two anticanonical classes are primitive, the quotient by
the ambient lattice is cyclic of order $\gcd(d_1,d_2)$.
Formula~\eqref{eq:index} gives the index in every case.
\item For two degree-five surfaces choose pentagon boundaries
and a free order-five quotient $\bar Z$ of a suitable member as
in Bini--Favale \cite[\S5.4]{BF}. At constant weights on each
pentagon and identity characters there is a free order-five
quotient $\bar V$ of an equivariant resolution. There is an
isomorphism of rank-six lattices
\[
 K^0_{\rm top}(\bar Z)/\operatorname{tors}
                    \ \xrightarrow{\ \sim\ }\ H_3(\bar V,\Z)
\]
with the pairing and period formula of (i) in the two descended
divisor directions. The torsion on the left before passage to
the quotient is $\Z/5$, and the group on the right is free.
The Hodge numbers are $(2,7),(7,2)$ downstairs.
\item The classical data and the moments of orders two, three
and four of the unit-weight pentagon suffice to compute every
genus-zero invariant of $\bar Z$. For instance the genus-zero
multiple-cover numbers of bidegrees $(1,1),(2,2),(3,3)$ are
$20,370,10150$ respectively.
\end{enumerate}
\end{theorem}

In (i) one may use any smooth characters and nonzero weights
as germs with $s$ sufficiently large. Independent characters
supply divisor directions missing from the weights. A turn
$\tau\mapsto\tau+Le$ acts by tensoring with $\cO_Z(-i^*e)$.
To obtain the ambient lattice we join two cut relative cycles.
To complete it we cross an opposite relative cycle of rank
zero in one pencil with a vanishing circle in the other. The
remaining boundary is a sum of tori. Each closes to a solid
torus in the small resolution. Their intersections with the
joins detect the rank and all first Chern classes, which proves
integral surjectivity.

For the blowup of the plane at $k$ points, Auroux, Katzarkov
and Orlov \cite[Construction~1.3 and \S3]{AKO} describe elliptic
mirrors with $k+3$ finite nodal fibres and $9-k$ components
at infinity. Doran and Thompson \cite{DT} study the relation
between del Pezzo surfaces and rational elliptic surfaces with
lattice polarizations. For positive Looijenga pairs, Lai and
Zhou \cite[Theorem~1.8]{LaiZhou} construct a canonical
compactification of the Gross--Hacking--Keel mirror family
with markings. Here we compactify the pencil of a specified
weighted sum of theta functions. We keep its sections and
identify the complement of the sections and the fibre at
infinity for each smooth character (Proposition~\ref{prop:pencils}).

Inoue \cite[\S\S4--5]{Ino} uses families of
Schoen threefolds as proposed mirrors for linear sections of
projective joins. Our compact construction also uses Schoen's
fibre products \cite{Sch}, with the two elliptic surfaces
obtained from the contact filtration. To identify their
relative cycle lattices we use Property~O
and Gamma Conjecture~I for del Pezzo surfaces \cite{HKLY}.
The decay criterion of \cite[Corollary~3.6.9]{GGI} singles out
the structure sheaf, and line bundle monodromy generates the
lattice. This argument applies even when only nearby loop
fibres are smooth. For results on Gamma Conjecture~II see
\cite[Theorem~6.4]{GI} and \cite[Theorem~1.4]{HKLS}.

The calculation of the pentagon in Part~\ref{part:local}
gives an independent identification of the surface lattice.
On the quotient in Theorem~\ref{th:pent}(ii) all integral
comparisons involving $K$-theory use its free quotient, denoted
by $\Kf$. We compare pairings and period maps.

We begin the proof of Theorem~\ref{th:pent} with the two surface
factors. The boundary divisors may fail to span the Picard group.
We work over smooth characters and identify the circle that
will supply the missing classes.

\subsection{Compactifying the loop potential}
Let $S$ be a del Pezzo surface, $c=c_1(TS)$, $d_S=c^2$ and
$D=\sum_{a=1}^rD_a\in|-K_S|$ a reduced simple normal crossings
divisor with a crossing. The components form a cycle of rational
curves by connectedness and adjunction, as in Section~\ref{sec:surface}.
For $r=2$ there are two edges. Put $m_a=cD_a$, so
$m_a\ge1$ and $\sum m_a=d_S$. Write $Y_\chi$ for the loop
mirror with character $\chi$, $w=\sum\lambda_a\theta_a$, and
$\eta$ for the chamber form. We use $I_m$ for a reduced cycle
of $m$ rational curves, including two transverse intersections
when $m=2$.

\begin{proposition}\label{prop:pencils}
The characters with smooth $Y_\chi$ form a nonempty open set.
At every such character and all nonzero weights the pencil of
$w$ compactifies to a rational elliptic surface $R\to\PP^1$ with
$r$ disjoint sections and fibre $F_\infty$ of type $I_{d_S}$.
Deleting $F_\infty$ and the sections recovers $Y_\chi$. Moreover
$\Div_R(\eta)=-F_\infty$. For general weights the finite singular
fibres are $12-d_S$ irreducible nodal curves with distinct values.
\end{proposition}
\begin{proof}
First suppose $r\ge3$, so all nonempty intersections of
components are connected. Use the comparison with curve
coefficients in \cite[Theorem~E]{ILM}, before specialization.
For a surface the wall structure and its product give those of
Gross--Hacking--Keel by \cite[Example~3.14 and Theorem~6.1]{GS2}.
Since $D$ is ample the pair is positive. By
\cite[Corollary~6.11]{GHK} the general fibre over the character
torus is smooth. Numerical and integral curve lattices agree here.

For $r=2$ blow up one crossing by $\pi:\widetilde S\to S$ with
exceptional curve $E$. The reduced total boundary has three
components with connected intersections and supports the ample
class $\pi^*D-\epsilon E$ for small positive $\epsilon$.
The preceding comparisons apply to this positive pair. Take an
upstairs character $\widetilde\chi$ giving a smooth fibre, put
$\xi=\widetilde\chi([E])$ and replace the character by
\[
       \widetilde\chi'(\beta)
          =\widetilde\chi(\beta)\,\xi^{E\cdot\beta}.
\]
The two fibres are isomorphic by boundary grading. Indeed, if
$p,q$ contribute to $l$ in class $\beta$, the contacts with
$E$ satisfy $p_E+q_E-l_E=E\cdot\beta$. Thus sending $\theta_p$
in the new algebra to $\xi^{p_E}\theta_p$ in the old one
preserves products. Since $E^2=-1$, the new character is trivial
on $[E]$ and factors through $\pi_*$. The subdivision comparison
in \cite[proof of Theorem~8.2]{ILM}, as in Section~\ref{sec:trace},
identifies this fibre with the fibre downstairs. This proves
nonemptiness in the two-component case as well.

Use the contact filtration for $D$ itself. With Rees variable
$h$ let $\bar Y$ be the Proj of the Rees algebra, with
$X_a=h\theta_a$. The chart at $h\ne0$ is $Y_\chi$.
The face algebra at $h=0$ is the coordinate ring of the union of the
planes of the consecutive pairs, with one plane for each crossing.
Thus the boundary in Proj is a cycle of $r$ lines. More precisely,
for $r\ge3$ the degree-one generators suffice by lifting leading
terms. For $r=2$ the graded algebra over $\C[X_1,X_2]$ is free
on $1$ and $(X_1X_2,0)$ in the two planes, with the latter
generator of degree two, as in Section~\ref{sec:surface}. Its square is
$X_1X_2$ times itself. Hence the weight-two vertex is absent,
and in both cases $h,X_a$ have no common zero and $\cO(1)$ is
invertible and ample. Each line has degree one. The construction
is projective and flat in families by the same lifts and the
filtered theta basis over the character torus.

The open edges are smooth. At the vertex $X_a=1$ the two
branches have analytic equation
\[
                       xy=h^{m_a}\cdot\text{unit}
\]
in the surface, by the double-locus calculation of
Lemma~\ref{le:old-node}. Indeed
the leading coefficient there is $\chi([D_a])$ after setting
the tangential coordinate to one. This also treats distinct
ends on the same other component. Resolve the vertices by
successive blowups of the singular sections of these local
equations. These descriptions hold locally in the character,
since the changes at a node use a nonzero leading coefficient
and the implicit function theorem. The minimal resolution
inserts $m_a-1$ curves, all with multiplicity one in the divisor
of $h$ in this chart. Indeed in the quotient presentation
$x=u^{m_a},y=v^{m_a},h=uv$ after absorbing a unit, the subdivision
rays have coordinates $(j/m_a,1-j/m_a)$. The resolved cycle has
length $d_S$. Its components are labelled by the edges and the
ordered chains between them. Smoothness of the affine part is
now open by properness of the resolved family.

On $\bar Y$ the form has a simple pole at the generic point of
each line. On an open cone of the Rees family use
$dh/h$ wedged with the relative form of Section~\ref{sec:trace} and
contract by the grading vector field on a degree-one slice.
The specialization of the relative form is
$\pm d\log X_a\wedge d\log X_b$ there, so the residue on the
line is $\pm d\log(X_b/X_a)$. Off the boundary the form is
nowhere zero. The vertex resolutions are crepant and the
pullback boundary is reduced, so the same divisor formula
holds on the resolution. The surface is connected since its
ample boundary is connected and the local rings there are
domains. A component disjoint from the boundary would be
projective and affine of dimension two. The resolution is a
smooth weak del Pezzo surface, hence rational. Indeed $-K$ is
nef and big, giving irregularity zero by vanishing, and the
Kodaira dimension is negative.

The pencil $[\sum\lambda_a X_a:h]$ misses the vertices in its
base locus. On each original line its numerator has a single
simple zero in the open edge. Blow up these $r$ points. The
exceptional curves are sections, the pole fibre is the strict
transform of the cycle, and the exceptional terms in the divisor
of the form cancel. The general member is smooth by Bertini and
connected by Stein factorization and a section. Adjunction gives
genus one. Since $K_R=-F_\infty$ there is no vertical exceptional
curve of the first kind. All these operations work locally in
the parameters. In particular a section adds no finite critical
point, and near each node over infinity the family has local
coordinates $1/w=xy$.

The critical locus over the finite plane is proper over weight
space. Indeed no critical points approach infinity by the same
normal crossings
description, or a finite point of a section by submersivity.
In a fixed fibre a positive-dimensional critical component would
be complete in the affine surface. Thus the critical locus is
finite over weight space. For $r\ge3$ the primitive
theta map is a closed immersion, so the critical incidence
is an open part of its conormal bundle. For $r=2$ it is the
conormal of the smooth branch curve of the double cover, since
the critical equations set the covering coordinate to zero
after completing the square, as in Section~\ref{sec:surface}.
Generic smoothness gives Morse points. Their critical values
are distinct for general weights because the derivatives of
the values are the distinct theta tuples. The singular fibres
are then irreducible nodal curves by relative minimality and
arithmetic genus one. A rational elliptic surface has Euler
number twelve by Noether's formula. Subtracting $e(F_\infty)=d_S$
gives the count.
\end{proof}

Such boundaries exist in every degree from two through nine.
Take the toric boundary for the toric surfaces and the pentagon
of Section~\ref{sec:pentagon} in degree five. In degrees four
and three blow up five and six points respectively in the plane.
With $E_i$ exceptional and $L_{ij}$ the transform of the joining
line, one may take
\[
 (E_1,L_{12},L_{34},L_{15}),\qquad
 (L_{12},L_{34},L_{56})
\]
respectively, choosing a nonconcurrent triangle. Among the
matchings using $L_{12}$ the three intersections of opposite
sides of the quadrangle on the other four points are noncollinear.
In degree two use the inverse image of an ordinary bitangent of
the smooth branch quartic of the anticanonical double plane.
Such a bitangent exists. The 56 exceptional curves give 28 pairs
exchanged by the covering involution, each over a distinct line
since $-K$ has degree one on each curve. At most twelve of the
lines can be hyperflexes, since each contributes two to the
degree 24 inflection divisor (the Wronskian of the plane series).
A line with two ordinary tangencies gives two transverse crossings.
In degree one ampleness rules out a reducible anticanonical member.

\subsection{The integral comparison at a smooth character}
Put $U=R\setminus F_\infty$, $E_b=w^{-1}(b)\subset U$ for
$b\gg0$ real, and $E_b^\circ=E_b\cap Y_\chi$. Use the signed
half-turn form $S(-,-)$ of Section~\ref{sec:pair}, here with
sign $-1$. Write $K(S)=K^0_{\rm top}(S)$ and
$\Psi_S(B)=\Ga(TS)\ch_L(B)$. On a logarithmic sheet put
$\tau=\log\chi+\sum_a(\log\lambda_a)[D_a]$.

\begin{theorem}[Gamma periods for del Pezzo surfaces]\label{prop:surfaceframe}
Let $S$ be a smooth complex del Pezzo surface of degree at
least two, $D$ a reduced simple normal crossings anticanonical
divisor with a crossing, and $\chi$ any character with $Y_\chi$
smooth. For all nonzero weights, on logarithmic sheets there are
integral isomorphisms
\[
 K(S)\longrightarrow H_2(Y_\chi,E_b^\circ;\Z)
       \longrightarrow H_2(U,E_b;\Z),\qquad B\longmapsto A_B ,
\]
taking the Euler form to $S$. Continue the cut along the outgoing
ray for the exponential integral. Then
\begin{equation}\label{eq:surfexp}
 \int_{A_B}e^{-w}\eta
   =\int_S \Psi_S(B)e^{-\tau}J^S(e^\tau,-1).
\end{equation}
These identifications are flat in both weights and characters,
with a turn $\tau\mapsto\tau+L e$ acting by tensoring with
$\cO(-e)$.
\end{theorem}
\begin{proof}
The second map is an isomorphism by excision and the Thom
isomorphism. The relative groups removed are shifted homology
groups of copies of $(\C,\{b\})$ from the sections. Cuts are
equivalent to right half-plane ends by lifting contractions.
For general weights the $12-d_S$ Lefschetz thimbles give a basis
on $U$, by the proper fibration over the finite plane with only
index-two handles relative to a regular fibre. Opposite thimbles
give a dual basis up to signs. The pair with sections is locally
trivial at the ends by Proposition~\ref{prop:pencils}. Thus the
groups and opposite intersection pairing transport, including
through coincidences of critical values. Put
$N=12-d_S=\dim H^*(S;\C)$.

\emph{Comparison of connections.}
Fix a smooth character $\chi$. Write $\Theta=(\theta_a)$ and
consider the exponential module on the
weight torus with top forms modulo
$(d-dw\wedge)\Omega^1(Y_\chi)$ and action
$\partial_{\lambda_a}-\theta_a$, allowing weight coefficients.
By \eqref{eq:graph} this is the restriction of the Fourier
transform of $\Theta_+\cO_{Y_\chi}$ with the indicated sign.
It is simple. For $r\ge3$ use the closed
immersion and simplicity on the connected smooth source. For
$r=2$ the finite double cover is small. Its direct image is the
intermediate extension of the two rank-one summands on the
unbranched open, by the small map theorem and Riemann--Hilbert
\cite{BBD,HTT}. The constant summand transforms to the origin
and the other is simple. Fourier transformation preserves
simplicity by the Weyl algebra isomorphism, and restriction
to the torus preserves simplicity or gives zero, by contracting
submodules along localization.

Exponential integration over the chamber torus $T_0$ divided
by $L^2$ gives a differential functional to germs, nonzero on
$\eta$ by \eqref{eq:moment}. Hence the functional is injective
by simplicity and $\eta$ generates. Its period on this torus is
$\mathcal S_{\pt}(\one)$ of Section~\ref{ss:lift} at $\xi=\chi$.
Every relation on the quantum unit kills this scalar, hence also
$\eta$. Sending $\one$ to $\eta$ thus surjects from the cyclic
submodule of the rational quantum connection generated by the
unit to the rational exponential module.

The target has rank at least $N$. To see this choose general
weights $u$ in the regular locus of the rational module,
avoiding the denominators of a rational derivative basis.
Rotate slightly so the critical values $p_j$ have pairwise
distinct real parts and pairwise distinct imaginary parts,
and use horizontal outgoing rays. The $N$ scalar integrals over
the thimbles, at $\lambda=tu$ with $t\to+\infty$, have leading
terms
\[
               e^{-tp_j}t^{-1}(a_j+O(t^{-1})),\qquad a_j\ne0
\]
by the holomorphic Morse lemma. A relation of germs continues
along the radial line, so independence follows by successive
comparison of the real exponential rates. These integrals give
horizontal functionals by Section~\ref{ss:relative}.
The estimates and differentiation there use only finiteness
of $\Theta$ and of the critical scheme over the weight torus,
both proved above. In particular any fixed number of weight
derivatives can also be computed by inserting the corresponding
polynomials in the $\theta_a$. Thus the rank is $N$, the unit
is cyclic and the rational map is an isomorphism. The resulting
solutions continue on the weight torus by the holomorphic quantum
connection. The scalar identities continue with them by the
integral formula. A flat cycle is determined by its scalar germ.

\emph{Normalization.}
Let $s_\alpha$ denote the vector dual to the row
$\mathcal S_\alpha$ at $\xi=\chi$ for the Poincar\'e pairing,
and $s_j$ the vector of the $j$th thimble. As in
\eqref{eq:gamma-s} and \eqref{eq:gm-sign},
$\partial_{\log\lambda_a}s_\alpha=-M_{[D_a]}s_\alpha$.
With $\mu=G-1$, $G|_{H^{2k}}=k$, and $M_c(u)$ evaluated
at this character and weights $u$,
\[
   y_j=(2\pi)^{-1}t^\mu s_j(tu),\qquad
   y_j'=(-M_c(u)+\mu/t)y_j .
\]
The rational inverse comparison expresses each component by
rational combinations of weight derivatives of the scalar
integral. On a general ray stationary phase therefore gives
$y_j=e^{-tp_j}t^{k_j}(v_j+O(t^{-1}))$, $v_j\ne0$, with integer
$k_j$. Indeed one can use a weight derivative basis invertible
at $u$, hence with only finitely many poles on this line.
The top component already has a nonzero term at exponent zero.
The expansions can be differentiated on smaller sectors and
hold to every order by Taylor expansion in Morse coordinates,
with exponentially smaller tails on the rays. Equating leading
terms gives $M_c(u)v_j=p_jv_j$, so the radial spectrum is simple.

The hypotheses of Lemma~\ref{le:pairing-rigidity} now hold.
In particular, the opposite parallel thimbles give a diagonal
intersection matrix, and small tilts cross no other critical
value by separation of the imaginary parts. Hence $k_j=0$,
the limiting vectors form a basis, and the expansions hold on
$|\arg t|<\pi/2+\delta$ for some $\delta>0$. In dimension two
\eqref{eq:opposite-scalar} reads
\[
  -I(A,B')=\kappa L^{-2}(s_A(\lambda)^\vee,s_{B'}(-\lambda))_S .
\]
The unit period uses the nowhere vanishing $\eta$, so the
opposite Gaussian calculation \eqref{eq:phase-norm} gives
$\kappa(v_j,v_j)_S=1$. Thus, up to orientation signs, the
thimble basis is a common scalar $r_0$ times the normalized
asymptotic basis, with $\kappa r_0^2=1$. Both scalars may still
depend on the character.

\emph{The calibrated pairing.}
Let $\ell=\log\chi$ and $\sigma=\ell+\sum_a(\log u_a)[D_a]$.
For any initial class $\alpha$ put
\[
 y_\alpha(\sigma,t)=(2\pi)^{-1}t^\mu
 P_-(e^{\sigma+c\log t},-1)^*e^{-\sigma-c\log t}\alpha ,
\]
where the adjoint is for the Poincar\'e pairing. This quantum
solution is defined for all $\sigma$, even when the loop mirror
at $e^\ell$ is singular. By the calibration in
\eqref{eq:stokesrad}, at $\sigma=0$ this is the solution of
\cite[(3.4.1)]{GGI} at $z=1/t$. We use the unscaled Gamma
class and the factor $(2\pi)^{-1}$, with no assumption on
an exceptional collection. For the clockwise half-turn
\eqref{eq:clockwise-calibration} gives
\begin{equation}\label{eq:calibrated}
 \mathcal E(\alpha,\beta):=L^{-2}\int_S\alpha^\vee e^{\pi\mathrm i c}\beta
   =\big(y_\alpha(\sigma,t),y_\beta(\sigma,e^{-\pi\mathrm i}t)\big)_S .
\end{equation}
By Gamma reflection and Riemann--Roch,
$\mathcal E(\Psi_S B,\Psi_S C)=\chi_S(B,C)$.

Write $\alpha_j$ for the initial classes of the thimbles.
Let $\mathscr L_\ell$ be the lattice of initial classes of
integral relative cycles. At fixed $\ell$ this lattice is
independent of the weights on their logarithmic cover by the
comparison of connections. The opposite pairing above, applied
after the half-turn, gives
$S(A,B)=\kappa\mathcal E(\alpha_A,\alpha_B)$.
Thus $\mathscr A_\ell=r_0^{-1}\mathscr L_\ell$ is unimodular
for $\mathcal E$ by opposite thimble duality. It is independent
of the choice of sign of $r_0$. For the basis
$\beta_j=\alpha_j/r_0$ of normalized thimble classes,
\[
 e^{tp_j}y_{\beta_j}(\sigma,t)\longrightarrow v_j/r_0,
 \qquad \mathcal E(\beta_j,\beta_j)=1 .
\]
For the second assertion use $t=\mathrm i R$ and
$e^{-\pi\mathrm i}t=-\mathrm i R$ in the common sector above
and let $R\to+\infty$.

\emph{Constancy of the normalized lattice.}
We compare initial classes at different characters without a
choice of paths through the simple-spectrum locus. By grading,
for any divisor direction $a$ one has
$\partial_a y_\alpha=-t M_a(e^\sigma)y_\alpha$.
Thus on a small ball in divisor space a fixed initial class
satisfies
\begin{equation}\label{eq:transportbound}
 \|y_\alpha(\sigma',t)\|
 \le \exp(C|t|\,\|\sigma'-\sigma\|)\,\|y_\alpha(\sigma,t)\|
\end{equation}
by integration on the segment. This holds for every $t$ on the
chosen sheet, with $C$ independent of $t$ and $\alpha$.

At a smooth character choose $u$ as above. The same choice
works for nearby $\ell'$ since the Morse points persist, their
values remain separated and a finite set of covariant weight
derivatives of the unit remains a basis at $u$. Use primes for
the corresponding data and match the values by continuity.
Write $\beta_j=\sum_k a_k\beta'_k$. For $t=\pm\mathrm i R$ the
matrix with columns $e^{tp'_k}y_{\beta'_k}(\sigma',t)$ has
bounded inverse as $R\to+\infty$, since its limit is a basis.
Consequently \eqref{eq:transportbound} gives
\[
 |a_k|\le C'\exp\big(\Re(t(p'_k-p_j))+CR\|\ell'-\ell\|\big).
\]
Here $C'$ may depend on the two endpoints. For $k\ne j$ choose
the sign so that the first term in the exponent is negative.
The distinct imaginary parts at $\ell$ make the exponent at
most $-\eps R$ for all sufficiently close $\ell'$. Hence
$a_k=0$ for $k\ne j$, and self-pairing gives $a_j=\pm1$.
This proves local constancy, without requiring uniform
asymptotic expansions at different parameters.

By Proposition~\ref{prop:pencils} the logarithms of smooth
characters form the complement of a proper analytic subset of
$H^2(S,\C)$, hence a connected set.
Write $\mathscr A$ for the common lattice. Re-expressing a fixed
cycle on the sheet $\ell+Le$ multiplies its initial class by
$e^{Le}$ for $e\in H^2(S,\Z)$. This preserves $\mathcal E$
and hence leaves $\kappa$ unchanged. It follows that
$e^{Le}\mathscr A=\mathscr A$ for every such $e$.

\emph{The structure sheaf from Gamma I and Property~O.}
Hu, Ke, Li and Su \cite[Theorem~1.1]{HKLS} propagate Gamma~I
on a domain where one simple eigenvalue has strictly largest
real part. For the use of line bundle monodromy with Gamma~I
see also \cite[Remark~1.2 and Theorem~3.10]{HKLS}. We give
the local argument using \eqref{eq:transportbound} so as to
compare the distinguished solution at the identity with an
actual thimble on a nearby smooth loop mirror.

By \cite[Theorems~1.1 and~1.2]{HKLY}, $S$ satisfies Property~O
and Gamma Conjecture~I. Thus $M_c(1)$ at $\sigma=0$ has a simple
positive eigenvalue $T_*$ equal to its spectral radius, and
the maximum $b_*$ of the real parts of its other eigenvalues
is strictly smaller. With $\gamma=\Ga(TS)=\Psi_S(\cO_S)$,
\cite[Corollary~3.6.9(2)]{GGI} gives, for some $\lambda_*>b_*$,
\[
                  \|y_\gamma(0,R)\|\le C_0 e^{-\lambda_*R}
                    \qquad(R\ge1).
\]
Only the quantum connection is used at $\sigma=0$.

Choose $b_*<b'<\min(T_*,\lambda_*)$. Take a smooth character
and general weights sufficiently near one that the continuation
$p_*$ of $T_*$ is the only eigenvalue with real part greater
than $b'$, and $C\|\sigma\|<\lambda_*-b'$ in
\eqref{eq:transportbound}. Write $\gamma=\sum_j a_j\beta_j$
at these parameters. On $t=R>0$ the same bounded inverse
argument gives
\[
 |a_j|\le C_1\exp\big(R(\Re p_j-\lambda_*+C\|\sigma\|)\big).
\]
It follows that $\gamma=a_*\beta_*$.
Since $\mathcal E(\gamma,\gamma)=\chi_S(\cO_S,\cO_S)=1$,
we have $a_*=\pm1$. This singles out an integral generator
even if the identity character has no smooth loop fibre.

Now $\mathscr A$ contains every $\Psi_S(\cO_S(e))$ by the
sheet translations. Line bundles generate $K(S)$ integrally.
Indeed the Atiyah--Hirzebruch filtration has free even graded
pieces on this rational surface. Differences $\cO_S(e)-1$
lift the divisor classes, and the product of two such
differences with intersection one gives the point class.
Use a pulled-back line twice on a blowup of the plane, or
the two rulings on a quadric. The Euler form is unimodular
by the rank--point pair and the negative divisor form.
Thus the inclusion $\Psi_S(K(S))\subset\mathscr A$ is equality
by determinants, and $\mathscr L_\ell=r_0\Psi_S(K(S))$.

\emph{Primitivity of the chamber torus.}
It remains to fix $r_0$. The torus $T_0$ has initial class
$L^2\pt=\Psi_S(\cO_{\pt})$ by the normalized trace and cyclicity.
It is primitive even in relative homology. In fact, put
$B=R\setminus Y_\chi$. The exact sequence
\[
 0=H^1(R,\Z)\longrightarrow H^1(B,\Z)
 \longrightarrow H_c^2(Y_\chi,\Z)\longrightarrow H^2(R,\Z)
\]
has $H^1(B,\Z)=\Z$ from the cycle graph, with the sections
adding only leaves, and $H^2(R,\Z)$ free. Under duality the
image of a generator is $T_0$ up to sign. To see this take an
annulus in an original line near one endpoint, avoiding the
section. The relative one-class across the annulus, extended by
zero, generates the cohomology of the graph since a circuit
crosses it once. Extend to a tubular neighborhood and take the
connecting class by cutting off in the normal radius. It is
represented by the wedge of a radial bump one-form of integral
one across the annulus with the derivative of that cutoff. Its dual
is the product of the core circle and a normal circle. In the
Rees coordinates this gives the chamber torus. Indeed the ratio
$X_b/X_a$ and the normal parameter $h/X_a$ change the two angular
coordinates by a unimodular matrix. The annulus is taken away
from the vertex so that the resolution does not affect it.
Finally $H_2(E_b^\circ)=0$ and $H_1(E_b^\circ)$ is free, so the
absolute group embeds primitively into the relative group.
Primitivity of $\cO_{\pt}$ in $K(S)$ now gives $r_0=\pm1$.
Thus $\kappa=1$ and \eqref{eq:calibrated} identifies $S$ with
the Euler form.

\emph{Variation of the character.}
The exponential integrals of locally transported classes vary
continuously in the character. One may first transport compact
cuts in the family of pencils with sections. In the exterior
lift radial scaling using the coordinates $1/w=xy$ at a node,
or one pole coordinate elsewhere, tangent to the sections,
and patch on the compactification. Flow derivatives and inverse
distances to the boundary grow at most exponentially in $\log|w|$
on compact parameter sets, so the exponential factor gives a
uniformly integrable bound. Now take $N$ nearby weight evaluations
which distinguish the scalar quantum solutions at a fixed
character. They exist by cyclicity and remain independent for
nearby characters. Solving this finite system makes each initial
class continuous. It lies in the fixed discrete lattice just
computed and is therefore locally constant on logarithmic sheets.
After transport to the sheet translated by $Le$, reading the
class back on the starting sheet multiplies it by $e^{-Le}$.
This is the inverse of the change of sheet for a fixed cycle.
This proves the theorem.
\end{proof}

\topic{Normalization of the mirror Gamma identity}
Fang, Wang and Zhou \cite[Conjecture~1.1]{FWZ} ask for cycles
whose oscillatory integrals are the Gamma central charges.
Their Theorem~1.5 proves a leading asymptotic formula in degrees
at least three. Here we obtain an equality of functions for
every class on the specified loop mirrors, including in degree
two. We give the change of convention explicitly, since the
grading contributes a scalar away from $z=1$.

\begin{corollary}[Surface central charges]\label{cor:surface-z}
Under the hypotheses of Theorem~\ref{prop:surfaceframe}, set
$G|_{H^{2j}}=j$, $\mu=G-1$ and $z^c=\exp(c\log z)$. For $z>0$
one has
\begin{equation}\label{eq:surface-z}
 \int_{A_B} e^{-w/z}\eta
   =\int_S z^c e^{-\tau}\Psi_S(B)\,
                      z^G J^S(e^\tau,-z).
\end{equation}
On a ray $\tau=\omega\log t$ this gives the identity in
\cite[Conjecture~1.1]{FWZ} at $z=1$ for these mirrors. With
$z^{-\mu}$ acting on the entire insertion as in the A-model
formula of \cite[\S1.1]{FWZ}, their central charge equals
$z^{-1}$ times the left side of \eqref{eq:surface-z}.
For the pentagon at positive weights and trivial character,
$B=\cO_S$ is represented by the positive quadrant in the
Laurent chart. This gives \cite[(3.3)]{IriLap} there.
\end{corollary}
\begin{proof}
Replace $\lambda_a$ by $\lambda_a/z$ with $\chi$ fixed. The
divisor parameter changes from $\tau$ to $\tau-c\log z$ since
$\sum_a[D_a]=c$. A positive rescaling keeps the outgoing ray
and transports the relative class by moving the cut along its
regular end. We may choose the cut beyond all critical values
during the rescaling. Hence \eqref{eq:surfexp} computes the
left side of \eqref{eq:surface-z}. In class $\beta\ne0$ the
$H^{2j}$ component of $J^S(Q,-z)$ has power $z^{-c\cdot\beta-j}$.
Indeed pairing against degree $4-2j$ requires
$2-j+k=c\cdot\beta$ for the term $\psi^k$, which comes with
$(-1)^k z^{-2-k}$. Including the constant term gives
\[
 J^S(e^{\tau-c\log z},-1)=z^G J^S(e^\tau,-z).
\]
This proves \eqref{eq:surface-z}. In the convention including
the divisor exponential one uses
$z^G(e^{-\tau/z}J^S)=e^{-\tau}z^G J^S$,
as in \cite[(3.3) and Remark~3.5]{IriLap}.

For $A=z^c e^{-\tau}\Psi_S(B)$, complementary degrees on a
surface give
\[
 \int_S A\,z^G J^S=z\int_S (z^{-\mu}A)\,J^S .
\]
On the stated ray $e^{-\tau}=t^{-\omega}$ and the coefficient
of class $\beta$ carries the weight $t^{\omega\cdot\beta}$.
Expanding the last integral by the descendant definition of
$J^S$ gives precisely the A-model expression in \cite{FWZ}.
For example the constant term for the point sheaf on the
oscillatory side is $L^2$, whereas the insertion with
$z^{-\mu}$ gives $L^2/z$. Finally Theorem~\ref{th:gamma-pentagon}
identifies $A_{\cO_S}$ with $\{x,y>0\}$ and the form there with
$d\log x\wedge d\log y$. The identifications agree since the
scalar period germ determines the relative class by cyclicity
in the proof of Theorem~\ref{prop:surfaceframe}. The Laurent
potential has positive coefficients and its support contains
the four exponents of $x,y,x^{-1},y^{-1}$, so zero is interior
to its Newton polygon. The five boundary classes are an
integral basis, so their real logarithms give all real divisor
parameters. This proves the last assertion.
\end{proof}

You \cite[Theorems~1.7, 1.9 and~1.10, Remark~1.11]{YouG}
obtained point and structure-sheaf identities in a relative
mirror construction and discussed transport to line bundles.
Theorem~\ref{prop:surfaceframe} determines the whole lattice
and its pairing even when the boundary classes alone do not
span. The proof uses the known Gamma Conjecture~I and
Property~O on the surface to calibrate the comparison.
Identifying a prescribed real representative of the
structure-sheaf class is a further assertion, made here for
the pentagon.

\subsection{The circle at infinity}
Write $\partial B$ for the boundary of $A_B$ in the compact
elliptic fibre $E_b$. The next calculation is independent of
the divisibility of $c$ in the Picard lattice.

\begin{lemma}\label{lem:circle}
An oriented vanishing circle $a$ of any node at infinity can
be chosen so that
\[
            \partial B\cdot a=\rk B .
\]
For $\rk B=0$ the boundary is a multiple of $a$, of absolute
multiplicity $|c\,c_1(B)|$. The same assertion holds after
transport to an opposite cut.
\end{lemma}
\begin{proof}
The vanishing circles in a smoothing of a polygon are parallel
primitive curves. Cutting any one neck leaves the smoothing
connected. Monodromy around infinity is a product of $d_S$
Dehn twists along them, as follows also by following $xy=t$
in each neck. Thus $|\gamma\cdot T_\infty\gamma|
=d_S|\gamma\cdot a|^2$. By Lemma~\ref{lem:seifert} in dimension
two, applied to the surface pencil, and Theorem~\ref{prop:surfaceframe},
\[
 \partial B\cdot\partial C
   =\chi_S(B,C)-\chi_S(C,B)
   =\rk B\,(c\,c_1(C))-\rk C\,(c\,c_1(B)).
\]
Rotating all weights once rotates the cut once on the fixed
pencil in the opposite direction. Its action on $K(S)$ is
tensoring by $K_S$. Taking $B=\cO_S$ and $C=K_S$ gives absolute
intersection $d_S$, so $\partial\cO_S\cdot a=\pm1$.
Rank-zero boundaries pair trivially with one another and span
a line, since $\partial K_S-\partial\cO_S$ is nonzero. This
difference lies on the vanishing line by the twist formula.
The assertions follow by taking the indicated orientation.
\end{proof}

\subsection{Two lists of moments for a product of surfaces}
For a product of del Pezzo surfaces as in Theorem~\ref{th:pent},
the smooth-character comparison reduces the input of
Corollary~\ref{cor:finite} to two one-variable lists. For
$e_i\in H^2(S_i,\Z)$ put
\[
 \mu_{i,m}(t_i)=\eps_{t_i^{e_i}}\left(
              \left(\sum_a\theta_{i,a}\right)^m\right),
 \qquad t_i^{e_i}(\beta)=t_i^{e_i\cdot\beta}.
\]
Here $t_i$ is a variable and all weights are one. Let
$A(x_1,x_2;t_1,t_2)$ be the scalar in \eqref{eq:Imain}
with $y^{(\beta_1,\beta_2)}=\prod_i
 x_i^{c_i\cdot\beta_i}t_i^{e_i\cdot\beta_i}$.

\begin{corollary}\label{cor:axes}
Fix the two degrees and the classical section data of
Corollary~\ref{cor:finite}. For $e_i$ outside a finite union of
proper rational hyperplanes, the two coefficient lists
\[
 [x_i^m]A\big|_{x_{3-i}=0}=\mu_{i,m}(t_i),\qquad
 1\le m\le (12-d_i)(21-2d_i)\le170
\]
determine all genus-zero invariants of $Z$ by numerical class
up to compatible marked isomorphism. One may instead use the
two lists of moments in independent boundary weights at
$\chi=1$ through the same orders if both loop surfaces at
$\chi=1$ are smooth.
\end{corollary}
\begin{proof}
By \eqref{eq:section-product} and \eqref{eq:moment}, regularizing
the product of the two scalar series gives
\[
 [x_1^m x_2^n]A=\binom{m+n}{m}
                 \mu_{1,m}(t_1)\mu_{2,n}(t_2).
\]
For one surface let $\Delta_i$ be the discriminant of the
characteristic polynomial of quantum multiplication by $c_i$
on even cohomology. It is a Laurent polynomial on the numerical
character torus by finiteness of the small product. Choose a
smooth character $\chi$ and general weights $\lambda_a$.
At the numerical parameter
\[
       \beta\longmapsto
       \chi(\beta)\prod_a\lambda_a^{[D_a]\cdot\beta}
\]
the proof of Theorem~\ref{prop:surfaceframe} identifies the
eigenvalues with the distinct critical values. Thus $\Delta_i$
is nonzero. Exclude the hyperplanes $e_i\cdot(\beta-\beta')=0$
for distinct exponents in its support. The powers of $t_i$
in $\Delta_i(t_i^{e_i})$ are then distinct, so this Laurent
polynomial is nonzero at some $t_i\in\C^\times$. This verifies
the spectral hypothesis of Theorem~\ref{th:finite} for the list
$(c_i,e_i)$, coefficients $(1,0)$ for $c_i$ and marked weights
$(1,t_i)$. That theorem concerns the quantum product and needs
no smoothness of the loop surface at the specialized character.
The corresponding series has coefficients
$z_0^m\mu_{i,m}(t_i)/m!$, with $z_0$ the weight of $c_i$.
Its bound for dimension two and even Betti number $12-d_i$
is the stated one. The volume is $d_i$.

For the alternative input the hypotheses of Theorem~\ref{th:surface}
hold. Apply Theorem~\ref{th:finite-integral},
which recovers even the integration scale for an admissible
boundary. Either procedure recovers the small unit columns of
the factors in every numerical class. Their tensor product and
Theorem~\ref{th:jets} for the threefold give the conclusion.
\end{proof}

In Theorem~\ref{th:vertical}, the numerical labels are retained
directly in the contact counts. Here a single exponent
$e_i\cdot\beta$ in addition to $c_i\cdot\beta$ suffices on each
factor. At equal weights with both characters trivial the period
can lose classes. Section~\ref{sec:compute} treats the invariants
that survive for a pair of pentagons.

\section{Extending the comparison to the full lattice of compact cycles}\label{sec:saturation}
We prove Theorem~\ref{th:pent}(i). The compactification has two
roles. It determines the rank and torsion of middle homology,
and it provides the fillings needed to extend the lattice of
joined cycles integrally.

\subsection{The compact threefold}
Use subscripts $1,2$ for the two surfaces of
Section~\ref{sec:compact}, with degrees $d_i$, Picard ranks
$\rho_i=10-d_i$, anticanonical classes $c_i$ and pencils
$w_i:R_i\to\PP^1$. Set $\rho=\rho_1+\rho_2$,
$M=S_1\times S_2$, $c=c_1+c_2$ and $W=w_1+w_2$ on
$U_1\times U_2$. Write $u=w_1,v=w_2$ locally in the discussion
of the base. Identify the bases by $v=s-u$, initially for
$s$ real and sufficiently large. Thus the finite singular sets
are disjoint after identification. Write $V_0$ for the compact
fibre product and $X$ for its part over the finite plane.

The only singularities of $V_0$ are $d_1d_2$ ordinary double
points, the pairs of nodes at infinity. At each one the equation
is $xy=zw$ with $xy=1/u$ after absorbing a unit in the second
pencil. A product of components through the node is locally a
ruling plane. Blowing up its ideal, for instance $(x,z)$,
replaces the node by a $\PP^1$ and is an isomorphism elsewhere
near it, as seen in the charts of $[x:z]$. Blow up strict
transforms of the component surfaces in succession. At a resolved
node the later centres are Cartier. This gives a projective small
resolution $V$ as in Schoen's construction \cite{Sch}. Here both
$d_i\ge2$, so the two local branches in either factor are distinct
global components. The construction works in families with the
components labelled. Put $D_\infty=V\setminus X$.

The meromorphic four-form
\[
                 \frac{\eta_1\wedge\eta_2}{W-s}
\]
has divisor $-V_0$ on $R_1\times R_2$. Its residue pulls back
to a volume form $\widetilde\omega_s$ on $V$ since the resolution
is small. Indeed it has neither poles nor zeros in codimension
one. The same construction gives a relative volume form over
the smooth parameter locus. For the period comparison we use
$\omega=\omega_s=s\widetilde\omega_s$. This normalization is
holomorphic through a regular value $s=0$ and vanishes there.
The divisor sequence for $V_0$, Serre
duality and rationality of the factors give
$H^1(\cO_V)=H^2(\cO_V)=0$, using rationality of ordinary double
points. Every finite fibre has Euler number zero since one
factor is smooth. Infinity contributes $d_1d_2$ before resolution
and each node contributes one more, so $e(V)=2d_1d_2$.

The local vanishing of the following class also follows from
\cite[Theorem~6.4 and Remark~6.5]{Don}. We give a filling in
each ruling to control intersections with the other chains.

\begin{lemma}[A torus at a pair of nodes]\label{lem:solid}
Over a point sufficiently near infinity the product of the two
vanishing circles bounds in $V$ over a radial segment to infinity.
\end{lemma}
\begin{proof}
Write $xy=zw=t$ at the chosen pair and use the ray $t<0$.
The vanishing torus has all four moduli equal to $\sqrt{|t|}$.
In the small resolution with coordinate $\zeta=z/x$ its sweep
closes to the solid torus
\[
    |x|\le\epsilon,\quad |\zeta|=1,\qquad
    y=-\bar x,\quad z=\zeta x,\quad w=-\bar x/\zeta .
\]
At $x=0$ this parametrizes a circle of the exceptional curve.
The other ruling interchanges $z,w$. Multiplying by constant
phases treats every ray. Changing representatives of the two
circles in a smooth fibre adds a boundary there.
\end{proof}

\subsection{Integral topology of the compactification}
The same solid torus controls a possible torsion contribution
to the middle homology. We include the calculation since the
integral extension will use Poincar\'e duality on the compact
threefold.

\begin{proposition}\label{lem:b3}
The threefold $V$ is simply connected and $H_3(V,\Z)$ is free.
The Hodge numbers $(h^{1,1},h^{2,1})$ of $Z,V$ are respectively
\[
                  (\rho,\rho+d_1d_2),\qquad
                  (\rho+d_1d_2,\rho).
\]
Integrally $H^2(V)$ is generated by the pullbacks of $H^2(R_i)$
and the $d_1d_2$ component divisors at infinity. The relations
identify each individual component pullback with its row or
column sum.
\end{proposition}
\begin{proof}
We may first use general weights. The finite critical points of
$W$ on $U_1\times U_2$ are pairs of Morse points. The sums of
critical values are distinct after a general scaling of one
factor. Relative to $X$ the product is obtained up to homotopy
by attaching cells of real dimension four. Here are the details
about nonproperness needed for this application of Lefschetz
theory. Off small neighborhoods of the critical pairs, lift
translations in a regular factor and patch using a partition of
unity. Outside a compact set use only factors with value outside
a fixed disk containing their critical values. Over a path of
bounded length each projected value varies by at most that
length. Properness of $U_i\to\C$ then prevents escape in finite
time. Thus one can contract the right half-plane to $s$, retract
to a strip in $\Re W$ containing all critical points, and use
the Morse deformation of $-\Re W$ between the two ends. In the
Morse balls the index is four. This gives the assertion and,
in dimension two for a single pencil, the corresponding
attachment of two-cells to a compact elliptic fibre.

In particular $\pi_1(X)\simeq\pi_1(U_1)\times\pi_1(U_2)$.
Taking a section in the other factor embeds each $U_i$ into
$X$, inducing the indicated factor since the map to the other
space factors through $\C$. These embeddings extend to $R_i$
inside $V$ since the sections avoid the nodes. The $R_i$ are
simply connected and $\pi_1(X)\to\pi_1(V)$ is onto by general
position. Thus $\pi_1(V)=1$.

Let $k$ be $\Q$ or any prime field $\mathbb F_p$ and put
$\epsilon_i=\dim_k H^1(U_i;k)$. The homology of the finite
fibre surjects in degree one onto that of $U_i$. The boundary
of the structure sheaf dies and has intersection one with
$a_i$ by Lemma~\ref{lem:circle}. Hence $\epsilon_i\le1$, and
if it is one the circle $a_i$ generates $H_1(U_i;k)$.
Over $\Q$ both dimensions are zero by the two boundaries with
intersection of absolute value $d_i$.

By the cell calculation and K\"unneth,
\[
 H^2(X;k)=H^2(U_1;k)\oplus H^2(U_2;k)
                \oplus\big(H^1(U_1;k)\otimes H^1(U_2;k)\big).
\]
For a class from $V$ the last summand vanishes. Indeed the two
first summands vanish on $a_1\times a_2$, the last is detected
by this torus if nonzero, and the torus bounds by
Lemma~\ref{lem:solid}. The two other components are isolated by
pullback along the embeddings using sections. Each therefore
lies in the image from $R_i$, and each such image occurs by
pullback along $V\to R_i$. The dimension of this image is
$10-d_i+\epsilon_i$ by the pair sequence, since
$H^2(R_i,U_i;k)=H_2(F_{\infty,i};k)=k^{d_i}$ and $H^1(R_i;k)=0$.
By duality with supports,
$H^2(V,X;k)=H_4(D_\infty;k)=k^{d_1d_2}$, freely generated by
the components. Its kernel in absolute cohomology has dimension
$\epsilon_1+\epsilon_2$ by the pair sequence and $H^1(V;k)=0$.
Consequently
\[
             \dim_k H^2(V;k)=20-d_1-d_2+d_1d_2
\]
over every one of these fields. Since $H_1(V,\Z)=0$, universal
coefficients identify $H^2(V;k)$ with $\operatorname{Hom}(H_2(V,\Z),k)$.
Equality of the dimensions excludes $p$-torsion in $H_2(V,\Z)$
for every prime $p$. Universal coefficients in degree three and
integral duality now give torsion-freeness of $H_3(V,\Z)$.

Over $\Z$ the two $H^1(U_i)$ vanish. Integral K\"unneth in
degree two has no Tor terms, so the same section argument gives
the asserted generators. The vertical classes inject for each
surface and for $V$ by the pair sequences. A relation first
restricts to zero on $X$, so each surface class in it is
vertical. Subtract its row or column identities. The remaining
vertical relation vanishes by injectivity. The row and column
identities are independent because their projections to the
surface summands are independent. These calculations persist
at special weights by smooth proper deformation of the labelled
resolutions, keeping the finite critical sets disjoint.

The Hodge numbers of $V$ follow from its Euler number. For $Z$,
weak Lefschetz gives $\pi_1(Z)=1$, $H^2(Z,\Z)=H^2(M,\Z)$
and $H^1(\cO_Z)=H^2(\cO_Z)=0$. Adjunction gives the Euler
characteristic computed by Bini and Favale
\cite[Theorem~3.1]{BF},
\[
 \chi_{\rm top}(Z)=\int_M(c\,c_3(TM)-c^2c_2(TM))=-2d_1d_2 .
\]
This proves the remaining assertions.
\end{proof}

\subsection{Joining two relative cycles}
We describe a chain on the common affine part of $V$. In this
subsection $A,B$ also denote the cut chains for classes on the
two surfaces, with the sections deleted. Write $s=2b$ and choose
cores with $\Re u,\Re v<b$ except at the respective boundaries
$u=b,v=b$, by taking $b$ large and appending real collars.
The pencils in the exterior half-planes are fibrations of pairs
with the sections. Use a trivialization there for transport,
denoted by a subscript on a boundary. Form the closed chain
\begin{equation}\label{eq:join}
 \delta(A,B)=
   \bigcup_{p\in A} \{p\}\times(\partial B)_{s-u(p)}
       \ +\
   \bigcup_{q\in B}(\partial A)_{s-v(q)}\times\{q\}.
\end{equation}
Here the unions mean pushforwards of product chains. Use the
factor order on both pieces. Their common boundary cancels.

\begin{lemma}\label{lem:product}
The join is the boundary at $s$ of the relative product for $W$.
It is compatible with parameter transport. On relative products
the signed half-turn pairing is the product of the two surface
pairings.
\end{lemma}
\begin{proof}
For exterior lifts of the sum use the lifts in the proof
of Proposition~\ref{lem:b3}, now tangent to the sections.
Such lifts exist by properness and submersivity on the sections.
Thus cuts for the sum identify with half-plane ends. For transport
in parameters first trivialize the compactified pencils with
the sections, preserving the base coordinate near infinity.
This is possible at nodes by the local family $1/w_i=xy$.
The changes of the finite values are bounded on compact parameter
sets. Correct their sum in the exterior by the translation lifts.

Append radial collars to both chains. On each extended chain
the real part of the potential is bounded below with compact
sublevels. Truncate both at $R$ so large that the two terminal
faces of the product lie in $\{\Re W\ge s\}$. Further truncation
changes the chain only in the end. Using the same construction
for homologies of the two cuts proves well-definedness. The
bounds can be chosen uniformly along compact paths, including
the half-turn with rotating end directions.

The product of the two collars from $b$ to $R$ already lies in
the end. For the remaining collar over $p\in A$ change its
endpoint from $R$ to $s-u(p)$ by the straight segment in
$\Re v\ge b$, extending the fibre chain using the trivialization.
The terminal sweep stays in $\Re W\ge s$, as does the change
over $\partial A$. Do the same over $B$. The collars now shrink
to zero at the seam and the resulting boundary is
\eqref{eq:join}. The first face has positive sign because the
outward coordinate passes two real directions.

For intersection with an opposite product all intersections
are in a compact set by the separate real-part bounds. Truncate
beyond it with both end faces separated from the opposite chain
and perturb in each factor. Exchanging two real two-planes
contributes sign $+1$, and the sign for complex dimension four
is the product of the two signs for surfaces.
\end{proof}

\begin{proposition}\label{prop:ambient}
Let $K=K^0_{\rm top}(Z)$, $H=H_3(V,\Z)$ and
$P=i^*K^0_{\rm top}(M)$. The joins give an isometry
\[
        (P,\chi_Z)\ \longrightarrow\ (H,-I_V),\qquad
             i^*(A\boxtimes B)\longmapsto\delta(A,B)
\]
onto a finite-index subgroup, satisfying \eqref{eq:pentcentral}.
\end{proposition}
\begin{proof}
The exponential integral of the product at scale $a>0$ is the
product of the two integrals in \eqref{eq:surfexp} with weights
scaled by $a$. Equivalently it is \eqref{eq:allrows} for $k=1$
and $\alpha=\Ga(TM)\ch_L(A\boxtimes B)$ by
\eqref{eq:section-product}. The logarithmic parameters together
give $\tau$ and scaling adds $c\log a$.

We detail why this is the exponential integral used by the cut
formula of Section~\ref{sec:inverse}. Each chain is a compact core with
a radial end on which volumes grow at most polynomially in the
cutoff by the logarithmic lifts on $R_i$. The product converges
absolutely with the exponential factor. Truncate it at
$\Re W=r$ for $r$ large. On the terminal face $\Im W$ stays
bounded, since each summand is real on its collar. Push this
face vertically to $W=r$ using the exterior lifts. Its sweep
and the face have at most polynomial volume in the compact
models, with polynomial bounds on inverse distances to the
deleted divisors. Indeed on each of the two single collars the
terminal radial coordinate is $r$ minus a bounded smooth function
on the other core. On the double collar the two radial coordinates
add to $r$ and no correction is needed. Vertical changes of bounded
length on the single collars are lifted in the large factor by
the logarithmic lifts divided by its value. These estimates also
hold after resolving the graph of the sum at infinity. The
change of model is algebraic and an isomorphism on the affine
open, so take maxima of its derivative norm and the new inverse
boundary distances on the compact sets cut out by the old
polynomial bounds, using semialgebraic growth.
Continuing the corrected face radially on the resolved graph
therefore adds an integral bounded by a polynomial in $r$ times
$\int_0^\infty e^{C\ell-ar e^\ell}\,d\ell$. This and the vertical
correction tend to zero. The resulting relative class is the
product above, by truncating first at a still larger rectangle.
Thus the cut Mellin formula applies to this product. Differentiating
the cut period by $s\partial_s$ as in Section~\ref{sec:pair}
gives the period on \eqref{eq:join}. Gamma adjunction and
\eqref{eq:mainQL} give exactly \eqref{eq:pentcentral}.

Exterior products generate $K^0_{\rm top}(M)$ by K\"unneth.
For two such classes $E,F$ the last lemma and
Lemma~\ref{lem:seifert} give
\begin{equation}\label{eq:ambientform}
 -I_V(\delta_E,\delta_F)
      =\chi_M(E,F)-\chi_M(F,E)=\chi_Z(i^*E,i^*F),
\end{equation}
where the subscripts on the left temporarily denote the joins
before passing to the restriction. The last equality uses the
divisor sequence and Serre duality in dimension four.
Intersection is unchanged since the chains are compact in
the common open.

The integral cohomology of $Z$ is torsion-free by integral weak
Lefschetz through homological degree two, duality and universal
coefficients. Its even cohomology is ambient over $\Q$ by hard
Lefschetz. By the Atiyah--Hirzebruch spectral sequence \cite{AH}
the skeletal filtration on $K$ has even integral cohomology
as associated graded, with leading Chern character the integral
symbol by Bott normalization. Indeed the differentials are
rationally zero and all groups start free. Thus $K$ is free of
rank $2+2\rho$ with unimodular Euler form, since opposite
filtration pieces pair by integral duality up to sign.
The rank of \eqref{eq:ambientform} is $2+2\rho=b_3(V)$.
Consequently the joins span over $\Q$. A combination restricting
to zero pairs to zero with all of them, hence vanishes in the
torsion-free $H$. This proves the proposition.
\end{proof}

\subsection{Closing the missing cycles at infinity}
Identify $K_\Q$ and $H_\Q$ by Proposition~\ref{prop:ambient}.
We now produce classes of $H$ for the entire subgroup
\[
 F^4K=\ker\big((\rk,c_1):K\longrightarrow
             \Z\oplus H^2(Z,\Z)\big).
\]
The construction permits both nonprimitive anticanonical classes
and a nonsquarefree index.

\begin{theorem}\label{th:cap}
For every rank-zero $D\in K(S_1)$ there is an integral three-cycle
$J_D$ in $V$ such that
\begin{equation}\label{eq:cap}
     -I_V(\delta(A,B),J_D)=\chi_{S_1}(A,D)\,\rk B .
\end{equation}
Together with the analogous cycles in the other order these
cycles generate $F^4K$ under the rational identification.
In particular $H=K$.
\end{theorem}
\begin{proof}
Take the clockwise half-turn of the chain for $D$ in the first
pencil, ending at $u=-b$. Call it $C$. Arrange $\Re u<b$
on its support and $\Re u>-b$ off its terminal collar by
choosing $b$ large after fixing the cores. By Lemma~\ref{lem:circle}
replace its boundary by $m$ signed copies of a vanishing circle
$a_1$ at infinity, adding a two-chain in the compact fibre over
$-b$. We are now allowed to meet the sections. This correction
is disjoint from all the test chains in \eqref{eq:join}, whose
first cores are chosen with $\Re u>-b$.

Over $p\in C$ take the circle $a_2$ of the second pencil at
$v=s-u(p)$, transported in the right half-plane $\Re v>b$.
Orient the chain by $C$ followed by $a_2$. Its remaining
boundary is $m$ copies of $a_1\times a_2$. Continue these tori
along the negative real ray in $u$ and close them by
Lemma~\ref{lem:solid}, with the orientation cancelling that
boundary. One can use a trivialization over the right half-plane
and adjust representatives at a distant finite cutoff by chains
in the product fibre. All these additions are outside the test
chains. This defines $J_D$.

Only the first piece of \eqref{eq:join} meets this cycle.
Perturb the two first-factor cores transversely and at the
finitely many intersections perturb the fibre circles. In the
local product of the first surface and the second elliptic
fibre the sign for passing $\partial B$ across $C$ is
$(-1)^{1\cdot2}=1$. Thus the intersection is
\[
 I_{U_1}(A,C)\,(\partial B\cdot a_2)
          =-\chi_{S_1}(A,D)\,\rk B .
\]
The compact-fibre corrections did not change the opposite
relative intersection. This proves \eqref{eq:cap}, with the
same sign when factors are interchanged.

For a rank-zero class on a surface, Riemann--Roch gives
\[
 \chi_{S_1}(A,D)=\rk A\,\chi_{S_1}(\cO,D)-c_1(A)\cdot c_1(D).
\]
The functional in \eqref{eq:cap} therefore extends to the
integral functional on $K$ given with respect to
$H^2(Z,\Z)=H^2(S_1,\Z)\oplus H^2(S_2,\Z)$ by
\[
 E\longmapsto \rk E\,\chi_{S_1}(\cO,D)-c_1(E)_1\cdot c_1(D).
\]
It agrees on the spanning subgroup $P$, so $J_D$ belongs to
$K$ by unimodularity. Taking $D$ to be the point gives the
rank functional itself, with zero terminal homology. Taking
rank-zero lifts of divisor bases in both factors and using
unimodularity on the surfaces gives all integral functionals
on $(\rk,c_1)$. Their Euler duals are exactly $F^4K$. Indeed
this primitive subgroup is isotropic and has half rank by the
filtration. As $P$ already surjects on rank and first Chern
class, $K\subset H$. Both are unimodular, so $K=H$.
\end{proof}

\subsection{The index of restriction}
For clarity we compute the index that the construction just
overcame. Put $L_i=H^2(S_i,\Z)$ with the intersection form and
write
\[
       c_i=h_i q_i,\quad q_i\text{ primitive},\quad
       k_i=q_i^2,\quad d_i=h_i^2k_i .
\]
The only $h_i>1$ occur for $\PP^2$ and $\PP^1\times\PP^1$,
with $h_i=3,2$ respectively.

\begin{proposition}\label{prop:index}
The index of the lattice of joins in $H$ is
\begin{equation}\label{eq:index}
 [K:P]=\gcd(h_1,h_2)\,h_2^{\rho_1-1}h_1^{\rho_2-1}
        \gcd(d_1,d_2,h_1h_2k_1,h_1h_2k_2).
\end{equation}
If both $c_i$ are primitive, the quotient is cyclic of order
$\gcd(d_1,d_2)$.
\end{proposition}
\begin{proof}
Rank and degree two restrict isomorphically. In degree four use
$H^4(Z,\Z)=L_1\oplus L_2$ by pairing with divisors. Multiplication
by $c_1+c_2$ gives as image generators
\[
       (c_1,0),\ (0,c_2),\
       \big((c_2 v)u,(c_1 u)v\big),\qquad u\in L_1,\ v\in L_2.
\]
Take $e_i$ with $q_i e_i=1$ and split $L_i=\Z e_i\oplus q_i^\perp$.
The mixed generators give $h_2 q_1^\perp$, $h_1 q_2^\perp$ and
$(h_2 e_1,h_1 e_2)$. If $h_1=h_2=1$ this gives exactly the
kernel of $(u,v)\mapsto c_1u-c_2v$ before adjoining the first
two generators. Those change the difference by $d_1,-d_2$.

In general write $q_i=k_i e_i+\sum_j a_{ij}f_{ij}$ in the
chosen splitting with $f_{ij}$ a basis of $q_i^\perp$. The
degree-four index is the gcd of the maximal minors. After
dividing by $h_2^{\rho_1-1}h_1^{\rho_2-1}$ these minors are,
up to signs,
\[
 d_1,\quad d_2,\quad h_1h_2 k_1k_2,\quad
 h_1h_2 k_2 a_{1j},\quad h_1h_2 k_1 a_{2j}.
\]
Indeed omit in turn a point column, the mixed $(e_1,e_2)$
column or one of the perpendicular columns. Primitivity gives
the last gcd in \eqref{eq:index}.

It remains to check the top filtration, including cancellation
among degree-four symbols. For $u\in L_i$ choose a rank-zero
lift $x_u$ with first Chern class $u$ and
$\int_{S_i}\ch_2(x_u)=c_i u/2$. Subtract a point multiple
from $\cO(u)-1$ using $u^2\equiv c_i u\bmod 2$.
Products of these lifts, the point classes and the units for
basis elements give a filtered basis on $M$. An element
restricting into $F^6K$ already starts in degree four on $M$.
Point classes from one factor have zero third Chern character.
For $x_u\boxtimes x_v$ the integral of the restricted third
Chern character is $(c_1u)(c_2v)$. For a point times a divisor
lift it is $c_i u$ from the other factor. Hence the top image
is precisely $\gcd(h_1,h_2)\Z$, even allowing cancellations.
Multiplying the two indices proves the formula.
\end{proof}

For example, the indices for two planes, two quadrics, a plane
and a degree-five surface, and two degree-four surfaces are
$27,64,81,4$, respectively. For a plane and a surface of degree
two the index is $3^7=2187$. Even the point class need not be a
restriction. The cycle $J_{\cO_{\pt}}$ supplies it in every case.

One can check the index and the effect of the extra cycles
directly by integer matrices. In the basis of the unit, the
lifts $x_u$ and the point, write $G_i$ for the Euler matrix
of $S_i$ and $e_i^0$ for the first coordinate column. Denote
the intersection matrix also by $L_i$ and the anticanonical
coordinate column by $c_i$. Put
\[
 G_i=\begin{pmatrix}1&c_i^{\mathsf t}L_i&1\\
                0&-L_i&0\\1&0&0\end{pmatrix},
 \qquad G=G_1\otimes G_2,\qquad
 B=\big(G_1'\otimes e_2^0\ \ \ e_1^0\otimes G_2'\big),
\]
where the prime deletes the first column. By
\eqref{eq:ambientform} and \eqref{eq:cap} the two matrices to
reduce are
\[
 G-G^{\mathsf t},\qquad
 \begin{pmatrix}G-G^{\mathsf t}&B\\-B^{\mathsf t}&0\end{pmatrix}.
\]
The lower right block vanishes by isotropy of $F^4K$.
For all $45$ unordered pairs of deformation types the products
of the nonzero Smith entries are respectively the square of
\eqref{eq:index} and one. For this check take
$L_i=\operatorname{diag}(1,-1,\ldots,-1)$ and
$c_i=(3,-1,\ldots,-1)^{\mathsf t}$ with zero through seven
exceptional classes, and the hyperbolic plane with
$c_i=(2,2)^{\mathsf t}$ for the quadric.

Two surfaces of degree two illustrate a different issue. The
two bitangent boundaries have just four weights between them,
whereas the Hodge pairs are $(16,20)$ and $(20,16)$. The
comparison gives all $34$ periods, with index two for the joins.
To see all sixteen deformation directions one needs the curve
characters in the construction.

\subsection{Periods, parameters and the compact integral structure}
By rational linearity \eqref{eq:pentcentral} now holds on $K$.
The isomorphism is compatible with transport since it is so on
the finite-index subgroup of joins, and the groups are free.
Parameter turns act by the specified line bundles by
Theorem~\ref{prop:surfaceframe}. The calculation of
Section~\ref{sec:pair} applies to all of $H$ with $B_H=-I_V$,
since the even image on $Z$ is full over $\C$.

After a constant change of basis via the Gamma classes and the
pairing, the normalized period vector has degree-zero and
degree-two entries $1,-i^*T$. These are ratios of linear
combinations of periods. Varying the independent characters
gives all $\rho$ directions, since the derivative of $T$ in
$\tau$ at fixed large $s$ tends to the identity as $s$ tends
to infinity, locally uniformly by Section~\ref{sec:fourier}.
Thus the derivative of the period line has rank $\rho$. It
factors through $H^1(TV)$, of dimension $\rho$ by contraction
with the volume form, proving local completeness. One can take
a transverse $\rho$-parameter slice. The period line and its
first derivatives span $F^2$ by transversality and dimension,
and $F^1$ is orthogonal to the line. This proves the compact
comparison in Theorem~\ref{th:pent}(i).

\subsection{Iritani's two lattices}\label{ss:iritani}
For the moment keep the general surface pair. Write $Y_i$ for
the affine loop surfaces, $U=X\cap(Y_1\times Y_2)$ for their
open level and $j:U\hookrightarrow V$ for the inclusion. Put
$J_{\rm open}=j_*H_3(U,\Z)\subset H=H_3(V,\Z)$. In
$W_3H^3(U,\Q)$ consider the lattices
\[
 \Lambda_{\rm comp}=j^*H^3(V,\Z),\qquad
 \Lambda_{\rm aff}=W_3H^3(U,\Q)\cap H^3(U,\Z).
\]
Integral cohomology in a rational space always means its image
modulo torsion. The first lattice uses extension to the compact
mirror. The second tests integrality only on cycles in $U$.
The joins in $U$ span $H$ over $\Q$ by
Proposition~\ref{prop:ambient}. Thus $j^*$ is rationally
injective in degree three and its image is $W_3$ by
\cite[Corollaire~3.2.17]{Del}. Under this identification,
universal coefficients give
\[
  \Lambda_{\rm comp}=\operatorname{Hom}(H,\Z),\qquad
  \Lambda_{\rm aff}=\operatorname{Hom}(J_{\rm open},\Z).
\]
Indeed integrality on all cycles of $U$ tests the functional
precisely on $J_{\rm open}$. Rational extension to $H$ and
reduction modulo $\Z$ give
\begin{equation}\label{eq:opendual}
 \Lambda_{\rm aff}/\Lambda_{\rm comp}
       \simeq\operatorname{Hom}(H/J_{\rm open},\Q/\Z).
\end{equation}
The kernel consists of integral extensions, and any character
of $H/J_{\rm open}$ lifts on a basis of $H$ to rational values.

Now assume both surfaces are toric with toric boundaries and
identity characters. Then $U=\{W/s=1\}\subset\mathbb T=(\C^\times)^4$.

\begin{theorem}[Iritani's Question~1 {\cite[\S6.6]{Ir}} for toric surface pairs]
\label{cor:iritani}
For smooth anticanonical hypersurfaces in products of two smooth
toric del Pezzo surfaces, the lattice corresponding near large
radius to $H_{A,\Z}$ in Iritani's notation is
$\Lambda_{\rm comp}$. For any smooth closure of the level
in a toric variety as in \cite[\S6]{Ir}, this is the restriction of the
intersection of the residual space with compact integral
cohomology. Moreover
\begin{equation}\label{eq:dualindex}
 \Lambda_{\rm aff}/\Lambda_{\rm comp}
 \simeq \operatorname{Hom}\!
 \left(\frac{H^4(Z,\Z)}{i^*H^4(M,\Z)},\Q/\Z\right).
\end{equation}
In the notation of Proposition~\ref{prop:index},
\begin{equation}\label{eq:affindex}
 [\Lambda_{\rm aff}:\Lambda_{\rm comp}]
 =\frac{[K:P]}{\gcd(h_1,h_2)}
 =h_2^{\rho_1-1}h_1^{\rho_2-1}
    \gcd(d_1,d_2,h_1h_2k_1,h_1h_2k_2).
\end{equation}
\end{theorem}

\begin{proof}
\emph{The open level and its marking.}
The simple-contact functions are the characters $t^{b_a}$ of
the primitive fan rays. Each facet of the fan polytope is the
simplex on a lattice basis by the Fano condition and smoothness.
The only lattice point besides the vertices is the origin, and
on every proper face the exponents are linearly independent.
In particular the face sums have no critical point on the
torus. Thus $U$ is the Laurent level of \cite[\S6]{Ir}, with
\[
 \alpha_a=\lambda_a/s,\qquad W_\alpha=W/s,\qquad
 q=[\alpha],\qquad q^\beta=\prod_a\alpha_a^{D_a\cdot\beta}
             =y^\beta .
\]
Here $q$ precedes the mirror change of variables. The critical
values of $W_\alpha$ are uniformly small for large positive $s$
with the moduli of the weights fixed, by finiteness of the two
critical schemes over the weight tori.

In the notation of \cite[Theorem~6.9]{Ir}, the scalar $F(q)$
is $A(y)$, the divisor parameter $\varsigma(q)$ is $i^*T$ on
the chosen sheet, and $\Omega_\alpha=\omega$ with the same
ordering of logarithmic coordinates. Indeed the toric
hypergeometric series for $M$ gives $J^M$ after removal of
$e^{u/z}$, by the toric mirror theorem as used in
\cite[\S4]{Ir}. The order $z^{-1}$ correction vanishes.
A negative divisor intersection contributes a numerator factor
$D_a$ with no $z$, so the term has order at most
$z^{-c\cdot\beta-1}$. Nonnegative intersections of total one
cannot satisfy
$\sum_a(D_a\cdot\beta)b_a=0$. The hypersurface factor is
$\prod_{m=1}^{c\cdot\beta}(c+mz)$. Thus the untwisted series
is $i^*(e^{u/z}I(y,z))$ and \eqref{eq:mainQL} gives the two
parameters. The form follows from $dW_\alpha=dW/s$ on a fibre.

The residual space in \cite[\S6.3 and Theorem~6.9]{Ir} has
rank $2+2\rho$, equal to $\dim_\Q W_3H^3(U,\Q)$ by the
injectivity just proved. For a smooth closure $V'$ as in that
comparison, the closure of the graph of the identity
on $U$ in $V\times V'$ and its transpose act integrally on
third cohomology modulo torsion. They send the dual of any
compact three-cycle in $U$ on one side to its dual on the
other, since the graph over the common open is the diagonal.
For the joins these duals on $V'$ lie in the residual space by
Lemma~\ref{lem:product} and \cite[Lemma~6.6]{Ir}. They span it
by restriction and the rank calculation. The correspondences
are therefore inverse on $H^3(V,\Q)$ and the residual space of
$V'$. Their integrality in both directions gives exactly the
stated intersection with the compact lattice.

To compare the integral markings take
$\lambda_a=r\lambda_a^0$ with fixed $\lambda_a^0>0$ and
$0<r\ll1$. Thus each nonconstant Fano monomial has a positive
power $r^{c\cdot\beta}$. Fix $s$ sufficiently large for the
entire phase torus of these weights.
The positive real chamber represents the structure sheaf on
each factor by \cite[Theorem~4.14]{IriInt}, cancelling the
common $(2\pi)^{-1}$ per surface as in Section~\ref{sec:two}.
Its product cut at $s$ is the positive sublevel, with boundary
the positive real sphere in $U$. Indeed $W$ is proper and
strictly convex in real logarithms since the rays surround
zero. By Lemma~\ref{lem:product} this sphere represents
$\delta_{\cO_Z}$ up to orientation. It is also the boundary of
the real chamber in \cite[\S6.4]{Ir}. A positive turn of
$\lambda_a$ adds $L[D_a]$ to $u$ and leaves the convergent
correction $f(y)$ unchanged. Thus $i^*T$ changes by
$Li^*[D_a]$, and the factor $e^{-Li^*[D_a]}$ on reading
back the flat section gives tensor product by
$\cO_Z(-i^*D_a)$ in both markings. These translates generate $P$ since
the toric divisors generate the Picard groups, adjacent
divisors give a point and exterior products generate on $M$.
Thus our identification followed by Poincar\'e duality and
restriction agrees on $P$ with \cite[Theorem~6.9, diagram
(6.8)]{Ir} (diagram (35) in the preprint), up to the common
sign $\epsilon_3=-1$ for passing to duals. This determines the
rational comparison since $P$ has full rank. Every even Chern
character on $Z$ is ambient over $\Q$, so $H_{A,\Z}$ uses all
of $K$. Theorem~\ref{th:cap} now identifies its image with
$\Lambda_{\rm comp}$.

\emph{The image of open homology.}
Under $H=K$ set $J=j_*H_3(U,\Z)$. Consider the exact sequence
\[
 H_4(\mathbb T,U;\Z)\xrightarrow{\partial}H_3(U,\Z)
                  \longrightarrow H_3(\mathbb T,\Z).
\]
We compute $j_*\im\partial=P$ directly over $\Z$, in agreement
with \cite[Lemma~6.6, Definition~6.7 and Theorem~6.9]{Ir}.
Each join bounds a relative product in $(\mathbb T,U)$ by
Lemma~\ref{lem:product}, so Proposition~\ref{prop:ambient}
gives $P\subseteq j_*\im\partial$ for all the weights under
consideration.

For the reverse inclusion first take general weights. By
naturality for $(\mathbb T,U)\hookrightarrow(U_1\times U_2,X)$
it suffices to compute the compact images of the relative
boundaries for the second pair. By the cell attachments
of Proposition~\ref{lem:b3}, $H_4(U_1\times U_2,X;\Z)$ is free
of rank $(12-d_1)(12-d_2)$. Take the products of two integral
surface thimble bases from Theorem~\ref{prop:surfaceframe}.
There are exactly this many products, and their pairing with
the opposite products is unimodular by Lemma~\ref{lem:product}.
They therefore form an integral basis. Their boundaries in $X$
map to the joins in $V$, so every relative boundary from
$(\mathbb T,U)$ maps into $P$.

For arbitrary nonzero weights take $s$ large enough to work
throughout a neighbourhood. A cycle in $U$ bounding in
$\mathbb T$ moves to nearby general weights by lifting a short
path near its compact support in the smooth open family. Its sweep in
the fixed torus shows that the moved cycle still bounds.
Its class in the compact family moves by parallel transport,
which preserves $P$ by Lemma~\ref{lem:product}. This proves
the reverse inclusion also at the original weights.

We construct lifts of a basis of $H_3(\mathbb T,\Z)$ and compute
their compact classes. Fix the four exponents of one facet.
Take each in turn as $b_1$, writing the others as $b_2,b_3,b_4$,
and use coordinates $x_i=t^{b_i}$. Choose a real linear
functional $l$ with $l(b_1)=1$ and $l(b)<1$ for every other
vertex, possible since $b_1$ is a vertex and zero is interior.
Set
\[
 |x_i|=s^{l(b_i)}\quad (2\le i\le4),\qquad
            |\lambda_{b_1}x_1/s-1|\le\tfrac12 ,
\]
where the weights are indexed by their exponents. On this disk
every other term of $W$ is $O(s^{1-\eps})$ for some $\eps>0$,
uniformly in all phases, since $|x_1|$ is comparable to $s$.
By Rouch\'e's theorem $W=s$ has a unique simple root there
for every choice of the three free phases. Its graph is a
compact oriented three-torus in $U$. In $\mathbb T$ it deforms
to the coordinate torus with $x_1=s/\lambda_{b_1}$. The four
graphs thus lift a basis over $\Z$.

Each graph returns with its orientation under every weight
turn by uniqueness of the root. The components at infinity
are labelled throughout these turns, so the same resolution
and the compact comparison transport along them. The compact
classes of the graphs are consequently fixed under all line
bundle twists. Over $\Q$ the common fixed space is the top
degree. Indeed taking logarithms after the Chern character
gives annihilation by every divisor. This kills the rank,
then the degree-two part by hard Lefschetz and the degree-four
part by duality, since $H^2(Z)$ is ambient. The integral fixed
lattice is therefore $F^6K=\Z[\cO_{\pt}]$.

Each graph meets the positive real sphere exactly once.
The free coordinates have prescribed positive values there,
and the unique root is real by conjugation and positive by
the disk condition. In the local coordinates $x_2,x_3,x_4$
the real and angular tangent spaces are complementary.
The intersection number is thus $\pm1$. Since
$\chi_Z(\cO_Z,\cO_{\pt})=1$, every graph represents
$\pm[\cO_{\pt}]$ in $H$. This also realizes the point class
of \cite[Theorem~6.10]{Ir}. Exactness gives
\begin{equation}\label{eq:openimage}
                   J=P+\Z[\cO_{\pt}].
\end{equation}
Transport gives the same equality on the chosen logarithmic
sheets, since $P$ and the point class are preserved by the
line bundle action.

\emph{The index.}
Use \eqref{eq:opendual} with $J_{\rm open}=J$.
Rank and first Chern class restrict isomorphically on the
first two graded pieces. Hence $K/P$ is represented in $F^4K$,
and $P\cap F^4K$ is the image of $F^4K^0_{\rm top}(M)$.
By \eqref{eq:openimage} we also divide out $F^6K$, so the
degree-four symbol identifies
\[
                 H/J\simeq H^4(Z,\Z)/i^*H^4(M,\Z).
\]
This proves \eqref{eq:dualindex}. The top filtration calculation
in Proposition~\ref{prop:index} gives
$|J/P|=\gcd(h_1,h_2)$, proving \eqref{eq:affindex}.
\end{proof}

Here are the two indices
$([K:P],[\Lambda_{\rm aff}:\Lambda_{\rm comp}])$
for all unordered toric pairs. Write $B_r$ for the blowup
of $\PP^2$ at $r$ general points and $Q_0=\PP^1\times\PP^1$.
\[
\begin{array}{c|ccccc}
 &\PP^2& Q_0&B_1&B_2&B_3\\ \hline
 \PP^2 &(27,9)&(3,3)&(3,3)&(9,9)&(81,81)\\
 Q_0   &      &(64,32)&(8,8)&(4,4)&(16,16)\\
 B_1   &      &       &(8,8)&(1,1)&(2,2)\\
 B_2   &      &       &     &(7,7)&(1,1)\\
 B_3   &      &       &     &     &(6,6)
\end{array}
\]
Thus the two candidate lattices differ in thirteen of the
fifteen cases. For the bicubic the degree-four generators in
Proposition~\ref{prop:index} span $3\Z^2$, so
$\Lambda_{\rm aff}/\Lambda_{\rm comp}\simeq(\Z/3)^2$.
The point contributes the other factor of three to the
ambient index $27$.

\subsection{Hosono's compact central charge formula}\label{ss:hosono}

A central charge here assigns a period to each class of sheaves.
Hosono proposed that one cohomology-valued series encodes all
these periods, including their integral basis and intersection
pairing \cite[Conjecture~2.2]{Hos}. The distinction between the
lattices in the table matters for this assertion. A period formula
on ambient restrictions determines the functions by rational
linearity. To use a basis of all numerical classes one must also
realize the corresponding fractions of cycles over $\Z$.

Use the assumptions and logarithms of Theorem~\ref{th:pent}(i).
Let $K_{\rm num}(Z)$ be the Grothendieck group of coherent sheaves
modulo the radical of the Euler form. For the ordinary Chern roots
$x_j$ of $TZ$ put
\[
 L=2\pi\mathrm i,\qquad
 \Gamma_Z^\pm=\prod_j\Gamma(1\pm x_j/L),\qquad
 w_Z(y)=\frac{i^*(e^{u/L}I(y,L))}{\Gamma_Z^+}.
\]
Here $I$ is the modified incidence series \eqref{eq:Imain} and
$u=\log y$. In particular the scalar component of $w_Z$ is $A$.

\begin{corollary}[Compact central charges]\label{cor:hosono}
The assignments
\[
 \operatorname{mir}(F)=\delta_{F^\vee},\qquad
 \Omega=(-L)^{-3}\omega
\]
give an isomorphism $K_{\rm num}(Z)\simeq H_3(V,\Z)$ taking
the Euler form to intersection, with the following periods.
For any integral basis $(E_j)$ of $K_{\rm num}(Z)$ write
$(\chi^{ij})=(\chi_Z(E_i,E_j))^{-1}$. Then
\begin{align}
 w_Z(y)&=\sum_{i,j}
   \left(\int_{\operatorname{mir}(E_i)}\Omega\right)
   \chi^{ij}\ch(E_j^\vee),\label{eq:hosvector}\\
 \int_{\operatorname{mir}(F)}\Omega
   &=\int_Z\ch(F)\,w_Z(y)\operatorname{td}(TZ)
       \qquad(F\in K_{\rm num}(Z)).\label{eq:hoscharge}
\end{align}
For each of the fifteen toric pairs of Theorem~\ref{cor:iritani},
with toric boundaries and identity characters, $w_Z$ is Hosono's
hypergeometric series in the Taylor convention specified below. Thus \eqref{eq:hosvector} and
\eqref{eq:hoscharge} realize \cite[(2.4) and (2.5)]{Hos}
on the full numerical lattice of these compact hypersurfaces.
\end{corollary}

\begin{proof}
\emph{The lattice.}
The map from algebraic to topological $K$-theory is surjective
here. Indeed $K_Z\simeq\cO_Z$ and $H^2(Z,\cO_Z)=0$. By hard Lefschetz
$H^4(Z)$ has type $(2,2)$, so Voisin's theorem
\cite[Theorem~2]{VoHodge} represents every integral class in
degree four by an integral combination of curves. In the
filtration used in the proof of Proposition~\ref{prop:ambient}
we can therefore lift all symbols by algebraic classes.
Use the unit, line bundles minus the unit, structure sheaves of
curves and a point, in order of increasing degree. The degree-four
symbol of a curve sheaf is its fundamental class by Riemann--Roch.
The Euler form factors through topological $K$-theory by the same
theorem and is unimodular there. Thus the kernel is exactly the
numerical radical. Duality of perfect complexes induces the ordinary
dual on this lattice. Since
$\chi_Z(F^\vee,G^\vee)=\chi_Z(G,F)=-\chi_Z(F,G)$, dualizing
cancels the minus sign in Theorem~\ref{th:pent}(i).

\emph{Normalization.}
By \eqref{eq:pentcentral} and \eqref{eq:mainQL} at $z=-1$,
\[
 \int_{\delta_{F^\vee}}\omega
 =\int_Z\Ga(TZ)\ch_L(F^\vee)\,i^*(e^{-u}I(y,-1)).
\]
Multiply degree $2j$ of the integrand by $(-1/L)^j$.
This ring automorphism multiplies the integral by $(-L)^{-3}$.
It takes the three factors to $\Gamma_Z^-$, $\ch(F)$ and
$i^*(e^{u/L}I(y,L))$, respectively. For the last factor use
homogeneity in \eqref{eq:Imain}, where the coefficient of $z^{-j}$
has degree $2j$ since $Z$ is anticanonical. The reflection formula
gives
\[
 \Gamma_Z^+\Gamma_Z^-=\prod_j\frac{x_j/2}{\sinh(x_j/2)}
 =e^{-c_1(TZ)/2}\operatorname{td}(TZ)=\operatorname{td}(TZ).
\]
This proves \eqref{eq:hoscharge}. Pair the right side of
\eqref{eq:hosvector} with $\ch(E_k)\operatorname{td}(TZ)$
and integrate. The contraction is
$\sum_j\chi^{ij}\chi_Z(E_j,E_k)=\delta^i_k$.
The Chern characters span even cohomology, giving
\eqref{eq:hosvector}. In particular the point has period $A$.
A turn $u\mapsto u+Lh$ multiplies $w_Z$ by $e^{i^*h}$ and
acts on $F$ by tensoring with $\cO_Z(i^*h)$, in agreement
with the dual in $\operatorname{mir}$.

\emph{Identification of the toric series.}
Write $m_a=D_a\cdot\beta$, $c=\sum_aD_a$ and $m=c\cdot\beta$.
For the Laurent equation $-s+\sum_a\lambda_a t^{b_a}=0$ the
relation attached to $\beta$ is $(-m,(m_a)_a)$. The signed
monomial of \cite[\S2.1]{HosM} is
\[
 (-1)^{-m}(-s)^{-m}\prod_a\lambda_a^{m_a}
   =\prod_a(\lambda_a/s)^{m_a}=y^\beta .
\]
Use the logarithm $\langle u,\beta\rangle$ of this monomial.
In a nef integral basis $(H_k)$ write $u=\sum_k H_k\log y_k$.
The Frobenius prescription of \cite[\S\S2.1--2.3]{HosM}
shifts the indices $H_k\cdot\beta$ by $H_k/L$ and takes
the Taylor expansion on $Z$. We include the Taylor factors
$1/2!$ and $1/3!$ as in \cite[\S2.3]{HosM} and the explanation
following \cite[(1.3)]{Hos}. These factors are absent from the
one-variable display (1.3) there. The resulting series is
\begin{equation}\label{eq:hosseries}
 i^*\left(e^{u/L}\sum_{\beta\ge0}y^\beta
  \Gamma(1+m+c/L)\prod_a(1/\Gamma)(1+m_a+D_a/L)\right),
\end{equation}
where $1/\Gamma$ is entire. Restriction implements Hosono's
quotient by the annihilator of $c$. Indeed $i_*i^*v=cv$, and
if $cv=0$ then $i^*v$ pairs to zero with all restricted classes.
They span even cohomology over $\Q$ by Lefschetz and duality.

We justify the effective range also for nonsimplicial cones.
On $B_r$ use the pullback $h$ of a line and the pencils $h-E_j$
through the blown-up points, and on $Q_0$ use the rulings.
Together with the line on $\PP^2$ these choices give product
bases with $c$ a nonnegative combination, so $m\ge0$ for all
nonnegative indices. If $m_a<0$, the reciprocal Gamma factor
is divisible by $D_a$. Hence the term vanishes unless all such
divisors meet. If they meet, choose a torus fixed point of their
intersection. Every nef integral divisor has an effective invariant
representative avoiding that point, by toric global generation.
It therefore pairs nonnegatively with $\beta$, which puts $\beta$
in the Mori cone. Every lattice point of this cone is effective
on our products. Indeed on each surface the cone is generated by
invariant curves. A negative intersection with a generator forces
that generator to have square $-1$ by adjunction and ampleness of
$-K$, and coefficient at least one in any nonnegative decomposition.
Subtract it and repeat, decreasing anticanonical degree. The remaining
class is nef and hence effective on the toric surface. Taking curves
in the two factors proves the assertion on the product.

Finally the toric Euler sequence and adjunction give
$\Gamma_Z^+=i^*(\prod_a\Gamma(1+D_a/L)/\Gamma(1+c/L))$.
Multiplying \eqref{eq:hosseries} by this class and using the
Gamma recurrence gives the numerator factor
$\prod_{k=1}^m(c+kL)$ and, for each ray, the factor
\[
 \begin{cases}
 \displaystyle\prod_{k=1}^{m_a}(D_a+kL)^{-1},&m_a\ge0,\\[3pt]
 \displaystyle\prod_{k=m_a+1}^0(D_a+kL),&m_a<0.
 \end{cases}
\]
All powers of $L$ cancel because $\sum_a m_a=m$.
These are exactly the factors of $I(y,L)$ in the toric mirror
calculation in Theorem~\ref{cor:iritani}.

For convergence, ampleness of $c$ gives $|m_a|=O(m)$ and at most
polynomially many classes of each degree $m$. After removing the
logarithmic exponential, the finite products above bound the
coefficients up to a polynomial in $1+m$ by
\[
 \frac{m!\prod_{m_a<0}|m_a|!}{\prod_{m_a>0}m_a!}
 \ \le\ \frac{(\sum_{m_a>0}m_a)!}{\prod_{m_a>0}m_a!}.
\]
Indeed after extracting the scalar factors each divisor contributes
only bounded powers of reciprocals of nonzero integers, with at
most three divisors retained on $Z$. The multinomial on the right
grows at most exponentially in $m$. This gives convergent series
for small $y_k$ and also for $|s|$ large with fixed weights, since
$y^\beta$ then contains $s^{-m}$.
\end{proof}

Hosono \cite[\S2]{Hos} reports tests of the formula in examples.
We use the numerical quotient of the algebraic $K$-group in
\cite[(2.1)]{Hos}, since the periods and pairings factor
through this quotient here.
Iritani's comparison \cite[Theorems~6.9 and~6.10]{Ir}
supplies the ambient lattice and the point cycle. Abouzaid,
Ganatra, Iritani and Sheridan \cite[Theorem~C]{AGIS} obtained
the Gamma asymptotics for ambient line bundles on Batyrev pairs.
Han \cite[Theorem~1.5]{Han} treats the local mirror problem.
The additional input here is the completion by compact cycles
at infinity in Theorem~\ref{th:cap}. It gives the numerical
correspondence in the lower row of \cite[(2.1)]{Hos} with the
specified periods. The construction leaves open the realization
of this correspondence by an equivalence of categories.

\section{Monodromy with both pencils fixed}\label{sec:fixed}

Return to the smooth anticanonical threefold $Z$ in
$M=S_1\times S_2$ of Theorem~\ref{th:pent}(i). Fix smooth
characters and nonzero weights such that the critical points of
each pencil are Morse, with distinct values, and the sums of one
value from each pencil are pairwise distinct. This holds for
general parameters. Vary $s$ alone in the complement of these
sums in $\C$. Write $G_s$ for the image of monodromy based at
a sufficiently large positive $s$ and use the identification
\[
       H=H_3(V_s,\Z)=K^0_{\rm top}(Z),\qquad
       P=i^*K^0_{\rm top}(M)\subset H
\]
of Theorem~\ref{th:pent}. The group $\operatorname{Sp}(H)$
preserves the integral Euler form $\chi_Z$.

\begin{theorem}[Integral monodromy]\label{th:fixed}
With the pencils fixed as above,
\[
  G_s=\big\langle T_{[F]}:F\in\operatorname{Pic}(Z)\big\rangle,
  \qquad T_v(x)=x-\chi_Z(v,x)v,\qquad
  [\operatorname{Sp}(H):G_s]<\infty .
\]
In particular the pencil group is the image on $K^0_{\rm top}$
of the group generated by spherical twists in line bundles and
has finite index in the image of all exact $\C$-linear
autoequivalences of the bounded derived category of coherent
sheaves on $Z$.
\end{theorem}

The exceptional bases provided by the surface thimbles need
not consist of line bundles. We identify a simultaneous system
of meridians for the compact pencil, one for each pair of
thimbles. A mutation in either surface basis preserves the group
generated by this system. Krah's transitivity theorem then
allows us to use line bundles. Two orthogonal directions suffice
to pass from density to arithmeticity.
Theorem~\ref{th:group14} gives the exact index for all
twenty-eight pairs with both anticanonical classes primitive.
For the two pentagons it is $5(5^{22}-1)$. Among the fourteen
pairs with $P=H$, the group is the full symplectic group for
degrees $(3,5),(3,7),(5,7)$ and the full inverse image of an
orthogonal group modulo two for the other eleven.

A conjecture of Kontsevich, formulated up to finite groups by
Lunts \cite[Conjecture~1.5]{Lunts}, relates mirror monodromy to
the action of derived autoequivalences. Lunts proves Zariski
density on the autoequivalence side for odd-dimensional
anticanonical hypersurfaces in smooth toric Fano varieties
and discusses arithmeticity on the two sides in \cite[\S6]{Lunts}.
See Seidel--Thomas \cite{ST} on twists, Canonaco \cite{Can} on
relations from exceptional sequences, and Chiodo--Iritani--Ruan
\cite[Theorem~2.26]{CIR} for the conifold twist in the weighted
hypersurface setting. Harder--Thompson \cite{HT} relate surface
thimbles to exceptional bases. For the threefolds here we
obtain the exact line bundle subgroup on a fixed mirror pencil
and prove arithmeticity on both sides. We use the criterion of
Bajpai--Dona--Nitsche \cite{BDN} and, for the finer group
calculation, the theory of vanishing lattices of Janssen
\cite{Janssen}. We first compare even cohomology, via topological
$K$-theory, with middle homology. Corollary~\ref{cor:lunts}
then treats total cohomology.

We prove Theorem~\ref{th:fixed}. The two thimble bases must be
read on one sheet, and the corresponding compact meridians must
generate the fundamental group with the surface parameters fixed.
Throughout this section and the next we put $\chi=\chi_Z=-I_V$
by Theorem~\ref{th:pent}(i). We have $T_{-v}=T_v$ and
$gT_vg^{-1}=T_{gv}$ for symplectic $g$.

\subsection{One choice of paths for all the sums}
Use $U_i$, $X$ and $W$ as in Section~\ref{sec:saturation}.
Denote the critical values of $w_1,w_2$ by $a_i,b_j$ respectively.
Assume all critical points are Morse, with distinct values in
each pencil and all $a_i+b_j$ distinct. This is a nonempty open
condition by Proposition~\ref{prop:pencils} and rescaling one
pencil. Put
\[
     \Sigma=\{a_i+b_j\}_{i,j},\qquad B=\C\setminus\Sigma.
\]
The resolution at infinity works over the entire finite $s$-plane.
Indeed in coordinates $t=1/u$, $t'=1/v$ the identification is
$t'=-t/(1-st)$, and the unit can be absorbed in a node coordinate
locally in the total space. The centres of the resolution are
labelled independently of $s$. The compact family is smooth over
$B$. At each excluded value there is just one ordinary double
point, in the open level, with smoothing coordinate $s-a_i-b_j$
by the Morse lemma in the two factors. We take a large positive
base point $s_0$. If $0\in B$, a small loop about zero acts
trivially since the compact family is smooth across zero.
The volume form there is $\widetilde\omega_s$. We continue
the same normalized periods of $s\widetilde\omega_s$ on all of $B$.

\begin{lemma}[Simultaneous marking of the meridians]\label{lem:common}
There are numerical exceptional bases $(A_i)$ and $(B_j)$ of
$K(S_1)$ and $K(S_2)$ and a geometric system of meridians of
$\Sigma$ based at $s_0$ whose compact vanishing cycles are, up to sign,
\[
                  v_{ij}=i^*(A_i\boxtimes B_j).
\]
The associated thimbles form a basis of
$H_4(U_1\times U_2,X_{s_0};\Z)$, where $X_s=W^{-1}(s)$.
Their boundary classes in $H$ span $P$ integrally.
\end{lemma}

\begin{proof}
Choose a direction $\xi$ of modulus one arbitrarily close to $1$
such that the imaginary parts after division by $\xi$ are
pairwise distinct within each of the three lists of values.
From each value take the parallel ray in direction $\xi$.
Cut these rays on a line $\Re(z/\xi)=R$ beyond all the
values in the list and join the endpoints by straight segments
to a common point farther to the right. This gives paths with
disjoint interiors within each list. In particular the meridians
for the sums generate $\pi_1(B,s_0)$, taking $s_0$ sufficiently
large. Tilting the ends by this small angle gives the same
relative groups as the positive cuts, by transport in a sector
at infinity free of critical values.
For the sums take $R$ beyond all $\Re((a_i+b_j)/\xi)$
with $\Re(s_0/\xi)>R$.

On each surface the thimbles form an integral basis by the
two-cell attachments of Theorem~\ref{prop:surfaceframe}.
Order the critical values by \emph{decreasing}
$\Im(z/\xi)$. We check triangularity with our sign and turn
conventions. Compare \cite[Definition~4.2 and Proposition~4.4]{HT},
where the boundary of the base turns clockwise. Here a clockwise
turn of the weights moves the end counterclockwise in the base.

Work in the coordinate $z/\xi$. Keep the first thimble on its
horizontal ray. For the second, tilt the ray upwards at a small
angle $\eps>0$ from its critical value to the line of real
part $R$. Take $R$ beyond a disc containing the values and then
$\eps$ so small that all height increments up to that line are
less than the minimum transverse gap. Go vertically up the line
to a height above the disc and return horizontally to the left.
Rounding the corners gives the upper bend of
Lemma~\ref{lem:seifert} by isotopy in the exterior and the
small initial tilt. Except for its start the path stays strictly
above the height of that start. Thus if the first index is
larger than the second the paths are disjoint.

On the diagonal the sole intersection is the Morse point.
In coordinates with rotated potential $z_1^2+z_2^2$ relative
to its critical value, the ordered tangent planes are $\mathbb R^2$
and $e^{\mathrm i\eps/2}\mathbb R^2$, with orientations related
by the rotation. The ordered determinant is $-\sin^2(\eps/2)$
in the complex orientation since interleaving the two bases
requires one interchange. The surface Seifert sign is $-1$,
giving diagonal entry one.
Use lifts tangent to the sections so that the thimbles miss
them. Theorem~\ref{prop:surfaceframe} gives the two
exceptional bases for the Euler forms. Here exceptional means
that the Euler matrix is upper triangular with diagonal one.

Fix $i,j$. Along the ray $s=a_i+b_j+\xi r$, $r>0$, form the
cycle with base segment
\[
       (u,v)=(a_i+\xi t,b_j+\xi(r-t)),\qquad 0\le t\le r,
\]
using the product of the two vanishing circles on the respective
rays. At the endpoints the appropriate circle collapses.
There are no intervening singular values on the two rays.
For small $r$ this is the Morse sphere, since in rotated Morse
coordinates the two real two-vectors have squared lengths
$t$ and $r-t$. For all $r>0$ it gives a continuous family of
cycles in smooth fibres, so it transports this sphere.

To check the marking at the other end, take the product of the
two infinite ray thimbles and use their ray lengths $t,t'$.
Set $r_{ij}=R-\Re((a_i+b_j)/\xi)$. Truncation by
$t+t'\le r_{ij}$ has the preceding sphere as its boundary.
Choose a single truncation length greater than every $r_{ij}$
and large enough to take both surface cuts past their critical
values. The part of the resulting square outside the triangle
has $t+t'\ge r_{ij}$, hence $\Re(W/\xi)\ge R$. The two chains
therefore agree relative to the same exterior for every pair. Transport of the boundary to
$s_0$ in this half-plane gives the join by Lemma~\ref{lem:product}.
The exterior for the sum is a fibration by the lifts in
Proposition~\ref{lem:b3}, and the three exterior half-planes
are contractible. In particular the transport straightening
each factor end is independent of the other index.
This identifies the entire system on the chosen sheet by
Proposition~\ref{prop:ambient}.

The relative group is free of rank $|\Sigma|$ by the attachment
in Proposition~\ref{lem:b3}. To see integrality directly, pair
the product chains with products of opposite surface thimbles.
The matrix is unimodular by Lemma~\ref{lem:product} and opposite
thimble duality, so the chains form an integral basis.
Finally exterior products give a basis of $K^0_{\rm top}(M)$
by K\"unneth, since the surfaces have torsion-free even
cohomology and zero odd cohomology. This proves the last assertion.
\end{proof}

\subsection{Line bundle transvections and mutation}
Applying the Picard--Lefschetz formula to the spheres in Lemma~\ref{lem:common} gives
\begin{equation}\label{eq:grid}
                G_s=\langle T_{v_{ij}}:i,j\rangle .
\end{equation}
Inverting a generator to account for the meridian convention
does not change this group.

\begin{lemma}[Line bundle transvections]\label{rem:normal}
Under the separation assumptions of Lemma~\ref{lem:common},
$G_s$ contains $T_{[F]}$ for every line bundle $F$ on $Z$.
\end{lemma}
\begin{proof}
We use parameter turns, as in Section~\ref{sec:fixed-weights}. In the product of the character and weight tori
let $\mathcal B_0$ be the nonempty open set of smooth characters
and nonzero weights with simple critical points and distinct
values and sums. The complements of the sums form a locally
trivial bundle of punctured planes over $\mathcal B_0$, by
isotopy in disjoint discs. The image of the fundamental group
of a fibre is normal in that of the total space by the homotopy
sequence. The compact family over this space uses the component
labels of Proposition~\ref{prop:pencils}. Thus its monodromy
normalizes the group of the fixed pencil.

Start at general parameters sufficiently close to one, using
logarithms close to zero. In each factor the eigenvalue singled
out by Property~O has strictly largest real part, and the
Gamma~I argument of Theorem~\ref{prop:surfaceframe} identifies
the corresponding thimble with $\pm[\cO_{S_i}]$. A sufficiently
small tilt preserves the strict gaps and the outgoing paths
up to isotopy. Lemma~\ref{lem:common} gives
$T_{[\cO_Z]}\in G_s$ for the corresponding pair.

The character tori alone supply every integral divisor winding
on the two factors. Indeed a loop in the product torus can be
perturbed relative to its base point off the proper algebraic
complement of $\mathcal B_0$, of real codimension at least two.
For each such loop take $s$ sufficiently large all along it,
going out and back on the same exterior path. The necessary
bound is uniform on the compact loop. Theorem~\ref{th:pent}
gives tensoring by the corresponding line bundle, with the sign
of the divisor reversed. All line bundles on $Z$ occur by weak
Lefschetz and the exponential sequence. Normality and conjugation
give their transvections. Finally $\mathcal B_0$ is connected,
so transport to any other parameters along a path at sufficiently
large $s$ carries the inclusion with it. A change of logarithmic
sheet merely permutes the line classes.
\end{proof}

We record a local observation for the specializations below.
At smooth identity characters and unit weights suppose that
each rightmost value is attained at a single Morse point, with
a strict real-part gap to all other values. The rightmost sum
is then a simple critical value of the sum even if other values
coincide. Its meridian still gives $T_{[\cO_Z]}$ up to
inversion on the sheet near the identity. Indeed isolate this sum in a small disc,
joining it to the large base point from the right. The disc and
approach can be kept separate from the other sums under a small
perturbation to general weights. The meridian transports in this
family of punctured discs and approach paths, and the isolated
Morse sphere transports by the local Morse model. The general
calculation in the lemma and flatness in Theorem~\ref{th:pent}
give the claim.

\emph{The reverse inclusion.}
For any $F,F'$ on $M$ we have
\begin{equation}\label{eq:koszul}
 \chi(i^*F,i^*F')=\chi_M(F,F')-\chi_M(F',F)
\end{equation}
by the anticanonical sequence and Serre duality.
For an adjacent exceptional pair $A,A'$ in the first list and
any member $B'$ of the second, put $v=i^*(A\boxtimes B')$,
$v'=i^*(A'\boxtimes B')$. Then
\[
 \chi(v,v')=\chi_{S_1}(A,A'),\qquad
 i^*((A'-\chi_{S_1}(A,A')A)\boxtimes B')=T_v(v').
\]
Replacing the pair by its left mutation therefore replaces
$T_{v'}$ by a conjugate by the retained generator $T_v$,
up to reordering. This works separately for every $B'$.
Right mutation is inverse to this change, and the same proof
applies to the second list. Signs have no effect.

Numerical and topological $K$-groups agree on each surface.
Indeed line bundles generate the latter, as in the proof of
Theorem~\ref{prop:surfaceframe}, and its Euler pairing is
perfect. Thus the map from algebraic $K$-theory is onto with
kernel exactly the numerical radical. Since
$\chi(\cO_{S_i})=1$ and $\rk K(S_i)=12-d_i\le10$, Krah's
theorem \cite[Corollary~4.21]{Krah} shows that \eqref{eq:grid}
is unchanged on replacing either basis by \emph{any} numerical
exceptional basis.

On a blowup of the plane at $m$ points use the line bundles
of divisors
\[
                    0,\ E_1,\ldots,E_m,\ H_0,\ 2H_0,
\]
where $H_0$ is the pullback of a line. On the quadric use
$(0,0),(1,0),(0,1),(1,1)$. In the first case
$\chi_S(\cO(D))=1+(D^2+c_S D)/2$, with $c_S=-K_S$,
vanishes for every earlier divisor minus a later one, and
in the second case use $(a+1)(b+1)$. The unitriangular matrices
of full size imply integrality of the bases by unimodularity.
Consequently every generator in this presentation is a line
bundle transvection. Together with Lemma~\ref{rem:normal}
this proves the equality in Theorem~\ref{th:fixed}. Alternatively,
tensoring both bases by arbitrary line bundles preserves the
group by mutation and realizes every line class in the first
entry of the product.

\subsection{Arithmeticity and derived autoequivalences}\label{ss:density}
We give the density argument in the spirit of
\cite[Theorem~6.2 and Proposition~6.3]{Lunts}.
Let $D$ be the complex Zariski closure of the subgroup generated
by the line transvections in $\operatorname{Sp}(H_\C)$.
For a line class $v$, powers
of $T_v$ give the whole one-parameter group
$x\mapsto x-t\chi(v,x)v$ in $D$. Since these connected
subgroups generate a Zariski dense subgroup, $D$ is connected.
Let $\mathcal R$ be the $D$-orbit of $[\cO_Z]$. Its linear span is $D$-stable.
For any line bundle $F$ and ample bundle $B'$ on $Z$ both
$\chi(\cO_Z,(B')^m)$ and $\chi((B')^m,F)$ are nonzero for
$m\gg0$, by the leading cubic term of Riemann--Roch. Applying
first $T_{(B')^m}-1$ and then $T_F-1$ puts $[F]$ in the span.
Line bundles generate $P$ by the surface generation in
Theorem~\ref{prop:surfaceframe} and K\"unneth. Since $P$
has finite index, $\mathcal R$ spans $H_\C$.

For completeness, $\operatorname{Lie}D$ contains the squares
$v^2$ for $v\in\mathcal R$ under the natural identification
$\mathfrak{sp}(H_\C)=\operatorname{Sym}^2 H_\C$, by conjugation.
For each such $v$, the vectors $w\in\mathcal R$ with
$\chi(v,w)\ne0$ form a nonempty open subset, hence still span
by irreducibility of the orbit. The brackets of $v^2,w^2$
are nonzero multiples of $vw$ for these pairs. Thus the Lie
algebra is full, giving $D=\operatorname{Sp}(H_\C)$. The
inclusion of Lemma~\ref{rem:normal} already implies that $G_s$
is Zariski dense.

We apply the criterion of Bajpai--Dona--Nitsche
\cite[Lemma~1]{BDN}. For a Zariski dense subgroup of the
symplectic group of an integral lattice of rank at least four
it suffices to exhibit two transvections with independent orthogonal
directions. Here $\rk H=2+2\rho\ge6$. If one surface has
Picard rank at least two choose a nonzero divisor $E$ on
it with $c_i E=0$. By \eqref{eq:koszul} and Riemann--Roch
\[
            \chi(\cO_Z,\cO_Z(E))=c_i E=0 .
\]
For two planes take $E=(1,-1)$ instead. The two products in
\eqref{eq:koszul} agree by exchange of the factors. In both
cases the classes are independent by rank and first Chern
class. This proves arithmeticity.

Each line bundle on $Z$ is spherical since $K_Z$ is trivial
and $H^1(\cO_Z)=H^2(\cO_Z)=0$. Its spherical twist induces
$T_v$ by the defining evaluation triangle \cite[Theorem~1.2
and (1.2)]{ST}. More generally the action of exact $\C$-linear
autoequivalences on even cohomology, read via the Mukai vector,
preserves $K^0_{\rm top}(Z)$ and the Euler form. By Orlov's
representability theorem \cite[Theorem~2.2]{Orlov} each such
equivalence has a Fourier--Mukai kernel. This kernel acts
on topological $K$-theory by pullback,
product and proper pushforward, with the stated cohomological
action by Riemann--Roch. The inverse kernel gives its inverse,
and preservation of the Euler form can be checked on algebraic
classes since $P$ spans over $\Q$. See \cite[Remark~6.1]{Lunts}.
Thus this image lies between $G_s$ and $\operatorname{Sp}(H)$,
proving the finite-index assertion of Theorem~\ref{th:fixed}.

\subsection{The exact index for two primitive anticanonical classes}
We compute the index in twenty-eight of the forty-five cases.
The dual of the lattice of joins will be denoted by
$P^\#=\{x\in H_\Q:\chi(x,P)\subseteq\Z\}$. Put
\[
 \Gamma=\ker\big(\operatorname{Sp}(P)\longrightarrow
                    \operatorname{Aut}(P^\#/P)\big).
\]
Since $P\subset H\subset P^\#$, every element of $\Gamma$
preserves $H$. Every transvection in a vector of $P$ belongs
to $\Gamma$, hence $G_s\subseteq\Gamma$.

\begin{theorem}\label{th:group14}
In Theorem~\ref{th:fixed} suppose both $c_i$ are primitive.
Put $n=\gcd(d_1,d_2)$, $2m=\rk H$, and $b_r=2^{r-1}(2^r+1)$.
Then
\[
 \begin{aligned}
 [\operatorname{Sp}(H):\Gamma]
   &=n^{2m+1}\prod_{p\mid n,\ p\ {\rm prime}}(1-p^{-2m}),\\
 [\Gamma:G_s]&=
 \begin{cases}
  1 & \text{if both degrees are odd},\\
  b_m & \text{if one degree is even and one odd},\\
  4b_{m-1} & \text{if both are even}.
 \end{cases}
 \end{aligned}
\]
When at least one degree is even the formula
\[
 q(i^*F\bmod 2P)=\chi_M(F,F)\bmod 2,\qquad F\in K^0_{\rm top}(M),
\]
defines a quadratic refinement on $P/2P$. It is zero on the
radical and has Arf invariant zero on the nondegenerate quotient.
In these cases $G_s$ consists exactly of those $g\in\Gamma$ such that
\begin{equation}\label{eq:dualquad}
   q(gx-x)+\chi(x,gx-x)=0\bmod 2\qquad (x\in P^\#).
\end{equation}
\end{theorem}

When $P=H$, condition \eqref{eq:dualquad} is just preservation
of $q$ modulo two. For the two pentagons both degrees are odd,
so $G_s=\Gamma$ and the index in $\operatorname{Sp}(H)$ is
$5(5^{22}-1)$.

\begin{proof}
\emph{The discriminant group.}
Write $t_i=[\cO_Z(c_i)]-1$ and $a_0=t_1-t_2$. With
$\chi_i(u)=\chi_{S_i}(\cO_{S_i}(u))$, \eqref{eq:koszul} gives
\[
 \chi(t_1,\cO_Z(u,v))=-(c_1 u)(c_2 v)-d_1\chi_2(-v).
\]
Indeed $\chi_1(u-c_1)=\chi_1(-u)$ and
$\chi_1(c_1-u)-\chi_1(-u)=d_1-c_1u$. Subtract the formula
with factors exchanged. Since the line bundles span $P$,
$\chi(a_0,P)\subseteq n\Z$. There is $b_0\in F^4K$ with
$\chi(a_0,b_0)=1$ by the primitive divisor symbol and duality.
As $[H:P]=n$ by Proposition~\ref{prop:index}, we have
\[
 \begin{aligned}
 P&=\{x\in H:\chi(a_0,x)\equiv0\bmod n\},\\
 H&=(\Z a_0+\Z b_0)\perp L',\qquad
 P=(\Z a_0+\Z n b_0)\perp L'
 \end{aligned}
\]
for a unimodular symplectic lattice $L'$. Thus $P^\#/P$ is generated
by $a_0/n,b_0$ and is isomorphic to $(\Z/n)^2$.

Inside $\operatorname{Sp}(H)$, first impose $ga_0\equiv a_0\bmod nH$.
The index counts the primitive vectors modulo $n$ and hence equals
$n^{2m}\prod_{p\mid n}(1-p^{-2m})$ over the prime divisors.
Indeed every such vector lifts to a primitive one. Choose a nonzero
first coordinate lifting its residue, then adjust the second by a
multiple of $n$ to avoid the prime factors of the first not dividing
$n$, by the Chinese remainder theorem. Primes dividing $n$ already
cannot divide all coordinates. A primitive vector extends to a
symplectic basis. The stabilizer modulo $n$ preserves $P$, acts
trivially on $H/P$, and belongs to $\Gamma$ exactly when
$(ga_0-a_0)/n\in P$. The residue of this difference quotient
in $H/P$ is a homomorphism of the stabilizer onto $H/P$, since
$T_{b_0}^n$ gives $b_0$. This proves the first index.

\emph{Reduction to a quadratic refinement.}
Put $V_2=P/2P$ and write $R_2$ for its radical. Each surface
is a blowup of the plane at one or more points.
Let $\mathcal S$ be the set of classes of line bundles on $Z$.
They span $P$ and are connected by steps of Euler pairing one.
Indeed on each factor the classes $D$ with $c_iD=1$ generate
$L_i$, since their differences give $c_i^\perp$. Tensoring by
such a divisor changes a line bundle $B$ to $B(D)$ with
$\chi_Z(B,B(D))=c_iD$ by the divisor sequence and surface
Riemann--Roch. Inverse steps give pairing $-1$.

Thus $(P,\Delta)$ with $\Delta=G_s\mathcal S$ is a skew-symmetric vanishing
lattice in the sense of Janssen. The set $\Delta$ spans $P$, contains a pair
with pairing one and is a single orbit under the group generated
by its transvections. Indeed a pair with pairing $\pm1$ spans
a unimodular plane on which its two transvections generate
$\operatorname{SL}_2(\Z)$, and conjugation gives all the
transvections of $\Delta$ from those of $\mathcal S$.
See also \cite[Proposition~5.1]{Baraglia}.
By \cite[Theorem~2.5]{Janssen}, recalled in
\cite[Theorem~10]{Schnell}, this group contains the kernel of
the action of $\Gamma$ on $P^\#/2P$. Indeed the identification
$x\mapsto\chi(x,-)$ takes $P^\#$ onto $\operatorname{Hom}(P,\Z)$
and $2P$ onto the image of twice the integral pairing map.
Thus this congruence kernel tests the action on the dual
modulo $2P$, which can be a stronger test than reduction on
$P/2P$.

The reduced vanishing lattice contains an $E_6$ configuration.
Choose exceptional curves $E_i$ on the factors and write
$B_{a,b}=\cO_Z(aE_1+bE_2)$. Then
\[
 \chi_Z(\cO_Z,B_{a,b})=(a+b)(1-ab/2)
\]
by subtracting the two products of the surface Euler
characteristics $1+(\pm a-a^2)/2$ and $1+(\pm b-b^2)/2$.
For the ordered list
\[
 (0,0),\ (1,0),\ (2,0),\ (3,1),\ (0,2),\ (2,3)
\]
apply this formula to the differences. The odd pairings
are exactly $12,23,34,45,36$, where $ij$ denotes positions
$i,j$ in the list. This is the $E_6$ graph. Janssen's classification
and criterion \cite[Proposition~4.13]{Janssen}, recalled in
\cite[\S5.2, Proposition~5.5]{Baraglia}, leave two possibilities
for the image on $V_2$. Among the symplectic transformations
fixing $R_2$ pointwise it is the whole group if there is no
invariant quadratic refinement, and the stabilizer of the
refinement otherwise. In the latter case the reduction of
$\Delta$ consists of all vectors outside $R_2$ of value one.

\emph{Descent of the self-pairing.}
Write $q_M(F)=\chi_M(F,F)\bmod 2$. Its polarization is the
pullback of $\chi_Z$ modulo two by the divisor sequence.
A transvection in a vector outside the radical preserves a quadratic
refinement precisely when the vector has value one.
Every line class pairs to one with another, and $q_M$ takes value one
on all ambient line bundles. Since these generate
$K^0_{\rm top}(M)$, any invariant refinement must pull back
to $q_M$ (the difference is linear). Conversely, descent of
$q_M$ gives an invariant refinement by Theorem~\ref{th:fixed}.
As $i^*$ maps onto $P$, descent is equivalent to vanishing
on $\ker i^*$.

Suppose $F$ has rank and first Chern class zero. Denote by
$p_i$ the surface point classes and write
\[
 \ch_2(F)=a p_1+C+b p_2,\qquad C\in L_1\otimes L_2 ,
\]
suppressing pullbacks. By Riemann--Roch and the characteristic
property of $c_i$,
\[
 q_M(F)\equiv 2ab+C^2\equiv C\cdot(c_1\otimes c_2)\pmod2 .
\]
Indeed the square of a sum is additive modulo two, and
$u^2\equiv c_i u$ on each factor. If $i^*F=0$, rank and first
Chern class vanish automatically. Pairing the restricted
degree-four symbol with $c_1$ and $c_2$ gives
\[
   C\cdot(c_1\otimes c_2)=-b d_1=-a d_2 .
\]
This proves descent if either degree is even.

If both degrees are odd, take
$D=d_1p_1-c_1\otimes c_2+d_2p_2$. It satisfies
$(c_1+c_2)D=0$, so $i^*D=0$ by the divisor description of
$H^4(Z,\Z)$ in Proposition~\ref{prop:index}. Lift $D$ to
$F^4K^0_{\rm top}(M)$ using the filtered basis there.
Its restriction belongs to $F^6K$. Subtract a multiple of
$[\cO_{\pt}]\boxtimes([\cO(E_2)]-1)$ to make the restriction
zero, since this class restricts to a generator of $F^6K$
by $c_2 E_2=1$. This leaves $D$ unchanged and gives
$q_M(F)\equiv d_1d_2\equiv1$, obstructing descent.

\emph{The radical and the Arf invariant.}
For this step suppose at least one degree is even, say $d_1$.
Let $U$ be the image of $P\cap F^4K$ in $V_2$. It is isotropic
of dimension $m$, since $P\cap F^4K$ is primitive in $P$ and has
rank $m$. For $u\in U$ lift an integral representative in $P\cap F^4K$
to $F$ on $M$, necessarily of rank and first Chern class zero.
In the notation above
\[
 \chi(t_1,u)\equiv -b d_1-C\cdot(c_1\otimes c_2)
   \equiv q(u)\pmod2 .
\]
For odd $n$ the space $V_2$ is nondegenerate. For even $n$
its radical has basis $a_0,n b_0$ modulo $2P$. Only the line
of $n b_0$ lies in $U$, by the primitive divisor symbol of $a_0$.
The displayed identity gives $q(n b_0)=0$ when $n$ is even.
For the other generator, surface Riemann--Roch gives
$\chi_i(-c_i)=\chi_i(0)=1$ and $\chi_i(c_i)=1+d_i$. Hence
\[
 \begin{aligned}
 q(t_i)&\equiv 2-\chi_i(c_i)-\chi_i(-c_i)
              =-d_i\equiv d_i\pmod 2,\\
 \chi(t_1,t_2)&=-d_1\big(\chi_2(-c_2)-\chi_2(0)\big)=0 .
 \end{aligned}
\]
The first line uses the ambient self-pairing of the difference
of two line classes. The second subtracts the values at $(0,c_2)$
and $(0,0)$ in the formula for $\chi(t_1,\cO_Z(u,v))$.
Consequently $q(a_0)\equiv d_1+d_2\equiv0$ when $n$ is even.
Thus $q$ descends to $V_2/R_2$ and the image of $U$ there
is Lagrangian in either case.

Write $2r=\dim(V_2/R_2)$ and use the same letters for images
in this quotient. Choose a symplectic basis $e_j,f_j$ with
the $e_j$ spanning the image of $U$. The value of $q$ is
constant on $t_1+U$, which contains $\sum_j q(e_j)f_j$. Thus
\[
 \operatorname{Arf}(q)=\sum_j q(e_j)q(f_j)=q(t_1)=0 .
\]
Summing $(-1)^q$ on each symplectic plane and multiplying gives
$2^r$, hence $q$ has $b_r$ zeros. Every refinement on the
quotient is $q+\chi(v,-)$ for a unique $v$ there. It has the
same number of zeros precisely if $q(v)=0$, by translating by
$v$. All these refinements are in the orbit of $q$ by
transvections in lifts of $v$ to $P$. Thus the image of $G_s$
on $V_2$ has index $b_r$ in that of $\Gamma$, by the reduced
classification. Here $\Gamma$ fixes $R_2$ pointwise, since for
a lift $z$ of a radical vector one has $z/2\in P^\#$.

\emph{Passage to the dual lattice.}
For $g\in\Gamma$ put
\[
 d_g(x)=gx-x\bmod 2P\in V_2,\qquad x\in P^\# .
\]
Triviality on the discriminant group gives $(g-1)P^\#\subset P$,
hence $(g-1)2P^\#\subset 2P$. Thus $d_g$ is defined on
$P^\#/2P^\#=V_2^\vee$, with $d_g=0$ precisely when $g$ acts
trivially on $P^\#/2P$. The map $V_2\to V_2^\vee$ induced by
inclusion is the reduced pairing. For odd $n$ it is an isomorphism.
Thus trivial action on $V_2$ implies $d_g=0$, and Janssen's congruence theorem
proves the index assertion for odd $n$, including the case of
two odd degrees where the reduced group is symplectic.

Whenever $q$ exists, set
$f_g(x)=q(d_g(x))+\chi(x,d_g(x))\bmod 2$.
It restricts on $P$ to $q(gx)+q(x)$.
The pairing with $x$ is well defined since $\chi(x,2P)\subset
2\Z$. We have
\[
 d_{gh}(x)=d_g(hx)+d_h(x),\qquad
 f_{gh}(x)=f_g(hx)+f_h(x).
\]
Indeed the cross term $\chi(d_h(x),d_g(hx))$ in the polarization
of $q$ changes $\chi(x,d_g(hx))$ into $\chi(hx,d_g(hx))$
modulo two. For a transvection in a line
class $v$, $d_g(x)=-\chi(v,x)v$ modulo two and $q(v)=1$,
so $f_g$ vanishes. This proves necessity of
\eqref{eq:dualquad}, and sufficiency for odd $n$ by the preceding
paragraph.

Now let $n$ be even and let $\Gamma_0$ be the kernel of the
action of $\Gamma$ on $V_2$. For $g\in\Gamma_0$, $d_g$ vanishes
on the image of $V_2$ in $V_2^\vee$ and takes values in $R_2$.
Indeed for $z\in P$ we have
$\chi(gx-x,z)=\chi(x,g^{-1}z-z)\in2\Z$. The image of
$V_2\to V_2^\vee$ annihilates $R_2$ and has dimension
$\dim V_2-\dim R_2$, so it is exactly the annihilator.
Restriction of functionals to $R_2$ therefore induces a map
\[
                  d_g:R_2^\vee\longrightarrow R_2 .
\]
For $x,y\in P^\#$ expand $\chi(gx,gy)-\chi(x,y)=0$.
The term $\chi(gx-x,gy-y)$ is even, so
$\chi(x,d_g(y))=\chi(y,d_g(x))$ modulo two. This proves symmetry.
For $g,h\in\Gamma_0$ we have $hx-x\in P$ and $d_g|_P=0$,
so the maps add under composition. For a basis $z_1,z_2$ of
$R_2$, the transvections in lifts to $P$ of $z_1,z_2,z_1+z_2$
belong to $\Gamma_0$. They give the three maps
$\lambda\mapsto\lambda(z)z$ for these $z$, spanning the whole
three-dimensional space of symmetric matrices. Hence the image
has order eight. The kernel lies in $G_s$ by Janssen's theorem.
As $q$ vanishes on $R_2$, condition \eqref{eq:dualquad} here
says $\lambda(d_g\lambda)=0$ for all $\lambda\in R_2^\vee$,
that is, the symmetric matrix is alternating.

Both alternating matrices occur in $G_s\cap\Gamma_0$.
Indeed choose a reduced line class $v$. The four vectors
\[
                 v,\quad v+z_1,\quad v+z_2,\quad v+z_1+z_2
\]
are reductions of members of $\Delta$, by the reduced orbit
description. Multiply their four transvections using these lifts.
All mutual pairings of the lifts are even. Each term involving
two or more transvection differences therefore lies in $2P$,
even for $x\in P^\#$, since the first pairing with $x$ is
integral. For their product $g$ we obtain in $V_2$
\[
 d_g(x)=\sum_{z\in R_2}\chi(v+z,x)(v+z)
       =\chi(z_1,x)z_2+\chi(z_2,x)z_1 .
\]
The constant and linear terms in $z$ cancel in the sum.
The result vanishes on $P$, so $g\in\Gamma_0$, and is the
nonzero alternating map on $R_2^\vee$ since every functional
there lifts to $P^\#$. This works for every even $n$, including
$4\mid n$. Janssen's congruence theorem now gives
$[\Gamma_0:G_s\cap\Gamma_0]=8/2=4$. Any element satisfying
\eqref{eq:dualquad} matches an element of $G_s$ on $V_2$,
and the remaining element of $\Gamma_0$ still satisfies the
condition. It therefore also belongs to $G_s$. This proves the
group description and the index $4b_{m-1}$.
\end{proof}

\subsection{Kontsevich's comparison on total cohomology}
\label{ss:lunts}
Two issues remain in passing from Theorem~\ref{th:fixed} to
\cite[Conjecture~1.5]{Lunts}. The conjecture uses the images on
\emph{all} rational cohomology, and in the toric case the mirror
family allows all coefficients to vary. Write $G_{\rm mon}(\cV)$
for the image of monodromy of a smooth projective family $\cV$
and $G_{\rm eq}(Z)$ for the image of the exact $\C$-linear
autoequivalences of $D^b\operatorname{Coh}(Z)$, both on total
rational cohomology. Following \cite[Definition~1.4]{Lunts},
write $\sim$ for the equivalence generated by passage to a
finite-index subgroup or quotient by a finite normal subgroup.

\begin{corollary}[From mirror monodromy to autoequivalences]
\label{cor:lunts}
Under the assumptions of Theorem~\ref{th:fixed}, let $\cV$ be
the compact pencil over $B$, or a smooth projective family
over a connected smooth base whose pullback to a nonempty
Zariski open subset of $B$ is that pencil there. Then for
every smooth anticanonical $Z\subset S_1\times S_2$,
\[
                   G_{\rm mon}(\cV)\sim G_{\rm eq}(Z).
\]
In fact the two images have finite-index subgroups conjugate
by a parity-reversing rational linear isomorphism. For the
pencil itself these subgroups can be taken to be its full
monodromy image and the image of the line bundle twists.

For two toric surfaces the conclusion also holds for the full
Batyrev mirror family on a fixed maximal projective crepant
partial resolution, over the open set parametrizing smooth
hypersurfaces. Thus for these dual families we obtain
the direction of \cite[Conjecture~1.5]{Lunts} with monodromy on
the Batyrev mirror and autoequivalences on the original
anticanonical family. The assertion for every smooth $Z$
includes the very general fibre used to define the
autoequivalence group of a family in \cite[\S1.2]{Lunts}.
\end{corollary}

\begin{proof}
\emph{The action in odd degree on $Z$.}
By weak Lefschetz and duality the only odd cohomology is $H^3$.
We show that the action there is finite. For a Fourier--Mukai
kernel $\cP$ the correspondence is
\[
            v(\cP)=\ch(\cP)\sqrt{\operatorname{td}(Z\times Z)}
\]
by \cite[\S2.2]{Lunts}. It preserves parity and $p-q$ on Hodge
components, since the kernel class is a sum of classes of type
$(j,j)$. On $H^3$ only its degree-six term acts, so the action
preserves each Hodge summand. It preserves the cup pairing as
well. Indeed by duality for the projections and $K_Z=\cO_Z$,
the inverse equivalence has kernel the transpose of
$\cP^\vee[3]$. In degree six the shift cancels the sign from
dualization, since the Todd square root has components only in
degrees divisible by four. Thus the inverse correspondence
in this degree is the transpose, which acts by the adjoint for
cup product by the projection formula.

The preserved lattice is $v(K^1_{\rm top}(Z))$ by topological
Riemann--Roch applied to the kernel and its inverse
\cite[\S2.1]{AddTh}, \cite[\S2.2]{Lunts}. In fact it is
$H^3(Z,\Z)$ here. The torsion-free cohomology calculation in
Proposition~\ref{prop:ambient} leaves just the degree-three
graded piece in odd topological $K$-theory, with the integral
leading Chern character, and the Todd factor leaves it unchanged.
All of $H^3$ is primitive since $H^5=0$. The Hodge--Riemann
relations therefore give a positive definite Hodge metric
preserved by this action. A lattice has only finitely many
isometries for such a metric.

Consequently projection of $G_{\rm eq}(Z)$ to even cohomology
has finite kernel. The line bundle twists act trivially on
$H^3$ since the correction to the diagonal in their kernels
is an exterior product of even classes. Their total image
therefore maps isomorphically to $G_s$ and has finite index in
$G_{\rm eq}(Z)$ by Theorem~\ref{th:fixed}.

\emph{The action in even degree on the mirror.}
Write $Y$ for a fibre of $\cV$. We have $H^1(Y,\Q)=0$ and
$H^{2,0}(Y)=0$ by Theorem~\ref{th:pent}(i) and constancy of
Hodge numbers. A relatively ample class $h$ is fixed by
monodromy. On the primitive part of $H^2(Y,\Q)$ the form
$(x,y)\mapsto\int_Y hxy$ is negative definite by the Hodge
index theorem. Its integral isometry group is finite. Hard
Lefschetz identifies $H^4$ with $hH^2$, and the end degrees
are fixed. Thus projection to $H^3$ has finite kernel.
For the pencil itself each meridian acts trivially outside
degree three by Picard--Lefschetz, since it smooths a single
ordinary double point. These meridians generate $\pi_1(B)$.

Inclusion of a nonempty Zariski open subset of $B$ induces a
surjection on fundamental groups, so the middle image for $\cV$ contains
$G_s$ under the marking and Poincar\'e duality. It lies in
the same integral symplectic group and hence contains $G_s$
with finite index. Since the kernel is finite, the pencil
image has finite index also on total cohomology. On the
remaining summands choose any
rational isomorphism $H^{\rm even}(Y,\Q)\simeq H^3(Z,\Q)$.
Both dimensions are $2+2(\rho+d_1d_2)$ by
Theorem~\ref{th:pent}(i). Together with the marked comparison
$H^3(Y,\Q)\simeq K^0_{\rm top}(Z)\otimes\Q
\xrightarrow[v]{\sim} H^{\rm even}(Z,\Q)$ this conjugates the
pencil image to the twist image, proving the first assertion.

\emph{The toric family.}
Take toric boundaries, identity characters and general nonzero
weights as in Theorem~\ref{th:fixed}. The Newton polytope of
the dual family is the fan polytope of $M$. Its lattice points
are the origin and the primitive rays $b_a$ by
Section~\ref{ss:iritani}. Thus the equations on the torus have
the form $\sum_a\lambda_a t^{b_a}-s=0$. Keeping the $\lambda_a$
fixed gives our open levels $U_s$. They are nondegenerate for
$s\in B$ since the level is smooth and the exponents on each
proper face are linearly independent. Batyrev's smoothness
and Hodge number formulas in dimension four
\cite[Corollaries~4.2.3 and~4.5.1]{BatDual} give smooth
Calabi--Yau closures $Y_s$ on the chosen resolution with
\[
             h^{2,1}(Y_s)=h^{1,1}(Z)=\rho,\qquad
             h^{1,1}(Y_s)=h^{2,1}(Z)=\rho+d_1d_2.
\]
Here one can compute on a general nondegenerate member on the
$Z$ side since the smooth parameter locus is connected.

In particular $b_3(Y_s)=b_3(V_s)$. The graph of the identity
on $U_s$ gives an isomorphism
\[
          H^3(V_s,\Z)\simeq H^3(Y_s,\Z)/\operatorname{tors}.
\]
Indeed the graph closure and its transpose send the duals of
compact cycles in $U_s$ to the same duals in the other closure,
as in the proof of Theorem~\ref{cor:iritani}. The joins span
over $\Q$ on $V_s$, and their intersections can be taken in
$U_s$. Thus the composite is the identity there, the ranks
agree, and the two integral correspondences are inverse
isometries modulo torsion. This comparison respects transport.
Locally one can move the finitely many compact representative
cycles inside the common smooth open family by lifting a small
base motion near their supports. They give flat classes in
both proper families and determine the comparison over $\Q$.

It follows that the full toric family has middle image between
$G_s$ and $\operatorname{Sp}(H)$. Its even image is finite by
the polarization argument above. Pass to the kernel of this
even action and require that the middle action lie in $G_s$.
The resulting subgroup still has finite index, projects
injectively to a finite-index subgroup of $G_s$, and is
conjugate to the corresponding subgroup of the twist image by
the same construction. This proves the assertion on total
cohomology.
\end{proof}

The arithmeticity assertion concerns the two symplectic
images. The identification on the complementary summands is
noncanonical. The comparison leaves open the reverse direction
of the conjecture and makes no claim that the full images are
conjugate or that paths lift to autoequivalences.

\section{Lattices generated by periods}\label{sec:orbits}
Put $p=[\cO_{\pt}]$ on $Z$. By \eqref{eq:pentcentral},
$L^{-3}\int_{\delta_p}\omega=A$. We use the same constant
factor $L^{-3}$ for every compact period and take germs at the
base point. Let $U$ be the level in the product of the two
affine loop mirrors, with inclusion $j:U\hookrightarrow V_s$.
Write $h_i$ for the divisibility of $c_i=c_1(TS_i)$ in the
Picard group.

\begin{theorem}[Integer spans of periods]\label{th:orbits}
Under the hypotheses of Theorem~\ref{th:fixed} the map from
$H\otimes\C$ to period germs in $s$ is injective. One has
\[
 \sum_{g\in G_s}(g-1)H=P,\qquad
 J_{\rm per}:=\Z[G_s]p=P+\Z p
          \ \subseteq\ J_{\rm open}:=j_*H_3(U,\Z)\subseteq H .
\]
The branches of $A$ span the rational compact period space.
Their integral span corresponds to $J_{\rm per}$, with
\[
 H/J_{\rm per}\simeq H^4(Z,\Z)/i^*H^4(M,\Z),\qquad
 [H:J_{\rm per}]=[H:P]/\gcd(h_1,h_2).
\]
This index is one for exactly fourteen of the forty-five unordered
pairs of deformation types. For toric boundaries on both factors
with identity characters,
\[
 J_{\rm open}=J_{\rm per},\qquad
 \Lambda_{\rm aff}/\Lambda_{\rm comp}
       \simeq\operatorname{Hom}(H/J_{\rm per},\Q/\Z)
\]
in the notation of Section~\ref{ss:iritani}.
\end{theorem}

The proof of Theorem~\ref{th:orbits} uses just the simultaneous marking and the inclusion
of the line bundle transvections obtained by varying parameters.
It is independent of the classification of exceptional bases
and the arithmeticity assertion of Theorem~\ref{th:fixed}.

For the quintic Iritani had already identified the compact
overlattice in \cite[Example~6.18]{Ir}. See also Doran--Morgan
\cite{DMor} on invariant lattices for rank-four variations and
Yamamoto \cite[Theorem~1.4 and Corollary~1.5]{Yam} on tropical lifts and Gamma asymptotics
for ambient classes. For Schoen threefolds, \DJ onlagi\'c
\cite[Theorems~5.5 and~6.4]{Don} describes periods by vanishing
cycles and computes the local vanishing subgroup at a resolved
pair of multiplicative fibres. Pichon-Pharabod \cite{PP} computes
integral homology, intersections and periods, including a
proper parabolic sublattice in Example~14, and studies Gamma
formulas for Hadamard products. Here the additive identification
of bases gives a comparison with the full topological $K$-group
of a specified anticanonical section. We determine the group
obtained by moving the sum alone and compare its two integral
spans with the image of open homology.

We first compute two subgroups of $H$ from the action of $G_s$.
We then compare them with the cycles supported on the open
mirror. The image of open homology can depend on the span of
the chosen boundary divisors even when the monodromy group is
unchanged.

\subsection{Continuation from the point class}
We use the simultaneous marking of
Section~\ref{sec:fixed}. By Lemma~\ref{lem:common} and
\eqref{eq:grid} all generators act trivially on $H/P$ since
their directions belong to $P$. In the other direction
Lemma~\ref{rem:normal} gives $T_v\in G_s$ for every line
class $v$. Riemann--Roch gives $\chi(v,p)=1$, hence
\[
                      (1-T_v)p=v.
\]
These classes generate $P$ integrally by
Theorem~\ref{prop:surfaceframe} and K\"unneth. Thus
$P\subseteq\sum_g(g-1)\Z p\subseteq\sum_g(g-1)H\subseteq P$,
and we obtain
\begin{equation}\label{eq:orbits}
   \sum_{g\in G_s}(g-1)H=P,\qquad J_{\rm per}=P+\Z p .
\end{equation}

Map $x\in H_\C$ to the germ $L^{-3}\int_{\delta_x}\omega$
at $s_0$, with weights and characters fixed. This takes $p$
to $A$ by \eqref{eq:pentcentral}. Its kernel is monodromy stable
by continuation of a zero germ and proper since $A$ tends to one.
Here is a direct irreducibility argument. If the kernel contained
$x\ne0$, some line class $v$ would pair nontrivially with $x$,
by nondegeneracy and the finite index of $P$. Then
$(1-T_v)x=\chi(v,x)v$ puts $v$ in the kernel. For any other
line class $w$ take the class $a$ of a sufficiently high power
of an ample line bundle. Both $\chi(a,v)$ and $\chi(w,a)$
are nonzero by the leading cubic term of Riemann--Roch.
Applying $1-T_a$ and then $1-T_w$ puts $w$ in the kernel,
a contradiction since the line classes span $H_\C$. Thus the
period map is injective, and the integral span of the branches
of $A$ is isomorphic to $J_{\rm per}$. We used the periods
before division by $A$, so their continuation is linear.

Write $g_0=\gcd(h_1,h_2)$ and
$C_Z=H^4(Z,\Z)/i^*H^4(M,\Z)$. The filtration calculation of
Proposition~\ref{prop:index} gives
\begin{equation}\label{eq:coinmarked}
 0\longrightarrow (\Z/g_0)p\longrightarrow H/P
   \longrightarrow H/J_{\rm per}\simeq C_Z\longrightarrow0 .
\end{equation}
Indeed subtract a restriction matching the rank and first
Chern class and take the degree-four symbol modulo ambient
symbols. Its kernel modulo $P$ is the point subgroup, of order
$g_0$ by the top filtration calculation. In particular
\[
 [H:J_{\rm per}]=h_2^{\rho_1-1}h_1^{\rho_2-1}
        \gcd(d_1,d_2,h_1h_2k_1,h_1h_2k_2).
\]
If either class is imprimitive this is greater than one, including
the two-plane case where it equals nine. Otherwise the degrees
range from two to eight, one type in each degree, and the index
is their gcd. There are fourteen coprime unordered pairs in this
range, out of the $45$ pairs in total. In all fourteen $P=H$.

In the toric setting of Theorem~\ref{cor:iritani},
\eqref{eq:openimage} gives $J_{\rm open}=P+\Z p$ without
a separation hypothesis. Under the assumptions of
Theorem~\ref{th:fixed}, \eqref{eq:orbits} identifies this group
with $J_{\rm per}$.
In particular the dual quotient in \eqref{eq:dualindex} is the
group of characters of the failure of the branches to span
integrally. For the bicubic the variation subgroup has index
$27$ and continuation of $A$ has index nine. The corresponding
indices for two quadrics are $64$ and $32$.

\subsection{The finite groups with the point distinguished}
The sequence \eqref{eq:coinmarked} splits by
$x\mapsto\chi(\cO_Z,x)\bmod g_0$ on $H/P$. Only two cases
need checking, since $g_0>1$ requires two planes or two quadrics.
For a plane the difference of the Euler characteristics of
$\cO(a)$ and $\cO(-a)$ is $3a$. For a quadric the two Euler
characteristics for opposite divisor classes agree modulo two.
Apply \eqref{eq:koszul} to products of line bundles to obtain
divisibility by $g_0$ on $P$. The point maps to one.

For clarity the groups $C_Z$ themselves can be read off
without a matrix reduction. For primitive classes they are
cyclic of order $\gcd(d_1,d_2)$. If only the first class is
primitive put $h=h_2$. Then
\begin{equation}\label{eq:smithmixed}
 C_Z\simeq
 \begin{cases}
   (\Z/h)^{\rho_1-1},& h\nmid d_1,\\
   \Z/\gcd(hd_1,d_2)\oplus(\Z/h)^{\rho_1-2},&h\mid d_1 .
 \end{cases}
\end{equation}
Indeed writing $c_1=d_1e+f$ with $c_1 e=1$ and
$f\in c_1^\perp$, the presentation of Proposition~\ref{prop:index}
kills $q_2^\perp$ and identifies $e_2$ with $-he$. This leaves
\begin{equation}\label{eq:presentmixed}
 C_Z=\frac{\Z e\oplus(c_1^\perp/h c_1^\perp)}
        {\langle d_1e+\bar f,\ d_2 e\rangle}.
\end{equation}
If $h\nmid d_1$, then $d_1$ is a unit modulo $d_2$, a power
of the prime $h$, and $e$ can be eliminated. Otherwise
$\bar f\ne0$ by primitivity. Eliminate this basis direction
instead, imposing $hd_1e=0$.

For two planes, a plane and a quadric, and two quadrics,
respectively, the groups are
\[
             (\Z/3)^2,\qquad \Z/3,\qquad
                         (\Z/2)^3\oplus\Z/4 .
\]
The first follows from the two point columns, the second from
the index. For the last, divide all the degree-four columns
by two. The resulting primitive presentation with $q_1,q_2$
in place of $c_1,c_2$ has cyclic quotient of order two since
$q_1^2=q_2^2=2$. Restoring the factor two gives the assertion.

\begin{remark}\label{rem:six}
For the dual $P^\#$ under $\chi$ each generating transvection
acts trivially on $P^\#/P$, since its direction belongs to $P$.
Thus the fixed pencil preserves every intermediate lattice.
For the two pentagons the alternating discriminant group is a
plane over $\mathbb F_5$, and all six lines give unimodular
extensions stable under $G_s$. Only one survives the weight
turns by Lemma~\ref{lem:unique}. Even arithmetic monodromy in
$s$ alone therefore leaves an ambiguity in recovering the full
compact lattice from the joins.
\end{remark}

\subsection{The image of the open level}\label{ss:openimage}
We compare the period orbit with $J_{\rm open}=j_*H_3(U,\Z)$
from Section~\ref{ss:iritani}. Here $U=X\cap(Y_1\times Y_2)$
omits the sections over the finite plane. Take the general
pencils of Theorem~\ref{th:fixed} at a large positive base
point. Homology has integral coefficients.

For each factor let $N_i\subset K(S_i)$ be the kernel of the
boundary map to $H_1(E_b^\circ)$ in the punctured fibre, using
Theorem~\ref{prop:surfaceframe}. Thus $N_i=H_2(Y_i)$ under
that identification since $H_2(E_b^\circ)=0$. Every element has
rank zero by Lemma~\ref{lem:circle}.

\begin{lemma}\label{lem:openlift}
For $D\in N_1$ the class $J_D$ of Theorem~\ref{th:cap} can be
represented in $U$. Its representative maps in $U_1\times U_2$
to the exterior product of the image of $D$ in $H_2(U_1)$ with
the image of the vanishing circle $a_2$ in $H_1(U_2)$.
The same holds with the factors exchanged. In particular
$J_{\rm per}\subseteq J_{\rm open}$.
\end{lemma}
\begin{proof}
Choose compact absolute two-cycles $C$ in $Y_1$ for a basis of
$N_1$ and take $s=2b$ with $b$ greater than $|w_1|$ on their
supports and all absolute critical values. An absolute cycle
represents its own transport to the opposite cut, by naturality
of the map from absolute to relative homology as the end moves.
In the construction of $J_D$ we can therefore use $C$ itself.
Take $a_2$ away from the sections and transport it over
$v=s-w_1(z)$ for $z\in C$, using a trivialization with the
sections over $\Re v>b$. The resulting cycle is closed in $U$
without any correction or cap. Its pairings are \eqref{eq:cap}.
Contracting the base values of the second factor within that
half-plane gives the asserted exterior product in $U_1\times U_2$.

The point on $S_1$ belongs to $N_1$ by the chamber torus in
Theorem~\ref{prop:surfaceframe}. Its $J_D$ is the point
class on $Z$ by \eqref{eq:cap}. The joins already lie in $U$,
which proves the inclusion by \eqref{eq:orbits}.
\end{proof}

Equation \eqref{eq:opendual} now relates the two lattices of
integral cohomology to the image computed by open cycles.
For toric boundaries and identity characters on both sides,
\eqref{eq:openimage} and \eqref{eq:orbits} give
$J_{\rm open}=J_{\rm per}$ under the separation assumptions above.

We record the topology that controls the difference in general.
The cell attachments of Proposition~\ref{lem:b3} give
$H_3(U_i)=0$ and
\[
 H_1(U_i)=H_1(E_b)/\partial K(S_i)\simeq\Z/h_i.
\]
Indeed $\partial\cO_{S_i}$ and $a_i$ form a basis and the
rank-zero boundaries generate $h_i\Z a_i$ by
Lemma~\ref{lem:circle} and unimodularity of $L_i$.
Also the image in $H$ of
\begin{equation}\label{eq:openker}
 \ker\big(H_3(X)\longrightarrow H_3(U_1\times U_2)\big)
\end{equation}
is $P$. The exact sequence of the pair identifies this kernel
with the image of the relative boundary. By Lemma~\ref{lem:common}
the thimbles give an integral basis and their boundaries in $V$
give the joins of two bases, generating $P$.
If both $c_i$ are primitive, K\"unneth gives $H_3(U_1\times U_2)=0$.
In that case
\[
                       J_{\rm open}=J_{\rm per}=P
\]
for every choice of the boundaries in Theorem~\ref{th:pent}.

\subsection{Closed classes on a surface}
The following calculation makes the dependence on the boundary
explicit. Use the notation of Section~\ref{sec:compact} for one
surface, put $L_S=H^2(S,\Z)$ and write
\[
 B_S=\sum_{a=1}^r\Z[D_a]\subset L_S,\qquad \ell=\rk B_S.
\]

\begin{lemma}\label{lem:closedclasses}
For a smooth character,
\[
 b_1(Y_\chi)=r-\ell,\qquad
 0\longrightarrow\Z[\cO_{\pt}]\longrightarrow
 H_2(Y_\chi)\xrightarrow{\,c_1\,} B_S^\perp\longrightarrow0
\]
where the first Chern class uses the surface comparison.
\end{lemma}
\begin{proof}
Put $B=R\setminus Y_\chi$. By duality with supports,
$H_1(Y_\chi)$ is the cokernel of the intersection map
$H_2(R)\to H^2(B)$, with one coordinate for each component,
since $H_1(R)=0$. The rational nullity of the component
intersection matrix equals $b_1(Y_\chi)$. Indeed the span of
the components contains the sum of a fibre and a section, of
square one, so is nondegenerate by the Hodge index theorem.

Compute the nullspace using the resolution in
Proposition~\ref{prop:pencils}. Label the old lines by the edges
$(a,a+1)$ and write $x_a$ for their coefficients. The row of each
$(-1)$-section forces its coefficient to be $x_a$ for the line it
meets. The fibre components have square $-2$. Along the chain
from $x_{a-1}$ to $x_a$ with $m_a-1$ inserted components their
coefficients interpolate linearly with slope
$y_a=(x_a-x_{a-1})/m_a$. The equation at the old line is
$x_a=y_a-y_{a+1}$. Hence
\[
             (m_a-2)y_a+y_{a-1}+y_{a+1}=0.
\]
Conversely these equations recover the null vector by the same
formulas. Neighbours are counted twice for $r=2$. This is the
matrix of the $D_a$ on $S$ by adjunction. Their span contains
the ample class $c$, so its nullity on the list of generators
is $r-\ell$, proving the first assertion.

The pair $(Y_\chi,E_b^\circ)$ has vanishing relative $H_1$ by
the excision of sections in Theorem~\ref{prop:surfaceframe}
and the two-cell attachments. Since $H_1(E_b^\circ)$ has rank
$r+1$, the kernel of the punctured boundary has rank
\[
  (2+\rk L_S)-(r+1)+b_1(Y_\chi)=1+\rk L_S-\ell.
\]
It is primitive in $K(S)$ since $H_1(E_b^\circ)$ is free.
It contains the point and consists of rank-zero classes.
For a turn of any one weight at fixed character, a compact
absolute representative can be kept fixed, taking the cut
sufficiently far out for the whole turn. By
Theorem~\ref{prop:surfaceframe} its class in $K(S)$ is
therefore fixed by tensoring with $\cO_S(-D_a)$. For a rank-zero
class $F$ the difference $F\otimes\cO_S(-D_a)-F$ has degree-four
symbol $-c_1(F)\cdot D_a$ times the point. Hence
$c_1(F)\in B_S^\perp$. Modulo the point the rank-zero group
identifies with $L_S$ by $c_1$. The image of the kernel modulo
the point is primitive there and has the full rank of $B_S^\perp$,
which proves equality.
\end{proof}

\subsection{One primitive factor and a toric plane or quadric}
\begin{theorem}\label{th:mixed}
Assume the hypotheses of Theorem~\ref{th:fixed}. Thus the
characters are smooth, the weights nonzero, the critical points
Morse with distinct values in each pencil, and all sums of one
value from each pencil pairwise distinct. Suppose further that
$c_1=c_1(TS_1)$ is primitive and $S_2$ is $\PP^2$ or
$\PP^1\times\PP^1$ with toric boundary and identity character.
Put $\ell=\rk B_{S_1}$, $h=h_2$, $k=k_2$, so $(h,k)$ equals
$(3,1)$ or $(2,2)$ respectively. Then $J_{\rm per}=P$ and
\[
 J_{\rm open}/P \simeq B_{S_1}^\perp/h B_{S_1}^\perp
                      \simeq(\Z/h)^{\rho_1-\ell},
\]
\[
 [H:J_{\rm per}]=h^{\rho_1-1}\gcd(d_1,hk),\qquad
 [H:J_{\rm open}]=h^{\ell-1}\gcd(d_1,hk).
\]
In particular for the plane the exponent of $3$ in the open
index is $r-1-b_1(Y_1)+\mathbf 1_{3\mid d_1}$, where $r$ is
the number of boundary components on $S_1$.
\end{theorem}
\begin{proof}
The point lies in $P$ by Proposition~\ref{prop:index} since
$h_1=1$. Hence \eqref{eq:orbits} gives $J_{\rm per}=P$.
K\"unneth gives
\[
         H_3(U_1\times U_2)=H_2(U_1)\otimes\Z/h
\]
since $H_1(U_1)=0$. The map to this group from $H_3(U)$ factors
through $H_3(Y_1\times Y_2)$, where $Y_2=(\C^\times)^2$.
The latter group is generated by exterior products, since the
second factor has free homology. Only $H_2(Y_1)\otimes H_1(Y_2)$
can contribute. As the image of $a_2$ generates $H_1(U_2)$,
Lemma~\ref{lem:openlift} realizes all such contributions by
the lifts of $J_D$ for $D\in N_1$. After subtracting these lifts,
the class in $H_3(X)$ lies in \eqref{eq:openker}. Hence these
$J_D$ generate $J_{\rm open}$ modulo $P$.

Since $F^6K\subset P$, the degree-four quotient of
Proposition~\ref{prop:index} computes $H/P$.
The degree-four symbol of $J_D$ in $L_1\oplus L_2$ is
$(c_1(D),0)$ by \eqref{eq:cap}, pairing with rank-zero lifts of
divisors. By Lemma~\ref{lem:closedclasses} this gives exactly
the image of $B_{S_1}^\perp$ in $H/P$. Use \eqref{eq:presentmixed}, with $F=c_1^\perp$,
$c_1\cdot e=1$ and $f=c_1-d_1e$.
If $d_2\nmid d_1$, a relation in $F/hF$ alone must use a
multiple of $d_2/\gcd(d_1,d_2)$ copies of the first relation.
This integer is divisible by $h$ since $d_2$ is a power of the
prime $h$. Thus $F/hF$ injects. The sublattice
$B_{S_1}^\perp\subset F$ is primitive, giving the stated
quotient. If $d_2\mid d_1$, the only possibility is
$d_1=d_2=8$. Then $\rho_1=2$ and $\ell=2$. Indeed if the
boundary classes spanned only a line, they would all be positive
integral multiples of the primitive $c_1$, contradicting their
sum since $r\ge2$. Thus $B_{S_1}^\perp=0$ in this case.
The two indices now follow from \eqref{eq:index}.
\end{proof}

\begin{corollary}\label{cor:localopen}
For a surface with smooth $Y_1$ at the identity character, the
integral kernel of the joint local period map of
Section~\ref{sec:joint-kernel} maps by first Chern
class isomorphically to $B_S^\perp$. In Theorem~\ref{th:mixed},
when the first character is the identity and smooth, the extra
open classes modulo $P$ are thus the reduction modulo $h$ of
this kernel on the first surface.
\end{corollary}
\begin{proof}
By Theorem~\ref{th:surface} this boundary is admissible.
The cup subalgebra generated by the marked
divisors contains $1,c$ and the point since $c^2\ne0$.
Its orthogonal complement is $B_S^\perp\otimes\C$ in degree
two and is killed by cup product with $c$. Thus the cited
kernel theorem identifies the required initial classes with the
intersection of this space with the Gamma lattice. Under
Theorem~\ref{prop:surfaceframe} they are precisely the
rank-zero classes $F$ with $c_1(F)\in B_S^\perp$ and
$\ch_2(F)=0$, since the degree-two term of the Gamma class
is a multiple of $c$. For such a first Chern class $D$ one has
$D^2\equiv cD=0\bmod 2$. Subtracting $(D^2/2)[\cO_{\pt}]$
from $[\cO(D)]-1$ gives the unique required lift.
The second assertion follows from the first formula of
Theorem~\ref{th:mixed}.
\end{proof}

\begin{example}\label{ex:threeindices}
Take a degree-two del Pezzo surface with the bitangent boundary
and a general character, paired with the toric plane at the
identity. Take general nonzero weights as in
Theorem~\ref{th:mixed}. The two components above the bitangent have
self-intersection $-1$ and meet twice. Thus $\rho_1=8$ and
$\ell=r=2$, giving
\[
 P=J_{\rm per}\subsetneq J_{\rm open}\subsetneq H,\qquad
 [H:J_{\rm per}]=3^7,\qquad [H:J_{\rm open}]=3.
\]
The six additional generators modulo $P$ are closed surface
classes crossed with the vanishing circle of the plane pencil.
By \eqref{eq:opendual} the two weight-three lattices differ by
index three here. Thus the index obtained by continuing the
fundamental period can exceed the one testing integrality on
all open cycles.
\end{example}

\section{The two order-five quotients}\label{sec:quotient}
We specialize the compact comparison to the pentagons. In this
case we can also identify the integral extension by weight monodromy
and descend it without inverting five.

\subsection{The pentagon and its monodromy}
Take two copies of the pentagon of Section~\ref{sec:pentagon}
at the identity character. With $(x,y)=(x_1,x_2)$ on the
first of its cyclic charts, write
\begin{equation}\label{eq:penta}
 w_\lambda=\sum_i\lambda_i x_i,\qquad
 \eta_S=d\log x_i\wedge d\log x_{i+1},\qquad
 x_{i-1}x_{i+1}=1+x_i .
\end{equation}
The five sides form an integral divisor basis, so the ten
weights suffice for local
completeness by the proof of Theorem~\ref{th:pent}(i). The
Hodge pairs are $(10,35),(35,10)$ and the index in
Proposition~\ref{prop:index} is five. The class for the structure
sheaf is represented at positive weights and large positive $s$
by the positive real level oriented as the boundary of the sublevel.
Indeed the two positive chambers represent the structure sheaves
by Section~\ref{sec:gamma-pentagon}. One may
truncate their product directly at $s$ by Lemma~\ref{lem:product}.
Each Laurent sum is proper with positive definite Hessian in real
logarithms by \eqref{eq:penta}, so this level is a three-sphere.
The turns of the weights give the line bundle translates, which
span the restriction lattice by the divisor basis and the point
class given by adjacent divisors.

\begin{lemma}\label{lem:unique}
In this case $K$ is the unique unimodular extension of $P$
in $P_\Q$ stable under the ten weight monodromies.
\end{lemma}
\begin{proof}
With dual taken for the alternating Euler form, $P^\#/P$ has
order $25$ and a perfect alternating pairing into $\Q/\Z$.
It is therefore a plane over $\mathbb F_5$. A unimodular
extension determines a line in this plane. We exhibit one
weight action with a unique invariant line.

Take a rational rank-zero class with first Chern class
$D=(c_1-c_2)/5$. It already pairs integrally with $F^4K\cap P$
by the primitive case of Proposition~\ref{prop:index}. Add a
rational degree-four term to its Chern character killing the
pairings with lifts of a divisor basis, then a degree-six term
killing the pairing with the unit. This gives $v\in P^\#$.
Let $t$ be tensoring by the line bundle of a first-factor
pentagon divisor $e$. Then $(t-1)v$ has degree-four symbol
$De=(-e,0)$ in the coordinates of Proposition~\ref{prop:index},
since $(c_1+c_2)(c_1-c_2)e/5=-e\,\pt_2$ on $M$.
This is integral of degree difference $-1$. After lifting that
symbol in $F^4K$ the remaining rational point multiple is integral
by pairing with the unit. Thus $(t-1)v$ gives a nonzero element
of $K/P$. Tensoring acts trivially on $K/P$ since the point
is in $P$ and every coset has a representative in $F^4K$.
Hence $t$ acts by a nontrivial unipotent block with unique
invariant line $K/P$.
\end{proof}

\subsection{The discriminant of the weighted compact pencil}
For each weight list $\lambda$ use $h^5=\prod_j\lambda_j$
and the Weierstrass coefficients of \eqref{eq:pent-masses}
and \eqref{eq:pent-wei} at $\widehat U=u/h$. Set
\[
 D_\lambda(u)=h^7(g_2^3-27g_3^2).
\]
By Proposition~\ref{prop:weighted-pencil}, this is the
characteristic polynomial of $w_\lambda$ on the critical
algebra, independent of the choice of $h$. For the second
list $\mu$ use $s-u$ in place of $u$. The two Weierstrass
equations describe the compact pencil over the regular part
of the common base.

\begin{proposition}\label{prop:pentres}
After resolving the nodes at infinity, the finite singular parameters
of the compact pencil are cut out set-theoretically by
\[
 \Delta(s)=\operatorname{Res}_u(D_\lambda(u),D_\mu(s-u)).
\]
This polynomial is monic of degree $49$ and has simple roots for
general weights. For weights constant on each factor with general
ratio it has nine distinct roots, of multiplicities $25$ once,
$5$ four times and $1$ four times. For equal nonzero weights on
both factors it has six distinct roots.
\end{proposition}
\begin{proof}
A finite singularity is a pair of critical points. The formula for
the resultant of a monic polynomial gives the product of
$s-\alpha-\beta$ over the two root lists, with multiplicity.
General lists have simple roots, and a general scaling of one
list separates all the sums. By \cite[(8.1)--(8.2)]{CM} and
the above formulas,
\[
 D_{b\one}(u)=(u+3b)^5(u^2-5bu-25b^2).
\]
The multiplicities follow by multiplication for a general ratio.
For equal lists the six unordered sums of the three distinct
values are distinct, as is seen by comparing their rational
and $\sqrt5$ parts after division by $b$.
\end{proof}

Here is the position of the symmetric family among related
fibre products. Each surface has fibres $I_5,I_5,I_1,I_1$.
Bouchard and Donagi \cite[Tables~7 and~11, case~4]{BD} treat
free order-five quotients of smooth fibre products with this
configuration, with Hodge numbers $(3,3)$ downstairs. In our
family the two $I_5$ fibres at infinity coincide on the base.
For weights $b_1\one,b_2\one$ of general ratio the additional
collision at $s=-3(b_1+b_2)$ gives $25$ further nodes. Translating
the finite common value to zero gives the configuration of
\cite[\S4, $i=0$]{Ino}, with two common $I_5$ fibres. Inoue
obtains $(51,1)$ for the small resolution there. In the rest of
this section we keep the finite singular sets disjoint.

\subsection{The quotient of the section}
Bini and Favale \cite[\S5.4]{BF} construct a smooth anticanonical
member of $S\times S$ with a free diagonal action of order five.
Use this member for $Z$ and put $p:Z\to\bar Z$. The comparison
upstairs is unchanged by this choice, by deformation invariance
in the smooth linear system with the ambient labels fixed.
An order-five automorphism of $S$ cycles a pentagon of lines.
Indeed the ten lines form the Petersen graph, identified with
two-element subsets of five symbols, with adjacency given by
disjointness. The group $\operatorname{Aut}(S)\simeq\mathfrak S_5$
acts as the full automorphism group of the graph. Indeed the
action is faithful since fixing the ten lines gives a plane
automorphism fixing four points in general position, and the
five maximal independent sets of size four recover the five
symbols. Fix a single generator $g$ of the diagonal group.
In each factor label the symbols by $\Z/5$ so that $g(i)=i+1$.
Choose the lines indexed by $j\in\Z/5$ on the two factors in
the respective cyclic orders
\[
       \{j,j+2\},\qquad \{-2j,-2j+1\}.
\]
In each list consecutive pairs are disjoint as sets of symbols,
and nonconsecutive pairs meet. Thus these are pentagons of lines
and $g$ rotates them by one and two steps respectively, since
$-2\cdot 2\equiv1\bmod 5$.
In particular $H^2(Z,\Z)$ and its dual are each two copies of
the regular integral permutation module.

The quotient has trivial canonical bundle. The free action
preserves the volume by the holomorphic Lefschetz formula,
since $H^{0,1}=H^{0,2}=0$ and the holomorphic Lefschetz number
of a nonidentity element is zero. Weak Lefschetz gives
$\pi_1(Z)=1$. With $G=\Z/5$ the homological Cartan--Leray
spectral sequence gives
\begin{equation}\label{eq:coinv}
 H_2(\bar Z,\Z)=H_2(Z,\Z)_G=\Z^2 .
\end{equation}
Indeed $H_2(G,\Z)=0$, the row $H_1(Z)$ is zero and the only
remaining possible incoming differential to the coinvariants
is from $H_3(G,\Z)=\Z/5$, hence zero. The two factor
anticanonical bundles have natural linearizations. Their
descents $\bar c_1,\bar c_2$ pair as a dual basis with
the coinvariants (use the dual pentagon bases).
The two numbers $(i,j)$ are therefore integral curve coordinates.
The invariant Picard rank is two and the Euler number is $-10$,
giving $h^{2,1}=7$. The cubic term of the quotient
Riemann--Roch formula of Bini and Favale \cite[Theorem~3.2]{BF}
gives the same intersections as pulling back to $Z$ and
dividing by five. Both mixed triples are $5^2/5=5$, and
the pure cubes vanish.

\begin{lemma}\label{lem:etale}
For $\beta=(i,j)\ne(0,0)$ one has
\[
 N^{\bar Z}_{ij}=\frac15\sum_{\gamma:\ p_*\gamma=\beta}N^Z_\gamma ,
 \qquad
 p^*J^{\bar Z}(Q,-1)=J^Z(Q,-1)\big|_{\gamma\mapsto p_*\gamma}.
\]
\end{lemma}
\begin{proof}
The pullback of the cover to a tree of rational curves is
trivial, since it is trivial on each component and the dual
graph is a tree. The stack of lifts of a stable map is finite
\'etale of degree five over the stable-map stack. More explicitly,
in a family the pushforward of the structure sheaf of the
pulled-back cover to the base is locally free of rank five
by base change, since each fibre is five trees with vanishing
$H^1$. Its spectrum is \'etale by the fibre description.
The cover is the base change of that spectrum to the universal
curve by the evaluation map of algebras, an isomorphism on
fibres. Choosing a sheet gives a lift, with stability unchanged.
The relative obstruction theories over prestable curves pull
back since $TZ=p^*T\bar Z$. Thus the virtual classes pull back
and the cotangent classes agree. This proves the first formula.
With one marking the choice of lift is equivalently the choice
of a lift at that mark, giving the second by flat base change
of evaluation. The constant term agrees as well.
\end{proof}

\subsection{The quotient of the fibre product}\label{ss:quotientV}
Set all weights on each factor equal, possibly different on
the two factors. Write $\rho$ for rotation of the coordinates
$x_i$. It preserves $\eta_S$ by \eqref{eq:penta}, extends to
the compactified pencil, and permutes the five sections and
the components and nodes of $F_\infty$ cyclically.
The computation in the proof of
Theorem~\ref{th:gamma-pentagon} gives two Morse points at
unit weights with constant tuples $x_i=(1\pm\sqrt5)/2$ over
$5(1\pm\sqrt5)/2$, respectively. The five other Morse points
are the cyclic translates of $(-1,-1,0,-1,0)$ over $-3$.
Thus the finite singular fibres consist of two irreducible
nodal curves and a cycle of five rational curves at $-3$.
For the latter, all five singularities are nodes, the arithmetic
genus is one and relative minimality excludes rational tails.
Rotation permutes the nodes cyclically, so the same holds for
the components. These calculations
also show that fixed points of $\rho$ can occur only at finite
singular values, since in the affine part all coordinates must be equal.

Use $(\rho,\rho^2)$ on the compact product. The action is free,
since finite singular sets are disjoint and there are no fixed
points at infinity. One can resolve equivariantly and projectively.
Number the component surfaces at infinity by $(i,j)\in(\Z/5)^2$.
Each orbit under $(1,2)$ consists of pairwise disjoint surfaces.
Indeed two distinct index pairs in it cannot differ by $\pm1$
in both coordinates. Blow up the successive orbits of strict
transforms as in Section~\ref{sec:saturation}. The action stays
free, and $\omega$ descends to a form $\bar\omega$ on the
smooth quotient $\pi:V\to\bar V$.

Here the topology in Proposition~\ref{lem:b3} can be obtained
without any surface period comparison. In the calculation there
of $H^1(U_i;k)$, the five sections meet the five components at
infinity in the identity matrix after relabelling. Thus the
map $H^2(R_i,U_i;k)\to H^2(R_i;k)$ is injective, since the
component classes are detected by pairing with the sections.
The pair sequence gives $H^1(U_i;k)=0$ over every field.
This replaces the use of Lemma~\ref{lem:circle} in that proof.

The presentation in Proposition~\ref{lem:b3} becomes the exact
sequence of $\Z[G]$-modules
\[
  0\longrightarrow\Z[G]^2\longrightarrow
       \Z[G]^9\longrightarrow H^2(V,\Z)\longrightarrow0 .
\]
Indeed on each compactified surface the five original boundary
lines form a basis before the pencil blowups. They have
self-intersection $-1$ by adjunction and degree one, determinant
one and full rank five. The five exceptional sections give
another regular permutation module. The 25 component surfaces
give five orbits and the row and column relations give two.
It follows that $h^{1,1}(\bar V)=7$. The Euler number is ten, so
$h^{2,1}(\bar V)=2$ and $b_3(\bar V)=6$.

The regular modules have zero higher group cohomology, so
the long exact sequence gives
\begin{equation}\label{eq:regularvanishing}
          H^a(G,H^2(V,\Z))=0 \qquad(a>0).
\end{equation}
In the cohomological Cartan--Leray spectral sequence of this
free action,
\[
 E_2^{a,b}=H^a(G,H^b(V,\Z))\ \Longrightarrow\
                      H^{a+b}(\bar V,\Z),
\]
all terms of positive group degree in total degree three vanish
by \eqref{eq:regularvanishing}, $H^1(V,\Z)=0$ and $H^3(G,\Z)=0$.
Write $N_G=\sum_{k=0}^4g^k$ for the norm. The periodic
resolution of the cyclic group, with maps $g-1,N_G$, gives $H^{2k-1}(G,\Z)=0$ and $H^{2k}(G,\Z)=\Z/5$
for $k\ge1$. The edge homomorphism therefore embeds
$H^3(\bar V,\Z)$ into the free group $H^3(V,\Z)^G$.
By duality $H_3(\bar V,\Z)$ is free as well.

\subsection{Descent without inverting five}
Start at positive real weights constant on each pentagon,
with $s$ large and positive. Continue on the symmetric slice
with equal logarithms on each pentagon. The integral comparison
of Section~\ref{sec:saturation} intertwines the two actions.
Indeed at the starting point the action preserves the positive
sphere with its orientation. Rotation of a
weight path permutes the individual coordinate monodromies.
Choose the action on classes by transport of divisors, so the
corresponding line bundles are permuted in the same order
(reversing the labelling if necessary). The small resolution
by orbits is defined also over the independent weights, with
the rotation covering permutation of those weights. The
monodromy translates of the positive class span rationally by
the calculation preceding Lemma~\ref{lem:unique}. Equality follows
also on the free lattices.

Identify $K=H$ as above. Both the pullback of $\Kf(\bar Z)$ and the
homological transfer of $H_3(\bar V,\Z)_{\fr}$ contain
\[
                    J_0=\Z[\cO_Z]+N_G K .
\]
For pullback use direct image of vector bundles under the
finite cover. For transfer use transfer after pushforward of
cycles. At the starting point the positive sphere is itself the
transfer of its oriented quotient. Transport gives the remaining
generator throughout the slice.

Both images have rank six and determinant at least $5^6$
in absolute value. Indeed each form scales by five under its
map, by Riemann--Roch and the degree of the cover on one side
and transverse intersection on the other. The two forms
downstairs are integral and nondegenerate over $\Q$ by duality
and the rational Chern character. Both maps are therefore
injective on free groups. To compute the determinant inside $J_0$ take the
structure sheaf, norms of two degree-two lifts, norms of two
degree-four lifts and the norm of the point. Use one basis
element in each of the two regular permutation modules and
the corresponding dual basis elements. The leading degree-two
and degree-four norms have pairing matrix $5\,\id_2$ up to
sign. The leading point is five times the point. Opposite
filtration degrees thus give determinant $5^6$ on these six
vectors, regardless of the higher terms. The inclusions and
these determinant bounds force the two images to coincide with $J_0$.

In particular the comparison downstairs is defined by
$\operatorname{tr}_{\pi}(\delta_{\bar E})=\delta_{p^*\bar E}$,
where $\operatorname{tr}_{\pi}$ denotes homological transfer.
The kernel of pullback on the full $K$-group is its torsion,
since $K$ is free and the induced map on the free quotient is
injective. For $\bar E\in\Kf(\bar Z)$,
pullback of the tangent bundle and Chern character,
Lemma~\ref{lem:etale} and integration of a transfer give
\[
 \frac{1}{A}\int_{\delta_{\bar E}}\bar\omega
    =\frac{1}{5A}\int_{\delta_{p^*\bar E}}\omega
    =\int_{\bar Z}\Ga(T\bar Z)\ch_L(\bar E)
                e^{-\bar T} J^{\bar Z}(Q,-1).
\]
Here $\bar T$ descends the invariant flat parameter on the
two-variable slice. The pairing descends by the same factor
and the argument of Section~\ref{sec:pair} gives the Yukawa
identity. The two independent logarithmic ratios show local
completeness as upstairs. This proves Theorem~\ref{th:pent}(ii).

The torsion qualification is essential. Equation~\eqref{eq:coinv}
gives $\operatorname{tors}H^3(\bar Z,\Z)=0$. On the other hand
$\pi_1(\bar V)=\Z/5$ by Proposition~\ref{lem:b3}, so
$\operatorname{tors} H^2(\bar V,\Z)=\Z/5$. In fact the
torsion of $K^0_{\rm top}(\bar Z)$ is also $\Z/5$. The first
Chern class injects on it since $H^4(\bar Z,\Z)$ and
$H^6(\bar Z,\Z)$ are free by \eqref{eq:coinv} and duality,
so the fourth filtration step is free by the spectral sequence
of \cite{AH}. The nontrivial character line bundle minus one
has zero rational Chern character and generates by its first
Chern class, using $\pi_1(\bar Z)=G$. Thus the torsion
exchange found for toric hypersurfaces in \cite{BK} does not
extend to this pair of quotients.

\subsection{The integral kernel on the symmetric slice}
We determine which compact cycles have zero period when the five
weights on each factor agree. Throughout, the two common values
$b_1,b_2$ vary \emph{independently}. Take germs on logarithmic sheets
near large radius in $t_i=b_i/s$. Write
\[
  \mathcal P_{\rm sym}(\delta)=\int_\delta\omega,\qquad
  E_i=w_i^{-1}(s+3b_{3-i}),\qquad
  \eta_i=dw_i\wedge\alpha_i
\]
on the regular locus, with $\alpha_i$ understood as a relative
differential. Thus in the Weierstrass coordinates above,
$\alpha_i=-h^{-1}d\xi/\upsilon$ on a fibre, where $h$
is the fifth root of the product of the weights in factor $i$.
Indeed \eqref{eq:pent-wei} uses the base differential $d(w_i/h)$ last.
The $E_i$ are taken in $R_i$ and are smooth compact elliptic curves.
Write $C_{i,j}$ for the component of the finite $I_5$ of the
$i$-th pencil parametrized in cyclic coordinates starting at
$x_{j-1}$ by
\[
                  (-1,y,-1-y,-1,0).
\]
Take the closure in $R_i$. The five components are cyclic translates.
For $\gamma\in H_1(E_{3-i},\Z)$ write $[C_{i,j}\times\gamma]$
in the order of the indicated cycles, using the natural inclusion
in $V$. Let $\lambda_{i,j}$ be the $j$-th weight on the $i$-th factor.

Hulek and Verrill \cite[Proposition~2.1]{HV} construct these
ruled-surface cycles for fibre products and compute their intersection
matrix and the resulting exact sequence over $\C$. We show that
the cycles span the period kernel integrally. For transverse
derivatives yielding elliptic periods on an involution locus of
another threefold see \cite[(4.27)--(4.31), (4.38)]{GvH}. The
single-pentagon integral calculation is in Section~\ref{sec:roots}.

\begin{theorem}\label{th:pentsplit}
The lattice of compact cycles with identically zero period on
the two-variable slice is
\[
 \ker\mathcal P_{\rm sym}=\ker N_G
  =\bigoplus_{i=1}^2
     \big(A_4(-1)\otimes H_1(E_{3-i},\Z)\big)
     \ \subset\ H_3(V,\Z).
\]
Here $A_4(-1)$ has the negative Cartan form and is represented by
any four components in chain order in the corresponding products.
The period image has rank six. It has index five in the period
image of $H_3(\bar V,\Z)$ for the descended form.

For periods of the indicated cycles continued off the slice,
the differential in the ten weights and $s$, keeping the curve
characters at the identity, is
\begin{equation}\label{eq:pentnormal}
 d\int_{[C_{i,j}\times\gamma]}\omega
   =2\pi\mathrm i\,s\left(\int_\gamma\alpha_{3-i}\right)
               d\log\frac{\lambda_{i,j+1}}{\lambda_{i,j}} .
\end{equation}
In particular these normal derivatives recover all sixteen
integral coordinates of a cycle in the kernel.
\end{theorem}
\begin{proof}
\emph{The six independent germs.}
The invariant form kills $\ker N_G$. On $H^G$ it suffices to
test the transfer from $\bar V$, since the transfer has full
invariant rank. Divide the periods downstairs by $A$ and use
the formula in the descent calculation. The coefficient at
$t_1^0t_2^0$ is the polynomial
\[
 \int_{\bar Z}\Ga(T\bar Z)\ch_L(\bar E)
                  \exp(-X_1\bar c_1-X_2\bar c_2),\qquad X_i=\log t_i .
\]
Indeed the corrections to the flat parameters and $J^{\bar Z}-1$
have positive order. Coefficients of powers of the logarithms are
unique by independent continuation around the two axes, followed
by polynomial interpolation. In the displayed polynomial the
cubic detects rank. After rank vanishes the two quadratics from
$\bar c_1,\bar c_2$ are independent since both mixed triple
products are five and the pure cubes are zero. The linear terms
then detect the degree-four symbol by duality, and the constant
detects the top symbol. Thus the invariant period map is injective
even after complexification. Since $5\mathcal P_{\rm sym}(\delta)=
\mathcal P_{\rm sym}(N_G\delta)$, this proves $\ker\mathcal P_{\rm sym}=\ker N_G$.

\emph{The two indices by Cartan--Leray.}
We compute the relevant lattices independently of the comparison
with $K$-theory. First $H^4(\bar V,\Z)$ is torsion-free. Indeed
$\operatorname{Ext}^1(H_2(\bar V,\Z),\Z)$ injects into the free
group $H^3(\bar V,\Z)$, so the finitely generated $H_2(\bar V,\Z)$
is torsion-free. Apply integral Poincar\'e duality.

Return to the spectral sequence of Section~\ref{ss:quotientV}.
The only possibly nonzero differential out of $(0,3)$ or into
$(4,0)$ is
\[
 d_4:E_4^{0,3}=H^3(V,\Z)^G
       \longrightarrow E_4^{4,0}=H^4(G,\Z)=\Z/5 .
\]
In fact the earlier targets $(2,2),(3,1)$ and sources $(2,1),(1,2)$
vanish by \eqref{eq:regularvanishing} and $H^1(V,\Z)=0$.
There are no incoming differentials at $(0,3)$ or outgoing
differentials at $(4,0)$. Now $E_\infty^{4,0}$ is the last
filtration subgroup of $H^4(\bar V,\Z)$, so it must vanish
since it is finite. Thus $d_4$ is onto. The edge map is
pullback, giving the integral exact sequence
\begin{equation}\label{eq:transferedge}
 0\longrightarrow H^3(\bar V,\Z)\xrightarrow{\ \pi^*\ }
 H^3(V,\Z)^G\xrightarrow{\ d_4\ }\Z/5\longrightarrow0 .
\end{equation}

Poincar\'e duality identifies pullback with homological transfer.
The rank-six unimodular pairing downstairs scales by five, so
\[
 [H^G:\operatorname{tr}_\pi H_3(\bar V,\Z)]=5,\qquad
                  |\det H^G|=5^6/5^2=5^4 .
\]
The fixed lattice in cohomology is primitive since it is the
kernel of $g-1$ on a free group. Hence the nonzero Smith factors
of $\pi^*$ into the whole group are $1,1,1,1,1,5$.
The evaluation pairings are perfect on the free groups in
degree three. Thus $\pi_*$ is the integral transpose of $\pi^*$
and
\[
                 [H_3(\bar V,\Z):\pi_*H]=5 .
\]
By $\omega=\pi^*\bar\omega$ and the injectivity downstairs just
proved, this is the index of the two period images.

\emph{Saturation of the ruled-surface lattice.}
The primitive fixed lattice in $H$ has orthogonal complement
$\ker N_G$. Indeed $N_G$ is self-adjoint for the intersection
form and its image spans the fixed space rationally. The two
lattices have equal absolute determinant since $H$ is unimodular.
Pairing gives a surjection from $H$ to the dual of either
primitive sublattice with kernel the other, so both discriminant
groups have order $[H:H^G\oplus\ker N_G]$. In particular
$\ker N_G$ has rank sixteen and determinant $5^4$.

Each ruled surface has zero restriction of the three-form and
its products persist along the slice. We also verify their
inclusion in $\ker N_G$ topologically, so the integral lattice
calculation is independent of the period argument. The order-five
group acts trivially on $H_1(E_{3-i},\Z)$ since a nonidentity
matrix of order five over $\Q$ needs the cyclotomic factor of
degree four. It acts transitively on the five components. Thus
\[
 N_G[C_{i,j}\times\gamma]=\sum_k[C_{i,k}\times\gamma].
\]
Take an oriented embedded basis loop for $\gamma$ and let
$r:V\to R_{3-i}$ be projection. The sum is dual to
$r^*\PD_{R_{3-i}}[\gamma]$. To check this even along the nodes,
pull back the Thom class of the loop with supports. Duality
with supports identifies its target with
\[
 H^3_{r^{-1}(\gamma)}(V,\Z)\simeq H_3(r^{-1}(\gamma),\Z)
       =\bigoplus_k\Z[C_{i,k}\times\gamma].
\]
The last equality follows by Mayer--Vietoris since the products
meet along circles. At a smooth point of each component away
from the nodes the projection is a submersion, giving local
coefficient one in the product orientation. This determines
the supported class, and forgetting supports proves the claim.
The class vanishes because the rational surface $R_{3-i}$ has
$H_1(R_{3-i},\Z)=0$. This also gives the relation among the
five products for every loop.

Four components in chain order have intersection matrix the
negative $A_4$ Cartan matrix. Crossing with fibre loops tensors
this matrix with the elliptic intersection matrix. Indeed the
other pencil is smoothly trivial on a disc about the given
value in the common base. Within this product one can perturb
the first cycle in $R_i$ to calculate even the self-intersections,
and moving a loop past a surface contributes sign $+1$.
The two sets are orthogonal since they lie over distinct points.
Each block has rank eight and determinant $5^2$, since the
Cartan determinant is five and the elliptic form is unimodular.
Their sum has the same rank and determinant as $\ker N_G$.
The square of the index is therefore one, proving saturation.

\emph{The same indices from the integral comparison.}
Here is a second calculation using the explicit transfer image
$J_0$ of the descent argument. In its six generators replace
$5[\cO_{\pt}]$ by $[\cO_{\pt}]$. These vectors form a basis
of $H^G$. Indeed after subtracting the rank, the invariant
degree-two symbol is a sum of multiples of the two orbit sums.
Subtract the corresponding norms and repeat in degree four
using the dual permutation bases. The remaining invariant top
symbol is a multiple of the point. Consequently
$[H^G:J_0]=5$ and $|\det H^G|=5^4$. Finally transfer takes
$\pi_*H$ to $N_GH$, and $J_0/N_GH$ has order five. It is
generated by the structure sheaf, whose rank is one while every
norm has rank divisible by five and $5[\cO_Z]=N_G[\cO_Z]$.
This recovers the pushforward index as well.

\emph{The normal differential.}
Take $i=1,j=2$ and omit the first weight index. On the component
$x=-1$ the only point added to the affine parametrization is at
$y=\infty$. Before the pencil blowup use $t=1/y$ and $x$ there.
In the projective chart $X_2=1$ of the compactification these
coordinates give
\[
  h=t,\quad X_1=tx,\quad X_3=(1+t)/x,\quad
  X_4=t(1+t+tx)/x,\quad X_5=t^2(1+x).
\]
Here $h$ is the homogenizing coordinate. The formulas extend
regularly, with $x=(1+t)/X_3$, near $(x,t)=(-1,0)$.
The moving base point is $t=0,\ x=-\lambda_3/\lambda_2$.

Choose a smooth radial cutoff $\chi$ zero on a large closed
disc in the $y$-plane and one outside a larger disc. Set
$\ell=\log(\lambda_3/\lambda_2)$ with initial value zero.
Transport the component as a smooth sphere by the graph
\[
                         x=-\exp(\chi\ell).
\]
Near zero use the original affine parametrization. Near infinity
the graph lifts smoothly to the moving blowup, since
$(x+\lambda_3/\lambda_2)/t=0$ there. Its $w_1$-values stay uniformly
near $-3b_1$ by compactness. Over the graph follow $\gamma$ in
the second pencil at $v=s-w_1$, using a smooth trivialization
on a small disc of regular values and for nearby parameters.
These varying cycles represent flat transport by continuity.

With the differential convention above, $\omega=s\eta_1\wedge
\alpha_2$ on this part of the level. Only the restriction of
$\alpha_2$ to the fibre enters after integration over the loop.
The pullback of $\eta_1$ to the sphere is zero off the annulus
and equals $\ell\,d\chi\wedge d\log y$ on it. Differentiating at
$\ell=0$ thus uses only the original elliptic period, constant
over the sphere. The annular integral of $d\chi\wedge d\log y$
is $2\pi\mathrm i$ with the complex orientation. This proves
\eqref{eq:pentnormal}. Rotation and exchange of the two surfaces
give the other formulas without a sign change.

For each fixed loop the five cyclic differences of logarithmic
coordinates generate the integral covectors of coordinate sum
zero, with sole relation their sum. Indeed deleting one difference
leaves the successive differences along a path. They form a basis
by taking partial sums. The two periods of a symplectic basis
of the smooth elliptic curve are independent over $\mathbb R$
by the bilinear relations. After division by $2\pi\mathrm i s$,
reading each coefficient in that period basis therefore recovers
the integer coefficients of the four component products with
each basis loop, for each factor.
\end{proof}

\begin{corollary}[Intersection from the second moments]\label{cor:hesscompact}
For each factor fix its fifth weight and use the four log ratios
to it as transverse coordinates. Let $M_i$ be five times the
Hessian in these coordinates of
$\log\big(\eps(W_\lambda^2)/2\big)$ at equal weights on that
factor. Choose oriented symplectic bases of the $H_1(E_i,\Z)$.
On the kernel of Theorem~\ref{th:pentsplit}, use the four derivative
coordinates in each of the two elliptic periods as in
\eqref{eq:pentnormal}, dividing out $2\pi\mathrm i s$.
In the order transverse coordinate followed by loop index,
the compact intersection form is
\[
   \bigoplus_{i=1}^2
      -M_i^{-1}\otimes\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
In particular the two second fusion moments determine the pairing
on the integral kernel in these coordinates.
\end{corollary}
\begin{proof}
On either pentagon write $m_j=\lambda_{j+2}\lambda_{j+4}$.
By Section~\ref{sec:second-moment},
$\eps(W_\lambda^2)/2=\sum_j m_j$.
The covector of the $j$-th component in \eqref{eq:pentnormal}
is $d\log(m_{j-1}/m_{j+1})$. The corresponding root in the
coordinate-sum-zero lattice of $\Z^5$ is $e_{j-1}-e_{j+1}$,
using the standard basis $e_j$. The dot products are $2$ on
the diagonal, $-1$ for differences of indices $\pm2$, and
zero otherwise. Indeed the two neighbours of $C_{i,j}$ are
$C_{i,j\pm2}$, as one sees at $y=0,-1$ in its parametrization.
Thus the component intersection matrix is the negative of
this root pairing.

Explicitly, let $V'$ have as columns the exponent vectors of
$m_j$ in the four varying weights. Its restriction to the real
sum-zero space sends these roots to the four-coordinate
covectors above and is invertible by the path-basis calculation.
Writing $P_0$ for orthogonal projection to that space,
differentiation gives $M_i=V'P_0(V')^{\mathsf t}$. Hence its
inverse represents the dot product in the covector coordinates.
Tensoring with the intersections of the loops proves the formula.
\end{proof}

\subsection{Three one-parameter specializations}
In all three examples take the identity characters, unit weights and
$s_0\gg0$ on the real sheet. The notation $G_s$ still denotes
monodromy over the complement of the finite critical sums, now
counted without repetition. Put $p=[\cO_{\pt}]$ and
$J_{\rm per}=\Z[G_s]p$ as before. We distinguish this lattice
from its image in germs until injectivity on its span is proved.

\begin{example}[The pentagon and the plane]\label{ex:mixedcollision}
Pair the degree-five pentagon with the toric plane. Then
\[
 \rk H=14,\qquad J_{\rm open}=P,\qquad [H:P]=81,\qquad
 J_{\rm per}\subsetneq P,\qquad \rk J_{\rm per}=6 .
\]
The branches of $A$ span a space of dimension six. Thus even
for smooth characters and Morse critical points the equality
$J_{\rm per}=P$ in Theorem~\ref{th:mixed} can fail when
critical values coincide.
\end{example}
\begin{proof}
The first pencil has the finite $I_5$ at $-3$ and two simple
nodal fibres as in Section~\ref{ss:quotientV}. The plane
potential is $x+y+1/(xy)$. Its critical points are
$x=y=\zeta$, $\zeta^3=1$, with logarithmic Hessian
$\zeta\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
and values $3\zeta$. The latter have distinct imaginary parts
and the three pentagon values are real. Thus the two sets of
three values give nine distinct sums. Each sum involving $-3$
comes from five critical pairs. In particular one cannot use
the separate meridians of Lemma~\ref{lem:common}.

The ranks of the two Picard groups are five and one. Hence
Theorem~\ref{th:pent} and Proposition~\ref{prop:index} give
$\rk H=14$ and $[H:P]=3^4$. The joins of
Proposition~\ref{prop:ambient} lie in the open level, so
$P\subseteq J_{\rm open}$. Take $s_0$ large enough for a small compact neighbourhood
of the weights, which is possible by finiteness of the critical
schemes. At nearby general weights with the same characters,
Theorem~\ref{th:mixed} gives $J_{\rm open}=P$
because the pentagon divisors form a basis. Any given singular
cycle on the present open level has compact support and can
be moved to these nearby open levels. Indeed the projection
from the open family is a submersion near the support, so a
smooth lift of a short parameter segment has a flow there for
a uniform positive time. Its image in the compact family is
parallel transport. Since $P$ is flat by the join construction,
this gives $J_{\rm open}\subseteq P$ at the special weights.
Likewise any fixed based loop in the regular $s$-plane avoids
the critical sums throughout a sufficiently small perturbation
of the weights, by compactness. Its action thus preserves $P$
by transport from general weights. As $p\in P$ by
Proposition~\ref{prop:index}, we get $J_{\rm per}\subseteq P$.

\emph{The upper bound.}
Cross four components in chain order of the finite $I_5$ with
loops in the plane pencil's compact elliptic fibre at $s+3$.
The products span a monodromy-stable subspace $R\subset H_\Q$.
Indeed the components stay fixed and the loops transport in
smooth fibres all along the regular $s$-plane. The intersection
form is the negative $A_4$ Cartan form tensored with the elliptic
form by the disc calculation of Theorem~\ref{th:pentsplit}.
Thus $\dim R=8$. Their period germs vanish since the products
stay on complex surfaces.

To see geometrically that $p\perp R$, choose a pentagon line $e$
and put $D=[\cO_{S_1}(e)]-1$. Since $c_1 e=1$,
\[
             i^*(D\boxtimes[\cO_{\pt,S_2}])=p .
\]
Indeed the only surviving Chern character is the top class,
of integral one by the divisor sequence, and $K$ is torsion-free.
Use the closed chamber torus of Theorem~\ref{prop:surfaceframe}
for the plane point in \eqref{eq:join}. The first piece is empty.
For $s_0=2b$ with $b$ larger than $|w_2|$ on that torus, the
other piece lies over $\Re u>b$, away from $u=-3$. Therefore
$\Q[G_s]p\subseteq R^\perp$, of dimension six.

\emph{Six independent translates.}
The rightmost sum $5(1+\sqrt5)/2+3$ is simple. The observation
after Lemma~\ref{rem:normal} gives $T_{[\cO_Z]}\in G_s$.
Allow just the common scale of each pencil to vary, say $a,b'$
in $\C^\times$. Delete the loci where two of the nine values
$a\alpha+b'\beta$ coincide, with $\alpha,\beta$ ranging over
the distinct values above. On this connected open set the
complements of the nine points form a locally trivial bundle,
even though some critical points have the same value throughout.
Hence the fixed pencil group is normal in the total monodromy
group. Both scale windings can be realized in this open set by
general position and lifted at large $s$, as in
Lemma~\ref{rem:normal}. They act by tensoring with
$\cO_Z(-c_1)$ and $\cO_Z(-c_2)$, respectively. Conjugating gives the transvections in
\[
             v_{mn}=[\cO_Z(mc_1+nc_2)],\qquad m,n\in\Z .
\]
Thus $(1-T_{v_{mn}})p=v_{mn}$ puts every $v_{mn}$ in the orbit
lattice. Here and below we suppress restriction of divisors to $Z$.

Under the ordinary Chern character their rational span contains
$1,c_1,c_2,c_1^2,c_2^2,c_1^2c_2$ by interpolation of
$\exp(mc_1+nc_2)$ in $m,n$. These classes are independent.
Indeed the pure cubes vanish and
$\int_Z c_1^2c_2=\int_Z c_1c_2^2=5\cdot9=45$ by integration
against $c_1+c_2$ on the product. This proves
$\Q[G_s]p=R^\perp$.

Finally the period germ of each $v_{mn}$ is nonzero. By
\eqref{eq:pentcentral} its leading polynomial in $\log s$
has cubic coefficient $\int_Z(c_1+c_2)^3/6=45$ before the
common factor $L^{-3}$. If $x\in H_\C$ has zero germ, so does
$(1-T_{v_{mn}})x=\chi(v_{mn},x)v_{mn}$. Thus $x$ is orthogonal
to $R^\perp$ and lies in $R_\C$. Since $R$ is nondegenerate
and its periods vanish, the germ map is injective on the
complex span of the orbit. This proves the assertion about
branches.
\end{proof}

\begin{example}[The diagonal of the two pentagons]\label{ex:pentdiag}
Return to the two pentagons. In Theorem~\ref{th:pentsplit}
impose $t_1=t_2=t$ with equal logarithms, and put
$C=i^*(c_1+c_2)$. For the resulting period map $\cP_{\rm diag}$,
\[
 \ker\cP_{\rm diag}
  =\left\{\delta_E\in H:\ \int_Z\ch(E)C^j=0
                       \text{ for }0\le j\le3\right\}.
\]
This is a saturated lattice of rank eighteen containing
$\ker\cP_{\rm sym}$ with free quotient of rank two. The compact
periods span a space of dimension four, already spanned by
the branches of $A$ on the diagonal. Here $\rk J_{\rm per}=4$.
\end{example}
\begin{proof}
Write $X=\log t$. By \eqref{eq:pentcentral} and \eqref{eq:mainQL}
the period before division by $A$ is
\begin{equation}\label{eq:diagperiod}
 \int_{\delta_E}\omega=
 \int_Z \ch_L(E)e^{-XC}\Ga(TZ)i^*I(y,-1),
                 \qquad y^\beta=t^{c\cdot\beta},\quad c=c_1+c_2 .
\end{equation}
We explain the symmetry on the cohomology used in this formula.
Identify the two surfaces and exchange the factors on $M$.
This induces an involution on $H^{\rm even}(Z,\Q)$ since
$i^*$ is onto there and its kernel on even cohomology is the
annihilator of $c$. Indeed $i_*i^*a=ca$, and if $ca=0$ then
$i^*a$ pairs to zero against every restriction, hence vanishes
by duality. The same construction applies to the two independent
pentagon rotations. Integration is invariant since it is given
by multiplication by $c$ and integration on $M$. This argument
requires no exchange automorphism of the chosen member $Z$,
of the resolution, or of either quotient.

The subspace fixed by the rotations and exchange has dimension
one in each of degrees $0,2,4,6$. In degree two the rotations
fix just the two orbit sums $c_1,c_2$ on the two permutation
modules, and exchange fixes their sum. Degree four is dual to
degree two, and the extreme degrees are trivial representations.
Thus the invariant algebra is $\Q[C]$ with basis
$1,C,C^2,C^3$, since
\[
       \int_Z C^3=\int_{S\times S}(c_1+c_2)^4=6\cdot5^2=150 .
\]
The two mixed triples upstairs are both $25$. In particular
within the six-dimensional $G$-fixed space the two directions
lost under exchange are represented in ordinary Chern characters
by $c_1-c_2$ and $c_1^2-c_2^2$. Indeed these are independent,
fixed by $G$ and negated by exchange, and the four powers of
$C$ are fixed by both.

By adjunction $\Ga(TZ)=i^*(\Ga(TM)/\Gamma(1+c))$. Every
coefficient of $i^*I(y,-1)$ on the diagonal is invariant as
well, by functoriality of $J^M$ under the indicated surface
automorphisms and exchange, since the specialization groups
classes by total anticanonical degree. Thus the factor multiplying
$\ch_L(E)$ in \eqref{eq:diagperiod} takes values in
$\C[C]$. This proves sufficiency of the four vanishing conditions,
as $\int_Z\ch_L(E)C^j=L^{3-j}\int_Z\ch(E)C^j$.

Conversely a zero germ has zero polynomial at order $t^0$,
\[
              \int_Z\ch_L(E)e^{-XC}\Ga(TZ)=0 .
\]
Indeed continuation $X\mapsto X+L$ and polynomial interpolation
separate the coefficients of powers of $X$, after which one
takes constant terms in $t$. The four coefficients test against
$C^j\Ga(TZ)$ up to nonzero scalars. These form a basis of
$\C[C]$ because the Gamma class has constant term one there.
This proves necessity over $\C$. On $1,C,C^2,C^3$ the matrix of the four rational
functionals is $150$ times the anti-identity matrix.
Hence the integral kernel has rank $22-4=18$ and is saturated.
It contains the rank-sixteen kernel of Theorem~\ref{th:pentsplit}
by restriction, and the latter is saturated in $H$, proving
the assertion on the quotient.

It remains to check continuation in $s$ alone, with $t=1/s$.
Let $W_0\subset H_\Q$ correspond to $\Q[C]$ under $\ch$.
The rational kernel just computed is $W_0^\perp$ for the Euler
form. Indeed dualizing preserves $\Q[C]$ and $\operatorname{td}(TZ)$
is an invariant unit by adjunction, so Riemann--Roch gives
precisely the same four tests. The kernel is monodromy stable
by continuation, hence so is $W_0$. It contains the point since
$\ch(p)=C^3/150$. The rightmost sum $5(1+\sqrt5)$ again comes
from a unique Morse pair. The observation after
Lemma~\ref{rem:normal} gives $T_{[\cO_Z]}\in G_s$. To determine
the large circle action on the entire lattice, identify the
level $s=s_0e^{\mathrm i\theta}$ at unit weights with the level
$s_0$ at weights $e^{-\mathrm i\theta}$ on both factors. The
equations agree after multiplication by $e^{-\mathrm i\theta}$.
Common scaling preserves the pencil base points and the labelled
resolution centres, so this identification extends over the
resolved family and is the identity at both endpoints. The circle
is therefore a simultaneous negative weight turn and acts by
tensoring with $\cO_Z(C)$ by Theorem~\ref{th:pent}. Conjugation
gives the transvections
in all $\cO_Z(mC)$, whose classes therefore belong to
$J_{\rm per}$ by application of $1-T_v$ to $p$. Their Chern
characters $\exp(mC)$ span $\Q[C]$ by interpolation. This
proves $\Q[G_s]p=W_0$. The four tests are independent on
$W_0$, so its periods span the entire diagonal period space.
\end{proof}

\begin{example}[Coincident sums on the bicubic mirror]\label{ex:bicubicdiag}
Take two toric planes with the same potential
$w=x+y+1/(xy)$. Each pencil has three Morse points with
distinct values, but some sums coincide. For the mirror of
a smooth bicubic $Z\subset\PP^2\times\PP^2$ we have
\[
 J_{\rm per}\subsetneq J_{\rm open}=P+\Z p,\qquad
 \rk J_{\rm per}=4,\qquad \rk J_{\rm open}=6,\qquad
 [H:J_{\rm open}]=9 .
\]
The branches of $A$ span a space of dimension four.
\end{example}
\begin{proof}
The critical points are $(\zeta,\zeta)$ with $\zeta^3=1$,
of value $3\zeta$, as in Example~\ref{ex:mixedcollision}.
The sums $6\zeta$ occur once each and $-3\zeta$ twice each.
Theorem~\ref{cor:iritani} gives the assertion about $J_{\rm open}$
since $\rk H=6$. Any based loop avoiding these six sums still
avoids all sums under a sufficiently small perturbation to
general weights. Its action transports in the compact family,
as do $P$ and $p$ on the chosen sheet. Thus
Theorem~\ref{th:orbits} gives $J_{\rm per}\subseteq P+\Z p$.

Put $c=3(H_1+H_2)$ for the hyperplane classes and $C=i^*c$.
As in Example~\ref{ex:pentdiag}, exchanging factors acts on
$H^{\rm even}(Z,\Q)$ via the ambient quotient by the annihilator
of $c$. The fixed space has dimension one in each even degree
by exchange of $H_1,H_2$ and duality. It equals $\Q[C]$ since
$\int_Z C^3=\int_{\PP^2\times\PP^2}c^4=6\cdot 3^4=486$.
Write $W_0\subset H_\Q$ for its inverse image under $\ch$.
By adjunction and Riemann--Roch exchange preserves the Euler
form, so the $(-1)$-eigenspace is $W_0^\perp$.

In \eqref{eq:diagperiod} take $t=1/s$. The Gamma class is
invariant by adjunction, and $i^*I(y,-1)$ is invariant by
\eqref{eq:section-product} since the parameters agree and the
hypersurface factor depends only on $c$ and the total degree.
Thus periods vanish on $W_0^\perp$. For $\ch(E)=C^j$,
$0\le j\le3$, the leading term of $\int_{\delta_E}\omega$
as $s\to+\infty$ is $486L^j(\log s)^{3-j}/(3-j)!$.
Indeed $I$ starts with $1$ and only the scalar term of
$\Ga(TZ)$ contributes to this highest power in $s^C$.
The four distinct powers give independence on $W_0$.
Continuation therefore preserves the kernel $W_0^\perp\otimes\C$
and hence $W_0$. Since $\ch(p)=C^3/486$, we get $\Q[G_s]p\subseteq W_0$.

The rightmost sum $6$ comes from a unique Morse pair, so the
observation after Lemma~\ref{rem:normal} gives $T_{[\cO_Z]}\in G_s$.
The large circle acts by tensoring with $\cO_Z(C)$ as in
Example~\ref{ex:pentdiag}. Conjugation gives $T_v$ for
$v=[\cO_Z(mC)]$, hence $v=(1-T_v)p\in J_{\rm per}$.
The Chern characters $\exp(mC)$ for $m=0,1,2,3$ span $\Q[C]$
by interpolation. Thus $\Q[G_s]p=W_0$, proving both assertions.
\end{proof}

\section{The two-variable calculation}\label{sec:compute}
We compute the entire genus-zero Yukawa tensor of the quotient
using just one pentagon at unit weights.

\subsection{Recovering the invariant equation}
Write $a=c_S$, $p_S$ for the point, and specialize a monomial
on $S$ to $t^{a\cdot\beta}$. Rotation acts on cohomology by a
five-cycle in the pentagon basis. Its invariant space has basis
$(\one,a,p_S)$ and $a^2=5p_S$. By invariance of the small
product, multiplication by $a$ preserves this space. The
grading, the unit and self-adjointness imply that its matrix
in this basis has the form
\[
 M(t)=\sum_{j=0}^3 M_jt^j=
 \begin{pmatrix}
 0& b t^2 & e t^3\\
 1& a_1t & (b/5)t^2\\
 0&5&0
 \end{pmatrix}.
\]
For example the coefficient of the point class in the last
column vanishes by pairing with the unit. Put $\Theta=t\partial_t$
and $P=\sum_m\eps(w^m)t^m/m!$. The point row at $z=1$ satisfies
$\Theta s=sM(t)$ and $s(\one)=P$ by Section~\ref{sec:lift}.
Eliminating the last two entries gives
\begin{equation}\label{eq:ode}
 [\Theta^3-a_1t\Theta(\Theta+1)-2bt^2(\Theta+1)-5et^3]P=0 .
\end{equation}
Indeed the second entry is $\Theta P$ and five times the third
is $\Theta^2P-a_1t\Theta P-bt^2P$.

Use the three moments $10,30,270$ computed in
Section~\ref{sec:pentagon}, either by the relations
\eqref{eq:penta} or by the shifted Ap\'ery period \cite{Ducat}.
Then $P=1+5t^2+5t^3+45t^4/4+\cdots$. Orders two, four and three
of \eqref{eq:ode}, in this order, give
\[
          b=20,\qquad a_1=2,\qquad e=15 .
\]
This uses neither simplicity of the specialized spectrum nor
an enumerative initial value.

\subsection{All bidegrees}
Specialize \eqref{eq:section-recursion} at $z=1$ to this
invariant space. With $R_0=\id$, $R_j=0$ for $j<0$, the matrix
and unit column in degree $j>0$ are
\begin{equation}\label{eq:rec}
 R_j=(j+\ad M_0)^{-1}\sum_{k=1}^3R_{j-k}M_k,\qquad
 J_j=R_j\one .
\end{equation}
Since $M_0^3=0$, the inverse is
$\sum_{b=0}^4(-\ad M_0)^b/j^{b+1}$. For instance
\[
     J_1=2a-20p_S,\quad J_2=5-\tfrac32a-10p_S,\quad
     J_3=5+\tfrac{19}9a-\tfrac{1855}{27}p_S .
\]
Use $x,y$ now for the two weight values divided by $s$. For
$h=c_1+c_2$ form the series in $H^*(S\times S)$
\[
      I(x,y,1)=\sum_{i,j\ge0}x^iy^j
                (J_i\otimes J_j)\prod_{\ell=1}^{i+j}(h+\ell).
\]
This is \eqref{eq:Imain} by the product calculation. Keep its
degree-zero, two and four components $A,B,C$. Write
$B/A=g_1 c_1+g_2 c_2$ and set $q_1=xe^{g_1}$, $q_2=ye^{g_2}$.
For example $A=1+10(x^2+y^2)+O((x,y)^3)$ whereas
$g_1=2x+O((x,y)^2)$ and $g_2=2y+O((x,y)^2)$.
Equation \eqref{eq:ratio} and Lemma~\ref{lem:etale} give
\begin{equation}\label{eq:count}
 \frac15\int_{S\times S}h^2
       \left(\frac CA-\frac{B^2}{2A^2}\right)
       =\sum_{i+j>0}(i+j)N^{\bar Z}_{ij}\, q_1^i q_2^j .
\end{equation}
In particular a triangular recursion computes every coefficient.
At total degree $m$ subtract the known terms of smaller degree
on the right in the original variables $x,y$. The residual
coefficient of $x^iy^j$ with $i+j=m$ is $m N^{\bar Z}_{ij}$.
Apply \eqref{eq:mob} with $r=3$.

\begin{center}
\small
\begin{tabular}{c|rrrrr}
 $m$ & $j=0$ & $j=1$ & $j=2$ & $j=3$ & $j=4$\\ \hline
 1&10\\
 2&15&20\\
 3&15&50\\
 4&10&100&370\\
 5&10&200&1575\\
 6&10&380&5375&10150\\
 7&15&690&15860&54075\\
 8&15&1200&42675&241830&433850\\
 9&10&2050&107290&941650&2729010
\end{tabular}

\smallskip
Genus-zero multiple-cover numbers $n^{\bar Z}_{m-j,j}$ for
$0\le j\le m/2$. Interchanging the two bidegrees gives the rest.
\end{center}

The table also admits a check independent of triangular
substitution. If $V(x,y)$ denotes the left side of \eqref{eq:count}
and $\Theta_1=x\partial_x$, $\Theta_2=y\partial_y$, then
\[
 (i+j)N^{\bar Z}_{ij}
  =[x^iy^j]\,V(x,y)e^{-ig_1-jg_2}
        \det(\delta_{ab}+\Theta_b g_a)_{a,b=1,2}.
\]
This follows by changing variables in the formal residue for
coefficient extraction. Indeed the logarithmic two-form changes
by the displayed determinant, nonconstant Laurent monomials
times that form are exact in the original $q$ coordinates and
the constant term of the Jacobian is one. For a check over
$\Q$ through row nine, work modulo $(x,y)^{10}$ in
\eqref{eq:rec} and the subsequent series operations. For each
$(i,j)$ with $1\le i+j\le9$, truncate the exponential after
power $i+j$, extract the indicated coefficient, divide by $i+j$
and apply \eqref{eq:mob} over the common divisors of $i$ and $j$.

To obtain $C$ the scalar, linear and
quadratic multipliers of $m!$ in the product of the $m$
factors are $1,H_m h,(H_m^2-H_m^{(2)})h^2/2$, with
$H_m^{(r)}=\sum_{\ell=1}^m\ell^{-r}$, $H_m=H_m^{(1)}$.
Integration of $h^2$ times $p_1,p_2,c_1c_2$ gives $5,5,50$,
respectively. For example $N^{\bar Z}_{22}=745/2$ and
$N^{\bar Z}_{33}=274070/27$. Removing covers of $(1,1)$
gives $370$ and $10150$. In flat coordinates the resulting
four independent tensor entries are specified by
\[
 \Yuk_{a,3-a}=5\,\mathbf 1_{\{1,2\}}(a)
  +\sum_{i+j>0}i^a j^{3-a} n^{\bar Z}_{ij}
                 \frac{q_1^i q_2^j}{1-q_1^i q_2^j},
 \qquad 0\le a\le3 ,
\]
with zeroth powers equal to one. Together with
Lemma~\ref{lem:low} this proves Theorem~\ref{th:pent}(iii).

\subsection{Two geometric checks}
We may compute upstairs on a general member by deformation.
Every curve of anticanonical degree one on $S$ is one of the
ten lines, by the anticanonical embedding and adjunction. For
a line $E$, restriction of the equation to $E\times S$ gives
two general anticanonical sections of $S$ as coefficients of a
linear form on $E$. They have five simple common zeros, so
there are $50$ curves of bidegree $(1,0)$ upstairs. For a pair
$E,E'$ the equation on $E\times E'$ is a general $(1,1)$
form and gives a unique smooth curve. The restriction maps
are surjective since the embeddings restrict to complete line
systems. No reducible image of bidegree $(1,1)$ occurs since
it would have to lie on such a smooth graph. In these two
bidegrees maps are embeddings and there are no contracted
unmarked tails. In the first case the normal sequence removes
the two constant directions by the transverse map to
$H^0(\cO_E(1))$. In the second case transversality to the
section in $E\times E'$ identifies the normal bundle in $Z$
with the two line normals pulled back from the factors.
Thus in either case it is $\cO(-1)^{\oplus2}$ by degree and
absence of sections. Each curve contributes one. Division
by five gives the two entries $10,20$ independently of the
period calculation.

\subsection{Contacts and the information retained by the period}
Return to the two contact types of Theorem~\ref{th:vertical}.
For the degree-five surface, summing the input counts over
their numerical labels gives $H_2(1)=H_3(1)=5$ from the moments
$10,30$. The ten exceptional classes sum
to $2a$, by adding the four exceptional divisors and the six
transforms of lines through pairs of blown-up points.
The total correction in \eqref{eq:surface-contacts} is therefore
$4H_2(1)=20$. We obtain $(9\cdot5-20)/5=5$ for the sum of the
two-point invariants in degree three.

Conversely, start with just the two totals $H_2(1),H_3(1)$ and
the marked surface lattice. In the notation of \eqref{eq:ode},
the degree-one calculation gives $a_1=2$ from the sum of the
exceptional classes. The other entries are
\[
 b=4H_2(1)=20,\qquad
 e=3\sum_{a\cdot\beta=3}\langle\pt,\pt\rangle^S_{0,2,\beta}=15
\]
by the divisor equation and the computation above. Thus the same
invariant matrix is obtained directly from tangencies. In
particular \eqref{eq:ode} gives
$4^3[t^4]P=2\cdot3\cdot4\cdot5+40\cdot3\cdot5=720$,
recovering the fourth moment $4![t^4]P=270$. With the classical
quotient data, \eqref{eq:rec} and \eqref{eq:count} now give all
bidegrees downstairs. Thus the fourth moment and the exceptional
curve calculation give independent determinations of $a_1$.

The pentagon makes the effect of specialization explicit.
With cyclic incidence fixed, moments through order three in
five independent weights recover the equations of the affine
loop mirror by Section~\ref{sec:pentagon}. At equal weights four independent
differences of the seven local periods vanish. The weighted
second moment recovers the pairing on their $A_4$ lattice
by Theorem~\ref{th:pentmain} and Corollary~\ref{cor:pent-hessian}. For two pentagons the
symmetric slice retains six of twenty-two compact periods, and
normal derivatives recover the sixteen missing coordinates by
Theorem~\ref{th:pentsplit}. On the free quotient the six
surviving periods form the full system. The three ordinary
moments $10,30,270$ and the classical data suffice for its
genus-zero theory by Theorem~\ref{th:pent}(iii). Upstairs,
Theorem~\ref{th:vertical} recovers the invariants separately in
every numerical class from the two lowest contact types on each
factor with their curve labels.

\end{document}